\documentclass[10pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,booktabs,mathtools}
\usepackage[margin=0.95in]{geometry}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{25,48,71}
\definecolor{accent}{RGB}{12,94,93}
\definecolor{warm}{RGB}{168,72,34}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  hypertexnames=false,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Sharp Bandwidth Exponents and Nonconvex Obstructions for Two-Sample Entropic Optimal Transport},
  pdfauthor={Felix X.-F. Ye},
  pdfsubject={60D05, 49Q22, 35P20, 62G20}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\Neu}{\mathrm{Neu}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\divg}{div}
\newcommand{\An}{\mathcal A}
\newcommand{\Bn}{\mathcal B}
\newcommand{\Hm}{\mathcal H}
\newcommand{\ang}{\mathcal S_\kappa}

\title{Sharp Bandwidth Exponents and Nonconvex Obstructions for Two-Sample Entropic Optimal Transport}
\author{Felix X.-F. Ye\thanks{Department of Mathematics and Statistics, University at Albany, Albany, NY, USA. \href{mailto:xye2@albany.edu}{\texttt{xye2@albany.edu}}}}
\date{}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.7ex plus -.7ex minus -.2ex}{1.25ex plus .2ex}%
  {\normalfont\normalsize\sffamily\bfseries\color{ink}}}
\renewcommand{\@maketitle}{%
  \begin{center}
    \parbox{.78\linewidth}{\centering\LARGE\bfseries\color{ink}\@title}\par
    \vspace{.75em}{\large\@author\par}
  \end{center}}
\def\ps@bandwidth{%
  \def\@oddhead{\small\color{ink}F. X.-F. Ye\hfil
    \textit{Sharp bandwidth exponents in entropic transport}\hfil\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\AddToHook{env/thebibliography/begin}{\pdfbookmark[0]{References}{bibliography}\small}

\begin{document}

\maketitle
\begin{abstract}
We determine the sharp universal bandwidth exponents for almost-sure spectral
convergence of two independent empirical clouds in entropic optimal transport.
On bounded connected Lipschitz domains with densities bounded above and away
from zero, the powers $p_d$ for unrestricted sample-size ratios are
$4/3$, $12/7$ and $d/2+d/[4(d+1)]$ in dimensions two, three and $d\ge4$,
respectively. Bounded importance weights give $4/3$, $9/5$ and
$d/2+d/[2(d+2)]$. With $n$ the smaller sample size and $\varepsilon=h^2$,
there is no logarithmic loss ($q_d=0$). Each fixed problem even admits
$h\ge n^{-1/(2p_d)-\xi}$ for some $\xi>0$. Nonconvex corners rule out
every smaller universal power. For ordinary samples of equal size in $d\ge4$,
exchange symmetry restores the power $d/2$ up to logarithms. The limiting
Schur form uses the effective law, while the ordinary Hessian uses a mixture
of the proposals for its norm.
\end{abstract}
\par\normalsize

\section{Introduction and main results}\label{sec:intro}

How small can the regularization be while the low modes of an empirical
transport plan still recover the geometry of the underlying law?
Even when every bandwidth ball contains many points of both clouds,
a nonconvex boundary can create a spurious mode. Across a narrow exterior
wedge, two atoms can be much closer to each other than the length of
any path joining them inside the domain. A small imbalance between the
clouds can then make a group of atoms exchange almost all its mass
across the wedge. We determine the powers at which such groups cease
to obstruct convergence over the entire Lipschitz class.

Let $\Omega\subset\R^d$, $d\ge2$, be a bounded connected Lipschitz open set,
$D=\overline\Omega$ and $\mu=\rho\,dx$ a probability on $\Omega$ with
$0<\rho_{\min}\le\rho\le\rho_{\max}<\infty$ a.e. Extend densities by zero.
Take independent i.i.d.\ sequences $(X_i)$ and $(Y_j)$ with laws
$\mu_X=\rho_X\,dx$ and $\mu_Y=\rho_Y\,dx$. The measurable proposal densities
and raw weights $w_X,w_Y$ are bounded above and away from zero on $\Omega$,
with common effective law
\[
 \frac{w_X\,d\mu_X}{\int w_X\,d\mu_X}
 =\frac{w_Y\,d\mu_Y}{\int w_Y\,d\mu_Y}=d\mu .
\]
Ordinary sampling takes $w_X=w_Y=1$. Use nested prefixes and set
\[
 \alpha=\sum_{i=1}^N a_i\delta_{X_i},\quad
 a_i=\frac{w_X(X_i)}{\sum_{l=1}^N w_X(X_l)},\qquad
 \beta=\sum_{j=1}^M b_j\delta_{Y_j},\quad
 b_j=\frac{w_Y(Y_j)}{\sum_{l=1}^M w_Y(Y_l)} .
\]
Write $n=\min(N,M)$, $L=1+\log n$, $\nu=(\alpha+\beta)/2$ on the disjoint
union of the labelled clouds, $a_X=\alpha-\mu$ and $a_Y=\beta-\mu$.
Constants may depend on the fixed problem, uniformly in $M/N$.

For $\varepsilon=h^2>0$ let $\pi_\varepsilon$, with array $\Pi^*$, minimize
$\int |x-y|^2\,d\pi+\varepsilon\KL(\pi\Vert\alpha\otimes\beta)$ among
couplings of $\alpha,\beta$. We use
$\KL(P\Vert R)=\int\log(dP/dR)\,dP+R(1)-P(1)$, infinite unless $P\ll R$.
For half the cost the temperature is $\tau=\varepsilon/2=h^2/2$, so
$e^{-|x-y|^2/(2\tau)}=e^{-|x-y|^2/h^2}$.
With $D_a=\diag(a_i)$ and $D_b=\diag(b_j)$ define
\[
 Q=D_a^{-1/2}\Pi^*D_b^{-1/2},\qquad
 S=I-Q^\top Q,\qquad g_S=1-\sigma_2(Q)^2,\qquad
 H=\begin{pmatrix}D_a&\Pi^*\\(\Pi^*)^\top&D_b\end{pmatrix}.
\]
Here $H$ omits the factor $1/\varepsilon$ in the dual Hessian. The matrix
$Q$ represents conditional expectation in orthonormal coordinates. For $n\ge2$, positivity
and Jensen's inequality give $1=\sigma_1>\sigma_2$. We order singular values
decreasingly and matrix eigenvalues increasingly from one, counting multiplicity.

For $0\le t\le1$ put $\zeta_t=t\mu_X+(1-t)\mu_Y$. Define
\[
 \Lambda_k(t)=\inf_{\substack{V\subset H^1(\Omega)\\\dim V=k+1}}
 \ \sup_{0\ne f\in V}\frac{\int|\nabla f|^2\,d\mu}{\int f^2\,d\zeta_t},
 \qquad
 \lambda_k^\Neu=\inf_{\substack{V\subset H^1(\Omega)\\\dim V=k+1}}
 \ \sup_{0\ne f\in V}\frac{\int|\nabla f|^2\,d\mu}{\int f^2\,d\mu}.
\]
Compact embedding and connectedness give discrete Neumann spectra with
simple zero at $k=0$ and positive first gaps. For ordinary sampling
$\Lambda_k(t)=\lambda_k^\Neu$ for all $t$.

\begin{theorem}[Sharp universal upper bound]\label{thm:main-upper}
Use the exponent $p_d$ in the appropriate column.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcc@{}}
\toprule
Dimension & Ordinary sampling & Bounded importance weights\\
\midrule
$d=2$ & $4/3$ & $4/3$\\
$d=3$ & $12/7$ & $9/5$\\
$d\ge4$ & $d/2+d/[4(d+1)]$ & $d/2+d/[2(d+2)]$\\
\bottomrule
\end{tabular}
\end{center}
For each fixed problem, one event of probability one covers every fixed
$k\ge1$ and every possibly random sequence of triples with $n\to\infty$,
$\varepsilon\to0$, unrestricted $M/N$ and
$\liminf \log n/\log(1/\varepsilon)\ge p_d$. Along all such sequences,
\[
 \frac{1-\sigma_{k+1}(Q)^2}{\varepsilon}\longrightarrow
       \frac{\lambda_k^\Neu}{2},\qquad
 \frac{N+M}{2\varepsilon}\lambda_{k+1}(H)
       -\frac14\Lambda_k\!\left(\frac{N}{N+M}\right)\longrightarrow0 .
\]
In particular $q_d=0$ suffices in
$\liminf n\varepsilon^{p_d}/(\log n)^{q_d}>0$, as does every fixed
$q_d<0$. In fact there is a problem-dependent $\xi>0$ for which the
eventual bound $h\ge n^{-1/(2p_d)-\xi}$ suffices in place of the ratio
condition on logarithms. The assertion for the ordinary eigenvalues
of $H$ under importance weighting uses Proposition~\ref{prop:ordinary-hessian}.
\end{theorem}

\begin{theorem}[Nonconvex obstruction]\label{thm:main-lower}
For each column, every $d\ge2$ and every $p<p_d$, there exist a fixed
nonconvex $\Omega$, density and sampling laws as above and a deterministic
sequence $(N_m,M_m,\varepsilon_m)$ with $n_m=\min(N_m,M_m)\to\infty$
and $\varepsilon_m$ strictly decreasing to zero such that
\[
 \frac{n_m\varepsilon_m^p}{(\log n_m)^q}\longrightarrow\infty
 \quad\text{for every fixed }q\in\R,\qquad
 \liminf_m\frac{g_S}{\varepsilon_m}
 =\liminf_m\frac{N_m+M_m}{2\varepsilon_m}\lambda_2(H)=0
 \quad\text{almost surely}.
\]
For ordinary sampling one may take $N_m=M_m$ in dimensions two and three
and $M_m=2N_m$ in dimensions $d\ge4$. For importance sampling one may
keep $1\le M_m/N_m\le2$.
\end{theorem}

\begin{theorem}[Exchange recovery for equal samples in $d\ge4$]\label{thm:equal-size-d4}
Let $d\ge4$ and let $\mu=\rho\,dx$ on a bounded connected Lipschitz domain
$\Omega\subset\R^d$ with $0<\rho_{\min}\le\rho\le\rho_{\max}<\infty$ a.e.
Take independent ordinary samples ($w_X=w_Y=1$) with $N=M=n$.
For some $C=C(\Omega,d,\rho_{\min},\rho_{\max})>0$, both limits of
Theorem~\ref{thm:main-upper} hold on one event of probability one for
every fixed $k\ge1$ and every possibly random sequence $(n_m,\varepsilon_m)$
with $N_m=M_m=n_m\to\infty$, $\varepsilon_m\to0$ and
$n_m\varepsilon_m^{d/2}\ge C(\log n_m)^{d/2+2}$ eventually.
Along all such sequences,
\[
 \frac{1-\sigma_{k+1}(Q)^2}{\varepsilon_m}\longrightarrow\frac{\lambda_k^\Neu}{2},
 \qquad
 \frac{n_m}{\varepsilon_m}\lambda_{k+1}(H)\longrightarrow\frac{\lambda_k^\Neu}{4}.
\]
\end{theorem}

In $d=2,3$ the ordinary corner powers $4/3$ and $12/7$ of
Theorems~\ref{thm:main-upper}--\ref{thm:main-lower} remain sharp for $N=M$.
In $d\ge4$ exchange symmetry cancels the signed corner current of
Section~\ref{sec:signed-current} and restores $d/2$ up to logarithms
(Theorem~\ref{thm:equal-size-d4}), so sharpness requires unequal sizes,
here $M_m=2N_m$.

Sharpness holds over the class with unrestricted $\rho_{\max}/\rho_{\min}$ and Lipschitz character.
In $d=2$ the ordinary construction with $N_m=M_m$ in Section~\ref{sec:fluct-outer} also witnesses
$p_2=4/3$ for bounded importance weights because $w_X\equiv w_Y\equiv1$ is admissible.

By Theorem~\ref{thm:main-upper} the example must depend on $p$. A uniform $\xi>0$ would make $p'$ defined by
$1/(2p')=1/(2p_d)+\xi$ a universal power, contradicting Theorem~\ref{thm:main-lower} for $p\in(p',p_d)$.

The Hessian conclusion follows from the uniform mass block identity in
Proposition~\ref{prop:preliminaries}\textup{(i)}
in the ordinary case and from Proposition~\ref{prop:ordinary-hessian} in the weighted case.
Figure~\ref{fig:slit-counterexample} illustrates the multiscale notched domain and the
pinched-throat mechanism behind Theorem~\ref{thm:main-lower}.

\begin{figure}[p]
\centering
\begin{minipage}{16.50cm}
\centering
\begingroup
\font\slitRoman=cmr8
\font\slitItalic=cmmi8
\font\slitSymbol=cmsy8
\everymath\expandafter{\the\everymath
  \scriptfont0=\slitRoman  \scriptscriptfont0=\slitRoman
  \scriptfont1=\slitItalic \scriptscriptfont1=\slitItalic
  \scriptfont2=\slitSymbol \scriptscriptfont2=\slitSymbol}
\catcode`\_=\active
\protected\def_#1{\sb{\mkern.2mu\relax#1}}
\begin{tikzpicture}[
    x=1cm,y=1cm,>=stealth,line cap=round,line join=round,
    every node/.style={font=\footnotesize,text=ink,inner sep=0pt,outer sep=0pt},
    heading/.style={font=\small\sffamily\bfseries,anchor=base west},
    subhead/.style={font=\small\sffamily\bfseries},
    key/.style={font=\footnotesize\sffamily\bfseries},
    rule/.style={draw=ink!36,line width=.43pt},
    wall/.style={draw=ink,line width=.76pt},
    axis/.style={draw=ink!85,line width=.46pt,->},
    cone/.style={draw=ink!63,line width=.47pt,dash pattern=on 1.95pt off 1.45pt},
    interface/.style={draw=ink!65,line width=.48pt,dash pattern=on 3pt off 2.1pt},
    guide/.style={draw=ink!36,line width=.43pt,dash pattern=on .48pt off 1.8pt},
    route/.style={draw=accent,line width=.98pt,dash pattern=on .26pt off 2.18pt},
    exclusion/.style={draw=warm,line width=.64pt,dash pattern=on 2.2pt off 1.55pt},
    insertion/.style={fill=warm!34,draw=warm,line width=.45pt},
    dimension/.style={draw=warm,line width=.55pt},
    focus/.style={draw=ink!65,line width=.5pt,rounded corners=1.5pt},
    callout/.style={text=accent,font=\small},
    hot/.style={text=warm,font=\small}]
\path[use as bounding box] (0,.30) rectangle (16.50,-17.29);
\def\slitPoint#1#2{(\fpeval{(#1)*72.27/2.54}pt,\fpeval{(#2)*72.27/2.54}pt)}
\def\slitA{1.85}
\def\slitK{.17}
\def\slitXi{.06}
\edef\slitT{\fpeval{(1-\slitXi)/(\slitA-\slitXi)}}
\def\slitE{\fpeval{\slitA*\slitK}}
\def\slitG#1{min(\slitA*(#1),max(1+\slitXi*((#1)-1),1+(2*\slitA-1)*((#1)-1)))}
\def\slitAlpha{\fpeval{atand(\slitE)}}
\edef\slitBeta{\fpeval{90+\slitAlpha/2}}
\def\wallVertex#1#2{\slitPoint{#1}{(#1)*\slitK*\slitG{#2}/(#2)}}
\def\notches#1{(0,0)
    \foreach \depthValue in {#1}{
      --\wallVertex{\slitT*\depthValue}{\slitT}
      --\wallVertex{\depthValue}{1}
      --\wallVertex{1.12*\depthValue}{2}
    }}
\node[heading] at (.035,0) {\textcolor{accent}{(a)}\enspace The notched domain \(\Omega\)};
\node[anchor=base east] at (6.74,0) {\((r,l),\quad v=0\)};
\draw[rule] (.01,-.235)--(6.78,-.235);
\begin{scope}[shift={(3.33,-3.91)}]
  \def\diskRadius{3.29}
  \def\depthOne{2.46}
  \def\depthTwo{1.11}
  \def\depthThree{.49}
  \edef\pathAngle{\fpeval{atand(\slitK)}}
  \edef\pathRadius{\fpeval{\depthOne*sqrt(1+\slitK^2)}}
  \def\coneRim{\slitPoint{\diskRadius*cosd(\slitAlpha)}{\diskRadius*sind(\slitAlpha)}}
  \def\onInterface#1{\slitPoint{(#1)*cosd(\slitBeta)}{(#1)*sind(\slitBeta)}}
  \def\upperWall{\notches{.21,\depthThree,\depthTwo,\depthOne}--\coneRim}
  \fill[ink!7] (0,0)--\onInterface{\diskRadius}
    arc[start angle=\slitBeta,end angle={360-\slitBeta},radius=\diskRadius]--cycle;
  \foreach \sgn in {1,-1}{
    \begin{scope}[yscale=\sgn]
      \fill[accent!14] \upperWall
        arc[start angle=\slitAlpha,end angle=\slitBeta,radius=\diskRadius]--cycle;
      \ifnum\sgn=1
        \draw[interface] (0,0)--\onInterface{.82};
        \draw[cone] \wallVertex{\slitT*\depthTwo}{\slitT}--\wallVertex{1.12*\depthTwo}{2}
          \wallVertex{\slitT*\depthOne}{\slitT}--\slitPoint{1.71}{1.71*\slitE}
          \slitPoint{1.91}{1.91*\slitE}--\wallVertex{1.12*\depthOne}{2};
      \else
        \draw[interface] (0,0)--\onInterface{.45};
        \draw[cone] \wallVertex{\slitT*\depthTwo}{\slitT}--\slitPoint{1.03}{1.03*\slitE}
          \wallVertex{\slitT*\depthOne}{\slitT}--\wallVertex{1.12*\depthOne}{2};
      \fi
      \draw[interface] \onInterface{.99}--\onInterface{\pathRadius-.08}
        \onInterface{\pathRadius+.08}--\onInterface{\diskRadius};
      \draw[wall] \upperWall;
    \end{scope}
  }
  \draw[wall] \coneRim arc[start angle=\slitAlpha,end angle=180,radius=\diskRadius]
    arc[start angle=180,end angle={360-\slitAlpha},radius=\diskRadius];
  \draw[route] \wallVertex{\depthOne}{1}
    arc[start angle=\pathAngle,end angle={360-\pathAngle},radius=\pathRadius];
  \draw[accent,line width=.84pt,->] (174:\pathRadius) arc (174:184:\pathRadius);
  \draw[axis] (0,0)--(0,.82) (0,1.01)--(0,2.12);
  \node at (.14,2.06) {\(l\)};
  \draw[axis] (0,0)--(1.22,0);
  \node at (1.40,0) {\(r\)};
  \fill[ink] (0,0) circle (1.04pt);
  \node at (-.19,-.20) {\(O\)};
  \node at (-1.02,1.72) {\(\theta=L_\kappa\)};
  \node at (-1.02,-1.72) {\(\theta=3L_\kappa\)};
  \node[font=\small] at (-1.42,.60) {\(w_\kappa=c_*\)};
  \node[callout] at (-1.42,.09) {\(\lambda_1=a\to a_0\)};
  \node at (-1.42,-.40) {\(\lambda_2>\text{0.99}\)};
  \node[text=accent] at (-1.18,-1.14) {length \(\gtrsim R_1\)};
  \draw[accent,line width=.46pt] (-2.13,-1.14)--(-2.01,-1.14);
  \node[callout] at (.925,1.76) {\(w_\kappa=1\)};
  \node[callout] at (.925,-1.60) {\(w_\kappa=1\)};
  \node at (1.17,1.265) {\(r=\mathcal G(l)\)};
  \draw[ink!73,line width=.45pt] (1.47,1.08)--(1.91,.45);
  \foreach \sgn in {1,-1}{
    \foreach \depthValue in {\depthTwo,\depthThree}
      \fill[warm] \slitPoint{\depthValue}{\sgn*\slitK*\depthValue} circle (.83pt);
    \fill[warm] \slitPoint{\depthOne}{\sgn*\slitK*\depthOne} circle (1.25pt);
  }
  \foreach \depthValue/\index in {\depthThree/3,\depthTwo/2}{
    \draw[ink!73,line width=.45pt] (\depthValue,-.425)
      --\slitPoint{\depthValue}{-\slitK*\depthValue-.055};
    \node at (\depthValue,-.63) {\(R_{\index}\)};
  }
  \node at (.04,-.62) {\(\cdots\)};
  \node[text=warm] at (2.02,0) {\(R_1\)};
  \draw[warm,line width=.94pt] \wallVertex{\depthOne}{1}
    --\slitPoint{\depthOne}{-\slitK*\depthOne};
  \node[text=warm] at (2.95,0) {\(2\kappa R_1\)};
  \draw[focus] (1.52,.905)--(-.40,.905)--(-.40,-.905)--(2.24,-.905)
    (1.665,.905)--(2.24,.905);
  \foreach \sgn in {1,-1}{
    \begin{scope}[yscale=\sgn]
      \draw[focus] (2.40,.905)--(2.72,.905)
        (3.04,.905)--(3.43,.905)--(3.43,0);
    \end{scope}
  }
  \draw[ink!80,line width=.72pt,->] (3.43,0)--(3.89,0);
\end{scope}
\node[font=\small] at (3.38,-7.77) {\(4L_\kappa=2\pi-2\arctan\epsilon_\kappa\)};
\draw[rule] (.28,-8.18)--(6.48,-8.18);
\node[font=\small] at (3.38,-8.66) {\(c_*=\tan^2(\pi a_0/2),\qquad 0<a_0<\text{1/2}\)};
\node[heading] at (7.33,0) {\textcolor{accent}{(b)}\enspace The cascade at fixed \(\kappa\)};
\node[anchor=base east,font=\small] at (16.46,0)
  {\(R_1\gg R_2\gg R_3\gg\cdots\downarrow0\)};
\draw[rule] (7.30,-.235)--(16.49,-.235);
\def\cellWave#1{\draw[warm,line width=.66pt]
  plot[domain=-.525:.525,samples=81,variable=\t]
  ({\t},{#1*cos(1080*\t)});}
\node[subhead,text=warm] at (9.21,-.69) {Periodic cell \(a_x(u)\)};
\begin{scope}[shift={(8.22,-1.18)}]\cellWave{.107}\end{scope}
\node[text=warm] at (9.96,-1.18) {\(\cos(K_\sharp u_1)\)};
\node at (9.21,-1.68) {\(u=x/\lambda_h,\quad\lambda_h=h/2\)};
\draw[rule] (7.51,-2.025)--(10.91,-2.025);
\def\smallZoom#1#2#3#4{%
  \begin{scope}[shift={(#1,-3.91)},scale=#2]
    \fill[ink!7] (-.29,-.53) rectangle (.71,.53);
    \foreach \sgn in {1,-1}{
      \begin{scope}[yscale=\sgn]
        \def\edge{\notches{.048,.107,.237,.524}--\slitPoint{.71}{.71*\slitE}}
        \fill[accent!14] \edge--(.71,.53)--\slitPoint{-.53*tand(\slitAlpha/2)}{.53}--cycle;
        \fill[white] \edge--(.71,0)--cycle;
        \draw[interface,line width=.34pt] (0,0)--\slitPoint{-.12*tand(\slitAlpha/2)}{.12}
          \slitPoint{-.195*tand(\slitAlpha/2)}{.195}--\slitPoint{-.53*tand(\slitAlpha/2)}{.53};
        \draw[wall,line width=.62pt] \edge;
        \fill[warm] \wallVertex{.524}{1} circle[radius=.022];
      \end{scope}
    }
    \draw[rule] (-.29,-.53)--(-.29,.53);
    \ifnum#3=1
      \draw[rule] (-.29,.53)--(.71,.53)--(.71,.48)
        (.71,.39)--(.71,-.39) (.71,-.48)--(.71,-.53)--(-.29,-.53);
    \else
      \draw[rule] (-.29,.53)--(.415,.53) (.50,.53)--(.71,.53)
        --(.71,-.53)--(.60,-.53) (.515,-.53)--(-.29,-.53);
    \fi
    \draw[focus,rounded corners=.9pt] (.285,.11)--(.285,.158)--(-.105,.158)
      --(-.105,-.158)--(.285,-.158)--(.285,-.11);
    \fill[ink] (0,0) circle (.018);
    \coordinate (fan#3top) at (.285,.158);
    \coordinate (fan#3bottom) at (.285,-.158);
    \coordinate (view#3top) at (-.29,.53);
    \coordinate (view#3bottom) at (-.29,-.53);
  \end{scope}
  \node[key] at ({#1+.21*#2},-2.46) {Zoom #3};
  \node at ({#1+.21*#2},-5.26) {\(#4\)};}
\smallZoom{7.754}{1.51}{1}{R_1}
\smallZoom{9.814}{1.80}{2}{R_2\ll R_1}
\draw[ink!50,line width=.43pt] (fan1top)--(view2top) (fan1bottom)--(view2bottom)
  (fan2top)--(11.56,-.95) (fan2bottom)--(11.56,-5.89);
\draw[axis] (8.90,-3.91)--(9.22,-3.91);
\node at (11.31,-3.91) {\(\cdots\)};
\node[callout] at (9.21,-5.93) {\(\delta_\kappa R_j^{2-a\vphantom{(}}\sim d_n\)};
\node[subhead,anchor=west] at (11.60,-.61) {Zoom \(j\)};
\node at (13.52,-.61) {\(R_j\downarrow0\)};
\node[anchor=east,text=accent] at (16.45,-.61) {Annuli \(2^k R_j\)};
\begin{scope}[shift={(14.025,-3.42)}]
  \def\zoomWall{\notches{.063,.139,.307,.68}--\slitPoint{2.47}{2.47*\slitE}}
  \begin{scope}
    \clip (-2.465,-2.47) rectangle (2.465,2.47);
    \fill[accent!8] (-2.47,-2.47) rectangle (2.47,2.47);
    \foreach \rad/\tone in {2.91/15,2.32/8,1.73/15,1.14/8}
      \fill[accent!\tone] (0,0) circle (\rad);
    \foreach \rad in {1.14,1.73,2.32,2.91}
      \draw[accent!56,line width=.48pt] (\slitAlpha:\rad)
        arc[start angle=\slitAlpha,end angle=180,radius=\rad]
        arc[start angle=180,end angle={360-\slitAlpha},radius=\rad];
    \foreach \sgn in {1,-1}{
      \begin{scope}[yscale=\sgn]
        \fill[white] \zoomWall--(2.47,-.04)--cycle;
        \draw[wall] \zoomWall;
        \fill[warm] \wallVertex{.68}{1} circle (1pt);
      \end{scope}
    }
  \end{scope}
  \draw[rule] (-2.465,-2.47) rectangle (2.465,2.47);
  \foreach \angle in {144,205,43}{
    \foreach \outer/\inner in {2.23/1.82,1.64/1.23,1.05/.77}
      \draw[accent,line width=.83pt,->] (\angle:\outer)--(\angle:\inner);
  }
  \node[callout] at (-.51,.14) {\(H_z\)};
  \node at (-.20,-.17) {\(O\)};
  \fill[ink] (0,0) circle (1pt);
  \foreach \mult/\yy in {2/-.78,4/-1.35,8/-1.97}
    \node[text=accent] at (-.24,\yy) {\(\mult R_j\)};
  \begin{scope}[shift={(0,1.98)}]
    \filldraw[fill=warm!13,draw=warm,line width=.58pt,rounded corners=1.1pt]
      (-.62,-.184) rectangle (.62,.184);
    \cellWave{.105}
  \end{scope}
  \draw[warm,line width=.97pt,->] (0,1.64)--(0,1.22);
  \draw[warm,line width=.97pt,->] (0,1.05)--(0,.50);
  \node[text=warm] at (.64,1.28) {\(B_{\rm cur}\)};
  \draw[warm,line width=.88pt] \wallVertex{.68}{1}
    --\slitPoint{.68}{-\slitK*.68};
  \draw[dimension,line width=.75pt,rounded corners=1.25pt]
    (.33,.14)--(.33,.39)--(.965,.39)--(.965,.36)
    (.33,-.14)--(.33,-.39)--(.965,-.39)--(.965,-.36);
  \draw[warm,line width=.62pt,->] (1.36,0)--(1.02,0);
  \node[hot] at (1.66,0) {\(R_j\)};
  \coordinate (zoomExit) at (.855,-.39);
\end{scope}
\draw[warm,->,line width=.8pt,rounded corners=2.7pt,
      preaction={draw=white,line width=2.55pt,-}]
  (zoomExit)--(14.88,-6.14)--(12.25,-6.14)--(12.25,-9.45)--(4.80,-9.45)--(4.80,-10.17);
\begin{scope}[shift={(0,-6.39)}]
  \foreach \xl/\xr in {7.31/12.03,12.47/16.48}
    \filldraw[draw=ink!30,fill=ink!2,line width=.43pt,rounded corners=2pt]
      (\xl,0) rectangle (\xr,-2.78);
  \node[subhead,anchor=west] at (7.49,-.31) {Outer forcing};
  \node[callout,anchor=east] at (11.85,-.31) {\(\mathcal P_v\rightsquigarrow H_z\)};
  \node[anchor=west] at (7.49,-.78) {\(d=2,3,\quad N=M\)};
  \node[anchor=east,text=accent] at (11.85,-.78) {\S\,8};
  \node[anchor=west,text=accent] at (7.49,-1.17)
    {\((\alpha-\beta)F_D,\quad \sigma_n=n^{-1/2}\)};
  \draw[ink!23,line width=.35pt] (7.49,-1.42)--(11.85,-1.42);
  \node[anchor=west] at (7.49,-1.67) {\(d\ge4,\quad M=2N,\quad k=2\)};
  \node[anchor=west] at (7.49,-2.06) {\(d\ge3,\quad\text{weighted},\quad k=1\)};
  \node[anchor=west,text=warm] at (7.49,-2.48) {\(B_{\rm cur}=h(nh^d)^{-k}\)};
  \node[anchor=east,text=warm] at (11.85,-2.48) {\S\S\,9--10};
  \node[subhead,anchor=west] at (12.65,-.31) {One fixed law};
  \node[anchor=east,text=accent] at (16.30,-.31) {\S\,11.3};
  \node at (14.475,-.78) {\(n_j>5n_{j-1},\; h_j<h_{j-1}/2\)};
  \node at (14.475,-1.19) {Disjoint patches};
  \node at (14.475,-1.58) {TV error \(O(2^{-j})\)};
  \node at (14.475,-2.03) {Hewitt--Savage \(0\)--\(1\) law};
  \node[callout] at (14.475,-2.47) {\(\Prob(\limsup_j E_j)=1\)};
\end{scope}
\begin{scope}[yshift=-.24cm]
\node[heading] at (.035,-9.81) {\textcolor{accent}{(c)}\enspace Pair insertion at \(R_j\)};
\node[anchor=base east,font=\small] at (10.17,-9.81)
  {\(g(r)=\min\{\epsilon_\kappa r,\kappa R_jG_\kappa(r/R_j)\}\)};
\draw[rule] (.01,-10.05)--(10.20,-10.05);
\draw[exclusion] (.19,-10.46)--(.74,-10.46);
\node[anchor=west] at (.88,-10.46) {No old atoms within \(d_0s_n\)};
\filldraw[insertion] (5.13,-10.46) circle (3pt);
\node[anchor=west] at (5.36,-10.46) {Insertion within \(d_1s_n\) \((d_1<d_0/3)\)};
\begin{scope}[shift={(.015,-13.47)}]
  \def\slitK{.106}
  \def\unitR{5.71}
  \def\leftT{.36}
  \def\rightT{2.14}
  \def\frameY{2.61}
  \def\excludeRadius{.61}
  \def\insertRadius{.192}
  \edef\startX{\fpeval{\unitR*(\slitT-\leftT)}}
  \edef\tipX{\fpeval{\unitR*(1-\leftT)}}
  \edef\endX{\fpeval{\unitR*(2-\leftT)}}
  \edef\frameX{\fpeval{\unitR*(\rightT-\leftT)}}
  \def\localY#1{\fpeval{\unitR*\slitK*\slitG{#1}}}
  \edef\leftY{\localY{\leftT}}
  \edef\startY{\localY{\slitT}}
  \edef\tipY{\localY{1}}
  \edef\endY{\localY{2}}
  \edef\rightY{\localY{\rightT}}
  \def\localWall{\slitPoint{0}{\leftY}--\slitPoint{\startX}{\startY}
      --\slitPoint{\tipX}{\tipY}--\slitPoint{\endX}{\endY}--\slitPoint{\frameX}{\rightY}}
  \foreach \sgn in {1,-1}{
    \begin{scope}[yscale=\sgn]
      \fill[accent!14] \localWall--(\frameX,\frameY)--(0,\frameY)--cycle;
      \draw[guide] (\startX,\startY)--(\startX,\frameY)
        (\tipX,{\tipY+\excludeRadius+.05})--(\tipX,\frameY)
        (\endX,\endY)--(\endX,\frameY);
      \draw[cone] \slitPoint{\startX}{\startY}--\slitPoint{\endX}{\endY};
      \begin{scope}
        \clip \localWall--(\frameX,\frameY)--(0,\frameY)--cycle;
        \filldraw[fill=warm!5,exclusion] \slitPoint{\tipX}{\tipY} circle (\excludeRadius);
        \filldraw[insertion] \slitPoint{\tipX}{\tipY} circle (\insertRadius);
      \end{scope}
      \draw[wall] \localWall;
      \fill[ink] \slitPoint{\startX}{\startY} circle (.88pt)
                 \slitPoint{\endX}{\endY} circle (.88pt);
      \draw[dimension] \slitPoint{\tipX+.10}{\tipY}--\slitPoint{4.91}{\tipY};
      \filldraw[draw=warm,fill=white,line width=.62pt]
        \slitPoint{\tipX}{\tipY} circle (1.27pt);
    \end{scope}
  }
  \draw[rule] (\frameX,.10)--(\frameX,\frameY)--(0,\frameY)
    --(0,-\frameY)--(\frameX,-\frameY)--(\frameX,-.10);
  \node[callout] at (2.29,1.99) {\(U/\delta_\kappa\longrightarrow +H_z\)};
  \node[callout] at (2.29,-1.99) {\(V/\delta_\kappa\longrightarrow -H_z\)};
  \node[text=ink!80] at (5.77,1.99) {\(l=\epsilon_\kappa r\)};
  \node[text=ink!80] at (5.77,-1.99) {\(l=-\epsilon_\kappa r\)};
  \node at (7.95,1.34) {\(l=g(r)\)};
  \node at (7.95,-1.34) {\(l=-g(r)\)};
  \node[text=warm] at ({\tipX-.045},{\tipY+.38}) {\(x\)};
  \node[text=warm] at ({\tipX-.045},{-\tipY-.39}) {\(y_j\)};
  \node[font=\small] at (1.76,0) {exterior slit};
  \edef\atomX{\fpeval{\tipX-.11}}
  \edef\atomY{\fpeval{\tipY+.082}}
  \draw[warm,line width=.85pt] (\atomX,\atomY)--(\atomX,-\atomY);
  \draw[warm,->,line width=1pt] (\atomX,.25)--(\atomX,-.11);
  \foreach \sgn in {1,-1}
    \fill[warm] (\atomX,{\sgn*\atomY}) circle (1pt);
  \draw[dimension,<->] \slitPoint{4.76}{-\tipY}--\slitPoint{4.76}{\tipY};
  \node[hot,anchor=west] at (5.02,0) {\(2\kappa R_j\)};
  \node[anchor=west] at (5.09,\tipY) {\(\textcolor{warm}{R_jP}=(R_j,+\kappa R_j)\)};
  \node[anchor=west] at (5.09,-\tipY) {\(\textcolor{warm}{R_jQ}=(R_j,-\kappa R_j)\)};
  \draw[warm,line width=.73pt,->] (6.34,0)--(10.62,0);
  \draw[axis] (0,-2.97)--(\frameX,-2.97);
  \foreach \tickX/\tickText in {\startX/t_\kappa,\tipX/1,\endX/2}{
    \draw[guide] (\tickX,-\frameY)--(\tickX,-2.88);
    \draw[ink,line width=.5pt] \slitPoint{\tickX}{-2.90}--\slitPoint{\tickX}{-3.04};
    \node[anchor=base] at (\tickX,-3.39) {\(\tickText\)};
  }
  \node[anchor=base,font=\small] at (6.45,-3.39) {\(t=r/R_j\)};
\end{scope}
\node[heading] at (10.79,-9.81) {Surplus window};
\node[anchor=base east] at (16.45,-9.81) {\(n=n_j\)};
\draw[rule] (10.76,-10.05)--(16.49,-10.05);
\node[font=\small] at (13.62,-10.46) {\(\mathcal A_m/(\delta_\kappa R_j^{2\vphantom{(}})=2z_m-2+o(1)\)};
\begin{scope}[shift={(12.34,-12.64)}]
  \fill[warm!18] (0,.69) rectangle (3.80,1.16);
  \foreach \yy/\divisor in {1.16/2,.69/4}{
    \draw[dimension,line width=.43pt] (-.06,\yy)--(3.80,\yy);
    \node[anchor=east,text=warm] at (-.15,\yy) {\(D_*s_nR_j/\divisor\)};
  }
  \draw[axis] (0,0)--(0,1.79);
  \node[anchor=east,font=\small] at (-.15,1.64) {\(\mathcal A_m\)};
  \draw[axis] (0,0)--(4.07,0);
  \foreach \xx/\val in {0/n_j,3.80/2n_j}{
    \draw[ink,line width=.46pt] (\xx,.064)--(\xx,-.064);
    \node at (\xx,-.26) {\(\val\)};
  }
  \node at (1.90,-.26) {\(m\)};
  \draw[warm,line width=.82pt] (.08,1.62)-|(.24,1.57)-|(.43,1.52)
    -|(.66,1.46)-|(.84,1.49)-|(1.03,1.41)-|(1.24,1.35)
    -|(1.42,1.28)-|(1.60,1.21)-|(1.84,1.08);
  \fill[warm] (1.84,1.08) circle (1.35pt);
  \node[text=warm] at (2.85,1.48) {current};
  \draw[ink,line width=.44pt] (-.06,.22)--(0,.22);
  \node[anchor=east] at (-.15,.22) {\(0\)};
  \draw[accent,line width=.82pt] (.08,.115)-|(.22,.19)-|(.41,.16)
    -|(.54,.25)-|(.68,.34)-|(.84,.30)-|(1.01,.38)-|(1.21,.42)
    -|(1.36,.37)-|(1.52,.45)-|(1.70,.53)-|(1.88,.49)
    -|(2.06,.57)-|(2.26,.62)-|(2.41,.66)-|(2.63,.77);
  \fill[accent] (2.63,.77) circle (1.35pt);
  \node[text=accent] at (3.26,.395) {score};
\end{scope}
\node at (13.62,-13.35) {\(\lvert\Delta\mathcal A_m\rvert=o(s_nR_j)\)};
\draw[rule] (10.76,-13.65)--(16.49,-13.65);
\foreach \step/\yy/\tone in {1/-14.01/warm,2/-15.09/ink,3/-16.18/accent}{
  \fill[\tone] (11.00,\yy) circle (.174);
  \node[key,text=white] at (11.00,\yy) {\step};
}
\node[subhead,anchor=west] at (11.40,-14.01) {Insert \((x,y_j)\)};
\node[text=warm] at (13.62,-14.49)
  {\(D_j\ge D_*s_nR_j/8\gg\varepsilon_m\log n_m\)};
\node[subhead,anchor=west] at (11.40,-15.09) {Restore the cost \(\ P_0\to0\)};
\node at (13.62,-15.58)
  {\(\KL(P^{\rm blk}\Vert P^+)\le Cn^2 e^{\mkern.2mu -c_\kappa s_nR_j/\tau}\)};
\node[subhead,anchor=west] at (11.40,-16.18) {Isolated mode};
\node[callout] at (13.62,-16.72) {\(g_S/\varepsilon_m\to0\)};
\end{scope}
\end{tikzpicture}\endgroup\par
\let\normalsize\small
\microtypesetup{protrusion=false,expansion=false}
\caption[The nested slit, outer forcing and pair insertion]{%
\textbf{(a)} The notches form one Lipschitz graph in the bounded, connected domain \(\Omega\).
\textbf{(b)} Self-similar notches \(R_j\downarrow0\) accumulate at \(O\); the annular projection \(\mathcal P_v\) recovers the amplitude of \(H_z\)
from a random score or a signed current. In the unchanged cone the cosine couples to a
second harmonic for \(k=2\) or to source marks for \(k=1\).
\textbf{(c)} The upper wall in~\eqref{eq:s6-Dg1} has slopes \(\xi_0\kappa>0\) on
\([t_\kappa,1]\) and \((2A-1)\kappa\) on \([1,2]\).
By Proposition~\ref{prop:pair-insertion} and~\eqref{eq:s11-T5} neither path skips the band.
With one source and \(p_*\) targets inserted, \eqref{eq:s11-T6} controls leakage at the original cost.
Almost surely the rescaled gap vanishes along a subsequence.
We compress depths and shell spacings in (a,b) and enlarge apertures and caps.}
\label{fig:slit-counterexample}
\end{minipage}
\end{figure}

\subsection{Overview of mechanisms and proof architecture}

\paragraph{Correcting the reference.}
The Schur energy averages conditional variances over source atoms.
Entropy controls smooth trials but allows eigenvectors to concentrate on a
few atoms. We compare nearby conditional laws over a radius determined by
the oscillation of the signed log scalings, or prices. A cut at any price
level measures the marginal error of a reference plan. We correct the
continuum kernel by summing powers of its Markov operator. Up to logarithms,
the residual scale near the critical power is $(nh^d)^{-1/2}$ in the
plane and $(nh^d)^{-1}$ for importance weights in higher dimensions.
For ordinary samples the covariance on centered tests is scalar. This
cancels the quadratic mean in the antisymmetric component, and a cubic
correction brings the scale to $(nh^d)^{-2}$ in $d\ge4$.

For ordinary samples of equal size, exchanging the clouds centers the
signed price. In $d\ge4$, Section~\ref{subsec:equal-size-d4} bounds the
effect of replacing one observation and hence controls the price by
$O(\log n)$ uniformly over the bandwidths of Theorem~\ref{thm:equal-size-d4}.

In dimension three we use the same symmetry at equal sizes to treat
rectangular arrays. We compare deleting one source with deleting
one target. After division by the squared step in reciprocal sample size,
the two mean second-order equations have the same forcing. Their common
nonlocal inverse cancels. Heat kernel estimates on the empirical graph
control the remaining diagonal term and the finite deletion errors.
Integration along lines of constant $1/N+1/M$ reaches equal sizes at
a cost independent of the aspect ratio.

\paragraph{Removing logarithmic losses.}
The global price range overestimates the tilt on a bandwidth ball.
If local oscillation fails to decay, rescaling at a violating radius
gives a bounded limit satisfying the De Giorgi inequalities for both signs,
after flattening and reflection at a boundary. Oscillation decay on
concentric balls forces this limit to be constant. The exponential test
and Moser iteration of Lemma~\ref{lem:barrier-linf} also control individual
sampled extrema. The resulting gain in the comparison radius gives
Theorem~\ref{thm:main-upper} via Proposition~\ref{prop:local-avg}.

\paragraph{The corner switch.}
In the straight sector underlying Figure~\ref{fig:slit-counterexample}, uniform density
gives first Neumann frequency $\pi/\omega\to1/2$ as the angle $\omega\to2\pi$. To prescribe
$0<a_0<1/2$ we use the angular conductivity $w=1$ on the outer quarters
and $w=\tan^2(\pi a_0/2)$ on the middle half. Matching the angular
mode and its flux gives $\tan^2(a\omega/4)=\tan^2(\pi a_0/2)$, hence
$a\to a_0$ for the first mode. The bounds on $\rho$ allow this contrast
for every fixed $a_0$. In higher dimensions we smooth the spherical
sections and recover the same limiting slit mode.

A forcing of size $F$ produces a potential of order $F R^a$ at depth
$R$. At fixed aperture it competes with the crossing cost when
$R^{2-a}\asymp F$. For $N=M$ in $d=2,3$, sampling fluctuations give
$F=\sigma_n=n^{-1/2}$. A systematic current gives $F=h(nh^d)^{-k}$
with $k=2$ for $M=2N$ in $d\ge4$ and $k=1$ for importance weights in
$d\ge3$. The current comes from a signed response to a periodic density
modulation. We first penalize crossings and determine the two slopes at
the facing tips. Varying the sample sizes and then inserting a balanced
group yields a surplus on the scale $s_nR$, where $s_n=n^{-1/d}$.
When $h^2\ll s_n R$ by a power, restoring the original cost leaves
superpolynomially small leakage. Balancing these scales as $a\downarrow0$
gives $4d/(d+4)$ for fluctuations and $d/2+d/(4+2kd)$ for the current.
To see why leakage controls the gap, test the Schur form on the
centered indicator of the target group. Its variance is comparable to
the group mass. Predicting this indicator by the source group indicator
bounds the mean conditional variance by the mass crossing the cut.
We place successive notches at one fixed aperture and enumerate the
candidate sizes in each window. Invariance under finite permutations
then gives the almost-sure obstruction for a single law.

\subsection{Related literature}

Scaling positive kernels by entropy minimization~\cite{borwein1994entropy}
yields transfer operators~\cite{junge2024entropic} and joint embeddings~\cite{landa2026eigenmaps}.
Low modes affect differentiation~\cite{li2025robust} and the cost of
solving the transport equations~\cite{chhaibi2025faster}. Spectral
convergence for diffusion maps and bistochastic graph Laplacians is
studied in~\cite{cheng2024bistochastic,wormell2021spectral}, and variational
consistency and rates for geometric graphs in~\cite{calder2022improved,garciaTrillos2018variational}.

Related statistical questions concern empirical potentials and decreasing
regularization~\cite{gonzalez2026empirical,mordant2026statistics}.
Random matching~\cite{ambrosio2022quadratic} measures displacement, while
harmonic approximation and large-scale regularity address its local
structure~\cite{goldman2018regularity,gvalani2025uniform}. The boundary
response connects our problem to regularity for convex potentials
\cite{caffarelli1992boundary} and quantitative stability by gluing
\cite{letrouit2024gluing}.
Here we determine the universal powers for unrestricted ratios on connected
Lipschitz domains and identify the proposal norm for the Hessian.

Even when the average displacement measured by $W_2$ is small, an eigenvector
of low energy can concentrate on a few empirical atoms. Near a narrow
nonconvex opening, a small discrepancy between the empirical marginals can
change which groups exchange mass across the exterior wedge. We control
this effect through the spatial oscillation of the signed scaling potential.

At smooth boundary points the rescaled domains tend to half spaces.
There, even reflection and Liouville's theorem force every sublinear
harmonic function with homogeneous Neumann data to be constant.
Reentrant multimaterial sectors admit arbitrarily small positive transmission
exponents~\cite[Theorem~8.1(iii)]{costabel1999singularities}.
We use an explicit angular conductivity contrast to control how a marginal
discrepancy reaches a narrow opening. Sections~\ref{sec:slit-toolkit}--\ref{sec:assembly}
convert this continuum response into a nearly isolated group of empirical
atoms along a deterministic sequence for one fixed sampling law.

\section{Preliminaries and shared analytical estimates}\label{sec:prelim}
\subsection{Scaling, entropy, sampling, and the Schur criterion}\label{subsec:prelim-basics}

Write $G_h(z)=\pi^{-d/2}h^{-d}e^{-|z|^2/h^2}$,
$\Gamma_c(x,y)=h^{-d}e^{-c|x-y|^2/h^2}$ and $\|g\|_\beta=\|g\|_{L^2(\beta)}$.
Unweighted norms are on $\Omega$. For scales $a\ll b$ means $a=o(b)$.

\begin{proposition}\label{prop:preliminaries}
\normalfont\textup{(i)}~\emph{Scaling.} For probabilities $\alpha,\beta$ on $D$, a positive continuous
kernel on $D^2$ has unique positive continuous factors giving unit rows and columns
on $D$ in the log gauge $\alpha(\log\phi_1)=\beta(\log\phi_2)$.
They coincide for a symmetric kernel and equal laws. For fixed kernel the factors
and their logs converge uniformly under weak convergence of the marginals.
Thus $d\pi_\varepsilon=k_h\,d\alpha\,d\beta$ with
$k_h=\phi_{1,h}(x)G_h(x-y)\phi_{2,h}(y)$.
Opposite constant log shifts preserve $k_h$. For uniform masses,
\[
 \frac{1-\sigma_j^2}{2}\le\frac{N+M}{2}\lambda_j(H)=
 \frac{1-\sigma_j^2}{1+\sqrt{1-\zeta_{N,M}(1-\sigma_j^2)}}\le1-\sigma_j,
 \qquad \zeta_{N,M}=\frac{4NM}{(N+M)^2},\quad j\le n .
\]
\noindent\textup{(ii)}~\emph{Geometry.} There is $t_0>0$ depending only on $\Omega$ with $|\Omega\cap B(x,t)|\ge ct^d$ for $x\in D$, $0<t\le t_0$.

\textup{(iii)}~\emph{Rows.} Normalize $G_h(x-y)\phi_{2,h}(y)\,d\beta(y)$ to $K_x$, $x\in\R^d$.
For $0<\phi_{2,h}\in L^1(\beta)$, $g\in L^2(\phi_{2,h}\beta)$ put
$F=K_xg$, $m_h=K_xY$, $\Sigma_h=h^{-2}\Cov_{K_x}Y$, $\mathcal V_g=h^{-2}\Var_{K_x}g$.
Then $\nabla m_h=2\Sigma_h$, $\nabla F=2h^{-2}\Cov_{K_x}(Y,g)$,
$|e\cdot\nabla F|^2\le4\mathcal V_g e^\top\Sigma_h e$ and
$|\nabla F|\le2\sqrt{\mathcal V_g\tr\Sigma_h}$.
On $[x,x+ue]\subset\Omega$, $|e|=1$, $u>0$, the squared increment of $F$ is at most
$2e\cdot(m_h(x+ue)-m_h(x))\int_0^u\mathcal V_g(x+ve)\,dv$.
Bounded $\|F\|_2+\|\mathcal V_g\|_1$ gives relative compactness of $F$ in $L^2(\Omega)$ even for varying data.

\textup{(iv)}~\emph{Entropy.} Along any sequence of probabilities $\pi_h$ and nonzero finite measures $R_h$ with $R_h(1)\to1$,
$\KL(\pi_h\Vert R_h)\to0$ gives vanishing total variation distance to
$\bar R_h=R_h/R_h(1)$ and uniform integrability under $\pi_h$ of
$0\le T_h\in L^1(\pi_h)$ if $\sup_h\bar R_h(e^{cT_h})<\infty$ for some $c>0$.
For $(\mu,\mu)$ the common factor $\phi=\phi_{\mu,h}$ extends smoothly by
$1/\phi=G_h*(\phi\mu)$. On $D$ and its $h$-collar, $c\le\phi\le C$ for $0<h\le1$,
and $\rho\phi\to\sqrt\rho$ in $L^2(\R^d)$ as $h\to0$.
Set $k(x,y)=\phi(x)G_h(x-y)\phi(y)$,
$PF(x)=\int k(x,y)F(y)\,d\mu(y)$.

\textup{(v)}~\emph{Sampling.} Almost surely for either weighted prefix measure $\nu_m$ ($\alpha$ with $N=m$, or $\beta$ with $M=m$), along every possibly random sequence
$m\to\infty$, $r\to0$ with $\liminf mr^d/\log m>0$, the sampling conditions
at $r$ hold for some $R\ge2$ and every fixed $a>0$,
\[
 \inf_{x\in D}\nu_m(B(x,Rr))\ge cr^d,\quad
 \sup_{x\in\R^d}\nu_m(B(x,ar))\le C_a r^d,\quad
 r_{a,h}(x):=\frac{\nu_m(B(x,ar))}{|B(0,ar)|}\to\rho\quad\text{in }L^1(\R^d).
\]
The $L^1$ limit for ball averages only requires $mr^d\to\infty$ as $r\to0$.
Under the stated logarithmic bound, $c\1_D\le G_{r/\sqrt2}*\nu_m\le C$ with the same $L^1$ limit.
For convergence along arbitrary null sequences it suffices to pass from any
subsequence to one on which all finitely many radii and $h$ decrease to zero.

\textup{(vi)}~\emph{Schur criterion.} For $\alpha,\beta\Rightarrow\mu$, $h\downarrow0$, use the rows $K_x$ of \textup{(iii)} with $\phi_{2,h}$ from \textup{(i)}, so $K_x=k_h(x,\cdot)\beta$ on $\supp\alpha$, and
$\mathcal E(g)=\alpha(\mathcal V_g)=h^{-2}(\|g\|_\beta^2-\|F\|_\alpha^2)$.
Conditions (a)--(d) imply
$(1-\sigma_{k+1}^2)/h^2\to\lambda_k^\Neu/2$, $(1-\sigma_{k+1})/h^2\to\lambda_k^\Neu/4$
for fixed $k\ge1$. Take every $G\in C_c^\infty(\R^d)$ and in (c)--(d)
every subsequence with bounded $\|g\|_\beta+\mathcal E(g)$.

\noindent (a) $m_h\to\Id$ in $L^1_{\rm loc}$ and $\tr\Sigma_h$ is locally uniformly integrable.

\noindent (b) $\limsup\mathcal E(G)\le\frac12\int|\nabla G|^2\,d\mu$.

\noindent (c) $\|F\|_2+\|\mathcal V_g\|_1$ stays bounded and
$\limsup\|g-G\|_\beta\le C\limsup\|F-G\|_2$ with $C$ independent of $G$.

\noindent (d) For fixed small $a>0$, uniformly bounded $r_{a,h}\ge0$ tend to $\rho$
in $L^1$ with $\int_\Omega r_{a,h}\mathcal V_g\,dx\le(1+\omega(a))\mathcal E(g)+o(1)$,
$\omega(a)\to0$ as $a\downarrow0$.

Conditions (a)--(d) hold if $W_2(\alpha,\mu)+W_2(\beta,\mu)=o(h)$ and, up to transposition, the source
meets the sampling conditions at $h^2$ or $h/\sqrt{1+\ell_h+\log(1/h)}$,
the latter requiring $|\log\phi_{i,h}|\le\ell_h$ on both supports in one gauge.
\end{proposition}
\begin{proof}
\textup{(i)} Apply \cite[(1.1)--(1.5) and Corollary~2.2]{mikami2021regularity}
with compact metric space $S=D$ and $q=K\in C(D\times D;(0,\infty))$.
Equations (1.1)--(1.5) give finite Borel measures $\nu_1,\nu_2$ with
unique product $\nu_1\times\nu_2$. The reciprocal integrals in (1.4) define
$a=-u_1,b=-u_2\in C(D)$ on all of $D$, with $\nu_1=e^a\alpha$,
$\nu_2=e^b\beta$, giving unit rows and columns everywhere on $D$.
Conversely, any such positive continuous factors give measures solving (1.1).
Uniqueness of the product fixes the measures up to reciprocal constants,
so (1.4) fixes $a,b$ up to opposite constant shifts on $D$.

If $\alpha_m\Rightarrow\alpha$ and $\beta_m\Rightarrow\beta$, then
$\alpha_m\times\beta_m\Rightarrow\alpha\times\beta$ on $D^2$.
In Mikami's normalization Corollary~2.2 gives $u_{i,m}(x_m)\to u_i(x)$
whenever $x_m\to x$ in $D$. Compactness gives $a_m\to a$, $b_m\to b$ uniformly.
The shift $(a+t,b-t)$ fixes $\alpha(a+t)=\beta(b-t)$ uniquely at
$2t=\beta b-\alpha a$, giving symmetry for symmetric $K$ and $\alpha=\beta$.
Since $2t_m=\beta_m b_m-\alpha_m a_m\to2t$, the shifted logs and their
exponentials still converge uniformly.

For $K=G_h(x-y)$ put $\pi^*=k_h\,\alpha\otimes\beta$.
Since $h^2\log k_h+|x-y|^2$ separates in $x,y$, its integral against
$\pi-\pi^*$ vanishes for every coupling $\pi$. Thus the objective difference
is $h^2\KL(\pi\Vert\pi^*)\ge0$, zero only for $\pi^*$.
For uniform masses $\Pi^*=Q/\sqrt{NM}$. Given an SVD $Q=U\Sigma V^\top$,
conjugating $H$ by $\diag(U,V)$ gives $|N-M|$ entries $1/\max(N,M)$ and $n$ blocks
\[
 \begin{pmatrix}1/N&\sigma_j/\sqrt{NM}\\ \sigma_j/\sqrt{NM}&1/M\end{pmatrix},
 \qquad \lambda_j^\pm=\frac{N+M}{2NM}(1\pm s_j),\qquad
 s_j=\sqrt{1-\zeta_{N,M}(1-\sigma_j^2)} .
\]
Thus $\lambda_j^-$ is nondecreasing and $\lambda_j^+$ nonincreasing in $j$.
At $\sigma=0$ they are $1/\max(N,M),1/\min(N,M)$ respectively.
Hence $\lambda_j(H)=\lambda_j^-$ for $j\le n$. Rationalize and use
$\sigma_j\le s_j\le1$ since $0<\zeta_{N,M}\le1$.

\textup{(ii)} Cover $D$ by finitely many graph cylinders of slope $\le L_*$
and interior balls. Take $t_0=\frac12\min_{x\in D}\max_U\dist(x,U^c)>0$
over this cover. In a cylinder containing $B(x,t_0)$, the cone
$y_d-x_d>L_*|y'-x'|$ in $B(x,t)$ lies above the graph and has volume $c(d,L_*)t^d$.

\textup{(iii)} Compact support and $L^2(\phi_{2,h}\beta)\subset L^1(\phi_{2,h}\beta)$
permit differentiation. Normalization replaces $\nabla_x\log G_h(x-y)=2h^{-2}(y-x)$
by $2h^{-2}(y-m_h)$, giving
both identities by testing $g,Y_l$. Apply Cauchy--Schwarz in direction $e$,
then sum over an orthonormal basis. For the segment bound use Cauchy--Schwarz
in $v$ and $\int_0^u2e^\top\Sigma_h(x+ve)e\,dv=e\cdot(m_h(x+ue)-m_h(x))\le\diam D$
since $m_h$ takes values in the convex hull of $D$.

Cover $\Omega$ by finitely many Lipschitz graph charts and interior balls,
each chosen inside a larger one. Each member $U$ of the cover, restricted
to $\Omega$, admits an open inward cone $\mathcal C_U$ of common radius $\tau_0>0$.
For $0<\tau\le\tau_0$ put $\mathcal C_{U,\tau}=\mathcal C_U\cap B(0,\tau)$.
Then $[x,x+w]\subset\Omega$ for $x\in U$, $w\in\mathcal C_{U,\tau}$. Set
\[
 A_\tau F(x)=|\mathcal C_{U,\tau}|^{-1}\int_{\mathcal C_{U,\tau}}F(x+w)\,dw .
\]
Since $U+vw/|w|\subset\Omega$ for $0\le v\le|w|$, the segment bound,
Jensen's inequality and Fubini give
$\|F-A_\tau F\|_{L^2(U)}^2\le2\diam(D)\tau\|\mathcal V_g\|_1$.
For fixed $\tau$, $A_\tau:L^2(\Omega)\to L^2(U)$ has square integrable
kernel $|\mathcal C_{U,\tau}|^{-1}\1_{\mathcal C_{U,\tau}}(y-x)$,
so it is Hilbert--Schmidt and hence compact. For bounded $\|F\|_2+\|\mathcal V_g\|_1$,
uniform approximation as $\tau\downarrow0$ and summation over the finite
cover give relative compactness in $L^2(\Omega)$ even for varying data.

\textup{(iv)} With $Z_h=R_h(1)$,
$D_h=\KL(\pi_h\Vert\bar R_h)=\KL(\pi_h\Vert R_h)+\log Z_h+1-Z_h\to0$.
Pinsker gives convergence in total variation. For $s=c/2$, $W=\min(sT_h\1_{\{T_h>b\}},m)$,
the Donsker--Varadhan variational formula for bounded measurable test functions
\cite[(1.2)]{birrell2021variational} gives
$\pi_h W\le D_h+\log\bar R_h(e^W)\le D_h+e^{-sb}\sup_h\bar R_h(e^{cT_h})$
since $e^W\le1+e^{-sb+cT_h}$. Let $m\to\infty$ by monotone convergence,
take the limit superior in $h$, then let $b\to\infty$. Integrability handles finite prefixes.

By (i), $a_h=\rho\phi$ satisfies $a_h(G_h*a_h)=\rho$ and $G_h*a_h$ extends
$1/\phi$ smoothly. Since $|y-z|^2\le2|x-y|^2+2|x-z|^2$,
$G_{h/2}(x-y)G_{h/2}(x-z)\le2^{3d/2}G_{h/\sqrt2}(x-y)G_h(y-z)$.
Integrate against $a_h(y)a_h(z)$ to get
$(G_{h/2}*a_h)^2\le2^{3d/2}G_{h/\sqrt2}*\rho\le C$.
Convolve the bound on $G_{h/2}*a_h$ with $G_{\sqrt3 h/2}$ to obtain
$1/\phi\le C$ everywhere. For $|x-x_0|\le h$, $x_0\in D$, integrate over
$\Omega\cap B(x_0,\min(h,t_0))$ where $a_h\ge c\rho_{\min}$ and
$G_h(x-y)\ge ch^{-d}$. Part (ii) gives $1/\phi(x)\ge c$ for $h\le1$.
On $\Omega$, $w=a_h-\sqrt\rho$ satisfies
$G_h*w+(\sqrt\rho/a_h)w=\sqrt\rho-G_h*\sqrt\rho$.
Pair with $w$ extended by zero. Since $\sqrt\rho/a_h\ge c$ and
$\langle w,G_h*w\rangle=\|G_{h/\sqrt2}*w\|_{L^2(\R^d)}^2\ge0$,
$c\|w\|_2\le\|\sqrt\rho-G_h*\sqrt\rho\|_2\to0$ by translation continuity.

\textup{(v)} Take $w=w_X$. The strong law gives
$\bar w_m=m^{-1}\sum_{i\le m}w(X_i)\to\bar w=\mu_X w>0$ and
$\nu_m\Rightarrow\mu$ by testing a countable dense set in $C(D)$. Fix $j\in\mathbb N$,
$j\ge1$, $r_0^d=(\log m)/(jm)$, $t=R_jr_0$. A maximal $r_0$-separated
net in $D$ has $O(r_0^{-d})$ points by packing. At each center the counts at radii
$t/2,3t\le t_0$ have means $\asymp mt^d=R_j^d(\log m)/j$ by (ii) and
the density bounds. For $R_j\ge2$ large, Bernstein bounds the probability of
relative error above $1/2$ by $2e^{-cmt^d}\le m^{-3}$ per ball.
The union costs $O_j(m^{-2})$. By Borel--Cantelli and the weight bounds
both masses are eventually $\asymp t^d$ throughout the net. Moving centers
by at most $r_0$ gives $\nu_m(B(x,t))\gtrsim t^d$, $\nu_m(B(x,2t))\lesssim t^d$ on $D$.

For $r_0\le r\le3r_0$ this gives the lower count directly. For $r>3r_0$,
$2R_jr\le t_0$, a maximal $3t$-separated set in $D\cap B(x,2R_jr)$,
$x\in D$, has $\gtrsim(r/r_0)^d$ points by covering and (ii). Their disjoint
$t$-balls lie in $B(x,3R_jr)$, giving the claim with $R=3R_j$.
For any $x\in\R^d$, $r\ge r_0$, a maximal $2t$-separated set in
$D\cap B(x,ar)$ has at most $(1+ar/t)^d$ points by packing $t$-balls.
Its $2t$-balls cover, giving the upper count.

Put $\tilde\nu_m=(\bar w_m/\bar w)\nu_m$ and $\psi_u=\1_{B(0,u)}/|B(0,u)|$.
For $J=\psi_u$ or $G_{u/\sqrt2}$, $0<u\le1$,
$\|J*(\nu_m-\tilde\nu_m)\|_{L^1(\R^d)}=|1-\bar w_m/\bar w|$.
Pointwise $J*\tilde\nu_m$ has mean $J*\mu$ and variance
$\le C(mu^d)^{-1}J*\mu_X$ since $J^2\le Cu^{-d}J$.
On $D_1=\{\dist(\cdot,D)\le1\}$, Fubini and Cauchy--Schwarz give
$\E Z(J)\le C(mu^d)^{-1/2}$ for $Z(J)=\|J*(\tilde\nu_m-\mu)\|_{L^1(D_1)}$.
One draw changes $Z$ by at most $2\|w\|_\infty/(m\bar w)$, so McDiarmid gives
$\Prob(Z>\E Z+m^{-1/4})\le e^{-c\sqrt m}$. Outside $D_1$ the error in
$L^1$ is zero for balls and $O(e^{-c/u^2})$ for Gaussians by integration.

By Borel--Cantelli the deviation bound holds eventually for the Gaussian at
$r_0$ and on a geometric mesh of $O(k\log m)$ ball radii in $[m^{-1/d},1]$
of ratio $1+1/k$, adjoining the endpoints. Rounding $u$ up to $u'$ costs
$\|\psi_u-\psi_{u'}\|_{L^1(\R^d)}=2(1-(u/u')^d)\le2d/k$, hence at most
$2d(1+\bar w_m/\bar w)/k$ in $Z$. For $u=ar\to0$, $mu^d\to\infty$
let $m\to\infty$, then $k\to\infty$. Thus $Z(\psi_u)\to0$.
Translation continuity gives $\psi_u*\mu\to\rho$ in $L^1$.

At $r_0$ the lower count bounds the Gaussian average below on $D$.
Shells of width $r_0$ and the packing bound give the upper bound
$C_j\sum_{l\ge0}(1+l)^de^{-2l^2}$. For $r>r_0$ convolution with
$G_{s/\sqrt2}$, $s^2=r^2-r_0^2$, preserves these bounds up to constants
by (ii) at $s$ and contracts the error
$\|G_{r_0/\sqrt2}*(\nu_m-\mu)\|_{L^1(\R^d)}=o(1)$ since $mr_0^d\to\infty$.
Also $G_{r/\sqrt2}*\mu\to\rho$ in $L^1$. Intersect over both samples
and integers $j,k\ge1$. The logarithmic hypothesis ensures $r\ge r_0$
eventually for some $j$. If convergence fails, a subsequence stays away from
the limit. Along it choose successive indices strictly decreasing all finitely
many positive scales tending to zero.

\textup{(vi)} Integrating the variance gives
$\mathcal E(g)=h^{-2}(\|g\|_\beta^2-\|F\|_\alpha^2)=h^{-2}z^\top Sz$
for $z=D_b^{1/2}g$, $Qz=D_a^{1/2}F$.
Hence the Courant--Fischer values are $(1-\sigma_j^2)/h^2$, also for
general laws since the continuous kernel $k_h$ gives a compact operator.

Under (a)--(d) extract $F\to f$ in $L^2(\Omega)$ for bounded norm and energy
by (c),(iii). Then $\|g\|_\beta\to\|f\|_\mu$ by (c) with smooth $G\to f$
in $L^2$, since $\|G\|_\beta\to\|G\|_\mu$ for fixed $G$. Polarize for inner products.
Each entry of $\Sigma_h$ is dominated by its trace and
$\int_E|\nabla F|\le2(\|\mathcal V_g\|_1\int_E\tr\Sigma_h)^{1/2}$.
Thus (a),(c) give local uniform integrability. Dunford--Pettis and distributional
differentiation of $m_h,F$ give $\Sigma_h\rightharpoonup I/2$,
$\nabla F\rightharpoonup\nabla f$ in $L^1_{\rm loc}$.

For $v\in C_c^\infty(\Omega)^d$, (iii) and Young give
$J_h=v\cdot\nabla F-v^\top\Sigma_h v\le\mathcal V_g$.
By (d), $\int\rho J_h=\int r_{a,h}J_h+o(1)\le(1+\omega(a))\mathcal E(g)+o(1)$.
Indeed on $\{|r_{a,h}-\rho|>\eta\}$ use bounded densities, convergence in
measure and uniform integrability on $\supp v$. Elsewhere the error is $O(\eta)$.
Pass to the limit inferior, then let $a\downarrow0$ to obtain
$\int(v\cdot\nabla f-|v|^2/2)\,d\mu\le E_*=\liminf\mathcal E(g)$.
Optimizing over multiples gives $|\int v\cdot\nabla f\,d\mu|^2\le2E_*\|v\|_\mu^2$.
By density and $L^2(\mu)$ duality the representing field equals $\nabla f$
a.e. since $\rho\ge\rho_{\min}$. Thus $f\in H^1$ and $\|\nabla f\|_\mu^2\le2E_*$.

By Stein extension~\cite[Chapter~VI, Theorem~5]{stein1970singular}, cutoff
and mollification, $C_c^\infty(\R^d)|_\Omega$ is dense in $H^1$.
Take $k+1$ such trials orthonormal in $L^2(\mu)$ with Rayleigh quotient
$\le\lambda_k^\Neu+\eta$ on their span. Their Gram matrix for $\beta$ tends to $I$.
By (b) the positive semidefinite energy matrices have bounded trace, hence bounded norm.
The forms are thus uniformly Lipschitz on the coefficient sphere.
Finite nets give (b) uniformly there, so by min--max
$\limsup(1-\sigma_{k+1}^2)/h^2\le\lambda_k^\Neu/2$ as $\eta\downarrow0$.
On a subsequence attaining the limit inferior extract joint limits $f_0,\ldots,f_k$
of the row averages of the first $k+1$ orthonormal right singular functions.
The limits are orthonormal. Each unit combination has Dirichlet integral at most
twice that limit inferior by the lower bound applied to the same combination.
Min--max gives the reverse bound. Divide by $1+\sigma_{k+1}\to2$.

For sufficiency transpose if needed, preserving singular values, so $\alpha$
meets the sampling conditions at $r\le h$. Covering by $O((h/r)^d)$ balls of radius $r$
gives $\alpha(B(y,h))\le Ch^d$. For $u=|x-y|/h$, cover $l\le u<l+1$
by $O((1+l)^d)$ balls of radius $h$. Thus
$\sup_y\int(1+u)^q\Gamma_c(x,y)\,d\nu(x)\le C_{q,c}$ for $\nu=\alpha,\mu$,
$q\ge0$, $c>0$.

Set $R_h=k\,\alpha\otimes\beta$, $R^0=k\,\mu^{\otimes2}$,
$J=|G(y)-G(x)|^2/h^2$. By (iv) and $\|\nabla G_h\|_{L^1(\R^d)}=O(1/h)$,
differentiating $1/\phi$ bounds $|\nabla\phi|+|\nabla\log\phi|\le C/h$
on the collar. There $k,kJ$ and $h$ times their first derivatives are bounded
by $C_G(1+u)^3\Gamma_1$. Integrate in $x$ against $\alpha$ or in $y$
against $\mu$. These integrals and $\log\phi$ have Lipschitz constant $C_G/h$
on $D$ by the shell bound, using segments up to length $h$ and boundedness
beyond. Replacing $\beta$, then $\alpha$, by $\mu$ costs $o(1)$ by
$W_1\le W_2=o(h)$. Hence $Z_h=R_h(1)\to1$ and $R_h J=R^0J+o(1)$.

Move the endpoints of $R^0$ independently by optimal quadratic transport
kernels from $\mu$ to $\alpha,\beta$, obtaining $\tilde\pi$.
Under these moves from $\mu^{\otimes2}$, $d\tilde\pi/d(\alpha\otimes\beta)$
is the conditional mean of $k$ given the outputs. Jensen gives
$\KL(\tilde\pi\Vert\alpha\otimes\beta)\le R^0(\log k)$.
The $o(h)$ displacements in $L^2$ change mean log factors by $o(1)$ and
mean squared distance by $o(h^2)$ since $\|x-y\|_{L^2(R^0)}=O(h)$.
On couplings $h^2\KL(\cdot\Vert R_h)$ differs from the objective by a constant
as in (i). Thus $0\le\KL(\pi_\varepsilon\Vert R_h)\le\KL(\tilde\pi\Vert R_h)
\le(R^0-\tilde\pi)(\log k)+Z_h-1=o(1)$.
Integrating $x$ first gives $R_h(e^{u^2/2})\le C$. By (iv) $u^2$ is uniformly
integrable under $\pi_\varepsilon$ and the total variation error vanishes.
Truncate $J\le C_Gu^2$ to get $\mathcal E(G)\le\pi_\varepsilon J=R^0J+o(1)$
by testing the variance at $G(x)$. At $y=x+hz$ the product
$a_h(x)a_h(x+hz)$ tends to $\rho(x)$ in $L^1(dx)$ for fixed $z$ by (iv),
translation continuity and Cauchy--Schwarz. Its norm is uniformly bounded.
Dominated convergence with $C_G|z|^2G_1(z)$ gives (b) since
$J\to|z\cdot\nabla G(x)|^2$ and $\int zz^\top G_1(z)\,dz=I/2$.

Fix $A=\max(4R,2\sqrt{2d+8})$. For $x\in\supp\alpha$, $K_x=k_h(x,\cdot)\beta$.
For $|z-x|\le Lr$, $0<L\le R$, $dK_z/dK_x=T/(K_xT)$ with $T=e^{2(z-x)\cdot(y-x)/h^2}$.
At $r=h^2$ the ratio is $\le e^{2L\diam D}$ by oscillation of $\log T$.
At $r=h/\sqrt{b_h}$, $b_h=1+\ell_h+\log(1/h)$, $|\log T|\le2AL$
on $u\le A\sqrt{b_h}$. Outside, on the supports,
$(1+T)k_h\le2\pi^{-d/2}h^{-d}e^{2\ell_h-u^2/2}\le h^5$ for small $h$
since $\log T\le2Ru/\sqrt{b_h}$. Thus $K_xT\ge e^{-2AL}(1-h^5)$.
Inside the ratio is $\le e^{4AL}/(1-h^5)$ and outside $K_z\le2e^{2AR}h^5\beta$.
Expanding $h^{-2}K_z|g-F(x)|^2$ gives in either case
\[
 \mathcal V_g(z)+h^{-2}|F(z)-F(x)|^2
 \le\frac{e^{C_0L}}{1-h^5}\mathcal V_g(x)+C_Rh^3(\|g\|_\beta^2+|F(x)|^2),
 \qquad C_0=\max(4A,2\diam D).
\]

Average against $d\alpha(x)\1_\Omega(z)\psi_{Lr}(z-x)\,dz$ for bounded
norm and energy. The $z$ density on $\Omega$ is $r_{L,h}$ from (v) for $\alpha$.
At $L=a$ this gives (d) with $\omega(a)=e^{C_0a}-1$ since $\|F\|_\alpha\le\|g\|_\beta$.
At $L=R$, $c_R\le r_{R,h}\le C_R$ bounds $\|\mathcal V_g\|_1$ and
$\|F\|_2^2$ since the average of $|F(z)-F(x)|^2$ is $O(h^2)$.
The $x$ marginal dominates $c\alpha$ by (ii). Splitting $F(x)-G(x)$
at $F(z),G(z)$ gives $\|F-G\|_\alpha^2\le C\|F-G\|_2^2+O_G(h^2)$.
Under $\pi_\varepsilon$ split $g(y)-G(y)$ at $F(x),G(x)$. The outer
differences have squared norms $h^2\mathcal E(g)$ and at most
$h^2\|\nabla G\|_\infty^2\pi_\varepsilon(u^2)=O_G(h^2)$, proving (c).

Finally average $K_z(|Y-z|^2/h^2)=\tr\Sigma_h(z)+|m_h(z)-z|^2/h^2$ at $R$
over $z\in E\subseteq\Omega$. Use $|y-z|^2/h^2\le2u^2+2R^2$.
For $u^2\le B$, $B\ge1$, use $r_{R,h}\le C_R$. Above $B$ use
$K_z\le C_R(K_x+h^5\beta)$ and $u\le\diam(D)/h$. Thus
\[
 c_R\int_E(\tr\Sigma_h+|m_h-\Id|^2/h^2)\,dz
 \le C_R\left((1+B)|E|+\int_{u^2>B}u^2\,d\pi_\varepsilon+h^3\right).
\]
Take $E=\Omega$, $B=1$ for $m_h\to\Id$ in $L^2$. For uniform integrability
of the trace take $B$ large by (iv), then $|E|$ small. This proves (a).
\end{proof}

\noindent\emph{Standard Lipschitz-domain facts.} Vertical integration in charts bounds the volume of the boundary strip of width $t$ by $Ct$.
For nearby $x,y\in D$, rising above the local graph, crossing and descending gives a path in $D$ of length $\le C|x-y|$.
For separated points, chain finitely many charts and interior balls by connectedness.
Stein's extension theorem~\cite[Chapter~VI, Theorem~5]{stein1970singular} gives one operator $E$ from $\Omega$ to $\R^d$
bounded simultaneously on $L^1$, $W^{1,1}$ and $W^{s,1}$ for every integer $s\ge1$.

\subsection{Continuum kernel derivatives, local-oscillation averaging, and dense-side reduction}

\begin{lemma}\label{lem:kernel-derivs}
On the $h$-collar of $D$ in both variables, for integers $i,j\ge0$,
\begin{equation}\label{eq:G2}
 |\nabla_x^i\nabla_y^j k(x,y)|\le C_{ij}h^{-d-i-j}e^{-c|x-y|^2/h^2}.
\end{equation}
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:preliminaries}\textup{(ii,iv)},
$1/\phi=G_h*(\phi\mu)\asymp1$ there. Gaussian integration bounds its
order-$i$ derivatives by $C_i h^{-i}$, hence also those of $\phi$ by induction.
Apply the product rule, absorbing Gaussian polynomials in the exponential.
\end{proof}

\begin{proposition}[Local-oscillation averaging]\label{prop:local-avg}
Assume $W_2(\alpha,\mu)+W_2(\beta,\mu)=o(h)$ and the sampling conditions on
both sides at $h$ and $r=h/U$, $U\ge1$. Suppose on the respective atoms in
one gauge $|\log\phi_{i,h}|\le CH$, $\osc_{B(z,t)}\log\phi_{i,h}\le CU^2$
for $z\in D$, with scalar $H\ge1$ and $h\sqrt{H+\log(1/h)}=o(\min(t,1))$.
Along any sequence with $h\to0$ on which these hypotheses hold with fixed $C$ while $H,U,t$ may vary, (a)--(d) of
Proposition~\ref{prop:preliminaries}\textup{(vi)} hold with $r_{a,h}$ formed at $r=h/U$. The log bounds extend to $D$ at radius $t/4$.
\end{proposition}
\begin{proof}
Set $u=|x-y|/h$, $R_h=k\,\alpha\otimes\beta$, $R^0=k\,\mu^{\otimes2}$.
Cover $l\le u<l+1$ by $O((1+l)^d)$ balls of radius $h$. Upper counts thus
bound integrals of $(1+u)^j\Gamma_c$ in either variable. Integrating
$k$ or $k|G(y)-G(x)|^2/h^2$ in one variable gives Lipschitz constant
$C_G/h$ by \eqref{eq:G2} and chart paths. Replacing $\beta$, then $\alpha$,
by $\mu$ costs $o(1)$ by $W_1\le W_2$, so $R_h(1)\to1$.
Move the endpoints of $R^0$ independently by optimal quadratic transport
kernels to obtain $\tilde\pi$. Conditional Jensen bounds its entropy relative
to $\alpha\otimes\beta$ by $\int\log k\,dR^0$. The $o(h)$ displacements in
$L^2$ change mean cost by $o(h^2)$ since $\|x-y\|_{L^2(R^0)}=O(h)$,
and mean log factors by $o(1)$ since $\Lip(\log\phi)\le C/h$. Thus
\[
 0\le\KL(\pi_\varepsilon\Vert R_h)\le\KL(\tilde\pi\Vert R_h)
 \le\int\log k\,d(R^0-\tilde\pi)+R_h(1)-1=o(1)
\]
by log separability and optimality. Since $R_h(e^{u^2/2})\le C$,
Proposition~\ref{prop:preliminaries}\textup{(iv)} gives uniform integrability of
$u^2$ under $\pi_\varepsilon$ and vanishing total variation error.
In $\mathcal E(G)\le\int|G(y)-G(x)|^2/h^2\,d\pi_\varepsilon$ replace
$\pi_\varepsilon$ by $R_h$ by truncation, then by $R^0$ as above, up to $o(1)$.
At $y=x+hz$ the latter
density $G_1(z)(\rho\phi)(x)(\rho\phi)(x+hz)$ tends to $G_1(z)\rho(x)$ in
quadratically weighted $L^1$ by Proposition~\ref{prop:preliminaries}\textup{(iv)}, $L^2$ translation continuity and Cauchy--Schwarz.
Taylor expansion and covariance $I/2$ give (b). In fact
$\|m_h-\Id\|_{L^1(\alpha)}=o(h)$. For the multiplier $(y-x)/h$ take the
absolute value after integrating in $y$. Total variation and truncation
still apply, then moving $\beta$ costs $O(W_1(\beta,\mu)/h)$ by the same
integrated derivative bound. Move $\alpha$ likewise and use $\int zG_1(z)\,dz=0$.

For $x\in D$, the reciprocal integral for $\phi_{1,h}$ on $B(x,t)$ has
unweighted Gaussian mass $\asymp1$ by counts. The rest costs
$O(e^{CH-ct^2/h^2})=o(e^{-CH})$. Thus $|\log\phi_{1,h}(x)|\lesssim H$
and $|\log\phi_{1,h}(x)+\log\phi_{2,h}(y)|\lesssim U^2$ for sampled $y$ there.
Transpose and use a common nearby atom to extend oscillations. For two
unsampled endpoints within $t/2$, insert an opposite atom within $Rh$
of each and combine the three log sums. Hence $k_h\le Ce^{CU^2}\Gamma_{1/2}$
everywhere (even $C\Gamma_{1/2}$ beyond $t/2$), and
$k_h\ge c_J h^{-d}e^{-CU^2}$ for $u\le J$ fixed.

For $|z-x|\le ar$, $a\le R$, $K_z$ is $K_x$ tilted by
$T=e^{2(z-x)\cdot(y-x)/h^2}$. On $u\le AU$, $|\log T|\le2aA$.
Outside, $(1+T)k_h\le Ce^{-cA^2U^2}\Gamma_{1/4}$ for large $A=A(R)$.
Thus $K_xT\ge e^{-2aA}(1-Ce^{-cA^2})$. Average against
$d\alpha(x)\1_{\{|z-x|<ar\}}\,dz/|B(0,ar)|$, $z\in\Omega$, denoting this by
$\langle\cdot\rangle_a$. Even for bounded $U$ the tail in
$\langle h^{-2}K_z|g-F(x)|^2\rangle_a$ costs at most
$Ce^{-cA^2U^2}h^{-2}\iint\Gamma_{1/4}|g(y)-F(x)|^2\,d\alpha\,d\beta$.
Lemma~\ref{lem:overlap-voronoi} restricts this integral to $u\le J$
with kernel $h^{-d}$, where comparison with $k_h$ costs $C_J e^{CU^2}$.
Large $A$ absorbs this factor and $e^{2aA}$ from normalization. Expand to get
\[
 \big\langle\mathcal V_g(z)+h^{-2}|F(z)-F(x)|^2\big\rangle_a
 \le\left(\frac{e^{4aA}}{1-Ce^{-cA^2}}+Ce^{-c'A^2}\right)\mathcal E(g).
\]
Take $A=A_0+a^{-1/2}$ for (d) by Fubini. At $a=R$ the lower count and
$\|F\|_\alpha\le\|g\|_\beta$ give the integral bounds in (c). Splitting
at $F(z),G(z)$ in the same average, the cone bound and upper counts give
$\|F-G\|_\alpha^2\le C\|F-G\|_2^2+o(1)$. Pass to $g(y)-G(y)$ under
$\pi_\varepsilon$ since $\|g(y)-F(x)\|_{L^2(\pi_\varepsilon)}^2=h^2\mathcal E(g)$
and $\|G(y)-G(x)\|_{L^2(\pi_\varepsilon)}=O_G(h)$.
Finally average $K_z(|Y-z|^2/h^2)=\tr\Sigma_h(z)+|m_h(z)-z|^2/h^2$ at $R$.
On $E\subset\Omega$ its integral is bounded by
$C_A((1+B)|E|+\int_{u^2>B}u^2\,d\pi_\varepsilon)+Ce^{-c'A^2}$.
Use $2u^2+2R^2$ with the central ratio bound and Gaussian shells on the tail.
Take $A$, then $B$ large before shrinking $|E|$. This gives (a), and
Proposition~\ref{prop:preliminaries}\textup{(vi)} applies.
\end{proof}

\begin{lemma}[Dense-side reduction]\label{lem:dense-side}
Almost surely, along all sequences with $n\to\infty$, $h\to0$, $m=\max(N,M)>n^{10}$ and $h^d\gtrsim n^{-1}$, the dense side meets
the sampling conditions at $h^2$. Up to transposition, (a)--(d) of Proposition~\ref{prop:preliminaries}\textup{(vi)} follow if both $W_2$ distances
to $\mu$ are $o(h)$. This holds if $n^{-1/d}L^2=o(h)$, in particular for $h\ge n^{-1/(2p_d)-\xi}$ with $0<\xi<1/d-1/(2p_d)$.
\end{lemma}
\begin{proof}
By monotonicity of $m/\log m$ for $m>e$, $mh^{2d}/\log m\gtrsim n^8/\log n\to\infty$.
Apply Proposition~\ref{prop:preliminaries}\textup{(v)}, then use the dense side as source in
Proposition~\ref{prop:preliminaries}\textup{(vi)}. By \eqref{eq:s2-winf} both distances
are $O(n^{-1/d}L^2)$ since $m^{-1/d}(\log m)^2$ eventually decreases.
\end{proof}

\subsection{Quantitative sampling, Sobolev discrepancy, \texorpdfstring{$W_\infty$}{maximum displacement} transport, and convex-set counts}

\begin{lemma}\label{lem:quant-sampling}
For either $\nu_m$ take $\lambda=\log m$, or $\lambda=L^2$ for $n\le m\le n^{10}$.
With failure $O(m^{-Q})$ or $Cm^C e^{-c'L^2}$ respectively ($Q,c'>0$ prescribed),
the following hold simultaneously, even after any one admissible observation
replacement, hence eventually almost surely for fixed laws.

\textup{(i)} For $0<t\le1$, $mt^d\ge\lambda$, put $\delta(t)=\sqrt{\lambda/(mt^d)}$
(thus $\delta(h)=\delta_1=L/\sqrt{mh^d}$ in the second case).
Every radius-$t$ ball has mass error $\le Ct^d\delta(t)$. On the same event, for $x\in D$ and $\delta(t)\le c_0$ with $c_0$
sufficiently small, $\nu_m(B(x,t))\ge ct^d/2$, where $\mu(B(x,t))\ge ct^d$ by the cone bound.
If $mr^d/\log m\to\infty$, lower counts on $D$ hold a.s. at every fixed multiple of $r\downarrow0$.

\textup{(ii)} For these $t$, smooth $F$ of Lebesgue mean $\bar F$, even $s>d+2$ and
$\ell_d(t)=1+\1_{\{d=2\}}\log(1/t)$,
\begin{align}
 |(\nu_m-\mu)F|&\le C\delta(t)\sqrt{\ell_d(t)}
 (t\|\nabla F\|_1+t^s\|F-\bar F\|_{W^{s,1}}),\label{eq:s2-disc}\\
 |(\nu_m-\mu)F|&\le C\delta(t)\textstyle\sum_{j=0}^s t^j\|\nabla^jF\|_1.\label{eq:s2-G7}
\end{align}
For $m\ge m_0$, the two choices of $\lambda$ give, respectively,
\begin{equation}\label{eq:s2-winf}
 W_\infty(\nu_m,\mu)\le C m^{-1/d}(\log m)^2\quad\text{or}\quad C m^{-1/d}L^2 .
\end{equation}
Constants are uniform under common diameter, chart, extension, Poincar\'e, density and weight bounds.

\textup{(iii)} For fixed $0<\eta<1$ on any bounded support $D$ with the stated density
and weight bounds, simultaneously for all convex Borel $A\subset D$,
\begin{equation}\label{eq:s2-R1-convex}
 |\nu_m(A)-\mu(A)|\le\eta\mu(A)+C_\eta\lambda/m .
\end{equation}
\end{lemma}
\begin{proof}
At $r_0=(\log m/m)^{1/d}$ use Proposition~\ref{prop:preliminaries}\textup{(v)}.
For the almost-sure lower count, a maximal $3Rr_0$-separated net in $D\cap B(x,ar/2)$ has $\gtrsim_a(r/r_0)^d$ centers
by the cone bound. Their disjoint $Rr_0$-balls lie in $B(x,ar)$ eventually.
For any bounded test $J$, divide the sum of centered $w(X_i)(J(X_i)-\mu J)$ by
$\sum w(X_i)\ge cm$. Bernstein bounds the error by
$C_K(\sqrt{\mu(J^2)\lambda/m}+\|J\|_\infty\lambda/m)$ with failure $2e^{-K\lambda}$.
One replacement costs $O(\|J\|_\infty/m)$. Round centers and radii of balls
meeting $D$ on a mesh $m^{-3}$, shifting radii by $\pm Cm^{-3}$.
The brackets differ by mass $O(m^{-3})$ and are polynomially many, giving (i).

On a fixed enclosing torus extend $\nu_m-\mu$ by zero. Use multipliers
$-ik/|k|^2,1$ on $0<|k|\le1/t$ and $|k|^{-s}$ above, for dyadic $t$.
For the three kernels $J$ let $A=t^{1-d},t^{-d},t^{s-d}$ respectively.
Summing $O(j^{d-1})$ modes per shell gives $\|J\|_\infty+t\|\nabla J\|_\infty\le CA$.
Parseval gives $\|J\|_2^2\le Ct^d A^2$ with an extra factor $\ell_d(t)$
for the first kernel.
Apply Bernstein to translates on a mesh $m^{-2s-4}$. The gradient bounds absorb
interpolation, $mt^d\ge\lambda$ absorbs linear terms and large $K$ covers all
points and $O(\log m)$ scales. The three convolutions are bounded by $C\delta(t)$
times $t\sqrt{\ell_d(t)},1,t^s$ respectively. Recover the discrepancy as
the divergence of the first or the second itself, plus $(-\Delta)^{s/2}$ of
the third. Pair with cutoff Stein extensions of $F-\bar F$ or $F$ respectively.
Poincar\'e bounds the former's $W^{1,1}$ norm by $C\|\nabla F\|_1$.
Integrate by parts using $W^{s,1}$ approximation (hence uniform) and round $t$ up
dyadically to obtain \eqref{eq:s2-disc}--\eqref{eq:s2-G7}.

Take $t$ as in \eqref{eq:s2-winf}, so $\delta(t)\sqrt{\ell_d(t)}=o(1)$.
For any subset $E$ of sites with neighborhoods $E_u$, mollify $\1_{E_{3t/2}}$
at $t/2$. The result $0\le F\le1$ equals one on $E_t$, vanishes off $E_{2t}$
and satisfies $|\nabla^j F|\le C_jt^{-j}\1_B$ on $\Omega$ for $j\ge1$,
$B=\{t\le\dist(\cdot,E)\le2t\}\cap\Omega$. By \eqref{eq:s2-disc} and
Poincar\'e the error is $o(1)|B|$. At every collar point $F$ or $1-F$
exceeds $1/4$ throughout a $ct$-ball inside $E_{3t}\setminus E$. Integrate
the respective lower masses from (i) and the cone bound over centers.
Fubini gives $|B|\lesssim\int_{E_{3t}\setminus E} F\,d\nu_m+\int_{E_{3t}}(1-F)\,d\mu$.
Absorb to get $\nu_m(E)\le\mu(E_{3t})$. Partition by sites within $3t$.
These are the capacitated matching inequalities for sending piece masses
to sites, so max-flow min-cut and nonatomic splitting give a map moving
points by $\le3t$. If $\delta(h)\sqrt{\ell_d(h)}\to0$, taking $t/h\to0$
slowly gives $W_\infty=o(h)$ likewise.

For the notched domains $D_R$ (Section~\ref{sec:slit-toolkit}) at fixed aperture and prefix, the positive
lower depth slope and bounded transverse slopes give a common inverse wall chart. The remaining
atlas is fixed, hence extensions are uniform. If Poincar\'e fails, extend
mean-zero functions of unit $L^1$ norm with gradients tending to zero.
Rellich gives a strong $L^1$ limit along a subsequence, constant on the
connected limiting domain by testing on interior compacta. Changes lie in $B(0,3R)$, so
this constant has mean zero and norm one, impossible.

Finally round unit normals and bounded offsets of $J$ halfspaces on a mesh
$m^{-3}$ in a bounding box. Offset shifts $\pm Cm^{-3}$ cost $O_J(m^{-3})$
in mass. Bernstein over $O_J(m^{3(d+1)J})$ brackets and Young's inequality
give \eqref{eq:s2-R1-convex} for such polytopes at any fixed precision.
Use thin slabs in lower dimension. Otherwise put $\bar A$ in John position
$B_1\subset K\subset dB_1$. Supporting planes at an $e$-net of normals
enclose $P\subset2dB_1$ for small $e$. All support inequalities then hold
up to $3de$, so $P\subset(1+3de)K$ and $P/(1+6de)\subset\operatorname{int}K$.
Pull back, using $\operatorname{int}\bar A\subset A$. The bracket difference
has mass $\le C_d e\rho_{\max}|A|\le C_d e(\rho_{\max}/\rho_{\min})\mu(A)$,
even when $P$ extends outside the support. Choose $e$ then the precision small.
\end{proof}

\subsection{Overlap inversion, Voronoi chains, general-reference cuts, and exponential barrier Moser bound}

\begin{lemma}\label{lem:overlap-voronoi}
\textup{(i)} For any Markov kernel $\bar P$ of density $\ge c'h^{-d}$ against
$\mu$ on $B(z,ch)^2\cap D^2$ for every $z\in D$,
$\|(I+\bar P)^{-1}\|_{\infty\to\infty}\le C$. Under an upper bound $C\Gamma_c$
this holds also with weight $e^\psi$, $\Lip\psi\le c_0/h$ for small $c_0$.

\textup{(ii)} For $\omega_1,\omega_2\in\{\alpha,\beta,\mu,\nu\}$ with counts at $h$
and lower radius $Rh$, $j=1,2$ and fixed $J=J(R)$,
\[
 \iint\Gamma_c|f_1(x)-f_2(y)|^j\,d\omega_1d\omega_2
 \le C_c\iint_{|x-y|\le Jh}h^{-d}|f_1(x)-f_2(y)|^j\,d\omega_1d\omega_2 .
\]
With counts at fixed fractions one may use $J=4$.
The same bound holds with $|f_1-f_2|^j$ replaced by $M(f_1-f_2)$ for
any even convex $M$ with $M(0)=0$ and $M(kt)\le k^2M(t)$ for integers $k\ge1$.
\end{lemma}
\begin{proof}
On $B(x,ch)$ both rows $\bar P,\bar P^2$ dominate $c''h^{-d}\mu$ by integrating
the intermediate point there. Thus $\|\bar P-\bar P^2\|_{\infty\to\infty}\le2(1-c_1)$,
$c_1>0$. Invert $(2I-\bar P)(I+\bar P)=2I+\bar P-\bar P^2$ by geometric
series, without symmetry. Conjugation by $e^\psi$ perturbs $\bar P$ by
$O(c_0)$ in norm by integrating $e^{c_0|x-y|/h}-1$ against the Gaussian.

Voronoi cells of a maximal $3Rh$-separated net ($h/4$ with fractional counts)
contain balls of one third the separation in $D$, hence have both masses
$\asymp h^d$. For distances $\le lh$, join cell centers by chart paths of
length $O((l+1)h)$, recording cells at steps $\le h/2$. Erase loops and
repeat a cell for odd link count if necessary. Successive cells have mutual
point distances $\le(12R+1)h$ or $\le4h$ respectively. Telescope through
independent normalized restrictions alternating the laws. Mass ratios are bounded.
For $k=O(l+1)$ signed link differences $t_i$, Jensen's inequality gives
$M(\sum_i t_i)\le k^{-1}\sum_i M(kt_i)\le k\sum_i M(t_i)$.
Evenness allows either link orientation. Packing within $C(l+1)h$ of
each link allows $O((l+1)^{2d})$ endpoint cell pairs.
Sum against $e^{-c(l-1)^2}$.
\end{proof}

For the next two lemmas assume counts at fixed multiples of $h$. Write
$W^0_{ij}=a_i b_j k(X_i,Y_j)$, $\Delta z=z_X(X_i)-z_Y(Y_j)$,
$D_W(z)=\sum W_{ij}|\Delta z|^2$, $\mathcal R(z)=\alpha(z_X)-\beta(z_Y)-\sum W_{ij}\Delta z$
and $V(z)=h^{-d}\iint_{|x-y|\le4h}|z(x)-z(y)|\,d\nu(x)d\nu(y)$.

\begin{lemma}\label{lem:cut-osc}
Take $W\asymp W^0$, requiring the lower bound only within $6h$.
Average a real tagged test $z$ against $\chi((x-\cdot)/h)\nu$ normalized to
mass one to get $Z(x)$, with $0\le\chi\in C_c^\infty(B_1)$ positive on $B_{1/2}$.
Only the first lower bound requires $z=\1_E$, $v=\min(\nu(E),1-\nu(E))$.
Take $\omega_i$ as above. In \eqref{eq:s2-res-W0} assume
\eqref{eq:s2-disc}--\eqref{eq:s2-G7} at $h$ with common bound
$\delta=\sqrt{\ell_d(h)\log n/(nh^d)}=o(1)$. In \eqref{eq:s2-osc} assume
$\Pi^*=We^{\Delta p}$ entrywise and small $\eta$. Then
\begin{align}
 c\min(v,hv^{1-1/d})&\le V(z)\le C\sum W|\Delta z|,\label{eq:s2-cut}\\
 \int |z-Z|\,d\nu+\textstyle\sum_{j=1}^s h^j\|\nabla^j Z\|_1
 &\le C V(z),\label{eq:s2-bump}\\
 \iint \Gamma_c|Z(x)-Z(y)|\,d\omega_1d\omega_2
 &\le C_c V(z),\label{eq:s2-gauss-diff}\\
 W=W^0\quad&\Longrightarrow\quad |\mathcal R(z)|\le C\delta V(z),\label{eq:s2-res-W0}\\
 |\mathcal R(z)|\le\eta\sum W|\Delta z|\ \text{on all cuts}
 &\Longrightarrow\quad\osc(p_X,p_Y)\le C\eta/h .\label{eq:s2-osc}
\end{align}
\end{lemma}
\begin{proof}
For like tags insert an opposite site within $h$ of the first, averaging over
mass $\ge ch^d$. Integrating out the unused site costs $O(h^d)$, giving the
upper cut bound by comparison within $5h$. Normalized bump derivatives
cost $C_jh^{-d-j}$. Subtract $Z(x)$ in positive derivatives, insert a second
bump point and integrate common centers of volume $O(h^d)$. This proves
\eqref{eq:s2-bump} and bounds $h^{-d}\int_\Omega\int_{B(x,h)}|z(y)-Z(x)|\,d\nu(y)dx$
by $CV(z)$. For cuts average $|z(y)-\bar Z|^a$, $a=d/(d-1)$, over these balls
and split at $Z(x)$. The cone bound, $0\le Z\le1$, upper counts and
Sobolev--Poincar\'e give $cv\le\int|z-\bar Z|^a\,d\nu\le C[V(z)+(V(z)/h)^a]$,
also for $\nu=\mu$. Inserting both bump points and integrating their centers
by upper counts leaves a broader Gaussian on tagged pairs. Apply
Lemma~\ref{lem:overlap-voronoi} to get \eqref{eq:s2-gauss-diff}.

For $W^0$, relative row and column defects are $O(\delta)$ by \eqref{eq:G2}
and \eqref{eq:s2-G7}, treating $z-Z$. Symmetry gives
$\mathcal R(Z)=(a_X-a_Y)(PZ)-(a_X\otimes a_Y)[k(x,y)(Z(x)-Z(y))]$.
Subtract $Z(x)$ in kernel derivatives using $P1=1$. Thus
$h^j\|\nabla^jPZ\|_1\le CV(z)$ for $1\le j\le s$ by \eqref{eq:s2-gauss-diff}.
Apply \eqref{eq:s2-disc} and Poincar\'e. Applying \eqref{eq:s2-G7} successively
costs $C\delta^2V(z)$ for the product term. Indeed each mixed scaled derivative
has $L^1$ norm $\le CV(z)$ by \eqref{eq:G2} and \eqref{eq:s2-gauss-diff} for
intact differences, or Gaussian integration and \eqref{eq:s2-bump} otherwise.

On price superlevels $\mathcal R(z)=\sum W(e^{\Delta p}-1)\Delta z$ has nonnegative
summands. Since $|e^u-1|\ge(1-e^{-1})\min(|u|,1)$, half the crossing weight
has $|\Delta p|\le C\eta$. Lowering by $2C\eta$ adds mass $\ge c\min(v,hv^{1-1/d})$
by bounded degrees and \eqref{eq:s2-cut}. From a top plateau $v<h^d$ one step
reaches mass $\ge ch^d$ since weight to new mass $w$ is $\le Ch^{-d}vw$.
Each subsequent dyadic band $[v,2v]$ to half costs $O(v^{1/d}/h)$ steps,
summing to $O(1/h)$. Grow also from the minimum until both sets exceed half
and meet. This proves \eqref{eq:s2-osc}, taking $\eta\downarrow0$ for zero error.
For $W^0$ a common gauge gives absolute log bounds $C(1+\delta/h)$.
\end{proof}

\begin{lemma}[Exponential barrier and Moser iteration]\label{lem:barrier-linf}
Suppose $W\asymp W^0$, $\Pi^*=We^u$ entrywise, $u=\Delta p$,
$\min_i\nu_i\ge cn^{-10}$, and for some $0\le b_i^*\le1/100$ and all $z,v$,
\begin{equation}\label{eq:s2-barrier-res}
 \left|\sum W(e^u-1)\Delta z\right|\le\sum W(b_i^*+b_j^*)|\Delta z|,
 \qquad \|b^*v\|_\nu\le C D_W(v)^{1/2}+Cb\|v\|_\nu .
\end{equation}
Put $B_j=B(x_0,jr_*)$, $x_0\in D$. Let $H\ge1$ bound $\osc p$,
$h\sqrt{H+L}\ll r_*\le1$. Assume the scales and reciprocals are polynomially bounded in $n$,
$M_0/L\to\infty$, $\gamma=hM_0/r_*$, $L\gamma=o(1)$, $b\le C\gamma$.
For either sign $\sigma$, if $f=\sigma(p-c)/M_0\le C$ on $B_2$ and
$\int_{B_2}f_+\,d\nu=o(r_*^d)$, then $\sup_{B_1}f_+=o(1)$.
\end{lemma}
\begin{proof}
Set $\Theta=C_1M_0(|x-x_0|/r_*-1)_+$, $Z=\1_{B_2}(M_0f-\Theta)_+$.
Choose $C_1$ so $Z=0$ off $B_{3/2}$. For arbitrary fixed $C_4$ take
$1\le q\le C_4L$, $S=M_0/q$, $v=e^{Z/(2S)}$, $T=\int_{B_2}v^2\,d\nu\gtrsim r_*^d$.
Put $t=\sigma\Delta\Theta$. Inside $B_2$, $(u-t)\sigma\Delta Z\ge|\Delta Z|^2$.
Test by $\sigma(v^2-1)$ and transfer $e^t-1$ to obtain
\[
 I:=\sum_{B_2\times B_2}We^t|e^{u-t}-1||\Delta(v^2)|
 \le\sum W(b_i^*+b_j^*+|e^t-1|)|\Delta(v^2)|+O(n^{-J})T .
\]
Indeed edges leaving $B_2$ with $\Delta Z\ne0$ have length $\ge r_*/2$.
There $W,We^u$ against the test cost $O(n^{-J})T$ for every $J$ by the global range.
Beyond $hL$ the right side, variation $\sum W|\Delta(v^2)|$ and $D_W(v)$
are equally negligible by Gaussian shells since $|t|\le C_1\gamma|x-y|/h$.
On shorter edges $t=o(1)$. For $|u-t|\ge1$ absorb the right side into $I/2$
by smallness of $b^*$. There $I$ controls variation and energy.
For $|u-t|<1$, $v_i/v_j\asymp1$ and $I$ controls $S$ times the energy since
$|u-t|\ge2S|\log(v_i/v_j)|\ge4S|v_i-v_j|/(v_i+v_j)$.

Use the form bound on $v-1+\chi$, where $\1_{B_{7/4}}\le\chi\le\1_{B_2}$,
$\Lip\chi\le C/r_*$. It equals $v$ on active short edges, has squared norm
$\le T$ and energy $\le CI+C(h/r_*)^2T$ by Gaussian second moments.
These also give $\sum_{\rm active,\ short}Wt^2(v_i^2+v_j^2)\le C\gamma^2T$.
Cauchy--Schwarz on small increments using $|\Delta(v^2)|=(v_i+v_j)|\Delta v|$ yields
\[
 I\le C(I/S)^{1/2}[I^{1/2}+(b+\gamma)T^{1/2}]+O(n^{-J})T,
 \quad I\le C\gamma^2T/S,\quad \sum W|\Delta(v^2)|\le C(\gamma/S)T .
\]
Absorb $CI/\sqrt S$ since $S\ge M_0/(C_4L)\to\infty$, taking $J$ large by
the polynomial bounds. Variation costs $CI+C(IT/S)^{1/2}$. The constants
are independent of fixed $C_4$ for large $n$, with $br_*/(hS)=qb/\gamma=O(q)$.

If $\max Z>4S$, test likewise by the signed maximum plateau indicator.
Long edges are negligible relative to \eqref{eq:s2-cut} by the atom bound,
so half the crossing weight has $|u-t|<1$. Lowering by two reaches mass
$\ge ch^d$ as in \eqref{eq:s2-osc}. Thus levels below $c\max V$, $V=v^2-1$,
have at least this mass. For level mass $w\le1/2$ their cut is $\ge ch w^{1/a}$,
$a=d/(d-1)$, and otherwise $w^{1/a}\le2w$.
Apply Minkowski to layers up to $c\max V$ since $V\le c^{-1}\min(V,c\max V)$.
Adding one on $B_2$ gives
$\|v^2\|_{a,\nu|_{B_2}}\le C(r_*^{d-1}+T+h^{-1}\sum W|\Delta(v^2)|)\le CqT/r_*$,
also immediate for $\max Z\le4S$.

For $\tilde\nu=\nu|_{B_2}/r_*^d$, $r_*^{d-d/a}=r_*$ gives
$\|e^{Z/M_0}\|_{aq,\tilde\nu}\le(Cq)^{1/q}\|e^{Z/M_0}\|_{q,\tilde\nu}$.
Iterate from fixed $q_0\ge1$ to the first $q\ge C_4L/2$, at most $C_4L$.
The product is $\le e^{C(1+\log q_0)/q_0}$ by geometric summation.
Since $\tilde\nu_i\ge cn^{-10}$, the maximum is bounded by $e^{(20+o(1))/C_4}$ times the last norm.
By bounded $f_+$ and the mean hypothesis, $\int e^{q_0 Z/M_0}\,d\tilde\nu\le C+o(1)$
with $C$ independent of fixed $q_0$. Let $n\to\infty$, then $C_4,q_0\to\infty$.
On $B_1$, $\Theta=0$.
\end{proof}

\begin{corollary}[Signed local averages]\label{cor:signed-averages}
Let $d=3$, $W\asymp W^0$, $\Pi^*=We^{\Delta p}$, $\min_i\nu_i\gtrsim n^{-10}$ and assume \eqref{eq:s2-barrier-res} with
$0\le b_i^*\le1/100$. Suppose $|p-c|\le CB$ globally, $\osc p\le H$, $H\ge1$, $B/L\to\infty$, $h\sqrt{H+L}\ll l_0<1/8$, $\gamma=hB/l_0$,
$L\gamma=o(1)$ and $b\le C\gamma$, with polynomially bounded scales and reciprocals. Pull $(p-c)/B$ back by maps from $\mu$ to the
two samples moving points by $o(h)$, obtaining $f_X,f_Y$. Suppose the $\mu$-averages of $\bar f=(f_X+f_Y)/2$ on $B(x,\ell)$ tend
to zero uniformly for $x\in D$, where $h\ll\ell\ll l_0$. Write $\mathbb B_j=B(x_0,jl_0)$. Then, uniformly for $x_0\in D$,
\[
 l_0^{-3}\int_{\mathbb B_2}|p-c|/B\,d\nu=o(1),\qquad \sup_{\mathbb B_1}|p-c|/B=o(1).
\]
\end{corollary}
\begin{proof}
The maps and cone bound give counts at fixed multiples of $h$. First use the variation estimate in the proof of
Lemma~\ref{lem:barrier-linf}, before the mean hypothesis enters, with both signs, $M_0=S=B$, $q=1$ and $r_*=4l_0$.
The barrier is flat on $\mathbb B_4$ inside $\mathbb B_8$, and the new parameter is $\gamma/4$. Here $Z\le CB$, so $T\lesssim l_0^3$ by counts.
Since the exponential expands differences on $[0,\infty)$, summing over the two signs gives
\[
 h^{-3}\iint_{\mathbb B_4^2,\,|x-y|\le3h} \frac{|p_X(x)-p_Y(y)|}{B}\,d\alpha(x)d\beta(y)\le C(\gamma/B)l_0^3=Chl_0^2 .
\]
For like tags within $h$ on $\mathbb B_3$ insert an opposite site within $h$ of the first and integrate the unused
neighbor by counts as in \eqref{eq:s2-cut}. Transport moves each endpoint by $o(h)$, so the bound holds for
$|f_i(x)-f_j(y)|$ against $\mu^2$ for all tag pairs on $\mathbb B_{5/2}$ with $|x-y|\le h/2$.

As in \eqref{eq:s2-bump}, the normalized $\mu$-bump average $F$ of $\bar f$ at $h/8$ satisfies
$\sum_{i=X,Y}\int|f_i-F|\,d\mu+h\int|\nabla F|\,dx\le Chl_0^2$ on $\mathbb B_{9/4}$. In derivatives subtract the mean and insert
a second point. Common centers have volume $O(h^3)$ and the denominator is $\gtrsim h^3$, so no derivative of $\rho$ enters.
Take a cutoff $\chi$ supported there, equal to one on $\mathbb B_{17/8}$, with $|\nabla\chi|\le C/l_0$. Since $F$ is bounded,
one global Stein extension operator for $D$ gives $\|\nabla E(\chi F)\|_1\le C_D(l_0^3+l_0^2)$ uniformly for $x_0\in D$.
Average the $L^1$ translation bound $C_D|y|l_0^2$ over $|y|<\ell$. By the density and cone bounds, replacing $F$ by its
$\mu$-average on $B(x,\ell)$ costs $C\ell l_0^2$ in $L^1(\mu|_{\mathbb B_{33/16}})$. Replacing $F$ inside by $\bar f$
costs $Chl_0^2$ by Fubini. As $h\ll\ell\ll l_0$, the signed averages and transport back give the first conclusion.
Now apply Lemma~\ref{lem:barrier-linf} to both signs with $r_*=l_0$, $M_0=B$ to get the second.
\end{proof}

In Section~\ref{sec:local-osc} the mean hypothesis will follow from compactness.

\subsection{Ordinary Hessian eigenvalues under importance weights}

\begin{proposition}\label{prop:ordinary-hessian}
Almost surely as $n\to\infty$, $h\to0$, for fixed $k\ge1$ under (a)--(d)
of Proposition~\ref{prop:preliminaries}\textup{(vi)} in either orientation,
in particular under Proposition~\ref{prop:local-avg},
\begin{equation}\label{eq:s2-proposal}
 \frac{N+M}{2h^2}\lambda_{k+1}(H)
 -\frac14\Lambda_k\!\left(\frac{N}{N+M}\right)\longrightarrow0 .
\end{equation}
Even without (a)--(d), $g_S/h^2\to0$ implies $(N+M)\lambda_2(H)/(2h^2)\to0$.
\end{proposition}
\begin{proof}
The strong law on a countable dense family in $C(D)$ gives $\alpha,\beta\Rightarrow\mu$
and weak convergence of the unweighted laws $\alpha^0,\beta^0$ to the proposals.
On finite continuity partitions match common cell masses then couple the $o(1)$
remainder by conditional products. Entropy is at most the log cell count
(mutual information of cell indices). Optimality and arbitrarily fine mesh
give diagonal concentration.

Pass to $t_n=N/(N+M)\to t\in[0,1]$, transposing if needed. The scaled quotient on $(u,-v)$ is
\[
 \frac{h^{-2}\int|u-v|^2\,d\pi_\varepsilon}
 {2[t_n\|u\|_{\alpha^0}^2+(1-t_n)\|v\|_{\beta^0}^2]},
 \qquad h^{-2}\int|u-v|^2\,d\pi_\varepsilon=\mathcal E(v)+h^{-2}\|u-Kv\|_\alpha^2 .
\]
A bounded numerator and unit bracket control both effective norms.
Indeed one coefficient is $\ge1/2$, raw and effective norms are equivalent,
and the two effective norms differ by $O(h)$.
By (c) and compactness extract $F=Kv\to f$ in $L^2$. For smooth $G_l\to f$
in $L^2$, (c) gives $\lim_l\limsup_n(\|v-G_l\|_\beta+\|u-G_l\|_\alpha)=0$,
passing through $v(y),G_l(y)$ by diagonal concentration. This holds in raw
norms too, so the bracket tends to $\int f^2\,d\zeta_t$.

Proposition~\ref{prop:preliminaries}\textup{(iii)} gives $\nabla m_h=2\Sigma_h$
and $|\nabla F|\le2\sqrt{\mathcal V_v\tr\Sigma_h}$. By (a),
local uniform integrability and distributional differentiation give weak
$L^1_{\rm loc}$ limits $I/2,\nabla f$ for $\Sigma_h,\nabla F$.
In (d) use $\mathcal V_v\ge X\cdot\nabla F-X^\top\Sigma_h X$, $X\in C_c^\infty(\Omega)^d$.
Uniform integrability permits replacing the uniformly bounded $r_{a,h}$ by their
$L^1$ limit $\rho$ on the right. Let $n\to\infty$, then $a\downarrow0$. Maximizing $\int(X\cdot\nabla f-|X|^2/2)\,d\mu$ by scaling
and $L^2$ duality gives $f\in H^1$ and $\liminf\mathcal E(v)\ge\frac12\int|\nabla f|^2\,d\mu$.

For smooth trials $(KG,-G)$, (b) and diagonal concentration give recovery
uniformly on fixed trial spheres by compactness of bounded form matrices.
Smooth density and min--max give the upper bound $\Lambda_k(t)/4$.
Extract jointly on the first $k+1$ modes orthonormal in the bracket.
Polarization preserves orthonormality, so the lower bound on combinations
gives the reverse inequality. Relative norm changes of $O(|s-t|)$ give
continuity of $\Lambda_k$ by min--max, proving \eqref{eq:s2-proposal}.

Finally take a centered unit right singular function $v$ at $\sigma_2$.
On $a(Kv,-v)+b(\1,-\1)$ the numerator is $a^2g_S/h^2$ and the bracket
is $\ge c\{a^2[t_n\sigma_2^2+(1-t_n)]+b^2\}\ge c(a^2\sigma_2^2+b^2)$
by effective centering and norm equivalence.
Since $\sigma_2\to1$ on the small-gap subsequence, min--max proves the transfer.
\end{proof}

On the unit cube use $\rho_X=\rho_Y=1+\eta\cos(2\pi x_1)$, $0<\eta<1$,
and reciprocal weights. For uniform $\mu$ the centered trial $\cos(\pi x_1)$
gives $\Lambda_1(t)\le(\pi^2/2)/(1/2+\eta/4)<\lambda_1^\Neu=\pi^2$.

\begin{remark}[Numerical checks]
Forty finite-state tests of the response identities \eqref{eq:s9-B1} in Section~\ref{sec:signed-current} gave absolute
errors below $3\cdot10^{-13}$. In 40 tests of the deletion identities \eqref{eq:s4-E11}--\eqref{eq:s4-E12} in
Section~\ref{sec:3d-deletion}, the errors were below $2\cdot10^{-13}$. Product quadrature on the square
at $\eta=0.7$, $N=M=512^2$ gave scaled Schur and Hessian gaps $4.92774$ and
$1.81173$, versus $1.81307$ for the continuum Hessian by cosine approximation.
With uniform target proposal and $M=2N$ the values were $4.92774$, $2.20501$, $2.20665$.
Both runs used $h=0.55/\sqrt{512}$.
\end{remark}

\section{Empirical reference corrections in dimensions three and higher}\label{sec:empirical-corr}

\begin{theorem}[Preliminary logarithmic bounds]\label{thm:prelim-positive}
Almost surely both limits in Theorem~\ref{thm:main-upper} hold simultaneously
for all fixed $k\ge1$ and possibly random triples with $n\to\infty$, $h\to0$,
unrestricted $M/N$ and $\liminf n\varepsilon^{p_d}/(\log n)^{q_d}>0$ for the pairs
\[
\begin{array}{l|ccc}
 (p_d,q_d)&d=3&d=4&d\ge5\\ \hline
 \text{Ordinary sampling}&(9/5,11/5)&(11/5,12/5)&(d/2+d/[4(d+1)],1)\\
 \text{Bounded importance weights}&(9/5,11/5)&(7/3,5/3)&(d/2+d/[2(d+2)],1)
\end{array}.
\]
\end{theorem}
Set $A_n=nh^d/\log n$, $\delta=\delta_n=A_n^{-1/2}$,
$\ell=1+\1_{\{3,4\}}(d)\log(1/h)$. Let $L_h$ bound both absolute log scalings in one gauge on the supports.
As \eqref{eq:s2-winf} gives $W_2=o(h)$,
Propositions~\ref{prop:preliminaries}\textup{(v,vi)} and~\ref{prop:ordinary-hessian} reduce
the proof to $A_n\gtrsim(1+L_h+\log(1/h))^{d/2}$, giving counts and averages
at $h/\sqrt{1+L_h+\log(1/h)}$ by monotonicity of $m/\log m$.

\subsection{First-order cancellation by powers of the Markov operator}

For either scheme we first obtain
\begin{equation}\label{eq:G1}
 (p_3,q_3)=(15/8,1),\quad (p_4,q_4)=(7/3,5/3),\quad
 (p_d,q_d)=(d/2+d/[2(d+2)],1)\quad(d\ge5).
\end{equation}
For $P,k$ of Section~\ref{sec:prelim}, $c\le\phi_{\mu,h}\le C$ by
Proposition~\ref{prop:preliminaries}\textup{(iv)},
so $k\ge c_R h^{-d}$ within $Rh$ for fixed $R$. Use Lemma~\ref{lem:kernel-derivs}, \eqref{eq:G2}.
Gaussian factorization gives $0\preceq P\preceq I$ for the symmetric Markov
contraction. Write $P^j\zeta=\int k_j(\cdot,y)d\zeta(y)$ for signed measures. Then
\begin{equation}\label{eq:G3}
 0\le k_j(x,y)\le C(1+(h\sqrt j)^{-d}),\qquad j\ge1 .
\end{equation}
Indeed \eqref{eq:s2-cut} for $\mu$ gives flow $\int_{E\times E^c}k\,d\mu^2
\ge c\min(v,hv^{1-1/d})$ for $v=\mu(E)\le1/2$. Take $f=k_j(x,\cdot)$,
$\mu f=1$, $u=\|f\|_\mu^2\le Ch^{-d}$ by contraction. For $u\ge8$,
$g=(f-u/4)_+$ has support mass $\le4/u$, $\mu(g^2)\ge\mu(f^2-uf/2)=u/2$.
Coarea on $g^2$, Cauchy--Schwarz and truncation give
$c\min(1,hu^{1/d})u\le\iint |g(x)^2-g(y)^2|k\,d\mu^2
\le C u^{1/2}\langle f,(I-P)f\rangle_\mu^{1/2}$.
Thus $I-P^2\succeq I-P$ gives $u-\|Pf\|_\mu^2\ge ch^2u^{1+2/d}$.
Until $u<8$, $u^{-2/d}$ gains $\ge ch^2$ per step, so
$\sup_x\|k_j(x,\cdot)\|_\mu^2\le C(1+(h\sqrt j)^{-d})$.
Apply Cauchy--Schwarz at half time for $j\ge2$.

\emph{Concentration.}
For $\zeta=\nu_m-\mu$ on either side take $\lambda=\log m$ or $\lambda=L^2$
($n\le m\le n^{10}$) as in
Lemma~\ref{lem:quant-sampling}, $mh^d\ge\lambda$, $\delta_m=\sqrt{\lambda/(mh^d)}$,
even $2\le T\le2h^{-2}$, $t=h\sqrt T$, $r=P^{T+1}\zeta$.
With $D_3(T)=T^{1/4}$, $D_4(T)=\sqrt{1+\log T}$ and $D_d(T)=1$ for $d\ge5$,
simultaneously for all such $h,T$,
\begin{equation}\label{eq:G4}
\begin{aligned}
 \sum\nolimits_{a=0,1}\Big\|\sum\nolimits_{1\le j\le T,\ j\equiv a\bmod 2}P^j\zeta\Big\|_\infty
 &\le C\delta_m D_d(T),\quad \|r\|_\infty+\|P^T\zeta\|_\infty\le C\delta_m T^{-d/4},\\
 |\mu(rZ)|&\le Ch\delta_m T^{-(d-2)/4}\|\nabla Z\|_1\qquad(Z\in W^{1,1}(\Omega)).
\end{aligned}
\end{equation}
Both tails of Lemma~\ref{lem:quant-sampling} apply, namely $O(m^{-Q})$ and
$Cm^C e^{-c'L^2}$, even after one replacement, hence eventual almost sure validity.
Constants depend on its uniform bounds, fixed orders and prescribed $Q,c'>0$.
In the estimates below one may use a common lower size $n\le N,M$.
For the polynomial tail take $\delta=\sqrt{\log n/(nh^d)}$ and for the second
tail take $\delta=L/\sqrt{nh^d}$ throughout, including the truncation time.
In either case $\delta_m\le\delta$ for each participating size.

By \eqref{eq:G3} each parity sum has kernel sup $Ch^{-d}$ since $d>2$, and
squared row norm $\le\sum_{j,l\le T}k_{j+l}(x,x)\le Ch^{-d}\sum_{u=2}^{2T}u^{1-d/2}
\le Ch^{-d}D_d(T)^2$. Both bounds are $Ct^{-d}$ for $k_T,k_{T+1}$.
On a large torus extend $\rho r$ by zero, with mean zero by invariance.
The mean-zero kernel $J$ of $\nabla\Delta^{-1}$ satisfies $|J(z)|\le C|z|^{1-d}$,
$|\nabla J(z)|\le C|z|^{-d}$ in torus distance.
Cut off the fundamental solution and correct the smooth mean-adjusted error by Fourier series.
Splitting at $2|v|$ and differentiating outside gives $\|J(\cdot+v)-J\|_1\le C|v|^{1/2}$.
In $J*(\rho r)(x)=\zeta(P^{T+1}J(x-\cdot))$ the test has sup and squared
$L^2(\mu)$ bounds $Ct^{1-d},Ct^{2-d}$. Within $t$ use the $O(t)$ mass of $|J|$
and $1\to\infty,1\to2$ bounds $Ct^{-d},Ct^{-d/2}$ by \eqref{eq:G3}.
Outside use contraction and integrate, also at $t\asymp1$.

For each $K$ divide the centered sum of $w(X_i)(K(X_i)-\mu K)$ by
$\sum w(X_i)\ge cm$. Summand variance and size are $\le C\|K\|_\mu^2,C\|K\|_\infty$.
At Bernstein failure $2e^{-B\lambda}$, $mt^d\ge mh^d\ge\lambda$ absorbs linear
terms and replacement error $C\|K\|_\infty/m$. After interpolation
$\|J*(\rho r)\|_\infty\le C_B\sqrt{\lambda/m}\,t^{1-d/2}=C_Bh\delta_m T^{-(d-2)/4}$.
Pair its divergence with a cutoff extension of $Z-\bar Z$ of $W^{1,1}$ norm
$\le C\|\nabla Z\|_1$ by Poincar\'e. Bounded field and divergence permit approximation.

For comparable $h,h'$ subtract the reciprocal equations to get
\begin{equation}\label{eq:s3-bandwidth}
 \|\phi_{\mu,h}-\phi_{\mu,h'}\|_{L^2(\mu)}\le C|h-h'|/h,\quad
 \|\phi_{\mu,h}-\phi_{\mu,h'}\|_\infty\le Ch^{-d/2-1}|h-h'|.
\end{equation}
The operator is positive Gaussian convolution against $\mu$ plus
$(\phi_{\mu,h}\phi_{\mu,h'})^{-1}\ge c$. The forcing
$(G_{h'}-G_h)*(\phi_{\mu,h'}\mu)$ is $O(|h-h'|/h)$ by the $L^1$ scale derivative.
Substitute back and use Cauchy--Schwarz. Thus $k$ changes by $\le Ch^{-3d/2-1}|h-h'|$,
$k_j$ by at most $j$ times this by telescoping. Spatial moduli are
$Ch^{-d-1}|x-x'|$ for $k_j$ by \eqref{eq:G2} on short chords and boundedness
otherwise, $Ch^{-d}|x-x'|^{1/2}$ for field kernels by translation of $J$.
As $h\ge m^{-1/d}$, $T\le2m^{2/d}$, $m^{-20}$ nets in each admissible interval
and on $D$ or the torus need $\le Cm^{20(d+1)+2}$ tests with errors $o(m^{-1/2})$
below all tolerances. Increase $B>20(d+1)+5$ as needed and sum.

\emph{Residual.}
Put $f=\sum_{i=1}^{T/2}(P^{2i}a_X-P^{2i-1}a_Y)$, $g=f|_{X\leftrightarrow Y}$,
$\eta=\delta D_d(T)$. Telescoping and \eqref{eq:G4} give
\begin{align}
 f+Pg+Pa_Y&=r_Y=P^{T+1}a_Y,\qquad g+Pf+Pa_X=r_X=P^{T+1}a_X,\label{eq:G5}\\
 h^j(\|\nabla^j f\|_\infty+\|\nabla^j g\|_\infty)&\le C_j\eta\qquad(j\ge0).\label{eq:G6}
\end{align}
For $j>0$ use \eqref{eq:G2} on $Pg,Pf,r_X,r_Y$ and \eqref{eq:s2-G7} of even
order $m_0>d+2$ on $\nabla_x^j k(x,\cdot)$ for $Pa_X,Pa_Y$, as $\delta_N,\delta_M\le\delta$.
For $\delta=o(1)$, $\eta=O(1)$, counts hold at fixed fractions of $h$.
With $W=W^0 e^{f(x)+g(y)}\asymp W^0$ every real tagged test satisfies
\begin{equation}\label{eq:G8}
 |\mathcal R(z)|\le C D_* V(z)\le C' D_*\sum W|\Delta z|,\qquad
 D_*=\eta^2+\delta T^{-(d-2)/4}.
\end{equation}
Use $Z$ and \eqref{eq:s2-cut}--\eqref{eq:s2-gauss-diff} of Lemma~\ref{lem:cut-osc}.
By \eqref{eq:G5}, bounded degrees and $\int k(x,y)(f(x)+g(y))\,da_Y(y)=O(\delta\eta)$
from \eqref{eq:G2}, \eqref{eq:G6}, \eqref{eq:s2-G7}, the row defect
$1-\int k(x,y)e^{f(x)+g(y)}d\beta(y)=-r_Y(x)+O(\eta^2)$.
Columns give $-r_X+O(\eta^2)$. In $\mathcal R(Z)$ expand $\alpha,\beta$ around
$\mu$ and $e^{f+g}=1+f+g+O(\eta^2)$. Symmetry kills the constant.
By \eqref{eq:G4}--\eqref{eq:G5} and \eqref{eq:s2-bump}, the error on $z-Z$
and the linear part of $\mathcal R(Z)$ satisfy
\begin{gather}
 |\mathcal R(z-Z)|\le C(\eta^2+\delta T^{-d/4})V(z),\label{eq:G12}\\
 (a_X-a_Y)(PZ)-\mu[Z(I-P)(f-g)]=\mu[Z(r_X-r_Y)],\quad
 |\mu[Z(r_X-r_Y)]|\le C\delta T^{-(d-2)/4} V(z).\label{eq:G13}
\end{gather}
The Taylor error on $\alpha\otimes\beta$ is $O(\eta^2 V(z))$ by
\eqref{eq:s2-gauss-diff}. Test $B_0=(Z(x)-Z(y))k(x,y)$ against $a_X\otimes a_Y$
and $B_1=B_0(f(x)+g(y))$ against this product, $a_X\otimes\mu,\mu\otimes a_Y$.
Then $\sum_{u,v=0}^{m_0} h^{u+v}\|\nabla_x^u\nabla_y^v B_i\|_{L^1(\Omega^2)}
\le C\eta^i V(z)$ by \eqref{eq:G2}, \eqref{eq:G6} and \eqref{eq:s2-gauss-diff}
for intact differences, Gaussian integration and \eqref{eq:s2-bump} for derivatives of $Z$.
Apply \eqref{eq:s2-G7} per discrepancy, differentiating under one signed integral
and integrating the other bound in $L^1$. This gives factors $\delta^2$ for $B_0$, $\delta$ or $\delta^2$ for $B_1$,
proving \eqref{eq:G8} pathwise.

Write $\Pi^*=We^{\Delta p}$ with $p_X=\log(\phi_{1,h}/\phi)-f$,
$p_Y=-\log(\phi_{2,h}/\phi)+g$, so $\mathcal R(z)=\sum W(e^{\Delta p}-1)\Delta z$.
For $D_*=o(1)$, \eqref{eq:s2-osc} and a common shift yield
\begin{equation}\label{eq:G14}
 \osc p\le CD_*/h,\qquad L_h\le C(1+D_*/h).
\end{equation}
All bounds inherit both tails of \eqref{eq:G4}, using $L/\sqrt{nh^d}$ for $\delta$
in the second. For $d=3$ take even $T\asymp\min(h^{-2},\delta^{-4/3})$.
Then $\eta\lesssim\delta^{2/3}$, $D_*\lesssim\delta^{4/3}+h^2$
since at the cap $\delta\le h^{3/2}$ gives $\delta\sqrt h\le h^2$.
For $d\ge4$ even $T\asymp h^{-2}$ gives $\eta\lesssim\delta\sqrt\ell=o(1)$,
$D_*\lesssim\delta^2\ell+h$. By \eqref{eq:G1}, $\log(1/h)\lesssim\log n$
and $A_n\gtrsim h^{-3/4}$ or $A_n\gtrsim(\ell/h)^{d/(d+2)}$, respectively,
dominating $A_n^{-1}h^{-3/2}$ or $(\ell/(hA_n))^{d/2}$ in the radius condition.

\subsection{Three-dimensional weighted estimate}

For $d=3$ extend the truncation in $F(x,y)=f(x)+g(y)$ to the largest dyadic
$T\le\min(h^{-2},c_*\delta^{-4})$, eventually $\ge2$. Denote by $f_J,g_J,F_J$
the blocks $J<j\le2J$ for $J=2,4,\ldots,T/2$ and $j=1,2$ for $J=1$.
For $\ell\delta^2=o(1)$ we prove \eqref{eq:W1} using \eqref{eq:W2},
whose constants are independent of small $c_*>0$.
\begin{gather}
 L_h\le C(1+\ell+\ell^2\delta^2/h),\label{eq:W1}\\
\begin{aligned}
 \|f_J\|_\infty+\|g_J\|_\infty&\le Cm_J,\quad m_J=\delta J^{1/4},\\
 \|f_J+Pg_J\|_\infty+\|g_J+Pf_J\|_\infty&\le Ce_J,\quad e_J=\delta J^{-3/4}.
\end{aligned}\label{eq:W2}
\end{gather}
Indeed $f_J+Pg_J=(P^{2J+1}-P^{J+1})a_Y$ for $J\ge2$, $(P^3-P)a_Y$ at $1$.
Interchange tags and apply \eqref{eq:G4}--\eqref{eq:G6}, also for fixed
$h^i\nabla^i$. Set $M_*=\sum_Jm_J\le Cc_*^{1/4}$, $B_b=\sum_J B_{J,b}$,
$B_{J,b}(z)^2=e_J^2+\iint\Gamma_b(z,x)\Gamma_b(z,y)F_J(x,y)^2\,d\mu^2$.
For any small $\lambda>0$, sufficiently small $b>0$ and $0<b'\le b/2$,
\begin{align}
 B_{J,b}&\le C_b m_J,\quad h^{i+j}|\nabla_x^i\nabla_y^j F_J(x,y)|
 \le C_{ij,\lambda}e^{\lambda(|x-z|^2+|y-z|^2)/h^2}B_{J,b}(z),\label{eq:W3}\\
 B_{J,b}(z)&\le C e^{2b'|z-w|^2/h^2}B_{J,b'}(w).\label{eq:W4}
\end{align}
Use \eqref{eq:W2} and differentiate the identity
\[
 F_J(x,y)=(f_J+Pg_J)(x)+(g_J+Pf_J)(y)
 -\iint k(x,y')k(x',y)F_J(x',y')\,d\mu(x')d\mu(y').
\]
Apply \eqref{eq:G2} and weighted Cauchy--Schwarz using
$-2c|x-y'|^2+b|z-y'|^2\le(-2c+2b)|x-y'|^2+2b|z-x|^2$
and likewise for $y,x'$. The same square inequality twice gives \eqref{eq:W4}.

\emph{Quadratic variation.}
For $W=W^0e^F$ and any tagged $v$,
\begin{equation}\label{eq:W5}
\begin{aligned}
 \|B_{J,b}v\|_\nu&\le C_b(m_J D_W(v)^{1/2}+\delta J^{-1/4}\|v\|_\nu),\\
 \|B_b^2v\|_\nu&\le C_b(M_*^2 D_W(v)^{1/2}+\ell\delta^2\|v\|_\nu).
\end{aligned}
\end{equation}
Let $V_x$ be the $L^2$ norm of $v$ under $\Gamma_{b/2}(x,z)d\nu(z)$ normalized by its
mass $\asymp_b1$. Then $\|V\|_\mu\le C_b\|v\|_\nu$ and
$\iint k(V_x-V_y)^2d\mu^2\le C_bD_W(v)$. Indeed reverse triangle on the product
of local laws and Gaussian integration leave a broader Gaussian on tagged pairs.
Reduce to $4h$ links by Lemma~\ref{lem:overlap-voronoi}, inserting opposite tags
within $h$ by \eqref{eq:s2-cut}. Chain length $O(j+1)$ on shell $j$ is summable
with $O((j+1)^6)$ packing, also on $\mu^2$. Fubini gives
$\|B_{J,b}v\|_\nu^2\le e_J^2\|v\|_\nu^2+
 C_b\iint\Gamma_{b/4}(x,y)V_x^2 F_J(x,y)^2d\mu^2$.
Replacing $V_xF_J$ by $V_xf_J(x)+V_yg_J(y)$ leaves $(V_x-V_y)g_J(y)$
of squared norm $\le C_bm_J^2D_W(v)$. Compare the sum with $k$ and integrate
$(V_x f_J+V_y g_J)^2=F_J(V_x^2 f_J+V_y^2 g_J)-f_Jg_J(V_x-V_y)^2$.
By \eqref{eq:W2} this gives $C_b(e_Jm_J\|v\|_\nu^2+m_J^2D_W(v))$,
$e_J^2\le e_Jm_J=\delta^2J^{-1/2}$. For $I\le J$ take $B_{I,b}$ in sup
and use the first bound on $B_{J,b}v$. Summation gives $CM_*^2$ and
$C\delta^2\sum_{I\le J}(I/J)^{1/4}\le C\delta^2\ell$.

\emph{Residual.}
For every real tagged $z$ and fixed small $b'>0$,
\begin{equation}\label{eq:W6}
 |\mathcal R(z)|\le\sum W_{ij}(b_i^*+b_j^*)|\Delta z|,\qquad
 b_v^*=C_{c_*}(\delta^2+h)+C B_{b'}(v)^2 ,
\end{equation}
with $C$ independent of $c_*$. Indeed the absolute row defect is
$\le C(\delta T^{-3/4}+\delta B_b(x)+B_b(x)^2)$ by \eqref{eq:G5},
\eqref{eq:s2-G7} on $kF$ and Gaussian shells for the Taylor error under
$\beta$, using \eqref{eq:W3} centered at $x$. Transpose for columns.
Against $|z-Z|$ insert the $O(h^{-3})$ bump and an opposite tag within $h$
for like tags. Move weights to local links by \eqref{eq:W4}, integrating
unused points by upper counts. Use $2\delta B_b\le\delta^2+B_b^2$ and
$\delta T^{-1/4}\lesssim\delta\sqrt h+C_{c_*}\delta^2\lesssim_{c_*}h+\delta^2$.

For $Z$, \eqref{eq:G13} and the double discrepancy on $B_0$ give
$O((\delta T^{-1/4}+\delta^2)V(z))$. For the Taylor error and discrepancies
on $B_1$, \eqref{eq:W3} at $x$, \eqref{eq:s2-G7} and the product rule give,
respectively, for smaller $c$,
\begin{align*}
 &C\iint\Gamma_c(x,y)B_b(x)^2|Z(x)-Z(y)|\,d\alpha d\beta,\\
 &C\delta\iint\Gamma_c(x,y)B_b(x)
 \Big(|Z(x)-Z(y)|+\textstyle\sum_{j=1}^{m_0}h^j(|\nabla^j Z(x)|+|\nabla^j Z(y)|)\Big)\,dx\,dy .
\end{align*}
Insert independent bump points at $x,y$. For derivatives subtract $Z(w)$
at the center and insert a second point. Scaled bump derivatives $\le Ch^{-3}$
give $h^j|\nabla^j Z(w)|\le Ch^{-6}\iint_{B(w,h)^2}|z_i-z_j|\,d\nu_i d\nu_j$.
On $kh\le|x-y|<(k+1)h$ upper counts on centers give $C(k+3)^3$ times
tagged variation with kernel $h^{-3}$ up to $(k+3)h$ and weight within this distance.
By the cell chains and $2\delta B_b\le\delta^2+B_b^2$ reduce to unlike links
within $6h$ controlled by $W$. Each lies within $C_\Omega(k+3)h$ of the weight,
so moving $B_b^2$ to $B_{b'}^2$ costs $Ce^{C'_\Omega b'(k+3)^2}$ by \eqref{eq:W4}.
Fix $b'\le b/2$ by geometry and $c$ so $e^{-ck^2}$ absorbs this and polynomial packing.

By counts, \eqref{eq:s2-G7} and \eqref{eq:G4}, \eqref{eq:W5}--\eqref{eq:W6}
hold with probability $1-O(n^{-Q})$ for any $Q$, or failure $\le Cn^C e^{-c'L^2}$
using $\delta_1=L/\sqrt{nh^3}$ throughout, even in $T$. Enlarged constants cover
all admissible bandwidths, $n\le N,M\le n^{10}$ and one replacement.
Given $\eta_0>0$ choose $c_*$ small after $b'$ and these constants.
Eventually $\|b^*\|_\infty\le\eta_0$ and
$\|b^*v\|_\nu\le\eta_0 D_W(v)^{1/2}+C_{\eta_0}(h+\ell\delta^2)\|v\|_\nu$.

\emph{Exponential test.}
Put $u=\Delta p$, $A=\osc p$, $2\eta_0<(1-e^{-1})/4$.
On price superlevels at least half the crossing weight has $|u|<1$ by \eqref{eq:W6}.
Moving two units from either extreme reaches mass $\ge ch^3$ since for initial
mass $0<w\le h^3$ the cut is $\ge cw$ by \eqref{eq:s2-cut} and weight to new
mass $w'$ is $\le Ch^{-3}ww'$. Reverse signs at the minimum.
For $A\ge C_0\ell$ take $p_*=\sigma(p-\operatorname{med}_\nu p)$,
$\sigma=\pm1$ giving $\max p_*\ge A/2$, $S=A/(C_0\ell)\ge1$, $v=e^{p_*/S}$.
At least half the mass has $v\le1$ and $\|v\|_\nu^2\ge ch^3e^{(A-4)/S}\to\infty$
for large fixed $C_0$. Integrate \eqref{eq:s2-cut} over levels of $v^2$ above
one, using $\min(w,hw^{2/3})\ge hw$ for $w\le1/2$, to get
\begin{equation}\label{eq:W7}
 ch\|v\|_\nu^2\le\sum W|\Delta(v^2)|.
\end{equation}
Testing by $\sigma v^2$ gives $\mathcal D:=\sum W|e^u-1||\Delta(v^2)|
\le\sum W(b_i^*+b_j^*)|\Delta(v^2)|$. On $|u|\ge1$ absorb the right side
into $\mathcal D/2$ and use $|\Delta(v^2)|\ge|\Delta v|^2$. Else
$v_i/v_j\in[e^{-1},e]$ and $|e^u-1||\Delta(v^2)|\ge cS|\Delta v|^2$
since $|u|=S|\log(v_i/v_j)|\ge2S|v_i-v_j|/(v_i+v_j)$.
Thus $D_W(v)\le C\mathcal D$. Use Cauchy--Schwarz on small edges, bounded degrees
and \eqref{eq:W5}, then absorb the $M_*^2$ term for small $c_*$ to obtain
\[
 \mathcal D\le C(\mathcal D/S)^{1/2}
 [M_*^2\mathcal D^{1/2}+C_{c_*}(h+\ell\delta^2)\|v\|_\nu],
 \qquad \mathcal D\le C_{c_*}(h+\ell\delta^2)^2\|v\|_\nu^2/S .
\]
The two classes in \eqref{eq:W7} cost $C\mathcal D$ and
$C\|v\|_\nu(\mathcal D/S)^{1/2}$, so $h\le C_{c_*}(h+\ell\delta^2)/S$
as $\ell\delta^2=o(1)$. Bounded corrections and $\log\phi$ give \eqref{eq:W1},
immediate for $A<C_0\ell$, extending to $D$ by reciprocity and Gaussian counts.
Now $nh^{18/5}\gtrsim(\log n)^{11/5}$ gives
$A_n\gtrsim h^{-3/5}(\log n)^{6/5}\gtrsim(1+\ell+\ell^2/(hA_n))^{3/2}$
since $\ell\lesssim\log n$.

\subsection{Quadratic cancellation for ordinary weights}

Henceforth use ordinary weights, $d\ge4$, $s=h^{-d/2}$, $\eta=\delta\sqrt\ell$.
For constant projection $\Pi$, $\Pi_0=I-\Pi$, put $S=(I+P)^{-1}$,
$U=(I-P+\Pi)^{-1}-\Pi$, $\Hm=P(I-P^2+\Pi)^{-1}-\Pi$.
These commuting self-adjoint operators act on measures by transposition,
with smooth parts given as $\mu$-densities.
Coarea as in \eqref{eq:G3} on both parts after median subtraction gives gap
$\ge ch^2$. Supports have mass $\le1/2$, total energy does not increase and
squared norms sum to at least the variance. Thus $\|U\|_{2\to2}+\|\Hm\|_{2\to2}
\le Ch^{-2}$, $\|S\|_{2\to2}\le1$ on $L^2(\mu)$. Lemma~\ref{lem:overlap-voronoi}
gives $\|S\|_{\infty\to\infty}\le C$ by $2v=(2I-P)f-(P-P^2)v$ for $v=Sf$,
$\|P-P^2\|_{\infty\to\infty}\le2(1-c')$.

Write $r(B)$ for the largest row or column $L^2(\mu)$ norm,
$a_B(y)=\int|B(y,z)|d\mu(z)$. For $B\in\{S_0,U_0,\Hm\}$, $S_0=S-I$, $U_0=U-I$,
\begin{align}
 \|B\|_\infty&\le Cs^2,\qquad r(B)\le Cs\sqrt\ell,\label{eq:Q2}\\
 \iint k(y,z)|\Hm_x(y)-\Hm_x(z)|^2\,d\mu^2&\le Cs^2,\qquad \Hm_x=\Hm(x,\cdot).\label{eq:Q3}
\end{align}
For $S_0=-PS=-P+PSP$ contraction and \eqref{eq:G3} even give $r(S_0)\le Cs$.
For $U_0,\Hm$ sum $P^j-\Pi$ over positive $j$ with extra $-\Pi$, or odd $j$,
respectively. Through $4h^{-2}$ use the kernel sums from the proof of
\eqref{eq:G4} with the same argument up to this fixed multiple. Then $|k_j-1|\le
Ce^{-cjh^2}$ by \eqref{eq:G3} at two outer times $\asymp h^{-2}$ and the gap
between, with tail $O(h^{-2})=O(s)$. For \eqref{eq:Q3} split off outer $P$'s
to evaluate $2\Hm(I-P)\Hm\preceq2P^2U$ on the diagonal, where
$P^2U=\sum_{j\ge2}(P^j-\Pi)$ costs $Cs^2$. Spatial and bandwidth Lipschitz bounds are polynomial in $1/h$. \eqref{eq:s3-bandwidth}
controls $P$ in kernel and operator norms. Use the inverse difference identity,
gap and outer rows in $S_0=-P+PSP$, $U_0=-\Pi+(P-\Pi)+PUP$, $\Hm=P-\Pi+P\Hm P$.
Polynomial nets in space and $h\ge m^{-1/d}$ thus give error $\le m^{-4}$
even for finite products and integrals.

Put $\xi_\pm=a_X\pm a_Y$, $F=(S\xi_++U\xi_-)/2=a_X+\mu f$,
$G=(S\xi_+-U\xi_-)/2=a_Y+\mu g$. Then $f=-PG$, $g=-PF$.
Bernstein on $S_0,U_0$ using \eqref{eq:Q2} and the nets on each cloud gives
$\|f\|_\infty+\|g\|_\infty\le C\eta$. Derivatives cost $C_j h^{-j}$ as in
\eqref{eq:G6} since $f=-Pa_Y-Pg$, $g=-Pa_X-Pf$. Symmetry gives $fF,gG$
equal masses. Thus $E+D'=S(fF+gG)$, $E-D'=U(fF-gG)$ solve \eqref{eq:Q4}.
We claim \eqref{eq:Q5}.
\begin{align}
 E+\mu PD'&=fF,\qquad D'+\mu PE=gG,\label{eq:Q4}\\
 \|PE\|_\infty+\|PD'\|_\infty&\le C\eta^2.\label{eq:Q5}
\end{align}
By \eqref{eq:G2}, \eqref{eq:s2-G7}, $P(fF)=P(fa_X)+P(f^2)=O(\delta\eta+\eta^2)$,
likewise $P(gG)$. Apply $S$ for the sum. On centered inputs $PU-2\Hm=-PS$,
leaving for $C_x(y,z)=(\Hm_x(y)-\Hm_x(z))k(y,z)$, by skew symmetry,
\begin{equation}\label{eq:Q6}
 \Hm(fF-gG)(x)=-(F\otimes G)(C_x)=\tfrac12(\xi_+\otimes\xi_-)(A_x),
 \qquad A_x=\Pi_0 S C_x U\Pi_0 .
\end{equation}
By \eqref{eq:Q2}--\eqref{eq:Q3}, $k\le Cs^2$ and Jensen,
$\|C_x\|_\HS\le Cs^2$, $r(C_x)\le Cs^3$, $\|a_{C_x}\|_2\le Cs$,
$\|a_{C_x}\|_\infty\le Cs^2$. Rows of $C_xU_0$ have norm $\le Cs\sqrt\ell\,a_{C_x}(y)$,
columns $\le Cs^2\|a_{C_x}\|_2$, entries $\le Cs^4$. Center and apply the
$L^2$ and sup bounds of $S$, the latter on unit $L^2$ tests for rows. For $A=A_x$,
\begin{align}
 \|A\|_\HS&\le Cs^2\sqrt\ell,\qquad r(A)\le Cs^3\sqrt\ell,\qquad
 \|A\|_\infty\le Cs^4,\label{eq:Q7}\\
 \int A(y,y)\,d\mu(y)&=0,\qquad \|\diag A\|_2\le Cs^3\sqrt\ell .\label{eq:Q8}
\end{align}
Indeed cyclic permutation gives $U\Pi_0 S C_x$ under the diagonal integral
by Fubini after expanding identities. $U\Pi_0 S$ is symmetric, $C_x$ skew
with zero diagonal. Also $|\diag(C_xU_0)|\le Cs^2a_{C_x}$, the $S_0$ term costs
$r(S_0)\|C_xU\|_\HS$ in $L^2$, centering at most a constant times the
Hilbert--Schmidt norm. Continuity includes boundary values.

For independent samples $Z_i,W_j$ from two laws, let $A$ be centered in each
variable under its own law. Bound the product $L^2$ norm, maximal row or column
$L^2$ norm and supremum by $D_2,D_1,D_0$, respectively. For even $q\ge2$,
\begin{equation}\label{eq:Q9}
 \Big\|\sum\nolimits_{i\le l,j\le m} A(Z_i,W_j)\Big\|_{L^q}
 \le Cq\big(lmD_2^2+q(l+m)D_1^2+q^2D_0^2\big)^{1/2}.
\end{equation}
Symmetrize twice by independent copies and Jensen. Sign symmetry and triangle
inequality give four times the norm with factors $\sigma_i\sigma'_j$ for independent fair signs.
Conditionally apply $\|\sum\sigma_i c_i\|_q\le C\sqrt q\|c\|_2$ (by cosh)
twice with Minkowski at $q/2$, getting $Cq(\sum A_{ij}^2)^{1/2}$.
Expand the $q/2$ power of the sum of squares, marking vertices at first use.
In reverse integration two, one or zero new vertices cost $D_2^2,D_1^2,D_0^2$
with at most $lm,q(l+m),q^2$ forward choices. A fair random split places each ordered off-diagonal pair across groups
in order with probability $1/4$. Conditional independence and Jensen give
\eqref{eq:Q9} for the off-diagonal sum from one sample with $l=m$ and factor four.
Only the moment inequality will be used for distinct proposal laws.

Insert \eqref{eq:Q7} into \eqref{eq:Q9}, divide by $lm$, take even $q\asymp B\log m_*$,
$m_*=\max(l,m)$. Markov at $e$ times the bound costs $e^{-q}$. Dividing by
$\delta^2\sqrt\ell$ gives $\le C_B v^{-1/2}(1+\log v/\log n)^2\le C'_B$
for $v=m_*/n$ by $nh^d\ge\log n$, even if $l=m>n$. Equation~\eqref{eq:Q8} centers the ordinary diagonal.
Importance weights generally change its integral. Bernstein after division by $l^2$
gives $C_B(l^{-3/2}s^3\sqrt{\ell\log l}+l^{-2}s^4\log l)\le C'_B\delta^2\sqrt\ell$
with failure $\le l^{-B}$. Sum over nets and $\le2m_*$ pairs per maximum,
using only participating sizes. Large $B$ gives summability and arbitrary polynomial
tails, hence \eqref{eq:Q6} is uniformly $O(\delta^2\sqrt\ell)$, proving \eqref{eq:Q5}.

Set $f_2=f^2-PD'$, $g_2=g^2-PE$. By \eqref{eq:Q4}, $E=fa_X+\mu f_2$,
$D'=ga_Y+\mu g_2$. Apply \eqref{eq:Q5}, then \eqref{eq:G2}, \eqref{eq:s2-G7}
to these representations in $PE,PD'$ to get
$h^j(\|\nabla^j f_2\|_\infty+\|\nabla^j g_2\|_\infty)\le C_j\eta^2$.

\subsection{Cubic cancellation for ordinary weights}

For $d\ge4$ we obtain
\begin{equation}\label{eq:C1}
 p_d=d/2+d/[4(d+1)],\qquad q_d=1+\1_{\{d=4\}}\,7d/[4(d+1)] .
\end{equation}
Put $T=S\Pi_0$, $R=PU$, $R_x=R(x,\cdot)$, $C_x(y,z)=(R_x(y)-R_x(z))k(y,z)$.
Estimates \eqref{eq:Q2}--\eqref{eq:Q3}, \eqref{eq:Q7}--\eqref{eq:Q8} hold with $R$
for $\Hm$ by summing all positive centered powers and $R(I-P)R=P^2U$.
For bounded, possibly Hilbert-valued $B$, and $A=T^i$, $A'=U^j$ in either
order ($i,j=1,2$), we prove uniformly in $x$, also with $S$ for $T$,
\begin{equation}\label{eq:C2}
 \|U C_x T B\|_2\le Cs\ell^2\|B\|_\infty,\qquad
 \|U\diag(A C_x A')\|_2\le Cs^3\ell^3 .
\end{equation}
\emph{Local energy.}
In $S=\tfrac12(2I-P)\sum_{l\ge0}[-(P-P^2)/2]^l$ the absolute kernel
$|P-P^2|/2$ has row and column masses $\le1-c$ by overlap, still $\le1-c/2$
with weight $e^{a|y-z|/h}$ for small $a>0$ by Gaussian bounds.
Thus $S,S^2$ have bounded absolute exponential moments by triangle inequality,
and equal $I$ plus continuous densities bounded by $Cs^2$ by taking one factor
in sup and summing geometric masses. By \eqref{eq:Q2} and Cauchy--Schwarz
$U,U^2$ kill constants and equal $I$ plus densities bounded by $Cs^2\ell$.

For $J=P,|S|,|S^2|$ or their sum let $E_J(f;B)=\int_B\int|f(y)-f(z)|^2J(y,dz)d\mu(y)$,
$E_J(f)=E_J(f;D)$. For $B_r=B(x,r)$, $r\ge h$,
\begin{equation}\label{eq:C3}
 E_J(f)\le CE_P(f),\qquad E_J(f;B_r)\le CE_P(f;B_{2r})+Ce^{-cr/h}\|f\|_2^2 .
\end{equation}
Telescoping length $l$ costs $l$ times the sum of link energies. Other links
give $O((1-c)^{l-O(1)})$ by row and column integration with polynomially many
products. Expand the selected link by $(P+P^2)/2$ into at most two $P$ steps.
Paths from $B_r$ of total length $\le r$ after expansion stay in $B_{2r}$.
Otherwise insert $e^{-ar/h}$ times all exponential weights and bound the
selected square by twice the endpoint squares. Masses still sum geometrically.
Using the initial ball mass permits $r^d\|f\|_\infty^2$ for $\|f\|_2^2$.
This includes atoms and Hilbert-valued tests.

Take $f=P^j\Pi_0 v$, $\|v\|_2\le1$, $j\ge0$, $g=k_l(x,\cdot)-1$, $l\ge1$. Then
\begin{gather}
\begin{aligned}
 E_P(f)^{1/2}&\le C(j+1)^{-1/2}e^{-cjh^2},&
 E_P(g)^{1/2}&\le Cs l^{-1/2-d/4}e^{-clh^2},\\
 \|f\|_\infty&\le Cs j^{-d/4}e^{-cjh^2},&
 \|(I-P)f\|_\infty&\le Cs j^{-1-d/4}e^{-cjh^2}\quad(j\ge1),
\end{aligned}\label{eq:C4}\\
 E_P(f;B_{2r})\le Cr^d((h/r)^2\|f\|_\infty^2+\|f\|_\infty\|(I-P)f\|_\infty),
 \qquad r\ge h .\label{eq:C5}
\end{gather}
For \eqref{eq:C4} split time equally between \eqref{eq:G3} and
$\sup_{0\le u\le1-ch^2}(1-u)^a u^j\le C(j+1)^{-a}e^{-c'jh^2}$,
$a=0,1/2,1$. Above $h^{-2}$ reduce the rate to absorb powers. At time one
use $P,P^2$ separately. For \eqref{eq:C5} pair $(I-P)f$ with $\chi^2 f$, $\1_{B_{2r}}\le\chi\le\1_{B_{3r}}$,
$\Lip\chi\le C/r$. Symmetrize using
$(f_y-f_z)\cdot(\chi_y^2 f_y-\chi_z^2 f_z)
\ge\tfrac14(\chi_y^2+\chi_z^2)|f_y-f_z|^2-C(\chi_y-\chi_z)^2(|f_y|^2+|f_z|^2)$
and the Gaussian second moment with one endpoint in $B_{3r}$.

\emph{Spatial tails.}
For $\theta=h\Lip\varphi\le1$, $\varphi$ real, Davies conjugation gives
$\|e^\varphi P e^{-\varphi}\|_{2\to2}\le1+C\theta^2$.
Schur's test on $k$ times $\cosh(\varphi_y-\varphi_z)-1$ or $\sinh(\varphi_y-\varphi_z)$
bounds the symmetric perturbation by $C\theta^2$ and skew part $B$ by $C\theta$.
The cross term in $\|Pv+Bv\|^2$ pairs $Bv$ with $Pv-v$. Use Young and
$\|(I-P)v\|^2\le\|v\|^2-\|Pv\|^2$.

For $1\le l\le h^{-2}$, $r\ge h\sqrt l$ let $H_l(r)=\|k_l(x,\cdot)\|_{L^2(B_r^c)}$.
For $l\ge2$ split $k_m$ at $br$, $m=\lfloor l/2\rfloor$, $b=4/5$.
Inside use $\varphi(y)=|y-x|/(h\sqrt l)$ for $l-m$ steps and
$\|k_m(x,\cdot)\|_2\le Cs m^{-d/4}$, outside contraction. Thus
$H_l(r)\le Cs m^{-d/4}e^{-(1-b)r/(h\sqrt l)}+H_m(br)$.
Iterate to the one-step Gaussian. Relative to $s l^{-d/4}$ depth $j$ contributes
$C2^{jd/4}e^{-c(b\sqrt2)^j r/(h\sqrt l)}$. Since $b\sqrt2>1$,
$H_l(r)\le Cs l^{-d/4}e^{-cr/(h\sqrt l)}$ and
\begin{equation}\label{eq:C6}
 E_P(g;B_r^c)^{1/2}\le Cs l^{-1/2-d/4}e^{-cr/(h\sqrt l)}
 \qquad(1\le l\le h^{-2},\ r\ge h\sqrt l).
\end{equation}
Use \eqref{eq:C4} to $4h\sqrt l$, then the cutoff proof of \eqref{eq:C5} on
$k_l$ with $\chi$ zero in $B_{r/2}$ and one outside $B_r$.
The forcing costs $H_l(r/2)\|(I-P)k_l(x,\cdot)\|_2\le H_l(r/2)Cs l^{-1-d/4}$
by half-time splitting. Endpoint squares outside $B_{r/4}$ cost
$C(h/r)^2H_l(r/4)^2$ in the error. Inside, jumps $\ge r/4$ give Gaussian
decay absorbing $1/l$.

\emph{Summing increments.}
Pair $UC_xTB$ with $v$. Up to sign sum
$\iint k(y,z)(g(y)-g(z))\langle TB(y),f(z)\rangle\,d\mu^2$ over $l,j$.
Split $f(z)=f(y)+[f(z)-f(y)]$. For $f(y)$ telescope in $l$ by
$(I-P)R_x=k(x,\cdot)-1$. The $j$ sum costs $Cs\sqrt\ell\|B\|_\infty$
by Cauchy--Schwarz at zero and \eqref{eq:Q2} on the smoothing part of $Uv$.
Use Cauchy--Schwarz on absolute increments with energies $E_P(g),E_J(f)$,
also for an independent second link from $y$ with bounded mass $|S|$ or $|S^2|$.
For $j\le l$, \eqref{eq:C3}--\eqref{eq:C4} sum to $Cs\sum_l l^{-d/4}e^{-clh^2}
\le Cs\ell$. For $j>l>h^{-2}$ they cost $Cs$ since
$\sum_{j>l}j^{-1/2}e^{-cjh^2}\le C\sqrt l$. For $j>l$, $l\le h^{-2}$ take
$r=t h\sqrt l$, $t=1,2,4,\ldots$. By \eqref{eq:C3}--\eqref{eq:C5} using the
sup error, $E_J(f;B_r)^{1/2}\le Ct^{d/2}l^{d/4-1/2}j^{-d/4}e^{-cjh^2}$.
Combine with \eqref{eq:C4} on the first ball and \eqref{eq:C6} at $r/2$ on shells.
Summing $t^{d/2}e^{-ct}$ then $l^{-1}$ costs
$Cs\sum_{j\ge1}(1+\log(2+j))j^{-d/4}e^{-cjh^2}\le Cs\ell^2$.
Duality and bounded absolute masses of $T,S$ give the first bound in \eqref{eq:C2}.

For $A=S^i$, $A'=U^j$, pairing the diagonal with $f=Uv$ gives
$\iiint f(w)A(w,dy)C_x(y,z)A'(z,dw)d\mu(z)$, with identities evaluated directly.
Split $f(w)=f(y)+[f(w)-f(y)]$. For $f(y)$ integrate $w$ to get symmetric $A'A$,
identity plus density bounded by $Cs^2\ell$. The identity vanishes and skew symmetry
replaces $f(y)$ by $(f(y)-f(z))/2$. For the increment the density of $A'$ costs
$Cs^2\ell$ times the two-link estimate with $|A|$. Its atom $w=z$ costs the
single-link estimate times $Cs^2$ from the density of $A$, double atom zero.
Transpose for reversed order. Finally $T^i=S^i-2^{-i}\Pi$ and
$\diag(\Pi C_x A')=-A'(C_x\1)$, $C_x\1=k(x,\cdot)-1$.
Since $U(C_x\1)=R_x$, applying $U$ costs $\le Ch^{-2j}s\sqrt\ell\le Cs^3\ell$
by \eqref{eq:Q2} and the gap, using $4+d/2\le3d/2$ precisely for $d\ge4$.

\emph{Cubic forcing.}
Set $S_1=F+G=T\xi_+$, $U_1=F-G=U\xi_-$. By \eqref{eq:Q4},
\[
 S_2=E+D'=\tfrac12 S(U_1PU_1-S_1PS_1),\qquad
 U_2=E-D'=\tfrac12 U(S_1PU_1-U_1PS_1).
\]
Substitute $PG=-f$, $PD'=f^2-f_2$ and their transposes. Symmetry gives equal
cubic masses. For the last estimate take expectations at fixed $N,M,h$ before any random choice.
\begin{gather}
 A_3=-E PG-F PD'=f_2a_X+\mu(2ff_2-f^3),\quad
 B_3=-D' PF-G PE=g_2a_Y+\mu(2gg_2-g^3),\label{eq:C7}\\
 [PU(A_3-B_3)](x)=\tfrac12(\langle S_1,C_xU_2\rangle+\langle S_2,C_xU_1\rangle),\label{eq:C8}\\
 \|PU[(A_3-B_3)-\E(A_3-B_3)]\|_\infty\le C\delta^3\ell^3 .\label{eq:C9}
\end{gather}
Up to constants the second pairing uses $D_x=S C_x U$ and the density in $u_1$
\begin{equation}\label{eq:C10}
 K(u_1,u_2,u_3)=\int A(y,du_1)V(y,u_2)D_x(y,u_3)\,d\mu(y),\qquad A\in\{T,U\},\quad V=PA .
\end{equation}
For the first use $D_x^\top$ with $D_x=T C_x U$. From the kernel for $(A,V)=(T,PU)$
subtract that for $(U,PT)$ with $u_1,u_2$ exchanged, grouping both inputs of $U_2$.
All kernels are centered in each input since $T,U$ kill constants. By
\eqref{eq:Q7}--\eqref{eq:Q8} and their proofs before left centering,
\begin{equation}\label{eq:C11}
 \|D_x\|_\infty\le Cs^4,\quad r(D_x)+\|\diag D_x\|_2\le Cs^3\sqrt\ell,\quad
 \|D_x\|_\HS+\|a_{D_x^\top}\|_\infty\le Cs^2\sqrt\ell .
\end{equation}
For column mass use $Cs^2$ for $C_x$, skew symmetry, $\|a_{C_x}\|_2\le Cs$
and \eqref{eq:Q2} for $C_xU_0$, then bounded masses of $S,T$.

Let $D_j(K)$ be the maximal $L^2$ norm fixing $j$ inputs of either grouped kernel.
Identify any pair to get $K^{(2)}$, then integrate the repeated variable for $\psi$. Then
\begin{align}
 D_j(K)&\le Cs^{3+j}\ell^3\quad(0\le j\le3),\qquad
 \|K(u_1,u_1,u_1)\|_{L^2(d\mu(u_1))}\le Cs^5\ell^3,\label{eq:C12}\\
 \|K^{(2)}\|_\HS&\le Cs^4\ell^3,\qquad r(K^{(2)})\le Cs^5\ell^3,\label{eq:C13}\\
 \|\psi\|_2&\le Cs^3\ell^3,\qquad \|\psi\|_\infty\le Cs^4\ell^3.\label{eq:C14}
\end{align}
Write $A=I+A_0$. Both $A_0,V$ have sup $Cs^2$ and row and column norms
$Cs\sqrt\ell$. For $V(u_1,u_2)D_x(u_1,u_3)$ use \eqref{eq:C11} directly, also transposed.
For $A_0$ pair the first two columns by Cauchy--Schwarz times $\|D_x\|_\infty$
for $D_3\le Cs^6\ell$. Take the free row norm and pair the other columns for
$D_2\le Cs^5\ell^{3/2}$. For $D_1$ with $u_1$ or $u_2$ fixed use Minkowski in $y$,
the other first factor's row norm and Cauchy--Schwarz between the fixed column
and row norm of $D_x$, giving $Cs^4\ell^{3/2}$. For the second pairing with $u_3$
fixed use both row bounds and the column mass in \eqref{eq:C11}. For $D_0$
apply \eqref{eq:C2} to $D_x^\top=-U C_x S$ on $A_0(y,\cdot)\otimes V(y,\cdot)$
of uniform Hilbert norm $\le Cs^2\ell$.

For $D_0$ and $D_1$ fixing $u_3$ in the first pairing split $U=\Pi_0+R$ in $U_2$.
Symmetry gives the input mass zero, so $\Pi_0$ acts as identity. Repeat with
$\pm C_xT$ in \eqref{eq:C10}, using \eqref{eq:C11} by the bounds on $C_x,T$
and $\|TC_xB\|_2\le Cs\|B\|_\infty$ by $\|a_{C_x}\|_2\le Cs$.
For $R$ the grouped kernel in $u_1,u_2$ has Hilbert--Schmidt norm $\le Cs^2\sqrt\ell$
uniformly in $y$ by \eqref{eq:Q6}--\eqref{eq:Q7}. Apply $TC_x$ using the
preceding Hilbert-valued estimate and row mass $\le Cs^2$, respectively.

In \eqref{eq:C13} fixing the repeated input uses $D_2$. With the singleton fixed,
the identity term uses $\|V\|_\infty$ times a row, column or diagonal norm of $D_x$.
Its Hilbert--Schmidt bound uses $\|V\|_\infty\|D_x\|_\HS$ or $r(V)\|\diag D_x\|_2$.
For $u_1=u_2$ apply Schur with absolute row and column masses $\le Cs^2\ell$
of $A_0(y,u_1)V(y,u_1)$ to a column of $D_x$ or to $D_x$ in Hilbert--Schmidt norm.
For $u_1=u_3$ or $u_2=u_3$ take $Cs^2$ for the fixed factor or row norm $Cs\sqrt\ell$
if free. Pair the remaining column of norm $Cs\sqrt\ell$ with that of $D_x$
in $y$, then use $\|D_x\|_\HS$, giving $Cs^5\ell^{3/2}$ or $Cs^4\ell^{3/2}$
also for $D_x^\top$. The triple diagonal uses $\|V\|_\infty\|\diag D_x\|_2$
and $\|A_0\|_\infty r(V)\|D_x\|_\HS$.

For \eqref{eq:C14} with $u_1=u_2$ the first pairing vanishes by commutation,
$\diag(TPU-UPT)=0$ including identity terms. The second gives $D_x^\top w$,
$w(y)=\int A(y,du_1)V(y,u_1)$ bounded by $Cs^2\ell$. Use \eqref{eq:C2} and the
column mass in \eqref{eq:C11}. For $u_2=u_3$ obtain $Aw$ with $w=\diag(D_x V)$,
for $u_1=u_3$ obtain $Vw$ with $w=\diag(D_x A)$, allowing transposition.
By \eqref{eq:C11}, $\|w\|_2\le Cs^3\ell$, $\|w\|_\infty\le Cs^4\ell$.
Thus \eqref{eq:Q2} gives the sup estimate and $T,PT$ are bounded on $L^2$.
For outer $U,PU$ use $PT=\Pi_0-T$, $PU=U-\Pi_0$, $2TU=T+U$ and \eqref{eq:C2}.
Skew symmetry gives $\diag(U^i C_xU^i)=0$. For $S C_x U$, $(A,V)=(U,PU)$,
appending $U$ or $PU$ gives right factor $U^2$ or $U^2-U$. For $-U C_x T$
with $(U,PT)$ or $(T,PU)$ append $PT$ or $T$ to get $T-T^2$ or $T^2$.

\emph{Concentration.}
For even $q\ge2$, $\varpi_m=\sqrt{1+qs^2/m}$, the normalized centered sums in
\eqref{eq:C9} have $L^q$ bounds
\[
\begin{array}{ll}
 \text{three distinct indices}&q^{3/2}s^3\ell^3\prod_{i=1}^3 m_i^{-1/2}\varpi_{m_i},\\
 \text{pair and singleton, centered in both}&m^{-1}qs^4\ell^3(ml)^{-1/2}\varpi_m\varpi_l,\\
 \text{pair and singleton, projection}&m^{-1}\ell^3(s^3\sqrt{q/l}+s^4q/l),\\
 \text{all equal}&m^{-2}\ell^3(s^5\sqrt{q/m}+s^6q/m).
\end{array}
\]
Symmetrize and apply the sign bound of \eqref{eq:Q9} thrice for independent
groups of sizes $m_i$. In the moment of the sum of squares, previously seen
coordinates $J$ allow $\le q^{|J|}\prod_{i\notin J}m_i$ choices and cost
$D_{|J|}(K)^2$ on reverse integration by \eqref{eq:C12}. Randomly partition
distinct indices within one cloud as in \eqref{eq:Q9}. Jensen costs a constant
and unnormalized bounds increase with group sizes, so use full sizes.
For a pair from size $m$ and singleton from size $l$, apply \eqref{eq:Q9},
\eqref{eq:C13} and $\|K^{(2)}\|_\infty\le D_3(K)$ to $K^{(2)}-\psi$, centered
in both inputs by centering in the singleton. For $\psi$ and the centered
triple diagonal integrate Bernstein's two-exponential tail with \eqref{eq:C14},
\eqref{eq:C12}. Same-cloud exclusions multiply the projection by $1-1/m$.

With $q\asymp B\log m_*$ for the largest participating size, divide by
$\delta^3\ell^3$ and use $s^2/n\le1/\log n$. As in \eqref{eq:Q9},
$v^{-1/2}$ absorbs fixed powers of $1+\log v/\log n$, $v=m_*/n$.
Expanding identities gives polynomial moduli also on diagonals in \eqref{eq:C10}.
The same nets and Markov summation prove \eqref{eq:C9} with arbitrary polynomial
tails and eventually almost surely. For sizes up to $n^{10}$, $nh^d\ge L^2$,
$q\asymp BL^2$ gives failure $Cn^C e^{-c'L^2}$ using $L/\sqrt{nh^d}$ for $\delta$.

\emph{Deterministic means.}
For $M_A=\E A_3=\mu m_A$, $M_B=\E B_3=\mu m_B$ and $Z$ of \eqref{eq:s2-bump},
\begin{equation}\label{eq:C15}
 h^j(\|\nabla^j m_A\|_\infty+\|\nabla^j m_B\|_\infty)\le C_j\delta^4\ell^2,\qquad
 |(M_A-M_B)(Z)|\le C\delta^4\ell^2 V(z).
\end{equation}
Independence and centering leave only one triply repeated observation.
Each size $m$ contributes $m^{-2}$ times the average over $p\sim\mu$ with
its discrepancy $\delta_p-\mu$, the other zero. The measures $F,G$ have bounded
atoms at $p$. Their densities and $f,g$ have uniform sup and $L^2(d\mu(p))$
bounds $(Cs^2,Cs\sqrt\ell)$ by \eqref{eq:Q2}. For $f_2(x;p,p),g_2(x;p,p)$
these are $(Cs^4\ell,Cs^3\ell)$. Use one sup factor for $f^2,g^2$, and
\eqref{eq:C11} in sup and on the diagonal for $PU_2$. For $PS_2$ apply
integration and Schur to $(PS)(x,p)V(p,p)+\int(PS)(x,y)A_0(y,p)V(y,p)d\mu(y)$
using $(Cs^2,Cs)$ for $PS$ and absolute row and column masses $\le Cs^2\ell$
for $A_0V$ by Cauchy--Schwarz.

Order-$j$ spatial derivatives cost $C_jh^{-j}$, including $p$ derivatives in sup.
By \eqref{eq:G2} scaled derivatives of $P$ have row and column $L^1,L^2$ norms
$\le C_j,C_js$. In the factorizations after \eqref{eq:Q3} and $R=P-\Pi+PR$
keep outer $P$ on each differentiated side. For $v=\nabla_x^j k(x,\cdot)$,
$j\ge1$, $\nabla_x^j R_x=Uv$ has energy $\langle v,Uv\rangle\le\|v\|_2^2+Cs^2\|v\|_1^2$,
giving \eqref{eq:Q3} and the diagonal $L^2$ estimate of \eqref{eq:C11} with this cost.
For sup bounds expand $TC_xU=(I+T_0)C_x(I+U_0)$ on the diagonal using
differentiated \eqref{eq:Q2} and scaled derivatives of $C_x$ of sup $Cs^4$,
absolute row and column masses $Cs^2$. With two smoothing factors use bounded
absolute mass of scaled derivatives of $T_0$ by $S_0=-PS$. This justifies differentiation under the average.

Averaging $f_2a_X$ in \eqref{eq:C7} gives density
$f_2(x;x,x)-\int f_2(x;p,p)d\mu(p)$ for source input, zero otherwise.
The other products are $O(s^4\ell^2)$ by sup bounds and Cauchy--Schwarz in $p$,
also for scaled derivatives. Transpose and use $m^{-2}s^4\le\delta^4$.
For the second bound, $(A_3-B_3)(Z)=-(E\otimes G+F\otimes D')(B_0)$
with $B_0=(Z(x)-Z(y))k(x,y)$. By \eqref{eq:Q4}, $E,D'$ have atoms $\le Cs^2$
and density bounds $(Cs^4\ell,Cs^3\ell)$. Double atoms vanish since $Z(p)-Z(p)=0$.
One atom evaluates the other density at $p$ and two densities pair by Cauchy--Schwarz.
The resulting averaged densities are $O(s^4\ell^2)$. Use \eqref{eq:s2-gauss-diff} and $m^{-2}$.

\emph{Third correction.}
Equal masses allow $F_3+\mu PG_3=A_3-M_A$, $G_3+\mu PF_3=B_3-M_B$ as in
\eqref{eq:Q4}. By $PS=SP$, \eqref{eq:C7}, \eqref{eq:s2-G7}, the $f_2,g_2$ bounds
and \eqref{eq:C15}, $\|P(F_3+G_3)\|_\infty\le C\delta^3\ell^2$.
By \eqref{eq:C9}, $\|P(F_3-G_3)\|_\infty\le C\delta^3\ell^3$. Thus
\[
 F_3=f_2a_X+\mu f_3,\quad f_3=2ff_2-f^3-m_A-PG_3,\qquad
 G_3=g_2a_Y+\mu g_3,\quad g_3=2gg_2-g^3-m_B-PF_3 .
\]
Take sup norms then use \eqref{eq:G2}, \eqref{eq:s2-G7} on these representations
to get $h^j(\|\nabla^j f_3\|_\infty+\|\nabla^j g_3\|_\infty)\le C_j\delta^3\ell^3$.
Multiply $W^0$ by $1+f+f_2+f_3$ and $1+g+g_2+g_3$ to form $W$ with $\Pi^*=We^{\Delta p}$,
the factors being
positive and $\asymp1$ when $\delta$ decays by a power of $h$ as in \eqref{eq:C1}.
Omitting $P(g_3a_Y)=O(\delta^4\ell^3)$ by \eqref{eq:s2-G7}, the relative row sum is
\[
 (1+f+f_2+f_3)(1-f+f^2-f_2+PG_3)=1-m_A+O(\delta^4\ell^{7/2}).
\]
Transpose and apply \eqref{eq:s2-bump} to $z-Z$. For $Z$ expand the adjusted
laws as $\mu+F+E+F_3+f_3a_X$, $\mu+G+D'+G_3+g_3a_Y$. At degree two
$FPG=-fF$, $GPF=-gG$ cancel by \eqref{eq:Q4}. Through degree three only
$(M_A-M_B)(Z)$ remains by \eqref{eq:C7}, controlled by \eqref{eq:C15}.
As in \eqref{eq:G8} each discrepancy costs $\delta$ and factors of degrees
one to three cost $\delta\sqrt\ell,\delta^2\ell,\delta^3\ell^3$ including
scaled derivatives. Thus degree four absorbs higher terms and \eqref{eq:s2-osc} gives
\begin{equation}\label{eq:s3-cubic-res}
 |\mathcal R(z)|\le C\delta^4\ell^{7/2}V(z),\qquad
 \osc p+L_h\le C(1+\delta^4\ell^{7/2}/h).
\end{equation}
By \eqref{eq:C1} and $\log(1/h)\lesssim\log n$, $A_n\gtrsim(\ell^{7/2}/h)^{2d/(4+4d)}$
ensures the radius condition with $q_4=12/5$, $q_d=1$ for $d\ge5$.
This proves Theorem~\ref{thm:prelim-positive}.

On the simultaneous events above, \eqref{eq:G8}, \eqref{eq:W5}--\eqref{eq:W6}, \eqref{eq:W1} and \eqref{eq:s3-barrier}
hold pathwise whenever $nh^d\ge n^c$ for fixed $c>0$, each in its stated setting with the indicated truncation.
Under this condition $\delta$ decays by a power of $n$ and $\ell=O(L)$. The logarithmic thresholds of Theorem~\ref{thm:prelim-positive}
enter only in checking the sampling radius. In \eqref{eq:s2-barrier-res} we may take
\begin{equation}\label{eq:s3-barrier}
\begin{array}{l|cc}
 & b/C\ \text{for }nh^d\ge n^c & b/C\ \text{near the critical power}\\ \hline
 d\ge4,\ \text{ordinary} & \delta^4\ell^{7/2} & \delta^4\ell^{7/2}\\
 d\ge4,\ \text{importance} & \delta^2\ell+\delta h^{(d-2)/2} & \delta^2\ell^{3/2}\\
 d=3 & h+\ell\delta^2 & \delta^2\ell^2
\end{array}.
\end{equation}
Indeed \eqref{eq:C2}--\eqref{eq:C15} give \eqref{eq:s3-cubic-res}. For $d\ge4$ and even $T\asymp h^{-2}$,
\eqref{eq:G8} gives $D_*\lesssim\delta^2\ell+\delta h^{(d-2)/2}$ in \eqref{eq:G14}. Use constant vertex bounds via \eqref{eq:s2-cut} in these
cases and \eqref{eq:W5}--\eqref{eq:W6} with $\eta_0\le1/100$ in $d=3$. Near $h=n^{-\theta}$, $\theta=1/(2p_d)$,
the extra terms $\delta h^{(d-2)/2}$ in $d\ge4$ and $h$ in $d=3$ are $o(\delta^2)$ since $(2d-2)\theta>1$.
This persists in a small fixed neighborhood of each exponent, including $7/24$ in $d=3$.

\subsection{Exchange symmetry for equal samples in dimensions four and higher}\label{subsec:equal-size-d4}

\begin{proof}[Proof of Theorem~\ref{thm:equal-size-d4}]
We first bound the signed price uniformly in the bandwidth. Exchange
centers this price, so it suffices to control its fluctuations. We estimate
the effect of replacing one observation using powers of the empirical
Markov operator.

\emph{Scales and counts.}
Fix $0<h_0<\min(1/4,t_0/4,\tau_0)$ using the radii in the proof of
Proposition~\ref{prop:preliminaries}\textup{(ii,iii)}. For $b_0,b_1\ge1$ put
\[
 \Lambda=b_0\log n,\quad r=h/\sqrt\Lambda,\quad R=h\sqrt\Lambda,\quad
 I_n=\{0<h\le h_0:nr^d\ge b_1(\log n)^2\}.
\]
For $h\le h_0$ the condition is $nh^d\ge b_0^{d/2}b_1(\log n)^{d/2+2}$.
Thus for large $n$,
\[
 I_n=[h_{\min},h_0],\qquad
 h_{\min}=b_0^{1/2}b_1^{1/d}n^{-1/d}(\log n)^{1/2+2/d},\qquad
 h\ge r\ge r_{\min}:=h_{\min}/\sqrt\Lambda\ge n^{-1/d}.
\]
Throughout the proof all implied constants depend only on
$d,\Omega,h_0,\rho_{\min},\rho_{\max}$. Only the threshold for $n$ may
depend on $b_0,b_1$. We work uniformly on $I_n$.

On an event $\mathcal B_n$ both empirical laws give mass $\asymp s^d$
to every $B(x,s)$ with $x\in D$ and $r_{\min}\le s\le h_0$, where
\begin{equation}\label{eq:ex-counts}
 \Prob(\mathcal B_n^c)\le Cn^C\exp(-cb_1(\log n)^2).
\end{equation}
Indeed, for $s=2^j r_{\min}\le h_0$, $j\ge0$, take nets of mesh $s/4$
in $D$ with $O(s^{-d})$ points. By Proposition~\ref{prop:preliminaries}\textup{(ii)}
and the density bounds, the masses under $\mu$ at radii $s/2,4s$ are
$\asymp s^d$. Bernstein bounds the probability of relative error above
$1/2$ by $Ce^{-cns^d}$ per test. Take $\mathcal B_n$ to be the event
that all tests pass. Ball inclusions cover intermediate radii and
$nr_{\min}^d=b_1(\log n)^2$ gives \eqref{eq:ex-counts}. One replacement changes each mass
by at most $1/n$, so the bounds persist with fixed relaxed constants.

\emph{Local comparison.}
Fix $z_0\in D$. Use the extensions in Proposition~\ref{prop:preliminaries}\textup{(i)} with
\[
 f_X=\log\phi_{1,h},\qquad f_Y=-\log\phi_{2,h},\qquad
 \psi=(f_X+f_Y)/2,\qquad \psi(z_0)=0 .
\]
Define
\[
 a_x(y)=k_h(x,y)=G_h(x-y)e^{f_X(x)-f_Y(y)},\quad
 Kg(x)=\langle a_x,g\rangle_\beta,\quad
 K^*v(y)=\int a_x(y)v(x)\,d\alpha(x).
\]
Both operators preserve constants on $D$. In this subsection $P=K^*K$
on $L^2(\beta)$ has matrix $Q^\top Q$ in orthonormal coordinates, so
$0\preceq P\preceq I$.

Assume the relaxed counts and $\|\psi\|_{L^\infty(D)}\le5\Lambda$.
Write $M_h=\|f_X\|_{L^\infty(D)}+\|f_Y\|_{L^\infty(D)}$.
Since $h^{-d}\le n$, the bound
$a_x(y)\le Ch^{-d}\exp(M_h-|x-y|^2/h^2)$ gives $a_x(y)\le n^{-100}$
beyond distance $Ch\sqrt{M_h+\log n}$ for a sufficiently large fixed $C$.
The mean distance in each row and column is therefore $O(h\sqrt{M_h+\log n})$.
The reciprocal equations give $\nabla f_X(x)=2(x-m_h(x))/h^2$ and
the transposed formula with opposite sign for $f_Y$. Thus both gradients
on $D$ are bounded by $Ch^{-1}\sqrt{M_h+\log n}$. Chart paths of length $O(r)$ control
the variation of $f_Y$ on $B(x,r)\cap D$. Restricting the unit row
integral to this ball and using its lower mass gives
\[
 f_X(x)-f_Y(x)\le C+d\log(h/r)+C\sqrt{(M_h+\log n)/\Lambda}.
\]
Here $d\log(h/r)=\tfrac d2(\log b_0+\log\log n)\le d\Lambda$ for
$b_0\ge1$ and $n\ge3$. Together with the bound on $\psi$, this controls
$\sup_D f_X$ and $-\inf_D f_Y$. Covering shells of width $h$ by balls
of radius $h$ gives $\sup_D(G_h*\alpha+G_h*\beta)\le C$ by the upper counts.
The reciprocal equations give $-\inf_D f_X\le-\inf_D f_Y+C$ and
$\sup_D f_Y\le\sup_D f_X+C$. Hence $M_h\lesssim\Lambda+\sqrt{M_h/\Lambda}$,
which yields
\begin{equation}\label{eq:ex-local}
 M_h\lesssim\Lambda,\qquad |m_h(x)-x|\lesssim R,\qquad
 |\nabla f_X(x)|+|\nabla f_Y(x)|\lesssim 1/r\quad(x\in D).
\end{equation}

For $|z-x|\le r$ in $D$ we have $a_z(y)\le Ca_x(y)+n^{-100}$ on $D$.
Indeed for $|z-y|\le CR$ the log ratio is bounded by \eqref{eq:ex-local}
and $rR=h^2$. Farther out the tail estimate applies. Averaging in $x$ gives
\[
 a_z(y)\le Cr^{-d}\int_{B(z,r)}a_x(y)\,d\alpha(x)+n^{-100}.
\]
The unit column integral gives $\sup_{z,y\in D}a_z(y)\lesssim r^{-d}$
and, by Fubini, $\sup_{y\in D}\int_\Omega a_z(y)\,dz\lesssim1$.
Jensen's inequality now bounds $K$ from $L^p(\beta)$ into $L^p(\Omega)$
and $L^p(\mu)$ for $p=1,2$. All these estimates hold on transposition.

\emph{Energy inequalities.}
Write $F=Kg$, $V(x)=\Var_{K_x}g=h^2\mathcal V_g(x)$ and
\[
 \mathcal D(g)=\alpha V=\langle g,(I-P)g\rangle_\beta
 =\|g\|_\beta^2-\|F\|_\alpha^2,\qquad
 E_g=\mathcal D(g)+n^{-99}\|g\|_\beta^2.
\]
For a source atom $x$ and $|z-x|\le r$ in $D$, test the row at $z$
against $|g-F(x)|^2$. The comparison above and $|F(x)|^2\le n\|g\|_\beta^2$
give
\[
 V(z)+|F(z)-F(x)|^2\lesssim V(x)+n^{-99}\|g\|_\beta^2.
\]
Integrate against $r^{-d}\1_{\{|z-x|<r\}}\,dz\,d\alpha(x)$ on $\Omega\times D$.
The counts bound the density in $z$ above and below, and the cone bound
gives a lower bound on the density relative to $\alpha$ in $x$.
Splitting $F(x)-c$ at $F(z)$ gives, for any constant $c$,
\begin{equation}\label{eq:ex-transfer}
 \int_\Omega V\,dz\lesssim E_g,\qquad
 \|F-c\|_\alpha^2\lesssim\|F-c\|_{L^2(\Omega)}^2+E_g .
\end{equation}
We prove, for $0<\tau\le\tau_0$,
\begin{equation}\label{eq:ex-energy}
 \begin{aligned}
 \Var_\beta g&\lesssim h^{-2}\mathcal D(g),\\
 \|g\|_\beta^2&\lesssim
 (1+\tau(\tau+R)/h^2)\mathcal D(g)+\tau^{-d}\|g\|_{L^1(\beta)}^2 .
 \end{aligned}
\end{equation}

Use the finite cover by $U$ with inward cones $\mathcal C_U$ of common
radius $\tau_0$ from the proof of Proposition~\ref{prop:preliminaries}\textup{(iii)}.
For the first inequality refine each $U$ into finitely many open patches
$W$ of diameter less than $\eta$ where $B(v,2\eta)\subset\mathcal C_U$.
For $x_W\in W$, every $x\in W$ joins every $z\in B_W=B(x_W+v,\eta)$
by a segment in $\Omega$, since $z-x\in\mathcal C_U$.
The segment estimate in part \textup{(iii)} gives
\[
 |F(x)-F(z)|^2\le2(\diam D)^2 h^{-2}
 \int_0^1 V((1-t)x+tz)\,dt .
\]
Integrate over $W\times B_W$, changing variables from $x$ for $t\le1/2$
and from $z$ otherwise, with Jacobian at least $2^{-d}$. Jensen bounds
the squared $L^2(W)$ distance of $F$ to its mean on $B_W$ by
$Ch^{-2}\int_\Omega V$. Nonempty overlaps have positive volume, so
comparing means along the finite connected cover gives the same bound
on $\Omega$ with one constant in place of the local means. Thus
$\Var_\alpha F\lesssim h^{-2}E_g$ by \eqref{eq:ex-transfer}.
For $\beta g=0$ we have $\alpha F=0$, hence
$\|g\|_\beta^2\lesssim h^{-2}E_g$. Absorb the error since
$n^{-99}h^{-2}\le n^{-99+2/d}$ and center $g$ to obtain the first bound.

For the second inequality average $F(x+w)$ over
$w\in\mathcal C_U\cap B(0,\tau)$ as in part \textup{(iii)}.
Young's inequality for the zero extension bounds the $L^2(U)$ norm
of the average by $C\tau^{-d/2}\|F\|_{L^1(\Omega)}$.
For $w=ue$ with $|e|=1$, \eqref{eq:ex-local} gives
$|m_h(x+w)-m_h(x)|\lesssim\tau+R$. The segment estimate and translation
within the cone give
\[
 \int_U |F(x+w)-F(x)|^2\,dx
 \lesssim \frac{\tau+R}{h^2}\int_0^u\int_U V(x+ve)\,dx\,dv
 \le \frac{\tau(\tau+R)}{h^2}\int_\Omega V .
\]
Average in $w$, sum over the cover and use \eqref{eq:ex-transfer} with
$c=0$ and $\|F\|_{L^1(\Omega)}\lesssim\|g\|_{L^1(\beta)}$.
Adding $\mathcal D(g)$ to $\|F\|_\alpha^2$ gives the second bound after
absorption, since $1+\tau(\tau+R)/h^2\lesssim1+h^{-2}+r^{-1}\lesssim n^{2/d}$.

\emph{Powers and sums.}
Choose $J=\lceil C_0h^{-2}\log n\rceil$ with $C_0$ large enough in terms
of the first constant in \eqref{eq:ex-energy}. Since $0\preceq P\preceq I$
and each atom has mass at least $1/n$,
\begin{equation}\label{eq:ex-mix}
 \|P^Jg-\beta g\|_{L^\infty(\beta)}
 \le\sqrt n\,e^{-ch^2J}\|g\|_\beta\le n^{-40}\|g\|_{L^\infty(\beta)} .
\end{equation}
For $z\in D$ and $j\ge0$ we claim
\begin{equation}\label{eq:ex-powers}
 \|P^ja_z\|_\beta\lesssim
 1+((j+1)r)^{-d/2}+(\sqrt{j+1}\,h)^{-d/2}.
\end{equation}
Indeed $s_j=\|P^ja_z\|_\beta^2$ decreases from $s_0\lesssim r^{-d}$
and $\|P^ja_z\|_{L^1(\beta)}=1$. For $s_j$ above a fixed threshold
take $\tau=(C'/s_j)^{1/d}\le\tau_0$ with $C'$ large enough that the
last term of \eqref{eq:ex-energy} costs at most $s_j/2$.
Since $I-P^2\succeq I-P$ and $R/h^2=1/r$,
\[
 s_j-s_{j+1}\ge\mathcal D(P^ja_z)
 \gtrsim s_j\min(1,rs_j^{1/d},h^2s_j^{2/d}).
\]
Each band $[s,2s)$ above the threshold takes at most
$C(r^{-1}s^{-1/d}+h^{-2}s^{-2/d})$ steps, as $s\lesssim r^{-d}$.
Summing over $s=2^l s_j$, $l\ge0$, when $s_j$ exceeds the threshold
bounds $j+1$ by $C(r^{-1}s_j^{-1/d}+h^{-2}s_j^{-2/d})$, proving
\eqref{eq:ex-powers}.

For $T_z=\sum_{j=0}^{J-1}P^ja_z$ we obtain
\begin{equation}\label{eq:ex-sums}
 \|T_z\|_\beta\lesssim r^{-d/2}+J,\qquad
 \|T_z\|_{L^\infty(\beta)}\lesssim r^{-d}+J .
\end{equation}
For the first bound sum \eqref{eq:ex-powers}. The series in $j^{-d/2}$
converges, as does that in $j^{-d/4}$ for $d>4$. At $d=4$ the latter
costs $Ch^{-2}(1+\log J)\lesssim J$ since $J\lesssim n^{2/d}\log n$.
For $j\ge1$, $P^ja_z(y)$ averages $\langle a_x,P^{j-1}a_z\rangle_\beta$
under the column law at $y$. Since $P$ is self-adjoint, split the $j-1$ powers
as evenly as possible between the factors. Cauchy--Schwarz and
\eqref{eq:ex-powers} bound the product of norms by
$C(1+r^{-d}j^{-d}+h^{-d}j^{-d/2})$.
Summing these bounds and adding $a_z\lesssim r^{-d}$ for $j=0$
proves the supremum estimate in \eqref{eq:ex-sums}.

\emph{Replacing one observation.}
Replace $X_i$ by $x'\in D$, giving $\alpha'$.
For $u=f_Y'-f_Y$, $v=f_X'-f_X$ temporarily shift the new gauge so
that $\beta u=0$. The reciprocal equations give on $D$
\[
 e^{-v}=Ke^{-u},\qquad e^{u(y)}=\int a_x(y)e^{v(x)}\,d\alpha'(x).
\]
On the target atoms put $U_\pm=e^{\pm u}/\|e^{\pm u}\|_{L^\infty(\beta)}$.
Then
\[
 (I-P)U_\pm\le (2a_{X_i}+a_{x'})/n .
\]
Indeed $e^v\le Ke^u$ gives the positive sign upon dropping the removed
term. For the negative sign put $t=(a_{x'}-a_{X_i})/n$.
Cauchy--Schwarz against $a_x(y)\,d\alpha'(x)$ gives
\[
 (1+t)^2e^{-u}\le\int a_x e^{-v(x)}\,d\alpha'(x)
 \le Pe^{-u}+n^{-1}a_{x'}\|e^{-u}\|_{L^\infty(\beta)} .
\]
Use $(1+t)^2\ge1+2t$ and $0<U_-\le1$. Iteration and \eqref{eq:ex-mix} give
\[
 U_\pm\le\beta U_\pm+n^{-40}+(2T_{X_i}+T_{x'})/n .
\]
At a maximizer of each sign, \eqref{eq:ex-sums} gives
$1-\beta U_\pm\lesssim(r^{-d}+J)/n=o(1)$ since
$nr^d\ge b_1(\log n)^2$ and $J\lesssim n^{2/d}\log n$.
Integrate $e^{-\osc_\beta u}=U_+U_-\ge U_++U_--1$.
Thus $\osc_\beta u=o(1)$ and $\|u\|_{L^\infty(\beta)}=o(1)$ by centering.
Undo the normalization and use $\pm u\le e^{\pm u}-1$ and
$\beta(e^{\pm u})\le1+C\|u\|_\beta^2$ to obtain on the atoms
\[
 |u|\lesssim\|u\|_\beta^2+n^{-40}+(T_{X_i}+T_{x'})/n .
\]
Integrate and absorb $\|u\|_\beta^2\le\|u\|_{L^\infty(\beta)}\beta|u|$.
Thus $\beta T_x=J$ gives $\beta|u|\lesssim J/n$, hence
$|u|\lesssim(J+T_{X_i}+T_{x'})/n$.

On $D$ the row equation gives $|v|\lesssim K|u|=o(1)$.
The column equation then gives
$|u|\lesssim K^*|v|+(a_{X_i}+a_{x'})/n$, since the added and removed
terms are $O(r^{-d}/n)=o(1)$ and the logarithm is Lipschitz near one.
Symmetry of $P$ gives $(KT_x)(z)=\sum_{j<J}\langle a_z,P^ja_x\rangle_\beta
=(KT_z)(x)$.
Substitute the bound on the atoms into these two equations and subtract
the change at $z_0$ to restore the anchor. For $z\in D$ this gives
\begin{equation}\label{eq:ex-replace}
 |\psi'(z)-\psi(z)|\lesssim n^{-1}(J+\mathcal J_z(X_i)+\mathcal J_z(x')),
\end{equation}
where the original sample alone determines
\[
 \mathcal J_z(x)=\sum_{t\in\{z,z_0\}}
 \left(a_x(t)+(KT_t)(x)+\int a_s(t)(KT_s)(x)\,d\alpha(s)\right).
\]
Uniformly in $z$,
\begin{equation}\label{eq:ex-envelope}
 \sup_{x\in D}\mathcal J_z(x)\lesssim r^{-d}+J,\qquad
 \|\mathcal J_z\|_\alpha+\|\mathcal J_z\|_\mu\lesssim r^{-d/2}+J .
\end{equation}
Indeed $a_x(t)\lesssim r^{-d}$ and $\int a_x(t)\,d(\alpha+\mu)(x)\lesssim1$.
Use \eqref{eq:ex-sums} and boundedness of $K$ into $L^2(\alpha)$ and
$L^2(\mu)$ for the second term. The last term averages such functions
against a probability, so the bounds follow by Minkowski.
Transposition gives the same estimates for replacing a target.

\emph{Symmetric cutoff.}
Take a deterministic net $\mathcal G\subset D$ of mesh $n^{-3}$ with
$|\mathcal G|\le Cn^{3d}$. Define
\[
 A=A(h)=\log\sum_{z\in\mathcal G}(e^{\psi(z)}+e^{-\psi(z)}),\qquad
 Z_z=\chi(A/\Lambda)\psi(z)\quad(z\in\mathcal G),
\]
where $\chi$ equals one up to $1$, decreases linearly to zero at $2$
and vanishes thereafter. Exchange of the independent samples preserves
their joint law and sends $(f_X,f_Y)$ to $(-f_Y,-f_X)$ by uniqueness
and the anchor. Hence $A$ is invariant, $\E Z_z=0$ and $|Z_z|\le2\Lambda$.
Without any count or price assumption the reciprocal equations bound
$|\nabla\psi|$ by $Ch^{-2}$ on a fixed box containing $D$, since both
conditional means lie in the convex hull of $D$. Thus
\begin{equation}\label{eq:ex-net}
 \|\psi\|_{L^\infty(D)}-Cn^{-3}h^{-2}\le\max_{\mathcal G}|\psi|
 \le A\le\max_{\mathcal G}|\psi|+\log(2|\mathcal G|).
\end{equation}

On $\mathcal B_n$, if $A\le3\Lambda$ then $\|\psi\|_{L^\infty(D)}\le5\Lambda$.
By \eqref{eq:ex-replace}--\eqref{eq:ex-envelope} the maximum change of
the net values is $O((r^{-d}+J)/n)=o(1)$, which also bounds $|A'-A|$.
If $A>3\Lambda$, a replacement giving $A'\le2\Lambda$ would permit the
reverse estimate under the relaxed counts, contradicting $A-A'>\Lambda$.
Thus in this case both cutoffs vanish.

For $A\le3\Lambda$, write $\Delta\psi=\psi'-\psi$ and
$w_t=e^{-A}(e^{\psi(t)}+e^{-\psi(t)})$. The $w_t$ sum to one and
are independent of the choice of index to replace. Along the segment
of net values $\psi+s\Delta\psi$, $0\le s\le1$, the absolute partial
derivative of the log sum in coordinate $t$ is at most
$e^{2\max_{\mathcal G}|\Delta\psi|}w_t$. Since $|\psi(z)|\le3\Lambda$,
\[
 |Z'_z-Z_z|\le|\Delta\psi(z)|+3|A'-A|
 \lesssim |\Delta\psi(z)|+\sum_{t\in\mathcal G}w_t|\Delta\psi(t)|.
\]
Let $\E_i'$ average over an independent replacement of observation $i$,
with resulting value $Z_z^{(i)}$. Jensen and \eqref{eq:ex-replace}--\eqref{eq:ex-envelope}
give on $\mathcal B_n$
\[
 \Xi_z:=\sum_{i=1}^{2n}\E_i'|Z_z-Z_z^{(i)}|^2
 \lesssim n^{-1}(r^{-d}+J^2).
\]
Indeed for each $t$ the squared terms for deleted sources sum to
$n\|\mathcal J_t\|_\alpha^2$ and those for new sources average and sum to
$n\|\mathcal J_t\|_\mu^2$. The target sum obeys the same bound.
Off $\mathcal B_n$ we have $\Xi_z\le32n\Lambda^2$.

\emph{Concentration on a mesh.}
For fixed $h,z$ apply the Efron--Stein moment inequality
\cite[Theorem~2]{boucheron2005moment} on the full product space of
the $2n$ observations. Both sums
$V^\pm=\sum_i\E_i'(Z_z-Z_z^{(i)})_\pm^2$ are bounded by $\Xi_z$.
Since $\E Z_z=0$, the two signs give
$\|Z_z\|_q\le C\sqrt q\,\|\sqrt{\Xi_z}\|_q$ in $L^q$ over the samples.
Take the first dyadic integer $q\ge(3d+6)\log n$, so
$q<2(3d+6)\log n$. Since $\Lambda=h^2/r^2\le n^{2/d}$, the contribution
of $\mathcal B_n^c$ to $\|\sqrt{\Xi_z}\|_q$ is at most
\[
 C\sqrt n\,\Lambda\big(Cn^C e^{-cb_1(\log n)^2}\big)^{1/q}
 \le C n^{1/2+2/d-cb_1/(2(3d+6))}\le n^{-5}
\]
by \eqref{eq:ex-counts}, fixing $b_1$ so that $cb_1/(2(3d+6))>7$.
This choice is independent of $b_0$. Since $nr^d\ge b_1(\log n)^2$
and $J\lesssim h^{-2}\log n$, we obtain
\begin{equation}\label{eq:ex-moment}
 \|Z_z\|_q\le Cq\left(\frac{r^{-d/2}+J}{\sqrt n}+n^{-5}\right)
 \le C\left(b_1^{-1/2}+\frac{(\log n)^2}{\sqrt n\,h^2}+qn^{-5}\right).
\end{equation}
The lower bound on $nh^d$ throughout $I_n$ gives
\[
 \sqrt n\,h^2=n^{1/2-2/d}(nh^d)^{2/d}
 \ge n^{1/2-2/d}b_1^{2/d}b_0(\log n)^{1+4/d}.
\]
Since $1/2-2/d\ge0$,
\[
 \frac{(\log n)^2}{\sqrt n\,h^2}
 \le\frac{(\log n)^{1-4/d}}{n^{1/2-2/d}b_1^{2/d}b_0}
 \le\frac{\log n}{b_1^{2/d}b_0}
 =\frac{\Lambda}{b_1^{2/d}b_0^2}.
\]
The first bound is $1/(b_0\sqrt{b_1})$ at $d=4$ and tends to zero
for $d\ge5$. Now fix $b_0$ large enough that
$\log(2|\mathcal G|)\le\Lambda/8$ and \eqref{eq:ex-moment} gives
$\|Z_z\|_q\le\Lambda/(8e)$ for large $n$. The constants in
\eqref{eq:ex-moment}, including $C_0$ in $J$, were fixed independently
of both parameters.

Markov's inequality gives $\Prob(|Z_z|>\Lambda/8)\le e^{-q}$.
Use a deterministic mesh of $I_n$ with both endpoints, spacing at most
$n^{-3}$ and $O(n^3)$ points. The union over this mesh and $\mathcal G$
costs $O(n^{3d+3}e^{-q})=O(n^{-3})$. By Borel--Cantelli and
\eqref{eq:ex-counts}, almost surely for all sufficiently large $n$
we have $\mathcal B_n$ and $|Z_z|\le\Lambda/8$ at every mesh point
for all $z\in\mathcal G$.

\emph{Continuity in the bandwidth.}
The scalings are differentiable in $h>0$. Indeed, on the atoms first
impose $\beta f_Y=0$ and solve the row equations for $f_X$.
Project the logarithms of the column integrals onto the subspace of
$\beta$ mean zero. Vanishing of this projection gives unit columns,
since their mean is one. The derivative in $f_Y$ of the row solution
is $K$, so the derivative of the projected equations at a solution
is $P-I$ on that subspace. Positivity makes the eigenvalue $1$ simple.
The implicit function theorem applies, and reciprocal extension to $D$
followed by the shift to $\psi(z_0)=0$ preserves differentiability.

At $h_0$ the unconditional gradient bound and the anchor give
$A(h_0)\le Ch_0^{-2}+\Lambda/8<\Lambda/4$ for large $n$.
Decrease $h$ through $I_n$ and suppose $A$ first reaches $3\Lambda/4$.
Up to this point \eqref{eq:ex-net} permits \eqref{eq:ex-energy}.
Let $\ell_X,\ell_Y$ be the row and column means of
$\partial_h\log G_h(x-y)=-d/h+2|x-y|^2/h^3$, both bounded by $Ch^{-3}$.
Differentiating gives
\[
 \partial_h f_X=K\partial_h f_Y-\ell_X,\qquad
 \partial_h f_Y=K^*\partial_h f_X+\ell_Y,\qquad
 (I-P)\partial_h f_Y=\ell_Y-K^*\ell_X .
\]
The last right-hand side has $\beta$ mean zero since $\beta\ell_Y=\alpha\ell_X$.
The first inequality of \eqref{eq:ex-energy} bounds the inverse on
centered functions by $Ch^{-2}$. Thus after subtracting
$\beta(\partial_h f_Y)$ the target derivative has $L^2(\beta)$ norm
at most $Ch^{-5}$ and supremum at most $C\sqrt n\,h^{-5}$ on the atoms.
Subtract the same constant from both derivatives. The row equation
and then the column equation give this supremum bound on $D$.
The anchor $\partial_h\psi(z_0)=0$ bounds the subtracted constant as well.
Hence
\[
 \|\partial_h\psi\|_{L^\infty(D)}\lesssim\sqrt n\,h^{-5},\qquad
 |\partial_h A|\le\max_{\mathcal G}|\partial_h\psi|,\qquad
 \partial_h\Lambda=0.
\]
At the preceding mesh point the cutoff equals one, so \eqref{eq:ex-net}
gives $A\le\Lambda/4$. Up to the first hit the change from this point
is at most
\[
 Cn^{-3}\sqrt n\,h_{\min}^{-5}\le Cn^{-5/2+5/d}\le Cn^{-5/4}=o(1),
\]
a contradiction. Therefore \eqref{eq:ex-local} gives $M_h\le C\Lambda$
simultaneously on $I_n$.

\emph{Displacement and spectral limits.}
Intersect this event with those of Proposition~\ref{prop:preliminaries}\textup{(v)}
and Lemma~\ref{lem:quant-sampling}\textup{(i,ii)} for both samples,
taking $\lambda=\log n$ and a fixed failure exponent above two.
We use the proof of \eqref{eq:s2-winf} at the finer scale
$t=C_\star(\log n/n)^{1/d}$. Indeed $\ell_d(t)=1$ here.
For either empirical law $\nu_n$ and any subset $E$ of its sites, let
$E_u=\{\dist(\cdot,E)<u\}$ and mollify $\1_{E_{3t/2}}$ at radius $t/2$
to obtain $0\le F\le1$. Then $F=1$ on $E_t$ and $F=0$ off $E_{2t}$.
On $\Omega$, derivatives of positive order $j$ are bounded by
$C_jt^{-j}\1_B$ for $B=\{t\le\dist(\cdot,E)\le2t\}\cap\Omega$.
Thus \eqref{eq:s2-disc} and Poincar\'e give
$|(\nu_n-\mu)F|\le C'\delta(t)|B|$ with $\delta(t)=C_\star^{-d/2}$.

Fix $0<c<1/2$ from the gradient bound so that at each $x\in B$
either $F$ or $1-F$ is at least $1/4$ throughout $B(x,ct)$.
These balls lie in $E_{3t}\setminus E$. For $cC_\star\ge1$ and
$\delta(ct)=(cC_\star)^{-d/2}\le c_0$ the lemma and the cone bound
give both masses there at least a fixed multiple of $(ct)^d$.
Integrating over centers and bounding their volume at each point
by $|B(0,ct)|$ gives
\[
 |B|\le C'' S_E,\qquad S_E=\int_{E_{3t}\setminus E} F\,d\nu_n
                 +\int_{E_{3t}}(1-F)\,d\mu .
\]
Here $C',C''$ are independent of $C_\star,E,n$. Choose $C_\star$ to meet
both conditions and $C'C'' C_\star^{-d/2}\le1/2$. Then
\[
 \nu_n(E)-\mu(E_{3t})=(\nu_n-\mu)F-S_E\le -S_E/2\le0 .
\]
The matching argument in the proof of \eqref{eq:s2-winf} gives
$W_\infty(\nu_n,\mu)\le3t$. Since $t/h\lesssim(\log n)^{-1/2-1/d}$ on $I_n$,
\[
 W_2(\alpha,\mu)+W_2(\beta,\mu)
 \le W_\infty(\alpha,\mu)+W_\infty(\beta,\mu)
 \le 6C_\star(\log n/n)^{1/d}=o(h).
\]

Take $C=b_0^{d/2}b_1$ in the theorem, with $h_0$ fixed by the geometry.
Every admissible sequence eventually has $h=\sqrt{\varepsilon_m}\in I_{n_m}$
with $n=n_m$. Use $\ell_h=\bar C\Lambda$ from the bound on $M_h$.
Since $\log(1/h)\le(\log n)/d$,
\[
 \tilde r=\frac{h}{\sqrt{1+\ell_h+\log(1/h)}}\gtrsim r,\qquad
 \frac{n\tilde r^d}{\log n}\gtrsim b_1\log n\longrightarrow\infty.
\]
Thus Proposition~\ref{prop:preliminaries}\textup{(v,vi)} applies at
$\tilde r\to0$, using decreasing subsequences if needed. For every fixed
$k\ge1$ it gives $(1-\sigma_{k+1}(Q)^2)/\varepsilon_m\to\lambda_k^\Neu/2$.
Part \textup{(i)} with $\zeta_{n,n}=1$ gives
$n\lambda_{k+1}(H)=1-\sigma_{k+1}(Q)$. Dividing the first limit by
$1+\sigma_{k+1}(Q)\to2$ gives the second on the same event.
\end{proof}

\section{Three-dimensional rectangular deletion cancellation}\label{sec:3d-deletion}
Here $d=3$ with ordinary weights. Exchanging samples reverses the mean
price and interchanges the sizes. We integrate from equal sizes using
two deletions with identical mean second-order forcing, separating
the global price bound $B$ from the displacement bound $hU$.

\subsection{Parameters and the continuity theorem}
Fix $n$ across $n\le N,M\le H_0=n^{10}$. Write $\pi_{ij}=\Pi^*_{ij}=a_i b_j k_h(X_i,Y_j)$ with
\[
 k_h(x,y)=G_h(x-y)e^{p(x)-q(y)},\quad
 (p,q)=(\log\phi_{1,h},-\log\phi_{2,h}),\quad
 \psi=(p+q)/2,\quad \mu\psi=0 .
\]
Positive scaling gives continuity of the reciprocal extensions in the data
and $h>0$, even at zero masses. Differentiation bounds gradients on a bounding
box by $Ch^{-2}$. On an $n^{-20}$-net $\mathcal G\subset D$ of size $\le Cn^{20d}$
set $A=\log\sum_{z\in\mathcal G}(e^{\psi(z)}+e^{-\psi(z)})$,
$X(x)=\chi(A/B)\psi(x)$ with $0\le\chi\le1$ Lipschitz, one up to 1 and zero from 2 on.

Take a deterministic interval $[h_-,h_+]\subset[n^{-1},n^{-1/5}]$ with
$nh^3\ge n^\kappa$ for some fixed $\kappa>0$. For a sufficiently large
constant $C_*$ let $C_*L\le B=B(h)$, $\Lip B\le n^{20}$ and
$1\le U=U(h)\le\sqrt B$. Use the same parameters at every pair, with
\begin{equation}\label{eq:s4-scales}
 \begin{gathered}
 r=h/U,\quad R=hU,\quad \ell=U^{-2},\quad
 \delta_1^2=\lambda/(nh^3),\quad \lambda\in\{L,L^2\},\quad
 w=C n^{-1/3}L^2,\quad l_0=hB/(\delta_1^2 L^6),\\
 S=\lceil C_1h^{-2}L\rceil,\qquad
 \mathfrak H=C\big(h^{-3}U^3+n^{-1}L^{30}h^{-7}U\big).
 \end{gathered}
\end{equation}
Here $S$ is a heat time with $C_1$ large. For fixed small $c_0<1/8$ assume uniformly
\begin{equation}\label{eq:s4-params}
 \begin{gathered}
 L^5\ll nr^3,\quad hBU^5+L^2\delta_1^4 U^6+Lh B^{3/2}(U^2+L)\ll1,\quad
 \ell\ll l_0,\quad L^2\ll B\ \text{when } l_0<c_0,\\
 LS\ll\sqrt n B,\quad L^{32} h^{-7}U\ll n^2 B,\qquad
 w\ll h,\quad wU/(hB)+w/\ell\ll1 .
 \end{gathered}
\end{equation}

\begin{theorem}[Split $(B,U)$ rectangular continuity in dimension three]\label{thm:3d-split}
Fix $Q_0\ge50$. Suppose $A(h_+)\le B(h_+)/2$ throughout the square
with failure $O(n^{-Q_0})$. Suppose also that on an event $\mathcal E_{\rm loc}$
with failure $\le Cn^C e^{-c'L^2}$, for every pair and bandwidth, both
before and after any one observation replacement in $D$, the oscillations
on the respective atoms satisfy
\begin{equation}\label{eq:s4-loc}
 \|\psi\|_\infty\le5B\quad\Longrightarrow\quad
 \sup_{x\in D}\big(\osc_{B(x,t)}p+\osc_{B(x,t)}q\big)\le CU^2,\qquad
 h\sqrt{B+L}\ll\min(t,1).
\end{equation}
Here $t=t(n,h)$ and $c'>40C_2$, $C_2>20d+90+Q_0$.
Under \eqref{eq:s4-scales}--\eqref{eq:s4-params}, with failure $O(n^{-Q_0})$,
$A\le B/2$ and $\sup_{N,M,h}(\|p\|_\infty+\|q\|_\infty+\osc_D\psi)/B\le C$
throughout the square and interval.
\end{theorem}

\noindent\emph{Sampling and reference.}
For polynomially small Gaussian tails replace $U<\sqrt L$ by $\sqrt L$ in the proof. The oscillation bound in \eqref{eq:s4-loc}
increases in $U$ at fixed $t,B$. Then $nh^3\ge n^\kappa$ and $hB\le h^{1/3}$ give $L^5\ll nr^3$ and $hBU^5+L^2\delta_1^4 U^6=o(1)$.
The $U^2+L$ bound gives $LhB^{3/2}\ll\ell$ at the new scale. Also $\ell$ decreases, $wU/(hB)\le w/h$ and $w/\ell=wL=o(1)$.
The drift loses at most $\sqrt L$, leaving $L^{30}h^{-7}U\ll n^2B$. Thus we may assume $U^2\ge L$.
In particular $hU^7\le hBU^5=o(1)$, $hU^3+hUL^2\ll\ell$,
$B\le S\lesssim h^{-3}$ and all scales and reciprocals are polynomial.

Include in $\mathcal E_{\rm loc}$ two-sided counts on $D$ and upper counts
everywhere from any required fixed fraction of $\inf_h r$ to fixed radii.
A finer net, cone volume, binomial tails, packing and covering give failure
$Cn^C\exp(-c\inf_h nr^3)$, allowing one replacement with enlarged constants.
Lemma~\ref{lem:quant-sampling} gives maps of displacement $\le w$ and
\eqref{eq:s2-G7}. Apply \eqref{eq:G3}--\eqref{eq:G6} with the continuum $P$
and common bound $\delta_1$ at the largest dyadic $T\le\min(h^{-2},c\delta_1^{-4})$.
The logarithmic factor $\ell$ of Section~\ref{sec:empirical-corr} is $O(L)$,
distinct from the radius $U^{-2}$ here. For $f,g$ of \eqref{eq:G5} and
$W=W^0e^{f+g}\asymp W^0$ as in \eqref{eq:G8}, write
$z=(p-\log\phi-f,q+\log\phi+g)=(p,q)+O(1)$ on the atoms. Then
$\pi=We^u$, $u=d_e z$, $d_e=\Delta$, and \eqref{eq:W5}--\eqref{eq:W6} give for all tests
\begin{equation}\label{eq:s4-res}
 \begin{aligned}
 \left|\sum W(e^u-1)d_e y\right|&\le\sum W(\eta_i+\eta_j)|d_e y|,\\
 \|\eta v\|_\nu&\le\eta_0 D_W(v)^{1/2}+C_{\eta_0}(h+L\delta_1^2)\|v\|_\nu,
 &\|\psi\|_\infty&\le C(L+L^2\delta_1^2/h).
 \end{aligned}
\end{equation}
The last bound follows from \eqref{eq:W1}, proved using \eqref{eq:W7},
since $L\delta_1^2=o(1)$. Use Gaussian row masses for extension and $\mu\psi=0$
to fix the gauge. Failure is $O(n^{-Q_0})$ for $\lambda=L$
or $Cn^C e^{-c'L^2}$ for $\lambda=L^2$. Indeed \eqref{eq:G4} and
\eqref{eq:s2-G7} use Bernstein with exponent a large multiple of $\lambda$
on polynomial meshes. Its linear term covers a replacement cost of twice
the test supremum divided by sample size. At Fourier radius $a=h,w$ the
relative cost for $\lambda=L^2$ is $O(1/(L\sqrt{na^3}))$, with $nw^3\gtrsim L^6$.
Choose $c$ small for $0\le\eta\le1/100$ and arbitrarily small fixed $\eta_0$
even with enlarged constants. Only counts and \eqref{eq:s4-loc} need
the stronger tail for concentration.

\subsection{Conditional heat decay and concentration}
Call $\|\psi\|_\infty\le5B$ with counts and \eqref{eq:s4-loc} a controlled
state. First $\mathfrak p=\|p\|_\infty+\|q\|_\infty\le CB$ follows from
the $\psi$ bound and counts at $h$ alone. Split $k_h\le e^{\mathfrak p}G_h$
at distance $Ch\sqrt{\mathfrak p+L}$ to bound mean displacements by this
radius and gradients by $C\sqrt{\mathfrak p+L}/h$. Chart paths and the row
lower count within $h$ give $p(x)-q(x)\le C+C\sqrt{\mathfrak p+L}$.
Thus $\psi$ bounds $p$ above and $q$ below up to this error. Reciprocity
and upper Gaussian masses give the other two bounds, yielding
$\mathfrak p\le CB+C\sqrt{\mathfrak p+L}$.

By the extension argument of Proposition~\ref{prop:local-avg}, nearby
opposite logs satisfy $p(x)-q(y)\le CU^2$ within $t/4$. Beyond, the
global range is absorbed by the Gaussian. Thus
\begin{equation}\label{eq:s4-C3}
 k_h\le C\Gamma_c\ \ (|x-y|\ge CR),\qquad
 |\nabla p|+|\nabla q|\le C/r,\qquad \sup k_h\le Cr^{-3}.
\end{equation}
Indeed beyond $C_J R$ the density is $\le n^{-J}$ for any fixed $J$,
so displacements average $O(R)$. Moving either argument by $O(r)$
changes the kernel by a bounded factor within $C_JR$ by the Gaussian
ratio and chart paths, with additive $O(n^{-J})$ globally. Integrate
over an $r$-ball and use normalization for the supremum. Averaging in
nearby source atoms and integrating their centers against $\mu$ costs
$O(1)$ by Fubini and the column equation. Thus $\int k_h(x,y)d\mu(x)\le C$.
The conditional operator $K$ with density $k_h$ maps $L^a(\beta)$ boundedly
to $L^a(\mu)$ for $a=1,2$ by Jensen, and likewise on transposition.

Put $P=P_Y=K^*K$, $P_X=KK^*$ on the samples, $F=Kg$, $V(x)=\Var_{K_x}g$
and $D(g)=\alpha V=\langle g,(I-P)g\rangle_\beta$. For $0<\ell_{\rm pat}<c_{\rm pat}$,
\begin{equation}\label{eq:s4-C4}
 \|g\|_\beta^2\le C(1+\ell_{\rm pat}(R+\ell_{\rm pat})/h^2)D(g)+C\ell_{\rm pat}^{-3}\|g\|_{1,\beta}^2,\qquad
 \Var_\beta g\le Ch^{-2}D(g).
\end{equation}
For $|z-x|\le r$ test at $F(x)$ to get
$V(z)+|F(z)-F(x)|^2\le CV(x)+Cn^{-J}(\|g\|_\beta^2+|F(x)|^2)$.
Integrate in $z\in\Omega\cap B(x,r)$ against $r^{-3}dz$, then in $\alpha$.
Counts and cone volume give $\int_\Omega V\le CD(g)+O(n^{-J})\|g\|_\beta^2$
and $\|F-a\|_\alpha^2\le C(\|F-a\|_2^2+D(g))+O(n^{-J})\|g\|_\beta^2$
for any constant $a$. On interior segments Proposition~\ref{prop:preliminaries}\textup{(iii)}
and the displacement bound give for unit $e$
\[
 |F(z+\ell_{\rm pat}e)-F(z)|^2\le 2h^{-2} e\cdot(m_h(z+\ell_{\rm pat}e)-m_h(z))\int_0^{\ell_{\rm pat}} V(z+ve)\,dv
 \le Ch^{-2}(\ell_{\rm pat}+R)\int_0^{\ell_{\rm pat}} V(z+ve)\,dv .
\]
On each of finitely many smaller graph patches and interior balls average
over a common cone of admissible increments of lengths $[\ell_{\rm pat}/2,\ell_{\rm pat}]$, volume
$\gtrsim \ell_{\rm pat}^3$. After zero extension Young bounds this average in $L^2$
by $C\ell_{\rm pat}^{-3/2}\|F\|_1$. Translation gives squared error
$\le C\ell_{\rm pat}(\ell_{\rm pat}+R)h^{-2}\int V$. Use $\|g\|_\beta^2=D(g)+\|F\|_\alpha^2$
and absorb errors. For the gap choose each patch with a visible interior
ball, shrinking the patch and taking height above the graph larger than
its Lipschitz constant times the horizontal span. Average the segment
estimate from each patch point to the ball. Vary the first point on the
first half and the ball point on the second, with Jacobians $\ge2^{-3}$.
Squared deviation from the ball average integrates to $\le Ch^{-2}\int V$.
The relatively open cover has connected intersection graph. Compare the
means on positive-volume overlaps and sum to use one constant throughout.
Transfer to $\alpha$ for centered $g$ and absorb with fixed $J=100$.
The gap depends only on geometry and the fixed comparison constants.

The centered $P^S$ has sup norm $\le n^{-100}$ by positivity, the gap and
atom masses $\ge n^{-10}$, increasing $C_1$ for any desired precision.
For a probability density $a\le Cr^{-3}$ relative to $\beta$,
\begin{equation}\label{eq:s4-C5}
 \|P^ja\|_\beta\le C(1+[(j+1)r]^{-3/2}+[h\sqrt{j+1}]^{-3/2}).
\end{equation}
For $V_j=\|P^ja\|_\beta^2$ above a large constant take
$\ell_{\rm pat}=(C'/V_j)^{1/3}$ in \eqref{eq:s4-C4} to absorb the mass term.
Since $I-P^2\succeq I-P$, $V_j-V_{j+1}\ge cV_j\min(1,rV_j^{1/3},h^2V_j^{2/3})$.
The time in $[v/2,v]$ is $O(1+r^{-1}v^{-1/3}+h^{-2}v^{-2/3})$, with
one absorbed since $v\lesssim r^{-3}$. Sum dyadically. Pairing two such
densities at half times doubles the exponents by Cauchy--Schwarz.
For $a_z=k_h(z,\cdot)$ and $H_z^+=\sum_{j<S}P^ja_z$ starting at zero,
\begin{equation}\label{eq:s4-C6}
 \|H_z^+\|_\beta\le C(r^{-3/2}+S),\qquad \|H_z^+\|_\infty\le C(r^{-3}+S).
\end{equation}
Indeed $h^{-3/2}\sum_{1\le j\le S}j^{-3/4}\lesssim S$.
For the second bound pair a one-step row of $P$, bounded by $Cr^{-3}$,
with the remaining powers and sum $j^{-3}$ and $j^{-3/2}$.

\emph{Replacing one observation.}
Move fraction $\theta\in[0,1]$ of $X_i$'s mass to $x'$. For changes
$(v,u)$ of $(p,q)$ with $\beta u=0$ the exact extended equations are
\[
 v=-\log K e^{-u},\qquad e^u=K^*e^v+\varsigma,\qquad
 \varsigma=(\theta/N)(a_{x'} e^{v(x')}-a_{X_i}e^{v(X_i)}).
\]
While $|u|\le1$ on targets, $|v|\le1$, $e^v\le Ke^u$ and
$e^{-u}\le(K^*e^v)^{-1}+C|\varsigma|\le K^*e^{-v}+C|\varsigma|$ by convexity. Hence
\begin{equation}\label{eq:s4-C7}
 (I-P)e^{\pm u}\le CN^{-1}(a_{X_i}+a_{x'}),\quad
 e^{\pm u}\le\beta(e^{\pm u})+O(n^{-100})+CN^{-1}(H_{X_i}^++H_{x'}^+).
\end{equation}
The second bound follows by $S$ iterations.
Since $e^{\max u}-\beta(e^u)\ge e^{-1}\max u$ by centering and likewise
for $-u$, \eqref{eq:s4-C6} gives $\|u\|_\infty\le C(r^{-3}+S)/N=o(1)$.
Continuity at zero weights closes the continuation. On the old product
$k_h(e^{v-u}-1)$ has zero row integral and column integral $-e^{-u}\varsigma$.
Testing by $v-u$ costs $O(1/N)$ and dominates $c\int(v-u)^2d\pi\ge cD(u)$.
Thus $\|u\|_\beta^2\le C/(Nh^2)$ and $\beta(e^{\pm u})\le1+C\|u\|_\beta^2$.
It follows that $|u|\le C(S+H_{X_i}^++H_{x'}^+)/N$ on targets.
Everywhere $|v|\le CK|u|$ and $|u|\le C(K^*|v|+|\varsigma|)$ since
$K^*e^v\in[e^{-1},e]$ and $\|\varsigma\|_\infty=o(1)$. In the original gauge
\begin{equation}\label{eq:s4-C8}
 |\psi'(z)-\psi(z)|\le C(S+G_z(X_i)+G_z(x'))/N,\quad
 \|G_z\|_\infty\le C(r^{-3}+S),\quad
 \|G_z\|_\alpha+\|G_z\|_\mu\le C(r^{-3/2}+S).
\end{equation}
Indeed sum $k_h(\cdot,z)$, $x\mapsto\langle a_z,H_x^+\rangle_\beta
=(K H_z^+)(x)$ by symmetry, and their averages replacing $z$ by a
source drawn conditionally at target $z$. Add the $\mu$-average in $z$
to restore the gauge. The estimates follow from \eqref{eq:s4-C3},
\eqref{eq:s4-C6}, the two bounds for $K$ and Minkowski. This envelope
depends only on the old sample. Transpose for a target replacement.

\emph{Symmetric cutoff.}
The net and unconditional gradient bound give
$\|\psi\|_\infty-o(1)\le A\le\|\psi\|_\infty+B/32$ for large $C_*$,
so $|X|\le3B$ everywhere. On $\mathcal E_{\rm loc}$, if $A\le3B$
then the state is controlled and \eqref{eq:s4-C8} changes all grid values and $A$ by $o(1)$.
If $A>3B$, a replacement giving $A'\le2B$ is impossible by the reverse
comparison from that controlled sample, using the enlarged constants.
In the former case differentiate the log sum along the chord of grid
values. The change is bounded by $C$ times the mean absolute change with
old weights proportional to $e^{\psi(z)}+e^{-\psi(z)}$, independent of
the replaced index. Lipschitz continuity of $\chi$, Jensen and
\eqref{eq:s4-C8} yield, integrating just the independent replacement,
\begin{equation}\label{eq:s4-C9}
 \mathcal V_X(x)=\sum\nolimits_{i=1}^{N+M}\E'_i|X(x)-X^{(i)}(x)|^2
 \le Cn^{-1}(r^{-3}+S^2).
\end{equation}
Indeed sum old and new envelope squares against $\alpha,\mu$ at cost
$C/N$ times their squared norms, and similarly for $M$. In the latter
case both cutoffs vanish.

For bounded $Z$ of independent inputs and $m\ge2$, $V^++V^-=\mathcal V_Z$
in the notation of \cite[Theorem~2]{boucheron2005moment}, giving
$\|Z-\E Z\|_m\le C\sqrt m\,\|\sqrt{\mathcal V_Z}\|_m\le Cm\,\|\sqrt{\mathcal V_Z}\|_m$.
For the first dyadic $m>C_2L$,
\begin{equation}\label{eq:s4-fluct}
 \|X(x)-\E X(x)\|_m
 \le CC_2 L\big((nr^3)^{-1/2}+S/\sqrt n\big)+O(n^{-10})=o(B).
\end{equation}
Off the event $\sqrt{\mathcal V_X}\le Cn^5B\le Cn^6$, and
$n^6(Cn^C e^{-c'L^2})^{1/(2C_2L)}\le n^{-14}$ eventually.
At $e$ times the bound Markov gives failure $\le e^{-m}$. A deterministic
grid of $\le Cn^{61}$ bandwidths times the net and size square costs
$Cn^{20d+81}<n^{20d+90}$, giving failure $O(n^{-Q_0-9})$.
Extend to $D$ by the spatial Lipschitz constant $Ch^{-2}$ of $X,\E X$.

Put $\mathfrak{b}(h)=\max_{N,M,x}|\E X(x)|/B$. This deterministic function is continuous
by dominated convergence ($|X|\le3B$), $Ch_-^{-2}$-equicontinuity and compactness.
On any deterministic terminal subinterval with $\mathfrak{b}(h)\le1/8$ use a mesh of step
$\le n^{-60}$ including both endpoints. With failure $O(n^{-Q_0})$,
$A\le B/2$ throughout. Indeed at the upper endpoint and each mesh point
with $A\le B/2$, $X=\psi$ and \eqref{eq:s4-fluct} gives $A<B/4$.
Up to a first crossing differentiate the reciprocal equations. The explicit
log kernel derivative is $O(h^{-3})$. Eliminating $\dot p$ gives
$(I-P)\dot q$ equal to centered forcing of this order. Invertibility
modulo constants justifies differentiation by the implicit function theorem.
By \eqref{eq:s4-C4} the centered solution has norm $\le Ch^{-5}$,
hence maximum $\le Cn^5h^{-5}$. Differentiating the extensions and restoring
the gauge gives this bound for both derivatives and thus for $|A'|$.
Both $A,B$ vary by $o(1)$ per step, excluding a crossing.

\subsection{Local dissipation and displacement marks}
Until expectations are taken, fix a controlled state satisfying
\eqref{eq:s4-res}. Write $\#A$ for edges meeting a ball $A$,
$\|J\|_{2,A}=\|J\1_{\#A}\|_{2,\pi}$, $s=h^{-3/2}$ and
$D_0=2+2\diam\Omega$. Radii above $D_0$ can use the full space.
Put $D_i=a_i^{-1}\sum_j W_{ij}(e^u-1)u$, define $D'_j$ by columns,
and set $\mathscr D(A)=\sum_{\#A}W(e^u-1)u$. Conditional displacement
second moments are $\le Ch^2(1+D_i)$ and $\le Ch^2(1+D'_j)$.
Indeed $D_i$ sums the two finite relative entropies in conditional units.
Normalizing the reference removes a nonnegative mass divergence.
Apply the entropy inequality using bounded reference moments of
$e^{|x-y|^2/(2h^2)}$ by counts. Also
\begin{equation}\label{eq:s4-log-mean}
 |x-y|^2 W_{ij}(e^u-1)/u\le Ch^2(a_i b_j\Gamma_{1/4}(x,y)+\pi_{ij}).
\end{equation}
Use $\pi$ for $u\ge |x-y|^2/(2h^2)$, otherwise $(e^u-1)/u\le e^{u_+}$
with value one at zero. For $A=B(x,l)$, $l\ge\ell$,
\begin{equation}\label{eq:s4-local-diss}
 \mathscr D(A)\le Cl^3\big((h+L\delta_1^2)^2+(Bh/l)^2\big)
 \le CU^{-6}l^3,\qquad \sum_{\#A}|X_i-Y_j|^2\pi_{ij}\le Ch^2l^3.
\end{equation}
Take $\1_A\le\chi\le\1_{2A}$ with $\Lip\chi\le C/l$, so $D_W(\chi)\le Ch^2l$
by Gaussian moments. For $|z-a|\le CB$ test \eqref{eq:s4-res} by $\chi^2(z-a)$,
whose increment is $(\chi_i^2+\chi_j^2)u/2+
(\chi_i-\chi_j)(\chi_i+\chi_j)(z_i+z_j-2a)/2$.
On the left the second term costs a quarter of the first plus $CB^2h^2l$
by Cauchy--Schwarz, \eqref{eq:s4-log-mean} and masses on $2A$.
On the right absorb the first for $|u|\ge1$ by small $\eta$.
Use Young elsewhere and on the second term with cost $CB^2 D_W(\chi)$.
The remaining sum $\sum W(\chi_i^2+\chi_j^2)(\eta_i^2+\eta_j^2)$ is
$\le C(\|\chi\eta\|_\nu^2+D_W(\chi))$ by bounded degrees and
$\chi_i^2\le2\chi_j^2+2|\chi_i-\chi_j|^2$. Apply \eqref{eq:s4-res},
$(Bh/\ell)^2=(hBU^5)^2 U^{-6}\ll U^{-6}$ and \eqref{eq:s4-params},
then the conditional moments.

Within each tag we claim, writing the source case,
\begin{equation}\label{eq:s4-same-tag}
 |z_X(X_i)-z_X(X_k)|^2\le C(D_i+D_k)\qquad (|X_i-X_k|\le4h).
\end{equation}
If the sum is small, both reference densities are $\gtrsim h^{-3}$ on
$B(X_i,h)$ of target mass $\gtrsim h^3$. One neighbor has combined
scalar dissipation $\le C(D_i+D_k)$, controlling both squared increments.
Otherwise Jensen in the Gaussian ratio in each direction bounds the log
difference by the mean change of squared cost divided by $h^2$, hence
$|p(X_i)-p(X_k)|\le C(1+\sqrt{D_i}+\sqrt{D_k})$. The corrections are bounded.
For normalized smooth $h$-bump averages $Z_X,Z_Y$ of $z$ as in
Lemma~\ref{lem:cut-osc}, on $A\cap\Omega$, $l\ge h$,
\begin{align}
 h(\|\nabla Z_X\|_2+\|\nabla Z_Y\|_2)&\le C\mathscr D(4A)^{1/2},\label{eq:s4-smooth-est}\\
 \|Z_X-Z_Y\|_1&\le C(l^{3/2}\mathscr D(4A)^{1/2}+\mathscr D(4A)).\label{eq:s4-smooth-align}
\end{align}
Subtract the average in derivatives of the normalized weights ($O(h^{-4})$)
and insert a second independent site. Cauchy--Schwarz, \eqref{eq:s4-same-tag}
and counts leave after squaring and integrating just the mass-weighted
$D_i,D'_j$ on $2A$. For alignment insert both tags. Integrating the common
center gives density $\le Ch^{-3}$ within $2h$, controlled by $W$.
Use $|u|\le C(\sqrt{(e^u-1)u}+(e^u-1)u)$ and Cauchy--Schwarz.

Fix large $J$ (say $1000$), increasing fixed tail precisions when needed.
For either tag at $z\in D$ let $d_z$ be the largest distance in $h$ units
to a sampled partner with $k_h\ge n^{-J}$. Such pairs are called significant.
Omitted conditional mass is $\le n^{-J}$, $d_z\le C_JU$. Put
\[
 v_0=C'_J\sqrt L,\qquad
 v_x=\max(v_0,\sup_{|z-x|\le10d_z h}d_z),\qquad
 c_i^3=\max(1,h^3\max_j k_h(X_i,Y_j))
\]
using both tags in the supremum and transposing for target marks.
Significant pairs of length $vh$, $v\ge v_0/2$, have $p(x)-q(y)\ge v^2/2$
by the kernel formula. Since $d_z\le v_x+|x-z|/(10h)$, caps near $x$
within $O(v_x h)$ are $O(v_x)$. For endpoint caps $O(v)$ Jensen in
both reciprocal equations, including the negligible omitted mass, gives
\begin{equation}\label{eq:s4-M4}
 |p(z)-p(z')|+|q(z)-q(z')|\le C(1+v|z-z'|/h+|z-z'|^2/h^2).
\end{equation}
Thus significant densities at distance $O(vh)$ change by bounded factors
on moving an endpoint by $ch/v$ in this region. Normalize using counts
at $ch/v_{X_i}\gtrsim r$ to get $c_i\le Cv_{X_i}$.

For $v\le v_x<2v$, dyadic from $2v_0$, a significant pair of length
between $vh/2$ and $2vh$ lies within $Cvh$. By \eqref{eq:s4-M4}
its price gap remains $\gtrsim v^2$ on respective $cvh$-balls for small
$c$, also after bounded correction and bump averaging on smaller balls.
Both have volume $\gtrsim(vh)^3$ in $\Omega$. Compare each mean to its
tag mean on a common interior ball or flattened half-ball of comparable
radius by Poincar\'e, then compare tags by \eqref{eq:s4-smooth-est}--\eqref{eq:s4-smooth-align}.
For a fixed enlargement $A=B(x,Cvh)$, $D_*=\mathscr D(A)/(vh)^3$,
this gives $v^2\le C(v\sqrt{D_*}+D_*)$, hence $D_*\gtrsim v^2$.
Take a maximal $vh$-separated set of such centers. The $2vh$-balls
cover the band with bounded overlap under fixed enlargement.
For $B_l=B(x_0,l)$, $l\ge\ell$, let $\mathcal A$ consist of the enlarged
balls meeting $B_l$. Summing dissipation and using \eqref{eq:s4-local-diss}
on a fixed enlargement ($Uh\ll\ell$) gives the first bound below. Take $\sigma_c>1$.
\begin{align}
 \sum\nolimits_{A\in\mathcal A}(|A|+\alpha(A)+\beta(A))
 &\le CU^{-6}l^3v^{-2},\label{eq:s4-M5}\\
 \alpha\{X_i\in B_l:v\le v_{X_i}<2v,\ c_i\ge \sigma_c\}
 &\le CU^{-6}l^3v/\sigma_c^6.\label{eq:s4-M6}
\end{align}
Indeed density $\gtrsim h^{-3}\sigma_c^3$ persists on a target $ch/v$-ball
by \eqref{eq:s4-M4}, giving conditional mass $\gtrsim \sigma_c^3/v^3$.
For edges with midpoints within $h$,
$k_h(x,y)k_h(x',y')\le e^2 k_h(x,y')k_h(x',y)$ since
$(x-x')\cdot(y-y')$ equals the squared midpoint difference minus the
squared difference of half-displacements. Integrating the second pair
against $\alpha\otimes\beta$ bounds plan mass in that midpoint ball
by $e^2/k_h(x,y)$ by normalization. The enlarged covers require
$O(h^{-3}U^{-6}l^3v^{-2})$ cubes of diameter $h$ by \eqref{eq:s4-M5}.
Each containing such a midpoint receives $\le Ch^3/\sigma_c^3$ in plan mass.
Divide by the conditional lower bound. Summing up to $v\le CU$ gives
$\alpha(B_l\cap\{c_i\ge \sigma_c\})\le CU^{-5}l^3 \sigma_c^{-6}$ for $\sigma_c\ge Cv_0$.
For $\mathcal B=\{z:d_z>4v_0\}$ on either tag and $1\le a\le CUL^2$,
\begin{equation}\label{eq:s4-M7}
 (dx+\alpha+\beta)\big(B_l\cap\{\dist(\cdot,\mathcal B)\le ah\}\big)
 \le CU^{-6}l^3a^3 .
\end{equation}
Enlarge the covers by factors $O(1+a/v)$ and sum \eqref{eq:s4-M5},
using $ah=o(\ell)$.

\subsection{Marked heat kernels and Green increments}
Use densities relative to the final tag. For $j\ge1$ put
$T_j(i)=\max(\|P_X^j(i,\cdot)\|_\infty,\|(P_X^jK)(i,\cdot)\|_\infty)$
and transpose for $Y$. We claim
\begin{align}
 T_j(i)&\le\min(s^2c_i^3,D_j^*),\qquad D_j^*=C(1+s^2U^3 j^{-3}+s^2j^{-3/2}),\label{eq:s4-M8}\\
 T_j(i)&\le C(1+s^2v_0^3j^{-3/2})
 \quad(j\le U^2,\ \dist(X_i,\mathcal B)\ge C_J h\sqrt j L^2).\label{eq:s4-good-heat}
\end{align}
For \eqref{eq:s4-M8} use \eqref{eq:s4-C3} and $s^2c_i^3$ on the first
step, split subsequent powers at comparable times in \eqref{eq:s4-C5}
and use contraction, also for a last conditional step.
Take source sites $A$ within half the distance threshold of $X_i$.
On $A$ and its $10v_0 h$ collar both caps are $\le4v_0$.
Centers within $r_0=ch/v_0$ have common conditional mass $\gtrsim1$
by \eqref{eq:s4-M4} and the Gaussian ratio within $4v_0h$ of the
first center, capturing all but $n^{-J}$. Averaging nearby source rows
and using column normalization bounds row densities on $A$ by $Cr_0^{-3}$.
For $f$ supported there insert $K^*f$ on the common mass for each pair
meeting $A$. Integrating out the unused neighbor by counts leaves
the integrated conditional squared error, giving
\[
 r_0^{-3}\iint_{|x-y|\le r_0}|f(x)-f(y)|^2d\alpha(x)d\alpha(y)
 \le C\langle f,(I-P_X)f\rangle_\alpha .
\]
The killed kernel $P_A=\1_A P_X\1_A$ is positive semidefinite and
substochastic. For $f\ge0$ of mass $\le1$ on $A$, $V=\|f\|_\alpha^2\ge8$,
$g=(f-V/4)_+$ has support mass $\le4/V$ and $\|g\|_\alpha^2\ge V/2$.
Since $v_0\lesssim U$, $\mathcal E_{\rm loc}$ supplies the counts at scale $r_0/4\gtrsim r$. Integrate the lower bound
in \eqref{eq:s2-cut} for the single law $\alpha$ at this scale over levels of $g^2$.
Cauchy--Schwarz on $(g_i+g_k)(g_i-g_k)$ and truncation contraction give
$\langle f,(I-P_A)f\rangle_\alpha\ge cV\min(1,r_0^2V^{2/3})$.
Starting from $Cr_0^{-3}$, the dyadic recurrence of \eqref{eq:s4-C5}
and splitting in halves prove \eqref{eq:s4-good-heat} for $P_A^j$.

Remove individual steps longer than $4v_0h$, giving $K_0$, $P_0=K_0K_0^*$.
Up to exit this costs $\le2n^{-J}$ per pair of steps by the collar.
For $\varphi(z)=|z-X_i|/(hv_0\sqrt j)$,
$\|e^\varphi P_0 e^{-\varphi}\|_{2\to2}\le1+C/j$.
Indeed Schur's test on bounded steps gives $O(1/j)$ for the symmetric
perturbation by $\cosh-1$ and $O(j^{-1/2})$ for the skew part by $\sinh$.
In the squared norm pair the skew term with $P_0 f-f$, then use Young and
$\|(I-P_0)f\|^2\le\|f\|^2-\|P_0 f\|^2$ by positive contraction.
The initial point density has norm $\le n^5$. Thus at each time through
$j$ the short walk has mass outside $A$ at most $Cn^5e^{-c C_J L^2/v_0}$.
Sum over times, add $2jn^{-J}$ and multiply by $n^{10}$ for final density.
Since $L^2/v_0\asymp L^{3/2}$, the error is negligible. Postcompose by $K$.

\emph{Three classes of starting sites.}
Define the centered Green row by $H_i|_X=\sum_{m\ge1}(P_X^m(i,\cdot)-1)$,
$H_i|_Y=\sum_{m\ge0}((P_X^mK)(i,\cdot)-1)$. By \eqref{eq:s4-C4} centered kernels
are bounded by $n^{10}e^{-cmh^2}$, negligible beyond $S$ even after summation
at cost $Ch^{-2}$. Choose $A_i$ bounding both sup norms, both uncentered
partial sums through $S$, the initial density and $S+1$. For either tag
\begin{equation}\label{eq:s4-M9}
 A_{\max}\le Cs^2U^3,\qquad
 \|A_\bullet\|_{2,\alpha|_{B_l}}\le CL^{20}s^2l^{3/2},\qquad
 \|A_\bullet^2\|_{2,\alpha|_{B_l}}\le CL^{20}s^4\sqrt U\,l^{3/2}
 \quad(l\ge\ell).
\end{equation}
The first cap follows by summing \eqref{eq:s4-M8}, since $S\lesssim s^2$.
In addition take $A_i\le CL^3s^2 m_i$ with the following marks.

(i) For $c_i>Cv_0$ use $m_i=Uc_i^2$. Sum the minimum of $s^2 c_i^3$
and $Cs^2U^3j^{-3}$ up to $U^2$, splitting at $U/c_i$. This costs
$O(s^2Uc_i^2)$ including the initial term since $c_i\le CU$.

(ii) For remaining sites within $C_J hUL^2$ of $\mathcal B$, divide the
distance by $C_J hL^2$, round down dyadically and raise to at least one,
obtaining $w_i$. Set $m_i=1+U/w_i^2$. Use \eqref{eq:s4-good-heat} through
$w_i^2$ if $w_i>1$, otherwise the initial bound. The terminal cap
$CL^{3/2}s^2 w_i^{-3}$ persists by contraction. Sum its minimum with
\eqref{eq:s4-M8} to $U^2$, splitting at $Uw_i$, for an additional
$CL^{3/2}s^2U/w_i^2$.

(iii) Else $m_i=1$ by \eqref{eq:s4-good-heat} through $U^2$.
In all cases later times cost $O(s^2)$ by \eqref{eq:s4-M8}, centering $O(S)$.
On $B_l$ a dyadic $c_i\asymp \sigma_c$ band in (i) has mass
$\le CU^{-5}l^3\sigma_c^{-6}$ by \eqref{eq:s4-M6} summed in $v$, contributing
$\le Cl^3 U^{-3}\sigma_c^{-2},Cl^3 U^{-1}\sigma_c^2$ to the second and fourth mark moments.
A $w_i=a$ band in (ii), including one, has mass $\le CL^6U^{-6}a^3l^3$
by \eqref{eq:s4-M7}. Multiply by $(1+U/a^2)^k$, $k=2,4$, and sum
$O(L)$ bands using $a\le U$, $\sigma_c\le CU$. Including (iii) gives moments
$\le CL^7l^3,CL^7Ul^3$, proving \eqref{eq:s4-M9}.

\emph{Green increments.}
There are nonnegative majorants satisfying
\begin{equation}\label{eq:s4-M10}
 \mathscr W=\E_i A_i|d_eH_i|^2\le W_{\rm short}+W_{\rm long},\quad
 \|W_{\rm short}\|_{2,B_l}\le CL^{20}s^4\sqrt U\,l^{3/2},\quad
 \|W_{\rm long}\|_{2,\pi}\le CL^{20}s^4,
\end{equation}
where $\E_i$ averages the source label. Match both tags on dyadic blocks
$j\le m<2j$ through $S$, truncating the last and separating $m=0$ on $Y$.
Squaring costs $CL$ times the sum of squares plus negligible tails.
For a block $H_{i,j}$ and starts in $F$ with kernel cap $D_F\ge1$ on both
tags, write $W_{j,F}=\int_F|d_eH_{i,j}|^2d\alpha(i)$. Then
\begin{equation}\label{eq:s4-M11}
 \|W_{j,F}\|_\infty\le Cj^2D_F,\qquad
 \int W_{j,F}\,d\pi\le Cj\int_F\min(s^2c_i^3,D_F,D_j^*)\,d\alpha(i).
\end{equation}
Use unit column masses and cancellation of centering constants for the first.
For the second, the target block is $K^*$ of the source block $f$, giving
energy $\langle f,(I-P_X)f\rangle_\alpha$.
For $0\le\lambda\le1$,
$(1-\lambda)|\sum_{m=j}^{j'}\lambda^m|^2\le Cj\lambda^j$ for $j'<2j$
since $(1-\lambda)\lambda^j\le C/j$. Apply spectral calculus to the
point density at $i$, giving $CjP_X^j(i,i)$ with all three caps.
For $m=0$ use $j=1$ and the squared row norm $\le s^2c_i^3$,
separating the centering term by a constant majorant $C\E_i A_i$.

For $j\ge U^2$ take $D_F=D_j^*\le CL^{3/2}s^2 j^{-3/2}$ up to $S$.
The geometric mean in \eqref{eq:s4-M11} gives $\|W_{j,F}\|_{2,\pi}
\le CL^{3/2}s^2\sqrt{\alpha(F)}$. Multiply by $CL^3s^2\sup_F m_i$ on
dyadic mark bands. Their sum costs $CL^4$ beyond $CL^3s^2$ by Cauchy--Schwarz
and the second moment. Two powers of $L$ for time suffice for $W_{\rm long}$.

For $j<U^2$ and edges meeting $B_l$ restrict starts to $B_{2l}$.
Indeed discard output lengths $>C_J Uh$ of negligible plan mass.
Both endpoints then lie in $B_{3l/2}$. Through $2U^2+1$ two-step times,
significant steps travel $O_J(hU^3)=o(\ell)$ in total. A density below
$n^{-J}$ at any position contributes $\le n^{-J}$ after integrating the
other row and column kernels. Sum over positions. The separate constant
for $m=0$ satisfies the local bound by \eqref{eq:s4-M9} and counts.
In (iii) use $D_F\le CL^{3/2}s^2j^{-3/2}$ by \eqref{eq:s4-good-heat}
at $j$ and contraction, with $\alpha(F)\le Cl^3$.
In (i),(ii) take $D_F\le Cs^2U^3 j^{-3}$ in the supremum and $s^2c_i^3$
in the integral. The factors $j^{-1},j$ cancel, giving
$\|W_{j,F}\|_{2,\pi}\le Cs^2U^{3/2}(\sup_F c_i)^{3/2}\sqrt{\alpha(F)}$.
In (ii) use $c_i\le Cv_0$ and multiply by $CL^3s^2(1+U/a^2)$ for cost
$CL^{6+3/4}s^4l^{3/2}$ per band and block since
$U^{-3/2}a^{3/2}(1+U/a^2)\le C$. In (i) the factor beyond
$CL^3s^4l^{3/2}$ is $U^{3/2}\sigma_c^{3/2}U\sigma_c^2 U^{-5/2}\sigma_c^{-3}=\sqrt{\sigma_c}\lesssim\sqrt U$.
One further $L$ for bands and two for time prove \eqref{eq:s4-M10}.

\subsection{A localized inverse on the tagged graph}
Let $\mathsf P$ alternate $K,K^*$ reversibly in $\nu$. Put
$\mathcal L=I-\mathsf P$, $Q_t=e^{-t\mathcal L}$ and $E(f)=\|d_e f\|_{2,\pi}^2$.
Since $d_e^*d_e=2\mathcal L$ for $\nu,\pi$, the orthogonal projection onto
edge gradients is
$\mathcal P=d_e(d_e^*d_e)^\dagger d_e^*=\tfrac12\int_0^\infty d_e Q_t d_e^*dt$,
where $\dagger$ inverts off the kernel and vanishes on it.
Singular values and \eqref{eq:s4-C4} give spectrum in $[0,2]$ with gap
$\gtrsim h^2$. Take absolute values of kernels entrywise. Define
\[
 \mathcal B_0(J)=\sup_{x\in D,\,\ell\le l\le D_0}l^{-1/2}\|J\|_{2,B(x,l)},\qquad
 \|J\|_*=\inf_{J=J_0+J_{\rm loc}}(\|J_0\|_{2,\pi}+U^{-1}\mathcal B_0(J_{\rm loc})).
\]
Both norms respect absolute domination by splitting in proportion to
absolute majorants. For $F=l^{-3}\1_{B(x,l)}$, $\ell\le l\le1$, put
$\mathscr O_F z=(\Cov_\alpha(F,z_X)+\Cov_\beta(F,z_Y))/2$.

\begin{lemma}\label{lem:3d-loc-inv}
In the controlled state with \eqref{eq:s4-res},
\begin{equation}\label{eq:s4-E2}
 \||\mathcal P|J\|_*\le CL^5\|J\|_*,\qquad
 |\mathscr O_F z|\le CL^5 h^{-1}U\|J\|_*
 \quad\text{if }d_e z=\mathcal P J .
\end{equation}
\end{lemma}
\begin{proof}
First transfer energy at scale $R$. For any fixed large $m$,
\begin{equation}\label{eq:s4-V1}
 D_W(f)\le CU^2 E(f)+O(n^{-m})\|f\|_\nu^2 .
\end{equation}
For $F_1=K f_Y$, $V=\Var_{K_x} f_Y$,
$\alpha(|f_X-F_1|^2+V)=E(f)$. Testing the nearby row at $f_X(x)$
as in \eqref{eq:s4-C4} gives
\[
 \int_\Omega V+r^{-3}\int\!\int_{\Omega\cap B(x,r)}
 |f_X(x)-F_1(z)|^2dz\,d\alpha(x)\le CE(f)+O(n^{-m})\|f\|_\nu^2 .
\]
In $R^{-3}\iint_{|x-x'|\le C'R}|f_X(x)-f_X(x')|^2d\alpha(x)d\alpha(x')$
average independently over both $r$-balls intersected with $\Omega$. By cone volume and
counts the remaining term is bounded by the same integral for $F_1$ with
Lebesgue measure and enlarged $C'$. Use a maximal $R$-separated net and
common visible balls of radius $cR$ on enlarged patches as in \eqref{eq:s4-C4}.
For a segment to a ball point $w$,
$|F_1(z)-F_1(w)|^2\le C(R/h)^2\int_0^1 V((1-a)z+aw)\,da$.
Integrate in $z$ on the first half, $w$ on the second. Bounded overlap
gives the cost $CU^2 E(f)$ plus the stated error, also on the other tag.

For any flow within $C'R$ on one tag with marginals bounded by $C$ times
its law, insert a site in the first endpoint's $R$-ball with density
$\le CR^{-3}$. Apply the last estimate to both links at enlarged radius.
For $W$ take a true conditional step from the first endpoint, costing
$CE(f)$ and inducing such a flow on the other tag. Truncate both steps
at $CR$ with $C$ large by \eqref{eq:s4-C3} and Gaussian counts.
For a long extra step the omitted marginals cost the maximum omitted row
mass times the original second marginal, and the omitted column mass at
the intermediate site. This proves \eqref{eq:s4-V1}.

Testing as in \eqref{eq:s4-local-diss} with $f$ replacing the cutoff costs
$CB^2(E(f)+D_W(f))$ for its difference by $(e^u-1)/u\le1+e^u$.
After absorption the residual costs $C\|f\|_\nu^2+CB^2 D_W(f)$ by small
$\eta$. Thus $\sum W(f_i^2+f_j^2)(e^u-1)u\le C(\|f\|_\nu^2+B^3 E(f))$
since $B^2(1+U^2)\le2B^3$. The conditional moments give
\begin{equation}\label{eq:s4-V3}
 \sum\pi_{ij}|X_i-Y_j|^2(f_i^2+f_j^2)\le Ch^2(\|f\|_\nu^2+B^3E(f)).
\end{equation}
Consequently for physical $\varphi$ with $\lambda_\varphi=\Lip\varphi\le c/(h B^{3/2})$,
\begin{equation}\label{eq:s4-V6}
 \|e^\varphi Q_t e^{-\varphi}\|_{2\to2}\le e^{Ch^2 \lambda_\varphi^2 t}.
\end{equation}
Differentiate the squared norm. Symmetrization leaves $\cosh(d_e\varphi)-1$.
Within $CR$ use \eqref{eq:s4-V3} since $\lambda_\varphi R=O(1)$. Outside use
$\cosh a-1\le a^2e^{|a|}$ and $k_h\le C\Gamma_c$ from \eqref{eq:s4-C3},
absorbing $e^{\lambda_\varphi|x-y|}$ in the Gaussian for cost $Ch^2 \lambda_\varphi^2\|f\|_\nu^2$.
Absorb $Ch^2 \lambda_\varphi^2 B^3 E(f)$ in the original dissipation by small $c$.
On $[t,2t]$, $1\le t\le S$, set $s_t=h\sqrt t$ and use distance with
slope $c/(s_t+hB^{3/2})$. Densities beyond $C_m L(s_t+hB^{3/2})$
are negligible since evaluation costs $(\min\nu)^{-1}\le2n^{10}$.
Use $s_t=h$ on $[0,1]$. The kernel $d_e Q_u d_e^*$ is a signed sum
of four vertex densities. When all four separations are large this
gives the same bound without dividing by edge masses.

For absolute kernels between $L^2(\nu)$ and $L^2(\pi)$ we have
\begin{equation}\label{eq:s4-V5}
 \||d_e Q_t|\|_{2\to2}\le C\sqrt{L/t},\qquad
 \||d_e Q_t d_e^*|\|_{2\to2}\le CL/t .
\end{equation}
For fixed $z$, $g=Q_u(\cdot,z)$ is a positive density for $u>0$ by
the power series and connectivity. Since $(x-y)\log(x/y)\ge2(x-y)^2/(x+y)$,
\[
 -\partial_u\nu(g\log g)=\tfrac12\pi[(d_e g)(d_e\log g)]
 \ge\int |d_e g|^2/(g_i+g_j)\,d\pi .
\]
The time integral is $\le\log(1/\nu(z))\le CL$. At each edge
$\int(g_i+g_j)d\nu(z)=2$, so Cauchy--Schwarz against $|f(z)|$ and
integration give $\int_0^\infty\||d_e Q_u||f|\|_{2,\pi}^2du\le CL\|f\|_\nu^2$.
For $t/4\le u\le t/2$,
\[
 |d_e Q_t||f|\le |d_e Q_u| Q_{t-u}|f|
 \le |d_e Q_u|\left(Q_{t/2}|f|+\int_{t/2}^{3t/4}|\mathcal L Q_v(|f|)|\,dv\right).
\]
The parentheses have norm $\le C\|f\|_\nu$ by $\|\mathcal L Q_v\|\le C/v$.
Average in $u$, then split at $t/2$ and compose absolute kernels.
Below time one absolute incidence gives constant bounds. Beyond $S$
the centered kernel is $\le(\min\nu)^{-1}e^{-ch^2t}$ in modulus with
negligible integral. Thus $\||\mathcal P|\|_{2\to2}\le CL^2$.

Only for $s_t>l\ge\ell$ do we need the following estimates at times
comparable to $t$. Then $t>(\ell/h)^2\gg B^3\gg U^2$ and
\begin{equation}\label{eq:s4-V10}
 \sup_i\big(\|Q_t(i,\cdot)\|_\nu+t\|(\mathcal L Q_t)(i,\cdot)\|_\nu\big)
 \le C(1+s_t^{-3/2}).
\end{equation}
In $e^{-t}\sum t^j\mathsf P^j/j!$ terms below $t/2$ cost
$Ce^{-ct}(\min\nu)^{-1/2}$. Otherwise use the initial $Cr^{-3}$ density,
\eqref{eq:s4-C5} for pairs of steps and contraction for an odd last step,
since $jr\gtrsim h\sqrt j$ and changing tag measure to $\nu$ costs only two.
Apply the row bound at $t/2$ and spectral calculus for the derivative.
Writing $\Gamma_t(i,j)=\|Q_t(i,\cdot)-Q_t(j,\cdot)\|_\nu^2$, for
$\ell\le l\lesssim s_t$ we have
\begin{equation}\label{eq:s4-V11}
 \int_{\# B_l}\Gamma_t\,d\pi\le C(h/l)^2 l^3(1+s_t^{-3}).
\end{equation}
Pair $\mathcal L f$ for the Hilbert-valued rows $f$ with $\chi^2 f$
using the cutoff of \eqref{eq:s4-local-diss}. Symmetrize and use
$\langle d_e f,d_e(\chi^2 f)\rangle\ge
(\chi_i^2+\chi_j^2)|d_e f|^2/4-C|d_e\chi|^2\|f\|_\infty^2$.
Use \eqref{eq:s4-local-diss} at $2l$ for the error, and bound the pairing by
$Cl^3\|f\|_\infty\|\mathcal L f\|_\infty$ using \eqref{eq:s4-V10} and
$t^{-1}\lesssim(h/l)^2$.

For output on $\#B_l$ restrict input on each dyadic interval through $S$
to edges meeting $B(x_0,C_m L(l+s_t))$ by \eqref{eq:s4-V6}, using
$hB^{3/2}\ll\ell$. Take all edges if this exceeds $D_0$. Short output
edges have both ends nearby. Longer ones have negligible mass against
the kernel bound $C/\min\nu$. Errors remain negligible since $\ell^{-1}$
is polynomial and $\|J\|_{2,\pi}\le C\mathcal B_0(J)$.
If $s_t\le l$, \eqref{eq:s4-V5} integrated costs at most $CL^2$
times the restricted norm, hence $CL^{5/2}l^{1/2}\mathcal B_0(J)$,
including $[0,1]$. Otherwise for $u\in[t,2t]$ splitting gives
\[
 |d_e Q_u d_e^*||J|(i,j)
 \le\Gamma_{u/2}(i,j)^{1/2}\||d_e Q_{u/2}|^*|J|\|_\nu
 \le CL u^{-1/2}\Gamma_{u/2}(i,j)^{1/2}\|J\|_{2,\pi}.
\]
Apply to restricted input and integrate by \eqref{eq:s4-V11}. The cost is
$CL\sqrt t(h/l)l^{3/2}(1+s_t^{-3/2})(Ls_t)^{1/2}\mathcal B_0(J)
\le CL^{9/4}l^{1/2}\mathcal B_0(J)$ since $s_t\lesssim\sqrt L$.
Sum $O(L)$ intervals and the tail, then combine with the global bound
to get the first part of \eqref{eq:s4-E2}.

Choose $z=\mathcal L^\dagger d_e^*J/2$ modulo constants. Pair $J$ against
$d_e\mathcal L^\dagger\zeta$ for signed tests supported on $B_l$ with
$|\zeta|\le l^{-3}$, so $\|\zeta\|_\nu\le Cl^{-3/2}$, $\|\zeta\|_{1,\nu}\le C$.
Spectral calculus gives $\|d_e Q_u\zeta\|_{2,\pi}\le Ct^{-1/2}$ times
$l^{-3/2}$ if $s_t\le l$, or $1+s_t^{-3/2}$ by \eqref{eq:s4-V10} at half
time otherwise. For $J_0$ integration per interval costs at most
$Ch^{-1}(l^{-1/2}+\sqrt L)\|J_0\|_{2,\pi}$.
For $J_{\rm loc}$ localize as above since both endpoints outside are far from the test.
The restricted norm $\le CL^{1/2}(l+s_t)^{1/2}\mathcal B_0(J_{\rm loc})$ yields
cost $\le CL^{1/2}h^{-1}(1+s_t^{3/2})\mathcal B_0(J_{\rm loc})
\le CL^{5/4}h^{-1}\mathcal B_0(J_{\rm loc})$.
Include $[0,1]$ by absolute incidence. Sum, use $l^{-1/2}\le U$ and
take the infimum. Tests at $D_0$ control both subtracted means since
$\alpha F,\beta F\le C$.
\end{proof}

\subsection{Cancellation between the two deletion experiments}
For $\mathcal O_F=\mathscr O_F(p,q)$ write
$\Delta_X\mathcal O_F=\E_i(\mathcal O_F^{(-i)}-\mathcal O_F)$ for uniform
source deletion with renormalization, conditional on the data. Define
$\Delta_Y$ by target deletion.

\begin{proposition}\label{prop:3d-deletion}
Under the hypotheses of Lemma~\ref{lem:3d-loc-inv} on the original state alone,
\begin{align}
 |(N-1)^2\Delta_X\mathcal O_F-(M-1)^2\Delta_Y\mathcal O_F|
 &\le \mathfrak H=C(h^{-3}U^3+n^{-1}L^{30}h^{-7}U),\label{eq:s4-E3}\\
 N\E_i|\mathcal O_F^{(-i)}-\mathcal O_F|+
 M\E_j|\mathcal O_F^{(-j)}-\mathcal O_F|&\le CS .\label{eq:s4-E13}
\end{align}
\end{proposition}
\begin{proof}
Set $\xi_i=1-N\1_{\{i\}}$, $\alpha_t=(1+t\xi_i)\alpha$ for
$0\le t\le t_*=(N-1)^{-1}$. Write $(v,u)$ for changes in $(p,q)$ with
$\beta u=0$. Even at the removed site by reciprocal extension,
\begin{equation}\label{eq:s4-E4}
 v=-\log K e^{-u},\qquad e^u=K^*((1+t\xi_i)e^v),\qquad
 u_1=(I-P)^\dagger K^*\xi_i,\quad v_1=K u_1 ,
\end{equation}
where subscript one denotes differentiation at zero. Thus
$(v_1,u_1)=-H_i$. With $D^i=d_e(v,u)$, $D_1^i=d_e(v_1,u_1)$,
\eqref{eq:s4-M9}--\eqref{eq:s4-M10} give
\begin{equation}\label{eq:s4-E5}
 A_{\max}\le Ch^{-3}U^3,\quad
 \|A_X^2\|_*+\|A_Y^2\|_*+\|\E_i A_i^2\|_*+
 \|\E_i A_i|D_1^i|^2\|_*\le CL^{20}h^{-6}.
\end{equation}
Evaluate marks at the indicated endpoints. On $\#B_l$ both are in $B_{2l}$
up to negligible tails by $R\ll\ell$ and polynomial bounds.
Use $U^{-1}l^{-1/2}\sqrt U\,l^{3/2}\lesssim1$, and for the constant use
Cauchy--Schwarz on $A^2$ with $\|1\|_*\lesssim U^{-1}$.
In particular $t_* A_{\max}L^5\lesssim L^5/(nr^3)=o(1)$.

Throughout the closed interpolation interval,
\begin{equation}\label{eq:s4-E6}
 \|v\|_\infty+\|u\|_\infty\le CtA_i,\qquad
 \|v-tv_1\|_\infty+\|u-tu_1\|_\infty\le Ct^2 A_i^2 .
\end{equation}
Repeat \eqref{eq:s4-C7} with $\varsigma=tK^*(\xi_i e^v)$, so
$|\varsigma|\le Ct(1+a_{X_i})$ while $\|u\|_\infty\le1$. Iteration costs $Ct A_i$
and mixing costs $Cn^{-100}\|u\|_\infty$ since constants are fixed.
Absorb at the two extrema and continue to $t_*$.
For $w_\pm=e^{\pm u}-1\mp t u_1$,
$(I-P)w_\pm\le Ct^2 A_i(1+a_{X_i})$. Indeed use $e^v\le K e^u$ and
$\varsigma=tK^*\xi_i+O(t^2 A_i(1+a_{X_i}))$. For the other sign write
$(a+\varsigma)^{-1}=a^{-1}-\varsigma/[a(a+\varsigma)]$ with $a=K^*e^v$,
$a,a+\varsigma=1+O(tA_i)$ and $a^{-1}\le K^* e^{-v}=P e^{-u}$.
Taylor and centering give $\beta w_\pm=O(t^2 A_i^2)$.
Iterate again. Since $0\le w_++w_-=O(t^2 A_i^2)$ the two upper bounds
absorb the mixing error times the maximum absolute norm.
This proves the second bound for $u$, hence for $v$ by \eqref{eq:s4-E4},
without division by a vanishing mass.

\emph{Averaged remainder.}
Put $\Psi(a)=e^a-1-a$. For every old tagged test $f$,
\begin{equation}\label{eq:s4-E7}
 \langle D^i,d_e f\rangle_\pi=t\langle\xi_i,K f_Y\rangle_\alpha
 -\langle\Psi(D^i)+t\xi_i(e^{D^i}-1),d_e f\rangle_\pi .
\end{equation}
Indeed $e^{D^i}-1$ has zero row integral and column integral equal to
that of $-t\xi_i e^{D^i}$. The product $\xi_i(e^{D^i}-1)$ thus pairs to
zero with row tests. Subtract the linear term and project to get
$|D^i-tD_1^i|\le C|\mathcal P|(|D^i|^2+t|\xi_i||D^i|)$.
For $\mathscr W_t=\E_i A_i|D^i|^2$, bound the squared difference by
$Ct A_{\max}$ times its modulus and average \emph{before} taking the norm,
\[
 \mathscr W_t\le 2t^2\E_i A_i|D_1^i|^2+
 Ct A_{\max}|\mathcal P|\big(\mathscr W_t+t^2(\E_i A_i^2+A_X^2)\big).
\]
Here $\E_i|\xi_i(x)| A_i^2\le\E_i A_i^2+A_x^2$ at each source site.
By \eqref{eq:s4-E2}, \eqref{eq:s4-E5} and $t A_{\max}L^5=o(1)$ we can absorb,
\begin{equation}\label{eq:s4-E9}
 \|\mathscr W_t\|_*\le CL^{20}t^2h^{-6}.
\end{equation}
For $J_3=\E_i[\Psi(D^i)-t^2(D_1^i)^2/2+t\xi_i(e^{D^i}-1-tD_1^i)]$,
Taylor's formula gives
\begin{equation}\label{eq:s4-E10}
 \begin{aligned}
 |J_3|&\le Ct\mathscr W_t+Ct|\mathcal P|
 (\mathscr W_t+t^2(\E_i A_i^2+A_X^2))+Ct^3(\E_i A_i^2+A_X^2),\\
 \|J_3\|_*&\le CL^{25} t^3h^{-6}.
 \end{aligned}
\end{equation}
Use $|(D^i)^2-t^2(D_1^i)^2|\le CtA_i|D^i-tD_1^i|$ for the middle term
and \eqref{eq:s4-E6} for the impulse term. In \eqref{eq:s4-E7} the first
coefficient has mean zero and the second is
$-\mathcal P((D_1^i)^2/2+\xi_i D_1^i)$. After subtracting both terms
the averaged gradient is exactly $-\mathcal P J_3$, including at $t_*$.
Transpose and reverse the signed log convention for the other experiment.

\emph{Quadratic coefficients.}
With just one of $\xi_X,\xi_Y$ nonzero, expand at zero by finite positive scaling
$(1+t\xi_X)e^v=1+tF_1+t^2 F_2+\cdots$,
$(1+t\xi_Y)e^{-u}=1+tG_1+t^2 G_2+\cdots$.
Center both first coefficients by the gauge. The marginal equations give
\begin{equation}\label{eq:s4-E11}
 \begin{aligned}
 F_1+K G_1&=\xi_X,& G_1+K^* F_1&=\xi_Y,\\
 F_2+K G_2&=-F_1 K G_1,& G_2+K^* F_2&=-G_1 K^* F_1 .
 \end{aligned}
\end{equation}
Use real singular triples $(\sigma_j,\varphi_j,\theta_j)$ of $K$ starting
with constants, completing both bases by null modes. The source impulse
has identity covariance on centered tests since
$\E_i\alpha(\xi_i f)\alpha(\xi_i g)=\Cov_\alpha(f,g)$, likewise on $Y$.
At $\sigma<1$ the respective multipliers of the impulse coefficient are
$(1,-\sigma)/(1-\sigma^2)$ and $(-\sigma,1)/(1-\sigma^2)$,
with one on unpaired perturbed modes. Thus the two mean right sides
in the second line coincide, both equal to
\[
 \left(\sum_{j\ge2}\frac{\sigma_j^2\varphi_j^2}{(1-\sigma_j^2)^2},
       \sum_{j\ge2}\frac{\sigma_j^2\theta_j^2}{(1-\sigma_j^2)^2}\right).
\]
Thus by the null space in \eqref{eq:s4-E11} the expected pairs $(F_2,G_2)$ differ by opposite constants.
The signed log coefficient is
$(F_2-F_1^2/2+\xi_X^2/2,-G_2+G_1^2/2-\xi_Y^2/2)$.
In source minus target expectation $F_1^2$ contributes
$\sum_{j\ge2}\varphi_j^2/(1-\sigma_j^2)$ before its prefactor and
$\xi_X^2$ contributes $\sum_{j\ge2}\varphi_j^2$. Both signs reverse on
the other tag. Thus modulo a common constant the difference is
\begin{equation}\label{eq:s4-E12}
 -\tfrac12\left(\sum_{j\ge2}\frac{\sigma_j^2}{1-\sigma_j^2}\varphi_j^2,\quad
 \sum_{j\ge2}\frac{\sigma_j^2}{1-\sigma_j^2}\theta_j^2\right).
\end{equation}
Unpaired modes cancel. The centered positive-power Green diagonals of
$P_X,P_Y$ in \eqref{eq:s4-E12} are bounded by $A_{\max}$.

For fixed old $\mathscr O_F$, multiplying each experiment by $t_*^{-2}$
with its own step costs at most $CL^{30}n^{-1}h^{-7}U$ for the remainder
by \eqref{eq:s4-E2} and \eqref{eq:s4-E10}. In
$\Cov_{\alpha_t}(F,p+v)-\Cov_\alpha(F,p+v)$ the linear terms with $p$
average to zero. Those with $v$ cost $Ct^2 A_{\max}$ in mean absolute
value by \eqref{eq:s4-E6}, $\alpha F\le C$ and $\E_i|\xi_i(x)|\le2$.
The product $-t^2\alpha(\xi_i F)\alpha(\xi_i(p+v))$ costs
$Ct^2(B+t A_{\max})$ since $\alpha|\xi_i|\le2$.
Transpose and use $B\lesssim h^{-3}U^3$ to obtain \eqref{eq:s4-E3}.

For \eqref{eq:s4-E13} test the density change by $v-u$ as after
\eqref{eq:s4-C7}. Since $\alpha|\xi_i|\le2$, $\|u\|_\beta^2\le Ct/h^2$.
At $t_*$ heat iteration gives $|u|\le Ct_*(S+H_{X_i}^+)$, $|v|\le CK|u|$.
Unit columns give $\E_i H_{X_i}^+=S$ pointwise, so both log changes cost
$CS/N$ on average at each site. The new law is $\le2\alpha$ and both
integrate $F$ to $O(1)$. For old prices use
$\E_i|(\alpha_{t_*}-\alpha)G|\le2t_*\alpha|G|$ for $G=F,p,Fp$,
costing $O(B/N)=O(S/N)$. Covariances ignore the gauge. Transpose to finish.
\end{proof}

\subsection{Integration in reciprocal sizes and closure of the estimate}
At fixed deterministic $h$ suppose for now that the controlled hypotheses
hold with failure $O(n^{-Q_0})$ per pair. Fix $F=\ell^{-3}\1_{B(x,\ell)}$
throughout the square. The untruncated observable always satisfies
$|\mathcal O_F|\le Ch^{-2}\ell^{-3}$ by the box gradient bound, so
exceptional terms cost $O(n^{-5})$ even after squared size factors.
Write $\bar o_{ij}=\E\mathcal O_F$ at sizes $i,j$. Exchanging the independent
samples sends $(p,q)$ to $(-q,-p)$, hence $\bar o_{ij}=-\bar o_{ji}$.
By exchangeability $\Delta_i \bar o_{ij}=\bar o_{i-1,j}-\bar o_{ij}=\E\Delta_X\mathcal O_F$
and similarly for $j$. Proposition~\ref{prop:3d-deletion} gives
$|\Delta_i \bar o_{ij}|\le CS/i$, $|\Delta_j \bar o_{ij}|\le CS/j$ for steps in
the square. Changing $(i-1)^2$ to $i(i-1)$ and similarly for $j$ costs $O(S)$,
\begin{equation}\label{eq:s4-A6}
 |i(i-1)\Delta_i \bar o_{ij}-j(j-1)\Delta_j \bar o_{ij}|\le\mathfrak H+CS
 \qquad(i,j>n).
\end{equation}

A one-sided recursion may have a negative coefficient. Smooth on
$I_i=[a_i,a_{i-1})$ with $a_i=1/i$, $d_i=|I_i|=1/(i(i-1))$.
For $\omega$ a smooth probability density supported in $(-1,1)$ put
$\sigma(a)=a^{3/2}$, $K_a(x)=\sigma(a)^{-1}\omega((x-a)/\sigma(a))$,
$w_a(i)=\int_{I_i}K_a$, $\widetilde o(a,a')=\sum_{i,j}w_a(i)w_{a'}(j)\bar o_{ij}$.
On $J_n=[H_0^{-1}+4H_0^{-3/2},n^{-1}-4n^{-3/2}]$ kernels are supported
inside $(1/H_0,1/n)$, so every decremented index stays in the square.
Active indices satisfy $i=a^{-1}+O(a^{-1/2})$, $d_i\asymp a^2$.
Differentiate endpoint integrals and sum by parts to obtain
\[
 \partial_a\widetilde o=\sum_{i,j}w_{a'}(j)K_a(a_{i-1})
 \left(1+\sigma'(a)\frac{a_{i-1}-a}{\sigma(a)}\right)\Delta_i \bar o_{ij}.
\]
Now $\sum_i|K_a(a_{i-1})-w_a(i)/d_i|\le\int|\partial_x K_a|\le Ca^{-3/2}$.
The $\sigma'$ terms have absolute coefficient sum $\le C\sqrt a\,a^{-2}$
by this bound and $\sum_i w_a(i)=1$. Thus
$\partial_a\widetilde o=\sum w_a(i)w_{a'}(j)i(i-1)\Delta_i \bar o_{ij}+O(Sa^{-1/2})$.
Subtract the other derivative and use \eqref{eq:s4-A6} to bound the modulus by
$\mathfrak H+CS(1+a^{-1/2}+{a'}^{-1/2})$. Integrate along $a+a'$ constant in $J_n^2$
to the diagonal midpoint, where antisymmetry gives zero.
Since $\int_0^{1/n}a^{-1/2}da=2/\sqrt n$, $|\widetilde o|\lesssim\mathfrak H/n+S/\sqrt n$.
Project $1/i,1/j$ separately onto $J_n$, moving by $O(i^{-3/2}),O(j^{-3/2})$.
Telescoping at most $C\sqrt i,C\sqrt j$ steps to the smoothed indices
costs $CS(i^{-1/2}+j^{-1/2})$. Uniformly in the center,
\begin{equation}\label{eq:s4-A7}
 \sup_{N,M}|\E\mathcal O_F|\le C(\mathfrak H/n+S/\sqrt n)=o(B),\qquad
 \frac{\mathfrak H}{nB}\lesssim\frac1{nr^3B}+\frac{L^{30}U}{n^2h^7 B}=o(1).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:3d-split}]
If $\mathfrak{b}(h)\ge1/8$ somewhere for infinitely many $n$, take the largest such
$h_*$ for each. If $h_*=h_+$ the starting hypothesis gives $A\le B/2$
there. Otherwise $\mathfrak{b}(h_*)=1/8$ and continuation on $[h_*,h_+]$ gives
the same bound. Thus in either case, with failure $O(n^{-Q_0})$ the
original states at this deterministic bandwidth are controlled, $X=\psi$,
and \eqref{eq:s4-A7} applies. If $l_0\ge c_0$, \eqref{eq:s4-res} gives
$\|\psi\|_\infty\le CL+CB/(c_0 L^4)<B/100$ for large $C_*,n$.
This contradicts $\mathfrak{b}(h_*)\ge1/8$ by $|X|\le3B$.

Otherwise transport the empirical averages to $\mu$. By \eqref{eq:s4-C3},
chart paths and $\mu\psi=0$,
\begin{equation}\label{eq:s4-A9}
 \left|\mathcal O_F-\mu(F\psi)\right|
 \le CB\big(wU/(hB)+w/\ell\big)=o(B).
\end{equation}
Price changes cost $CwU/h$ also in the subtracted means, whose population
sum vanishes. The moved indicator costs only an annulus of mass $\le Cw\ell^2$
even at the boundary. By \eqref{eq:s4-A7} and the exceptional bounds,
$\sup_{N,M,x}|\E\mu(FX)|=o(B)$. Apply \eqref{eq:s4-fluct} at $h_*$ on
the spatial net and extend. With probability tending to one,
\begin{equation}\label{eq:s4-A10}
 \sup\nolimits_{N,M,x}\ell^{-3}\Big|\int_{B(x,\ell)}\psi\,d\mu\Big|=o(B).
\end{equation}
Only the field was concentrated, so no union over discontinuous tests enters.

Apply Corollary~\ref{cor:signed-averages} with $p$ there equal to $z$, $c=0$ and $H=CB$. For Lemma~\ref{lem:barrier-linf} in its proof,
use the barrier residual scale $b_{\rm bar}=C(h+L\delta_1^2)$ in place of $b$ in~\eqref{eq:s2-barrier-res}. Indeed $W\asymp W^0$,
$\pi=We^{d_e z}$, $\min\nu\ge1/(2n^{10})$ and \eqref{eq:s4-res} gives the residual bounds with $b^*=\eta\le1/100$. All scales and their
reciprocals are polynomially bounded. Since $l_0<c_0$, \eqref{eq:s4-params} gives $B/L^2\to\infty$ and $h\sqrt{H+L}\ll\ell\ll l_0$.
Also $\gamma=hB/l_0=\delta_1^2L^6$ gives $L\gamma\le L^9/(nh^3)=o(1)$ and $b_{\rm bar}\lesssim\gamma$ since $h/\gamma=l_0/B$.

We have $|z|/B\le C$. Pull $z_X/B,z_Y/B$ back to $f_X,f_Y$ by the maps of displacement $w=o(h)$. By \eqref{eq:s4-C3} and the
bounded corrections, $\bar f=(f_X+f_Y)/2$ differs from $\psi/B$ by $O(B^{-1}+wU/(hB))=o(1)$. Its $\mu$-averages on $\ell$-balls
thus vanish uniformly by \eqref{eq:s4-A10} and cone volume. With $\mathbb B_j=B(x_0,jl_0)$, the corollary gives
\begin{equation}\label{eq:s4-A15}
 \sup\nolimits_{x_0\in D} l_0^{-3}\int_{\mathbb B_2}|z|/B\,d\nu=o(1)
\end{equation}
and $\sup|z|=o(B)$ on the atoms.
By the maps and cone volume both clouds are $O(w)$-dense. Bounded
corrections and $wU/(hB)=o(1)$ give $\|\psi\|_\infty=o(B)$,
contradicting $\mathfrak{b}(h_*)\ge1/8$ since $|X|\le3B$. Thus $\mathfrak{b}(h)<1/8$ throughout
and continuation on the full interval proves the theorem.
\end{proof}

\begin{theorem}[Logarithmic rectangular bound]\label{thm:3d-rect-log}
With ordinary sampling in dimension three and unrestricted $M/N$,
$\liminf nh^{24/7}/(\log n)^{32}>0$ suffices for both simultaneous
almost-sure limits of Theorem~\ref{thm:main-upper} as $n\to\infty$, $h\to0$.
For every fixed $Q_0\ge50$ and $c_*>0$, in the gauge $\int\psi\,d\mu=0$, the absolute log bounds are $O(L+L^8/(\sqrt n h^2))$
with failure $O(n^{-Q_0})$ throughout the size square and $c_*n^{-7/24}L^{28/3}\le h\le n^{-1/5}$.
\end{theorem}
\begin{proof}
Use $\lambda=L$, $B=C_0(L+L^8/(\sqrt n h^2))$, $U=\sqrt B$.
Then \eqref{eq:s4-loc} follows globally from the coarse controlled bound
using counts alone. At $h_+=n^{-1/5}$, $L^2\delta_1^2/h=L^3/(nh^4)=o(1)$,
so \eqref{eq:s4-res} gives the start for large $C_0$.
Write $D_*=n^{7/4}h^6\gtrsim L^{56}$. When the second term dominates,
$nr^3,hBU^5,\delta_1^4 U^6$ have orders $D_*/L^{12},L^{28}/D_*,L^{26}/D_*^2$,
hence bounds $\gtrsim L^{44},O(L^{-28}),O(L^{-86})$ respectively.
Otherwise $U\asymp\sqrt L$ gives the same bounds since $nh^3\ge n^{1/8}$ eventually.
Thus counts fail with probability $\le Cn^C e^{-cL^{44}}$,
$LhB^{3/2}U^2=LhU^5=o(1)$ and $S/(\sqrt n B)\lesssim L^{-7}$.
Also $n^{-2}h^{-7}U/B\lesssim L^{-4}/D_*$, so $\mathfrak H/(nB)\lesssim L^{-30}$.
For $x=n^{-1/2}h^{-2}$, $l_0/\ell=B^2/(x^2L^7)\ge C_0^2 L^9$,
and $l_0<c_0$ forces $C_0 x L^8\le B<c_0 x^2 L^7$, hence $B\gtrsim L^9$.
Clearly $\Lip B\le n^{20}$, $w=o(h)$, $wU/(hB)+w/\ell=o(1)$ since
$h\ll\ell$ and $U\le B$. Apply Theorem~\ref{thm:3d-split}.
In particular at $h=n^{-7/24+\xi}$ for fixed $0<\xi<1/1000$ the bound is
$O(L+L^8 n^{1/12-2\xi})=o(n^{1/12+14\xi})$.

Borel--Cantelli and intersection over $c_*=1/j$ give one event including
random choices. By $nr^3\gtrsim L^{44}$, Proposition~\ref{prop:preliminaries}\textup{(v)}
gives sampling at $h,r$, and \eqref{eq:s2-winf} gives $W_2=o(h)$.
Apply Proposition~\ref{prop:local-avg} with $H=CB$, $t=1$ and the uniform
Hessian identity in Proposition~\ref{prop:preliminaries}\textup{(i)}.
For $h>n^{-1/5}$ Theorem~\ref{thm:prelim-positive} suffices.
Outside the square take $n=\min(N,M)$ and use Lemma~\ref{lem:dense-side}
with \eqref{eq:s2-winf} on each side.
\end{proof}

\section{Local oscillation reduction and removal of logarithmic losses}\label{sec:local-osc}

\subsection{Local reduction of oscillation}

To increase the averaging radius $h/U$ in Proposition~\ref{prop:local-avg}
we reduce the oscillation on balls large enough to control the Gaussian
tails by the global range. Work on $n\le N,M\le n^{10}$ with a common
lower bound $n$. Until the final proof use $\alpha$ for a decay exponent
and $H$ for a scalar range bound. Oscillations of a tagged price $p$
include both tags, with $x_i$ the position of vertex $i$.

\begin{lemma}[Local oscillation]\label{lem:local-osc}
Fix a uniform family $\mathcal F$ on $\Omega$ with the density and weight
bounds of Section~\ref{sec:intro}. Suppose both empirical laws have
$W_\infty$ distance $o(h)$ from $\mu$ uniformly, $\min_i\nu_i\ge cn^{-10}$,
$W\asymp W^0$, $\Pi^*=We^{\Delta p}$ and \eqref{eq:s2-barrier-res} holds
for all real tests with $0\le b_i^*\le1/100$. Let $\osc p\le H$,
$0<r_-\le r_+\le1$. For fixed $\gamma_0,K_0>0$ require
$h,H,b,r_\pm\in[n^{-K_0},n^{K_0}]$ and
\begin{equation}\label{eq:s5-scales}
 H\ge n^{\gamma_0},\qquad r_-/r_+\le n^{-\gamma_0},\qquad
 hH/r_-\le n^{-\gamma_0},\qquad b r_+/(hH)\le 1/L .
\end{equation}
There is one $\alpha>0$ depending only on $\mathcal F$ (the fixed geometry,
bounds and uniform estimates above, including $\gamma_0,K_0$) such that
for all sufficiently large $n$,
\[
 \sup_{x\in D}\osc_{B(x,r)}p\le 2H(r/r_+)^\alpha
 \qquad(r_-\le r\le r_+).
\]
\end{lemma}
\begin{proof}
Suppose there are violations for $\alpha_k\downarrow0$ and $n_k\to\infty$.
At a violating center $x$ take the largest violating dyadic multiple $r$
of the given radius up to $r_+$. In this proof write $M=2H(r/r_+)^{\alpha_k}$
for the amplitude. Then $M<\osc_{B(x,r)}p\le H$, so
$r/r_+<2^{-1/\alpha_k}\to0$. Center at the midrange $c$ on this ball.
For any $T\ge1$ use the first dyadic multiple strictly above $Tr$, or
the global range if it exceeds $r_+$. Thus
\[
 \sup_{B(x,Tr)}|p-c|\le\osc_{B(x,Tr)}p\le M(2T)^{\alpha_k},
 \qquad M\ge2n^{\gamma_0-K_0\alpha_k}\ge n^{\gamma_0/2}.
\]
Set $a=h/r$, $\gamma=hM/r\le2hH/r_-\le2n^{-\gamma_0}$. Since $\alpha_k<1$ eventually,
$b/\gamma=(b r_+/(2hH))(r/r_+)^{1-\alpha_k}\le b r_+/(2hH)\to0$.
Both $W$ and $\Pi^*$ have total mass
$O(n^{-J})$ past $C_J h\sqrt{H+L}=o(r)$ for any fixed $J$, by the
Gaussian bound times $e^H$. We may increase $J$ to absorb all polynomial
factors. The transports and cone bound give counts at fixed multiples of $h$.

\emph{Truncation.}
For $\sigma=\pm1$ and a fixed level $\kappa\in\R$ put
$T_i=(\sigma(p_i-c)-M\kappa)_+$, $m(u)=\min(u^2,|u|)$.
In coordinates scaled by $r$ about $x$, take $0\le\chi\le1$ equal to one
on $A$ and supported in a fixed bounded region $B$, with $\Lip\chi=J_\chi$.
Write regions also for their physical preimages. Allow $B$ an $o(1)$
enlargement in scaled coordinates. Uniformly for fixed regions, bounded
levels and bounded $J_\chi$ we claim
\begin{equation}\label{eq:s5-trunc}
 \sum_{i,j\in A}W_{ij}m(\Delta T)
 \le C J_\chi^2 a^2\int_B T^2\,d\nu
      +C_B(b^2+a^2)r^d+o(\gamma^2r^d).
\end{equation}

Test \eqref{eq:s2-barrier-res} by $\sigma\chi^2 T$, writing $u=\Delta p$,
$e_{ij}=b_i^*+b_j^*$. Call an endpoint active when $T_i>0$.
If only $i$ is active, the left summand divided by $W_{ij}$ is
$|e^u-1|\chi_i^2 T_i$ with $|u|\ge T_i$, and likewise for $j$.
For $|u|\ge1$ absorb $e_{ij}\chi_i^2 T_i$ by smallness. Otherwise use
$|e^u-1|\gtrsim|u|$ and Young's inequality. This leaves control of
$\chi_i^2 m(T_i)$ up to $C\chi_i^2 e_{ij}^2$.
On two active endpoints $\sigma\Delta T=u$, so with bars denoting
endpoint means the increment is $\overline{\chi^2}u+\sigma\bar T\Delta(\chi^2)$.
The first term gives $\overline{\chi^2}u(e^u-1)$, controlling
$\overline{\chi^2}m(u)$ after the same absorption and squared error.
Since $|\Delta(\chi^2)|\le2\sqrt{\overline{\chi^2}}|\Delta\chi|$,
Young's inequality on the second term on both sides costs a small
fraction of the first product and at most
\[
 C\overline{\chi^2}e_{ij}^2+
 C(J_\chi/r)^2(T_i^2+T_j^2)|x_i-x_j|^2
       \left(1+\frac{e^u-1}{u}\right).
\]
The quotient equals one at zero. With $W$ restored, the squared distance
times the quotient has row and column sums bounded by $Ch^2$ times the
vertex mass. For $u\ge |x_i-x_j|^2/(2h^2)$ use $2h^2\Pi^*$, elsewhere
sum the Gaussian with half exponent. The same moment bound holds for $W$.
The tail estimate restricts edges meeting the cutoff to the enlarged
$B$ at cost $o(\gamma^2r^d)$. Bounded degrees reduce the squared residuals
to $C\|b^*\eta\|_\nu^2$ for a cutoff $\eta$ equal to one there, supported
in a larger fixed scaled ball with $\Lip\eta\le C_B/r$ in physical units.
Counts and second moments give $\|\eta\|_\nu^2\le C_B r^d$,
$D_W(\eta)\le C_B a^2 r^d$.
Apply \eqref{eq:s2-barrier-res} to obtain \eqref{eq:s5-trunc} with first
constant independent of the level and radii.

\emph{Pullback and compactness.}
Realize the $o(h)$ displacements by maps from $\mu$, splitting the mass
of each cell with the same admissible sites by nonatomicity as in
Lemma~\ref{lem:quant-sampling}. Pull $(p-c)/M$ back to functions $v_1,v_2$
on the scaled domain, dividing mass by $r^d$. Put $t_i=(\sigma v_i-\kappa)_+$.
On $A'$ separated from the artificial boundary of $A$, with Lebesgue
measure on both variables, \eqref{eq:s5-trunc} gives
\begin{equation}\label{eq:s5-pairs}
 \frac{1}{\gamma^2 a^d}\iint_{\substack{\zeta,\zeta'\in A'\\ |\zeta-\zeta'|<a}}
 m\big(M(t_1(\zeta)-t_2(\zeta'))\big)\,d\zeta\,d\zeta'
 \le C J_\chi^2\int_B(t_1^2+t_2^2)\,d\zeta+o(1).
\end{equation}
Indeed displacements $o(a)$ put the sampled endpoints within $2h$ in
physical units, where $W_{ij}\gtrsim a_i b_j h^{-d}$. The residual costs
$O_B((b/\gamma)^2+M^{-2})=o(1)$. Conversion of the two measures on the left
and one on the right costs only $\rho_+/\rho_-^2$ for
$\rho_-=\rho_{\min}$, $\rho_+=\rho_{\max}$, enlarging $B$ again by $o(1)$.
For like tags within $a/4$ insert an opposite tag averaged over the
$a/4$-ball at the first point, of volume $\gtrsim a^d$ in the domain.
Use $m(u+v)\le4(m(u)+m(v))$ and integrate the unused endpoint at cost
$O(a^d)$. This gives \eqref{eq:s5-pairs} for all tag pairs on slightly
smaller regions, with a fixed reduction of the distance threshold.

Pass to a subsequence on which $\dist(x,\partial\Omega)/r$ tends to infinity
or stays bounded. In the first case use interior coordinates. In the
second, pass to a common chart from a finite cover. In this chart
above a Lipschitz graph $\psi$, use coordinates scaled about the vertical
projection $(p_k',\psi(p_k'))$ of $x$ onto the graph and flatten by
\[
 w=\Phi_r(\zeta',\zeta_d)=
 \left(\zeta',\zeta_d-\frac{\psi(p_k'+r\zeta')-\psi(p_k')}{r}\right).
\]
The centers remain bounded by Lipschitz continuity. These maps are
uniformly bi-Lipschitz with Jacobian one. Every fixed bounded region of
$\{w_d\ge0\}$ is available eventually, and \eqref{eq:s5-pairs} persists
with a smaller fixed distance multiple, composing cutoffs with $\Phi_r$.

In the resulting space or half-space take $0\le\eta\in C_c^\infty(B_1)$
positive near zero and $c_0$ sufficiently small. Average both tags with
the probability
\[
 P_w(i,d\zeta)=\frac{\eta((w-\zeta)/(c_0a))\,d\zeta}
 {2\int\eta((w-y)/(c_0a))\,dy},\qquad \bar t(w)=\int t\,dP_w .
\]
The denominator is $\asymp a^d$ even at the face. On bounded inner regions
$\|t_i-\bar t\|_1=O((\gamma+\gamma^2)/M)$ by \eqref{eq:s5-pairs} and Cauchy--Schwarz
on $M|\Delta t|\le1$, using the linear bound above one.
Suppressing tags, split
$\nabla\bar t=\iint(t(\zeta)-t(y))\,\nabla_w P_w(d\zeta)P_w(dy)=G_1+G_2$
at $M|t(\zeta)-t(y)|=1$. Then
\[
 \|G_1\|_2^2\le C J_\chi^2\int_B(t_1^2+t_2^2)+o(1),
 \qquad \|G_2\|_1=O(\gamma^2/(aM))=O(\gamma).
\]
Indeed the differentiated density is $O(a^{-d-1})$. Apply Jensen to
the small differences and integrate common centers of volume $O(a^d)$
in both estimates. This bounds $\|G_1\|_2^2$ and $\|G_2\|_1$ by the
pair integral in \eqref{eq:s5-pairs} times $C \gamma^2/(aM)^2$ and
$C \gamma^2/(aM)$ respectively, with $aM=\gamma$.

Take $\sigma=1$ and levels below the local range on successively larger
boxes. This gives $W^{1,1}$ bounds for the averages of $v_i$.
Compactness into $L^1$, the approximation above and local boundedness
give along one subsequence a common strong local $L^2$ limit $v_*$
for both tags up to the face. It is globally bounded since
$(2T)^{\alpha_k}\to1$ for every fixed $T$. All fixed truncations converge
likewise. For concentric balls about zero, intersected with the half-space
if necessary, take $\chi$ from one to zero in the middle third of
$[R,R']$, with $J_\chi\le C/(R'-R)$, leaving room for both buffers.
Since $G_2\to0$ in $L^1$, distributional differentiation identifies
every weak $L^2$ limit of $G_1$ with the gradient of the limit truncation.
Weak lower semicontinuity gives $v_*\in H^1_{\rm loc}$ up to the face and
\begin{equation}\label{eq:s5-dg}
 \int_{B_R}|\nabla(\sigma v_*-\kappa)_+|^2
 \le \frac{C}{(R'-R)^2}\int_{B_{R'}}(\sigma v_*-\kappa)_+^2
 \qquad(0<R<R').
\end{equation}
Even reflection across $\{w_d=0\}$ doubles both integrals, giving the
two De Giorgi inequalities on full balls centered at zero.

\emph{Oscillation decay.}
The cutoff argument for \eqref{eq:s5-dg} applies to arbitrary concentric
cubes $K_r(y)\subset K_R(y)$ with a uniform constant $C$.
Indeed \eqref{eq:s5-trunc} allows arbitrary Lipschitz cutoffs, and a
transition in the middle third of $[r,R]$ leaves room for the $O(a)=o(1)$ buffers.
In the boundary case $\{w_d\ge0\}$, for any such cubes in $\R^d$ apply
the estimate on $\{w_d>0\}$ to the restriction of the cube cutoff and
separately to the restriction of its reflection across $\{w_d=0\}$, and add.
This gives both De Giorgi inequalities for the even extension $v_*$
on all concentric cubes in $\R^d$. Since $(\sigma v_*-\kappa)_+$ for
$\sigma=\pm1$, $\kappa\in\R$ covers $(v_*-k)_\pm$ for every $k\in\R$,
we have $v_*\in[DG]_2(\R^d;C)$ in the sense of \cite[(1.1)]{klaus2018degiorgi}.
By \cite[Theorem~1.1(II)]{klaus2018degiorgi}, for $K_s=K_s(y)$,
\[
 \operatorname{ess\,osc}_{K_r}v_*
 \le C(r/R)^\alpha\operatorname{ess\,osc}_{K_R}v_*
 \qquad(0<r<R).
\]
Letting $R\to\infty$ and using global boundedness proves constancy on
every $K_r$, hence everywhere up to a null set.

\emph{Sampled extrema.}
Shift $c$ by $M$ times this constant. Transport back using bounded densities
and displacements $o(r)$ to get $\int_{B(x,2r)}|p-c|/M\,d\nu=o(r^d)$,
with $|p-c|/M$ bounded there. Apply Lemma~\ref{lem:barrier-linf} for both
signs with $r_*=r$, $M_0=M$, $\gamma=hM/r$. We have counts at $h$, $\min_i\nu_i\gtrsim n^{-10}$,
$W\asymp W^0$, \eqref{eq:s2-barrier-res} and the original range bound $H$.
All scales and inverses are polynomial,
$h\sqrt{H+L}\ll r\le1$, $M/L\to\infty$, $LhM/r=L\gamma\to0$ and $b=o(\gamma)$.
Thus $\sup_{B(x,r)}|p-c|=o(M)$, contradicting the violation.
\end{proof}

\subsection{Endpoint improvement except for ordinary sampling in dimension three}\label{subsec:other-endpoints}

In the following four cases the residual order $k$ determines the bandwidth exponent
\[
 \theta=\frac{kd+2}{d(kd+3)}=\frac1{2p_d},\qquad
 \begin{array}{c|cccc}
 &d=2\ \text{both}&d=3\ \text{importance}&d\ge4\ \text{importance}&d\ge4\ \text{ordinary}\\ \hline
 k&1/2&1&1&2\\
 p_d&4/3&9/5&d/2+d/[2(d+2)]&d/2+d/[4(d+1)]
 \end{array}.
\]
Put $\upsilon=2/[d(kd+3)]$, $\omega=k/(kd+3)$. Then
$\theta=\upsilon+\omega$, $1-d\theta=d\upsilon/2$ and $k(1-d\theta)=\omega$.
Fix $\xi_{\max}<\min(\upsilon/3,\omega/[4(kd+3)])$ positive and so small that
$(2d-2)(\theta-\xi_{\max})>1$ for $d\ge3$. This is possible since
$(d-2)kd+d-4>0$ there. Write $h=n^{-\vartheta}$. Throughout $|\vartheta-\theta|\le\xi_{\max}$
we have $nh^d\ge n^{d\upsilon/6}$, so \eqref{eq:s2-winf} gives displacements
$\le h/L$ eventually.

On the simultaneous almost-sure events of Sections~\ref{sec:prelim} and~\ref{sec:empirical-corr}, the estimates for
$d\ge3$ apply pathwise throughout this window by $nh^d\ge n^{d\upsilon/6}$, even below the logarithmic thresholds of
Theorem~\ref{thm:prelim-positive}. In all four cases we have $W\asymp W^0$, $\Pi^*=We^{\Delta p}$ and \eqref{eq:s2-barrier-res} with
\begin{equation}\label{eq:s5-coarse}
 b=C L^J(nh^d)^{-k},\qquad
 \osc p\le C L^J\big(1+(nh^d)^{-k}/h\big)
\end{equation}
for fixed $C,J$. For $d=2$ take $W=W^0$ in
Lemma~\ref{lem:cut-osc}, using \eqref{eq:s2-res-W0}, \eqref{eq:s2-cut}
and \eqref{eq:s2-osc} with $\ell_2(h)\lesssim L$.
For $d\ge3$ put $\delta^2=\log n/(nh^d)$. For importance weights in
$d=3$ use \eqref{eq:W5}--\eqref{eq:W6} with dyadic
$T\asymp\min(h^{-2},c_*\delta^{-4})$, choosing $c_*$ small for
$\|b^*\|_\infty\le1/100$. Use \eqref{eq:W1} for the range.
Here $nh^4=o(1)$, so $h=o((nh^3)^{-1})$ and the
truncation term $\delta T^{-1/4}\lesssim\delta\sqrt h+C_{c_*}\delta^2$
is $O(\delta^2)$.
For importance weights in $d\ge4$ take even $T\asymp h^{-2}$
in \eqref{eq:G8}, \eqref{eq:G14}. Then $\eta^2\lesssim L\delta^2$ and
\[
 (nh^d)\delta T^{-(d-2)/4}\lesssim
 (n h^{2d-2}\log n)^{1/2}=o(1).
\]
For ordinary weights in $d\ge4$, \eqref{eq:C2}--\eqref{eq:C15}
give \eqref{eq:s3-cubic-res}. In all cases with a uniform residual
multiple of $\sum W|\Delta y|$ for all tests $y$, take constant $b_i^*=b$, eventually
below $1/100$. For $d\ge3$ this verifies the bounds in \eqref{eq:s3-barrier} up to
powers of $L$, before checking sampling at the averaging radius.
The reference factors and their inverses are bounded,
so $p$ differs from the two signed log scalings by $O(1)$ in a common gauge.

First fix $\mathcal F$ of Lemma~\ref{lem:local-osc} with these constants,
displacements $\le h/L$, $\gamma_0=\min(\upsilon,\omega/4)$, $K_0=2$ and
$b r_+/(hH)\le1/L$. This family is independent of $\xi$.
Take one exponent $\alpha>0$ given by the lemma for this family.
With $\alpha$ fixed, choose
\[
 0<\xi<\min\left(\xi_{\max},\frac{\alpha \omega}{2(kd+5)}\right),\qquad
 H=n^{\upsilon+(kd+2)\xi},\quad r_-=n^{-\omega/2},\quad
 r_+=c_\Omega\in(0,1],\quad U^2=n^{\upsilon-3\xi}.
\]
For $|\vartheta-\theta|\le\xi$ all scales in the lemma lie between $n^{-2}$
and $n^2$, $H\ge n^{\gamma_0}$ and $r_-/r_+\le n^{-\gamma_0}$ eventually.
Since $(kd+1)\theta-k=\upsilon$, \eqref{eq:s5-coarse} gives
\begin{align*}
 \osc p&\le C L^J n^{\upsilon+(kd+1)\xi}=o(H),&
 b r_+/(hH)&\le C L^J n^{-\xi}\le1/L,\\
 hH/r_-&\le n^{-\omega/2+(kd+3)\xi}\le n^{-\gamma_0},&
 h\sqrt{H+L}/r_-&\lesssim n^{-\gamma_0}/\sqrt H .
\end{align*}
Thus the data belong to $\mathcal F$ for all sufficiently large $n$.
The lemma bounds oscillations at $t=r_-$ by
$C n^{\upsilon+(kd+2)\xi-\alpha \omega/2}=o(U^2)$, and $U^2\gg L$ absorbs the
corrections. Centering $p$ gives absolute log bounds $O(H)$. At $r=h/U$,
\[
 nr^d\ge n^{1-d(\theta+\xi)-d(\upsilon-3\xi)/2}=n^{d\xi/2}.
\]
Proposition~\ref{prop:preliminaries}\textup{(v)} gives sampling at $h,r$ on both sides.
Since $W_2\le W_\infty=o(h)$, Proposition~\ref{prop:local-avg} applies.

For $h>n^{-\theta+\xi}$ the power margin absorbs the logarithms in
Theorem~\ref{thm:prelim-positive} for $d\ge3$. In the plane
Lemma~\ref{lem:cut-osc} gives absolute log bounds
$H=C(1+L/(\sqrt n h^2))$. With $U^2=H+\log(1/h)$ we have $hU=o(1)$
and $n(h/U)^2/L\gtrsim\min(nh^2/L^2,n^{3/2}h^4/L^2)\to\infty$.
Apply Proposition~\ref{prop:local-avg} with $t=1$ also for weighted samples.
For $\max(N,M)>n^{10}$, take $n=\min(N,M)$ and use
Lemma~\ref{lem:dense-side} since $\theta+\xi<1/d$ and
\eqref{eq:s2-winf} still gives $W_2=o(h)$ on both sides.

\subsection{Endpoint improvement for ordinary sampling in dimension three}\label{subsec:ordinary-endpoint}

With $B,U,w,\ell$ as in Section~\ref{sec:3d-deletion}, apply Theorem~\ref{thm:3d-split} on $[h_-,h_+]$,
$h_\pm=n^{-7/24\pm\xi}$. For $0<\xi<1/1000$ use \eqref{eq:s4-scales} with
\[
 B=n^{1/12+14\xi},\quad U=n^{1/24-4\xi},\quad r=h/U,\quad R=hU,\quad
 \ell=U^{-2},\quad \delta_1=\frac{L}{\sqrt{nh^3}},\quad
 l_0=\frac{hB}{\delta_1^2 L^6}=\frac{nh^4 B}{L^8}.
\]
Here $h=n^{-\vartheta}$, $\vartheta_-=7/24-\xi\le \vartheta\le \vartheta_+=7/24+\xi$.
The exponent of $n$ in each quantity below is affine in $\vartheta$.
Substitution at both endpoints gives
\[
\begin{array}{c|cc@{\qquad}c|cc}
 &\vartheta_-&\vartheta_+&&\vartheta_-&\vartheta_+\\ \hline
 nr^3 &15\xi&9\xi& L^8 l_0 U^2&10\xi&2\xi\\
 hBU^5 &-5\xi&-7\xi& L^8 l_0&-1/12+18\xi&-1/12+10\xi\\
 L^{-4}\delta_1^4 U^6 &-30\xi&-18\xi& n^{-1/2}h^{-2}/B&-16\xi&-12\xi\\
 hB^{3/2}U^2 &-1/12+14\xi&-1/12+12\xi& n^{-2}h^{-7}U/B&-25\xi&-11\xi
\end{array}
\]
Thus for each fixed such $\xi$, $nr^3\ge n^{9\xi}\gg L^5$,
$L\ll U^2\le B$, $B\gg L^2$, and
\[
 hBU^5+L^2\delta_1^4 U^6+LhB^{3/2}(U^2+L)
 \lesssim n^{-5\xi}+L^6n^{-18\xi}+L n^{-1/12+14\xi}=o(1).
\]
Also $\ell/l_0\le L^8 n^{-2\xi}$, so $h\ll\ell\ll l_0\ll1$.
For $S=\lceil C_1h^{-2}L\rceil$, $LS/(\sqrt n B)\lesssim L^2n^{-12\xi}$
and $L^{32}h^{-7}U/(n^2B)\le L^{32}n^{-11\xi}$.
The interval lies in $[n^{-1},n^{-1/5}]$ and $nh^3\ge n^{1/8-3\xi}$.
Also $B\ge C_*L$ eventually and $\Lip B=0$. In particular
$\mathfrak H/(nB)\lesssim(nr^3 B)^{-1}+L^{30}n^{-11\xi}=o(1)$.
For $w=C n^{-1/3}L^2$, the transfer bounds are
\[
 \frac wh\lesssim L^2n^{-1/24+\xi}=o(1),\qquad
 \frac{wU}{hB}+\frac w\ell
 \lesssim L^2(n^{-1/12-17\xi}+n^{-1/4-8\xi})=o(1).
\]

This verifies \eqref{eq:s4-params}, including $w=o(h)$.

Fix $Q_0\ge50$, $C_2>20d+90+Q_0$ and $c'>40C_2$.
Lemma~\ref{lem:quant-sampling} with $\lambda=L^2$ and \eqref{eq:G4}
give counts at $h$, \eqref{eq:s2-G7}, the kernel estimates and transports
within $w$ with failure $\le Cn^C e^{-c'L^2}$, simultaneously on the
size square and the whole $1/1000$ neighborhood, including any one
replacement in $D$. Indeed $nw^3\gtrsim L^6$, and the relative Fourier
test cost at $a=h,w$ is $O(1/(L\sqrt{na^3}))$. The linear Bernstein
term in \eqref{eq:G4} covers twice the kernel supremum divided by sample
size. With these enlarged constants choose $c_*$ small in the dyadic
truncation $T\asymp\min(h^{-2},c_*\delta_1^{-4})$ as in
\eqref{eq:W5}--\eqref{eq:W6}. Together with \eqref{eq:W1} and $L\delta_1^2=o(1)$ these give all of
\eqref{eq:s4-res}, including $\|\psi\|_\infty\le C(L+L^2\delta_1^2/h)$.
For the corrected price $z$ we have $\Pi^*=We^{\Delta z}$,
$W\asymp W^0$, $\min_i\nu_i\ge1/(2n^{10})$ and \eqref{eq:s2-barrier-res}
with $b=C(h+L\delta_1^2)$ and $\|b^*\|_\infty\le1/100$.

In the notation of Section~\ref{sec:3d-deletion} assume
$\|\psi\|_\infty\le5B$. The estimate preceding \eqref{eq:s4-C3}
uses only counts at $h$ to give $\mathfrak p\le CB+C\sqrt{\mathfrak p+L}$,
hence $\mathfrak p\le C B$. The bounded corrections therefore give
range at most $H=C'B$. Set $r_-=n^{-1/6}$, $r_+=l_0$. Uniformly,
\[
 r_-/l_0\le L^8 n^{-1/12-10\xi},\qquad
 hH/r_-\le C n^{-1/24+15\xi},\qquad
 \frac{b l_0}{hH}\le C L^{-5}\le 1/L
\]
since $h/\delta_1^2=nh^4/L^2\le n^{-1/6+4\xi}/L^2$.
Fix $\mathcal F$ in Lemma~\ref{lem:local-osc} with $\gamma_0=1/100$,
$K_0=2$, displacements $\le h/L$ and the \emph{enlarged post-replacement
constants} for counts and \eqref{eq:W5}--\eqref{eq:W6}.
By the bounds above, every sample on this event satisfying
$\|\psi\|_\infty\le5B$ belongs to the same family for all $0<\xi<1/1000$.
Obtain $\alpha>0$ for this family, then fix
$0<\xi<\min(1/1000,\alpha/264)$. Since $B/U^2=n^{22\xi}$,
\[
 B(r_-/l_0)^\alpha\le U^2 L^{8\alpha} n^{22\xi-\alpha/12}=o(U^2).
\]
Restoring the bounded corrections proves \eqref{eq:s4-loc} with
$t=r_-\gg h\sqrt{B+L}$ for both the original and the replaced sample
whenever the respective coarse bound holds.
Counts down to fixed fractions of $r$ follow with the same tails and
replacement stability by $nr^3\ge n^{9\xi}$. In the reverse comparison
for \eqref{eq:s4-C9}, $A'\le2B$ gives $\|\psi'\|_\infty\le2B+o(1)\le5B$.
Thus \eqref{eq:s4-C8} starting at the replaced sample gives $|A-A'|=o(1)$,
excluding $A>3B$.

Finally $n^\xi\gg L^{28/3}$ puts $h_+$ in Theorem~\ref{thm:3d-rect-log}.
There $B_{\rm old}(h_+)=O(L+L^8 n^{1/12-2\xi})=o(B)$, hence
$A(h_+)\le B/2$ including the $O(L)$ net cost, with failure $O(n^{-Q_0})$.
Theorem~\ref{thm:3d-split} gives absolute log bounds $O(B)$ and
$\|\psi\|_\infty\le A+o(1)\le5B$ throughout with the same failure order.
By Borel--Cantelli these bounds and \eqref{eq:s4-loc} hold eventually
almost surely. With $W_2\le w=o(h)$ and simultaneous sampling at $h,r$
we may apply Proposition~\ref{prop:local-avg} at $r=h/U$.
Above $h_+$ use Theorem~\ref{thm:3d-rect-log} since
$nh^{24/7}\ge n^{24\xi/7}$. Outside the square use Lemma~\ref{lem:dense-side}
and \eqref{eq:s2-winf} since $7/24+\xi<1/3$.

\subsection{Completion of the upper bound}

\begin{proof}[Proof of Theorem~\ref{thm:main-upper}]
Restore the notation of Section~\ref{sec:intro}, with $n=\min(N,M)$.
Intersect the probability-one events above for the fixed problem.
Split any sequence with $n\to\infty$, $h\to0$ and
$h\ge n^{-1/(2p_d)-\xi}$ eventually into three regimes. Within the size square $\max(N,M)\le n^{10}$, Proposition~\ref{prop:local-avg}
applies in the window for local oscillation $n^{-1/(2p_d)-\xi}\le h\le n^{-1/(2p_d)+\xi}$ by Sections~\ref{subsec:other-endpoints}
and~\ref{subsec:ordinary-endpoint}. Above this window in the square, use Section~\ref{subsec:other-endpoints} in the
plane, Theorem~\ref{thm:3d-rect-log} for ordinary sampling in dimension three and Theorem~\ref{thm:prelim-positive} in all
remaining cases. For $\max(N,M)>n^{10}$ apply Lemma~\ref{lem:dense-side}, transposing if needed. In each regime the Schur
criterion of Proposition~\ref{prop:preliminaries}\textup{(vi)} gives the limit. Hence for every fixed $k\ge1$,
$g=1-\sigma_{k+1}(Q)^2$ satisfies $g/\varepsilon\to\lambda_k^\Neu/2$
and $(1-\sigma_{k+1}(Q))/\varepsilon\to\lambda_k^\Neu/4$ in either orientation.
For uniform weights the block identity in Proposition~\ref{prop:preliminaries}\textup{(i)} gives
\[
 \frac{N+M}{2\varepsilon}\lambda_{k+1}(H)
 =\frac{g/\varepsilon}{1+\sqrt{1-\zeta_{N,M}g}}
 \longrightarrow\frac{\lambda_k^\Neu}{4}
\]
uniformly in aspect ratio since $0\le\zeta_{N,M}\le1$.
For importance weights Proposition~\ref{prop:ordinary-hessian} gives
\eqref{eq:s2-proposal}, with $\Lambda_k(N/(N+M))/4$ in place of
$\lambda_k^\Neu/4$ even when the size ratio has no limit.

The same event covers all data-dependent triples. Since $\varepsilon=h^2$,
\[
 \liminf\frac{\log n}{\log(1/\varepsilon)}\ge p_d
 \quad\Longrightarrow\quad
 \limsup\frac{\log(1/h)}{\log n}\le\frac1{2p_d}
 \quad\Longrightarrow\quad
 h\ge n^{-1/(2p_d)-\xi}\quad\text{eventually}.
\]
For every fixed $q_d\le0$, a positive lower limit of
$n\varepsilon^{p_d}/(\log n)^{q_d}$ gives
$p_d\log(1/\varepsilon)\le\log n-q_d\log\log n+O(1)$,
which implies the first condition.
\end{proof}

\section{Notched slit-cone geometry, angular spectrum, and local toolkit}\label{sec:slit-toolkit}

For Theorem~\ref{thm:main-lower} fix $0<a_0<1/2$ ($a_0<0.001$ in dimension
three), then a small aperture $\kappa$. Put $B_t=B(0,t)$,
$A=\kappa^{-1/10}$, $\epsilon_\kappa=A\kappa=\kappa^{9/10}$,
$\delta_\kappa=\kappa^2$, $\xi_0=a_0/8$ and $t_\kappa=(1-\xi_0)/(A-\xi_0)$.

\subsection{Scale-one slit-cone geometry and uniform two-wing charts}

In depth, lateral and transverse coordinates $x=(r,l,v)$ (omit $v\in\R^{d-2}$
in the plane; see Figure~\ref{fig:slit-counterexample}) set $D_0=\R^d\setminus\{r\ge0,l=0\}$. Form $D_\kappa^0$ by removing
$\{r\ge-\epsilon_\kappa|v|,\ |l|\le g_{\epsilon_\kappa}(r,v)\}$. For $r\ge0$ put
$g_{\epsilon_\kappa}=\epsilon_\kappa(r+|v|\eta(r/|v|))$ ($\epsilon_\kappa r$
at $v=0$), with smooth $\eta$ one near zero, zero from 4 on,
$-1/2\le\eta'\le0$. For $-\epsilon_\kappa|v|\le r<0$ put
$g_{\epsilon_\kappa}=\epsilon_\kappa|v|f_{\epsilon_\kappa}(r/(\epsilon_\kappa|v|))$.
To form $f_{\epsilon_\kappa}$ integrate
from $-1$, blending $c/(2\sqrt{1+t})$ smoothly into $\epsilon_\kappa$ before
$-1/2$. An interior bump of bounded positive amplitude makes the derivative
integrate to one for small $c,\kappa$. Thus
$f'_{\epsilon_\kappa}\gtrsim\epsilon_\kappa$, $f_{\epsilon_\kappa}=1+\epsilon_\kappa t$
near zero and the rounded back is $r=-\epsilon_\kappa|v|+l^2/(c^2\epsilon_\kappa|v|)$.
Hence $\ang=D_\kappa^0\cap S^{d-1}$ is smooth. Unit annulus charts of radius
$c'\epsilon_\kappa$ are uniformly smooth after scaling since $|v|\gtrsim1$ at
the cap and transition, with faces $\gtrsim\epsilon_\kappa$ apart elsewhere.
At depth $R$ replace the half-width for $r\ge0$ by
\begin{equation}\label{eq:s6-Dg1}
 \min\{g_{\epsilon_\kappa}(r,v),\,\kappa R G_\kappa(r/R)+2\epsilon_\kappa|v|_1\},
 \qquad G_\kappa(t)=
 \begin{cases}
 1+\xi_0(t-1),&t_\kappa\le t\le1,\\
 1+(2A-1)(t-1),&1<t\le2,\\
 At,&\text{otherwise}.
 \end{cases}
\end{equation}
The branches match at $t_\kappa,1,2$. Changes require $t_\kappa R<r<2R$,
$|v|_1<r-RG_\kappa(r/R)/A\le R$, hence lie in $B_{3R}$. Let $D_\kappa$ be the
infinite cone modified at $R=1$. The tips are $RP,RQ$ with $P=(1,\kappa,0)$,
$Q=(1,-\kappa,0)$. For $|r/R-1|,|v|_1/R<1/20$ the second width applies,
a maximum of affine functions over both branches and transverse signs.
Each wing is convex there. Outward normals have pairwise dot products
$\ge1-C_d\epsilon_\kappa^2$, so stepping opposite one respects all walls.
A ball of radius $c\kappa R$ centered on that wing excludes the other,
gives artificial faces fixed relative slack and contains a comparable
interior ball by moving laterally inward.

Depth slopes $\gtrsim_{a_0}\kappa$ and transverse slopes $O_d(\epsilon_\kappa)$
on $r\ge0$ give one inverse Lipschitz wall $r=\mathcal G(l,v)$, even for
disjoint depth intervals accumulating at zero. For $l>0$, $\mathcal G_l\ge0$
and $|\nabla_v\mathcal G|\le C_d(1+\mathcal G_l)$ by inversion, using
$O_d(\epsilon_\kappa(1+1/f'_{\epsilon_\kappa}))$ on the cap. In
$(p,q)=(r+l,l-r)$ this wing is an epigraph with
\[
 \partial_p q=(1-\mathcal G_l)/(1+\mathcal G_l)\in[-1,1],\qquad
 |\nabla_v q|=2|\nabla_v\mathcal G|/(1+\mathcal G_l)\le C_d.
\]
The edge $q=-p$ joins at $p=-\epsilon_\kappa|v|$. Reflect for $l<0$.
These uniform charts tend locally to half-space charts with a.e.\
differential convergence off $r=0$ as $\kappa\downarrow0$.
The omitted thickness in $B_t$ is $O_d(\epsilon_\kappa t)$, and vertical
integration gives boundary strip volume $\le C_\kappa u t^{d-1}$ for $u\le t$.

Uniform ball volume fractions follow, and reflection after cutoff gives
local Sobolev estimates and Rellich compactness. For Poincar\'e use mapped
half-balls covering both wings in $B_t$ inside $B_{Ct}$. Compare means
on overlaps with a radius-$ct$ ball crossing $l=0$ behind the slit, where
interior limits agree. This works also for $R/t\to0$ at fixed aperture.
In smooth flattened charts Hestenes's $C^{1,1}$ extension
$3H(x',-t)-2H(x',-2t)$ for $t<0$ matches values and gradients since $3-2=-3+4=1$.

In $B_1\cap D_\kappa^0$ for $d\ge3$ round the seam outside $B_{1/2}$ by
taking the maximum of $|x|-1$ and signed angular distance (constant deep
inside), mollifying the absolute value by a small even bump. Convex
combinations of nonzero orthogonal gradients never vanish, and radial
monotonicity preserves connectedness.
Keep straight planar kinks. In higher dimensions smooth previous changes
by convolving $\mathcal G$ in $(l,v)$ at radius $u$ with cutoff one near
kinks, transition width $t\gg u$. Value error $O_\kappa(u)$ and extra slope
$O_\kappa(u/t)$ do not accumulate since neighborhoods at distances
$\asymp_\kappa R$ from zero can be disjoint. Allow arbitrarily small volume
errors and smooth densities within the positive bounds.
Call the closed finite prefix $D$, conical in $B_{r_0}$, and its enlargement
$D_R$. Integrate over interiors, $\Omega=\operatorname{int}D_R$,
$R^{-1}\Omega\cap B_{r_0/R}=D_\kappa\cap B_{r_0/R}$.
Take sample limits at fixed prefix, density and aperture (constants $C_D$)
before $\kappa\downarrow0$.

Fix $e>0$ small depending on $d$ and $0\le\omega\le1$ smooth, supported
where $|r-1|,|l|,|v|_\infty<2e$, equal to one at half these widths, all
inside the convex charts. With $c(x,y)=|x-y|^2/2$ we use
\[
 c_\kappa=c+\kappa^{3/2}\omega(x)\omega(y)\1_{\{l_x l_y<0\}},\qquad
 c_R(x,y)=R^2c_\kappa(x/R,y/R)=c(x,y)+P_0(x,y).
\]
This auxiliary penalty $P_0$ will be removed before concluding
Theorem~\ref{thm:main-lower}. On its support $|x-y|\gtrsim\kappa R$, so
$|\nabla P_0|\le C\kappa^{3/2}R\le C\sqrt\kappa|x-y|$ on the domain.
Smooth interpolation of signs inside the gap preserves separation up to
a factor with $\|\nabla^jP_0\|_\infty\le C_{\kappa,j}R^{2-j}$ in space.
Use $\varepsilon=h^2$, $\tau=\varepsilon/2=h^2/2$, so
$e^{-c/\tau}=e^{-|x-y|^2/h^2}$.

\subsection{Bounded-density angular conductivity contrast and spectral gap}

Measure $\theta$ from the positive lateral face through the planar sector
of length $4L_\kappa=2\pi-2\arctan\epsilon_\kappa$. Uniform density gives
$\pi/(4L_\kappa)\to1/2$. For arbitrarily small $a_0$ exploit
$0<\rho_{\min}\le\rho\le\rho_{\max}<\infty$.
Small positive transmission exponents for multimaterial sectors are classical
\cite[Theorem~8.1(iii)]{costabel1999singularities}. We specify the contrast
and compute the first two Neumann frequencies because both enter the aperture limit.
Before normalization put
$w_\kappa=1$ on outer quarters and additions, $w_\kappa=c_*=\tan^2(\pi a_0/2)$
on the middle half. Solve $-(w_\kappa\Phi')'=\lambda^2 w_\kappa\Phi$ with
\[
 a=\frac{\pi a_0/2}{L_\kappa},\qquad
 \Phi_\kappa(\theta)=
 \begin{cases}
 \cos(a\theta),&0\le\theta\le L_\kappa,\\
 \cot(aL_\kappa)\sin(a(2L_\kappa-\theta)),&L_\kappa\le\theta\le2L_\kappa .
 \end{cases}
\]
Extend oddly about $2L_\kappa$. Values match, end derivatives vanish
and $w_\kappa\Phi_\kappa'$ agrees across rays since
$\sin(aL_\kappa)=c_*\cot(aL_\kappa)\cos(aL_\kappa)$.
Midpoint Dirichlet (odd) or Neumann (even) data give
$\tan^2(\lambda L_\kappa)=c_*$ or $\sin(2\lambda L_\kappa)=0$.
Thus $\lambda_1=a\to a_0$, $\lambda_2=\pi/(2L_\kappa)>1$.
Compactness gives completeness.

At $L_\kappa=\pi/2$ denote the limits by $w,\Phi$, independent of $v$.
Then $H_z=z(r^2+l^2)^{a_0/2}\Phi(\arg(r,l))$ on $D_0$ has gradients
$\pm za_0 e_r$ on the two faces at depth one. In $d\ge3$ smoothly interpolate
$w_\kappa$ on the sphere in $r/\epsilon_\kappa$ between $c_*$ and one,
matching $w$ for $|r|\ge2\epsilon_\kappa$ with order-$j$ cost
$C_j\epsilon_\kappa^{-j}$. Extend homogeneously, giving one near the tips.

Write angular eigenvalues as $\lambda_j(\lambda_j+d-2)$, $\lambda_j\ge0$.
For $d\ge3$ let $u=|x|^\lambda\phi(x/|x|)$ be a homogeneous weak Neumann
$w$-harmonic mode on $D_0$ of degree $0<\lambda<1$.
Since $D_0$ and $w$ are invariant under edge translations in $v$,
tangential difference quotients solve the same weak Neumann equation.
Their $L^2$ norms on annuli are bounded by the $L^2$ norm of $\partial_{v_i}u$
on larger annuli. Caccioppoli's inequality thus bounds them in $H^1$ on
smaller annuli, so $g=\partial_{v_i}u$ belongs to $H^1$ there and solves
the same equation. Since $g$ is homogeneous of degree $\lambda-1$,
separation of radial and angular variables gives its angular factor in
$H^1(D_0\cap S^{d-1})$ the eigenvalue $(\lambda-1)(\lambda+d-3)<0$.
Nonnegativity of the angular quadratic form forces $g=0$.
Thus $u$ is independent of $v$ and the planar transmission calculation
applies. Hence $a_0$ is simple and alone in $(0,1)$ on the product slit,
and $v_j$ gives frequency
one. Extend angular functions with degree zero to $1/2<|x|<2$.
Wing compactness on $3/4<|x|<3/2$ preserves degree zero and agreement
across the back, also on the limiting slit. Strong $L^2$ convergence
and a.e.\ weight convergence (extended by zero) preserve norms.
Complete squares against interior fields and exhaust for the lower bound.
Restrict finite-dimensional slit trials for the reverse by dominated convergence.
Thus min--max gives $a=\lambda_1\to a_0$,
$\lambda_2>0.99$ eventually. Normalize $|x|^a\Phi_\kappa\to H_1$ in annular
$L^2$, so $I_\kappa=\int_{\ang}w_\kappa\Phi_\kappa^2\asymp1$.
For finitely many modes weak convergence
and convergence of energies imply strong convergence of zero-extended
weighted gradients along subsequences.

\begin{lemma}[Exterior mode classification]\label{lem:s6-ext-modes}
Let $u\in H^1_{\rm loc}(D_0\setminus\overline B_4)$ be weakly Neumann
$w$-harmonic there, with zero net weighted flux across $\partial B_4$ if $d=2$.
Suppose
\[
 \int_{D_0\cap(B_T\setminus B_4)}w|\nabla u|^2\le CT^{d-2+2\lambda}
 \qquad(T\ge8),\qquad \lambda<\lambda_2(0)=1 .
\]
Then for unique $c,z\in\R$,
\[
 u=c+zH_1+u_{\rm dec},\qquad
 T^{-2}\int_{D_0\cap\{T/3<|x|<4T\}} |u_{\rm dec}|^2w
 =\begin{cases}O(T^{2-d})&d\ge3,\\ O(T^{-2a_0})&d=2\end{cases}
 \qquad(T\to\infty).
\]
In particular $u=c+u_{\rm dec}$ if the growing coefficient vanishes.
The same expansion and bounds hold at fixed small $\kappa$ on
$D_\kappa\setminus\overline B_4=D_\kappa^0\setminus\overline B_4$ with
$w_\kappa$, $\lambda<\lambda_2(\kappa)$, $a$ in place of $a_0$ and
$|x|^a\Phi_\kappa(x/|x|)$ in place of $H_1$.
\end{lemma}
\begin{proof}
Write $\varrho=|x|$ and use $w$ for the weight of either cone. On compact
radial intervals in $(4,\infty)$ the energy bound gives $H^1$ up to the
faces by annular Poincar\'e applied to truncations with mean taken on an
interior ball. Take an orthonormal Neumann eigenbasis $(\phi_m)_{m\ge0}$
in angular $L^2(w)$ with eigenvalues $\mu_m=\lambda_m(\lambda_m+d-2)$
in nondecreasing order. Here $\phi_0$ is constant and $\phi_1$ is the
normalized first angular factor. Expand $u=\sum_{m\ge0} c_m(\varrho)\phi_m$,
$c_m(\varrho)=\int u(\varrho,\theta)\phi_m(\theta)w(\theta)\,d\theta$.
Testing with $\phi_m$ times a smooth compactly supported radial function
gives the radial equation and hence its solutions
\[
 (\varrho^{d-1}c_m')'=\mu_m\varrho^{d-3}c_m,\qquad
 c_m=A_m\varrho^{\lambda_m}+B_m\varrho^{2-d-\lambda_m}\quad(m\ge1).
\]
The zero mode is $A_0+B_0\varrho^{2-d}$ for $d\ge3$ and
$A_0+B_0\log\varrho$ for $d=2$. The constant $\varrho^{d-1}c_0'$
is the flux times $\phi_0$, so $B_0=0$ in the plane.
If $m\ge2$ and $A_m\ne0$, the angular energy on $[T/2,T]$ is at least
$\mu_m\int_{T/2}^T |c_m|^2\varrho^{d-3}d\varrho
\gtrsim_m |A_m|^2 T^{d-2+2\lambda_m}$ for large $T$, contradicting growth.

Subtract $A_0\phi_0=c$ and $A_1\varrho^{\lambda_1}\phi_1=zH_1$,
using the corresponding first mode at fixed aperture. Orthogonality and
the distinct radial powers determine $c,z$ uniquely. Fix an $L^2$ trace
at $b>4$. Each remaining power has exponent at most $-\nu$, where
$\nu=d-2$ for $d\ge3$ and $\nu=\lambda_1$ for $d=2$.
Thus for $\varrho\ge b$ Parseval gives
$\|u_{\rm dec}(\varrho,\cdot)\|_{L^2(w)}^2
\le(b/\varrho)^{2\nu}\|u_{\rm dec}(b,\cdot)\|_{L^2(w)}^2$.
Radial integration and division by $T^2$ give $O(T^{d-2-2\nu})$ as claimed.
On the full punctured cone the same radial equations continue to zero,
where finite energy excludes every decaying power.
\end{proof}

For $\varrho=|x|$ set $H=\varrho^k\Phi_\kappa(x/\varrho)$, $k\in\{a,2-d-a\}$.
Uniformly up to each wall and piecewise in the plane, for every fixed integer $j\ge0$,
\begin{equation}\label{eq:s6-D1}
 |\nabla^j H|\le C_{\kappa,j}\varrho^{k-j},\qquad
 C_{\kappa,j}\le C(d,a_0,j)\epsilon_\kappa^{-j}.
\end{equation}
For $j\le2$ one may take a common $C=C(d,a_0)$ before $\epsilon_\kappa^{-j}$,
uniform in $\kappa$. The planar formula gives these estimates directly.
In $d\ge3$ test $H$ by $\zeta^2|H|^{p-2}H$ on a unit annulus.
Young gives for radial cutoffs
$\|\nabla(\zeta|H|^{p/2})\|_2^2\le Cp^2\|\nabla\zeta\|_\infty^2\int_{\supp\zeta}|H|^p$.
Wing Sobolev iteration with $p_j=2(d/(d-2))^j$ and geometric losses gives
a uniform supremum since $\sum(j+1)/p_j<\infty$. Flatten at scale
$c\epsilon_\kappa$. The tangential difference equation for coefficients $a^{ij}$
has source $-\partial_i((D_t a^{ij})\partial_j H(\cdot+t))$.
Cutoff tests absorb the quotient gradient at the preceding $H^1$ cost.
Iterate from the energy test of $H$, then solve for $a^{dd}\partial_{dd}H$
and differentiate in increasing normal order. Embed above order $d/2+j$,
extend and rescale for \eqref{eq:s6-D1}, likewise for each fixed mode.

\subsection{A singular Neumann test and the first-mode projection}

\begin{lemma}\label{lem:s6-singular-test}
\textup{(i)} For symmetric uniformly elliptic $\mathsf A$ on $D$ equal to $w_\kappa I$
in $B_{r_0}\cap D$, there is a Neumann harmonic $F_D=S+Z$ off zero,
$Z\in H^1(D)$, $S=\zeta(\varrho)\varrho^{2-d-a}\Phi_\kappa$ with smooth
cutoff supported there, one near zero. For smooth $\psi$ rising from zero
to one on $[1,2]$, constant elsewhere, set
$F_v=Z(0)+\psi(\varrho/v)(F_D-Z(0))$ for $v\ge4R$ small enough that
$\zeta=1$ on $B_{2v}$. Extend $F_v$ by $Z(0)$ into the notch. For $H\in H^1(\Omega)$,
\begin{align}
 \mathcal P_v(H)&=-v^{-a}\int_1^2\!\!\int_{\ang} w_\kappa\Phi_\kappa H(vt,\theta)
 t^{1-a}\big[\psi''(t)+(3-d-2a)\psi'(t)/t\big]\,d\theta\,dt,\label{eq:s6-A6}\\
 \int_\Omega\mathsf A\nabla F_v\cdot\nabla H
 &=\mathcal P_v(H)+\mathcal Q_v(H),\quad
 \mathcal Q_v(H)=\int_{v<\varrho<2v}(H-c')Q_v\,dx,\quad
 |Q_v|\le C_D v^{a-2},\label{eq:s6-A7}\\
 \mathcal P_v((z\varrho^a+z_-\varrho^{2-d-a})\Phi_\kappa)
 &=(d-2+2a)z I_\kappa .\label{eq:s6-A8}
\end{align}
Here $c'$ is arbitrary and the tensor on the addition is immaterial.
The projection in \eqref{eq:s6-A6} only needs annular $L^2$ data and
annihilates constants by angular orthogonality.

\textup{(ii)} In the plane take $\mathsf A=w_D I$ as in
Section~\ref{sec:fluct-outer}. For sufficiently large fixed $J_D$ and
$R=o(L^{-J_D})$, there is a $Z_n$ frozen at the kinks, including zero,
with $\|Z_n-Z\|_{H^1(D)}=o_D(L^{-4})$ and piecewise
$\|Z_n\|_{C^2}\le C_D L^{C_D}$. The frozen test
$F_v^{\rm fr}=\psi(\varrho/v)S+Z_n$, extended constantly into the notch,
satisfies
\[
 \int_\Omega w_D\nabla F_v^{\rm fr}\cdot\nabla H
 =\mathcal P_v(H)+\int_D w_D\nabla(Z_n-Z)\cdot\nabla H ,
\]
where $w_D$ is extended by one on the addition.
\end{lemma}
\begin{proof}
Off zero $f_0=-\divg(\mathsf A\nabla S)$ is bounded on the cutoff annulus,
zero elsewhere and centered by angular orthogonality and flux matching.
Poincar\'e and Riesz solve $\int_D\mathsf A\nabla Z\cdot\nabla H=-\int_D f_0 H$
modulo constants. Center $F_D$ under $\mu_D=w_D\,dx/Z_D$, $Z_D=\int_D w_D$
for the prefix weight $w_D$. Its singularity is integrable, of infinite
energy and, for $d=2,3$, in $L^2$ since $\int_0^c t^{3-d-2a}dt<\infty$.
Thus $\sigma_D=\|F_D\|_{L^2(\mu_D)}>0$ there.

Near zero the coefficients of $Z$ solve
$(\varrho^{d-1}z_j')'=\lambda_j(\lambda_j+d-2)\varrho^{d-3}z_j$,
with powers $\lambda_j,2-d-\lambda_j$ ($1,\log\varrho$ for the planar
zero mode). Finite energy removes singular terms. Parseval from a fixed
trace bounds the annular root mean square of $Z-Z(0)$ by $C_D\varrho^a$,
hence $|\nabla^j(Z-Z(0))|\le C_{D,j}\varrho^{a-j}$ by scaled regularity.
Radial differentiation gives \eqref{eq:s6-A7} since $d-1+2(2-d-a)=3-d-2a$.
Cutting $Z-Z(0)$ yields $Q_v$, centered by the constant test. Only the
first mode contributes to $\mathcal P_v$. Its decaying integrand is a
multiple of $(t^{3-d-2a}\psi')'$. The growing multiplier of $zI_\kappa$ is
$-\int_1^2[t\psi''+(3-d-2a)\psi']dt=-[-1+(3-d-2a)]=d-2+2a$.

For the planar weight $\mathsf A=w_D I$ of Section~\ref{sec:fluct-outer},
separate likewise at old kinks, where the weight is constant on each sector. Frequencies
grow linearly and piecewise angular derivatives polynomially by the interval
equation. Cauchy--Schwarz on the trace and the geometric radius ratio give
normal convergence after differentiation off the vertex and local bounds
$|\nabla^j(Z-Z(\text{vertex}))|=O_D(t^{\lambda-j})$ at distance $t$, $\lambda>0$.
Reflect evenly at Neumann sides. At interfaces fold the lower solution
onto the upper. Their difference has zero trace and their weighted sum
zero normal derivative, giving odd and even harmonic extensions.
At circle endpoints first invert through the unit circle, preserving
Dirichlet energy and angular weight to continue the weak equation.

For \textup{(ii)} freeze $Z$ at its vertex value within $L^{-J_D}$ of each
kink, transitioning smoothly by twice that radius. The squared gradient
cost is $O_D(L^{-2J_D\lambda})$ with $\lambda$ the smallest local positive
frequency. The derivative bounds give the claimed piecewise $C^2$ estimate.
Since $Z_n$ is constant near the addition, the computation of
\eqref{eq:s6-A7} for $F_v^{\rm fr}$ leaves $\mathcal P_v$ unchanged and
replaces $\mathcal Q_v$ by the stated integral.
\end{proof}

\subsection{Local estimates and a four-step bootstrap}

Take $N,M\asymp n$, masses $\asymp n^{-1}$, $s_n=n^{-1/d}$,
$\sigma_n=n^{-1/2}$, $q=h\sqrt L$, $m_0=d/2-1+a$.
Work on the transport event $\mathcal E_{\rm tr}$ of
Lemma~\ref{lem:quant-sampling}\textup{(ii)}
with $\lambda=\log m$. For any prescribed $Q>1$ the union over both lists
and $m\in[n,2n]$ costs $O_D(n^{1-Q})$ in failure probability, uniformly in
$R$ by the common chart and density bounds. The same estimate holds over
any fixed enlargement of this size window. By \eqref{eq:s2-winf} take maps
$T_X,T_Y$ from $\mu$ to $\alpha,\beta$ of displacement at most $w_n=C_Ds_n L^2$.
Assume $w_n\ll h\ll R$ by powers and density proportional to
$w_\kappa$ near zero. Write the auxiliary optimum as
\begin{equation}\label{eq:s6-A2}
 J=\frac{d\pi}{d\alpha\,d\beta}=e^{(U+V-c_R)/\tau},\quad
 U(x)=-\tau\log\!\int e^{(V-c_R(x,\cdot))/\tau}d\beta,\quad
 \nabla U(x)=K_x[x-Y+\nabla_xP_0],
\end{equation}
where $K_x=J(x,\cdot)\beta$, and transpose for $V$.
Leading constants are uniform. Restrict ball norms to $\Omega$.

\begin{lemma}\label{lem:s6-toolkit}
\textup{(a)} In \eqref{eq:s6-A2}, for
$E(\ell)=\int(\1_{B_\ell}(x)+\1_{B_\ell}(y))|x-y|^2\,d\pi$ take prices
$(F_X,F_Y)=(U,-V)$, $\mathfrak e(\ell)=\sqrt{E(\ell)}$, $g_\ell=q$.
For relative energy write $\pi_{ij}=W_{ij}e^{u_{ij}}$,
$u_{ij}=p_X(X_i)-p_Y(Y_j)$, $W_{ij}\le C a_i b_j G_h(X_i-Y_j)$.
Take $(F_X,F_Y)=\tau(p_X,p_Y)$ and define $\mathfrak e(\ell)^2$ by replacing
$|x-y|^2d\pi$ in $E(\ell)$ by $h^2u(e^u-1)dW$.
Assume $|\sum W(e^u-1)\Delta z|\le\sum W b_{ij}^*|\Delta z|$,
$0\le b_{ij}^*\le c$ small, $\sum_{B_{3\ell}^2}W(b_{ij}^*)^2\le b_\ell^2\ell^d$.
Use $g_\ell=h b_\ell$ and polynomial price bounds in one gauge.
The physical potentials admit affine interpolants satisfying
\eqref{eq:s6-A11} and the convex gradient diameter and transfer bounds
\eqref{eq:s6-A12}--\eqref{eq:s6-A13}.
Call a pair active if at least one endpoint is sampled and $J\ge n^{-J_0}$.
Take $J_0=120$ unless a larger fixed exponent is needed for the tails.
For two active pairs \eqref{eq:s6-A15} requires only the anchor to be
fully sampled. For small $\ell\ge2R$, assume $E(C_0\ell)\le c\ell^{d+2}$
with $C_0$ large and $c,\kappa,q/\ell$ small. Then \eqref{eq:s6-A14} holds
and active pairs meeting $B_{2\ell}$ have length $<\ell/8$.
Under this localization either energy satisfies the annular Caccioppoli
estimate, with $\mathcal A_\ell=B_{3\ell}\setminus B_{\ell/2}$,
\begin{equation}\label{eq:s6-A16}
 \mathfrak e(\ell)^2\le Cg_\ell^2\ell^d+
 \frac C{\ell^2}\left(\int_{\mathcal A_\ell}|F_X-c'|^2d\alpha+
 \int_{\mathcal A_\ell}|F_Y-c'|^2d\beta\right)+O_D(n^{-J_1'}).
\end{equation}
Here $c'$ is arbitrary, $J_1'$ prescribed by increasing $J_0$.

\textup{(b)} Let $\ell\ge2R$ tend to zero. At fixed prefix and aperture
require $R/\ell\to0$. Alternatively take $\kappa\downarrow0$ diagonally,
with $\ell/r_0\to0$ and prefix errors vanishing first.
Assume localization on every fixed enlargement and density
proportional to $w_\kappa$ in the cone. Assume \eqref{eq:s6-A17}--\eqref{eq:s6-A18}
for some $E_0$ at least inverse polynomial. Thus $E_0=o(\epsilon_\kappa^2\ell^{1+d/2})$,
$\mathfrak e(T\ell)\le C_T E_0$ and $g_{T\ell}\ell^{d/2}=o(E_0)$ for each fixed $T\ge1$.
For relative prices ($d\ge3$) require interpolants $H_i$, $i=X,Y$,
with $t=T\ell$, $e_t=\mathfrak e(C_0t)$ and norms on $B_t$ satisfying
\[
 \|\nabla H_i\|_2+h^{-1}\|F_i\circ T_i-H_i\|_2\le C e_t,\qquad
 \|H_X-H_Y\|_1\le C(h t^{d/2}e_t+e_t^2).
\]
For $H_*=(H_X+H_Y)/2$ require also
$\int w_\kappa\nabla F\cdot\nabla H_*=o(E_0\ell^{-m_0})$ for
$F=\ell^{2-d-a}H(\cdot/\ell)$, with $H$ any fixed angular mode times a
smooth radial cutoff compactly supported outside $\overline B_4$, or on any punctured
annulus if $R/\ell\to0$.

Take $\mathcal U=U_*=(\widetilde U-\widetilde V)/2$ for physical prices
and $\mathcal U=H_*$ for relative prices.
In units $\ell,M_\ell=E_0\ell^{1-d/2}$ the transported prices and interpolants
converge subsequentially modulo a common constant to $u$ in local $L^2$,
with weak gradient convergence for the interpolants. For the limiting weight,
$u$ is Neumann harmonic outside $\overline B_4$ with zero planar flux,
and on the punctured cone if $R/\ell\to0$.
If $C_T\le C'T^{d/2-1+\lambda}$ with $\lambda<\lambda_2(\kappa)$ at fixed
aperture or $\lambda<1$ on the slit limit, Lemma~\ref{lem:s6-ext-modes}
gives its expansion. A zero growing coefficient implies \eqref{eq:s6-A19}
along that subsequence.
\end{lemma}
\begin{proof}
\textup{(a)} \emph{Interpolation.} For $a_x=T_Xx$, $p_a(z)=U(a)+\nabla U(a)\cdot(z-a)$
set $\widehat U(x)=U(a_x)$, $\widetilde U(x)=\int\eta_{w_n}(x,y)p_{a_y}(x)dy$
with a smooth bump of radius $w_n$, positive on the inner half and normalized
over $\Omega$. Differentiating \eqref{eq:s6-A2} in space gives
$D^2U=K_x D^2_{xx}c_R-\tau^{-1}\Cov_{K_x}(\nabla_x c_R)\preceq C_\kappa I$.
The two tangent inequalities yield, for $|x-y|\le w_n$,
$|p_{a_y}(x)-p_{a_x}(x)|\le Cw_n|\nabla U(a_y)-\nabla U(a_x)|+C_\kappa w_n^2$.
Subtract $p_{a_x}(x)$ against the differentiated bump. Its bounds
$Cw_n^{-d-j}$ in orders $j=0,1$, Fubini, Jensen and the score and penalty
bounds give for $\ell\gg w_n$, also for $V$,
\begin{equation}\label{eq:s6-A11}
 \|\nabla\widetilde U\|_{2,B_\ell}
 +w_n^{-1}\|\widetilde U-\widehat U\|_{2,B_\ell}
 \le C\sqrt{E(2\ell)}+C_\kappa w_n\ell^{d/2}.
\end{equation}
For smooth convex $f$, $L^1$ Poincar\'e and $|D^2f|\le\Delta f$ bound
the mean deviation of $\nabla f$ on $B(x,2v)$ by the first right side below.
Monotonicity preserves half any deviation in $B(x,v)$ on a cone about it
of radius $v$ and half-angle $\pi/3$. Hence
\begin{align}
 \diam\nabla f(B(x,v))&\le C v^{1-d}\int_{B(x,3v)}\Delta f,\label{eq:s6-A12}\\
 \int_{E'\cap\Omega}|\nabla U\circ T_X-\nabla\widetilde U|
 &\le C_D w_n\left(|E'_{Cw_n}|+\int_{E'_{Cw_n}}\Delta f\right),
 \quad f=C_\kappa|x|^2/2-U .\label{eq:s6-A13}
\end{align}
For \eqref{eq:s6-A13} integrate \eqref{eq:s6-A12} in the bump formula,
using ambient neighborhoods of measurable $E'$. This works also with
$\nabla U$ replacing $\nabla\widetilde U$. Under the energy bound,
\begin{equation}\label{eq:s6-A14}
 \sup_{B_{3\ell}}|\nabla f|\le C_\kappa\ell,\qquad
 \int_{B_{2\ell}}\Delta f\le C_\kappa\ell^d .
\end{equation}
Indeed the thin band allows a finite directional net of balls of radius
$c'\ell$ in $\Omega\cap B_{12\ell}$ with projection $>5\ell$ in each
required direction. Each has mass $\gtrsim\ell^d$ by transport, hence an
atom with $|\nabla U|\le\ell$ by score and energy. Use monotonicity against
the anchor in the direction of $\nabla f$ and integrate against a cutoff.

\emph{Localization.} With a sampled endpoint $J\le Cn$ by reciprocity, so
$U+V-c_R\le Cq^2$, with reverse bound on active pairs. Inactive mass is
$\le n^{-J_0}$. Cross an active pair with a fully sampled active anchor.
Both crossed pairs have a sampled end, so cancellation of prices gives
\begin{equation}\label{eq:s6-A15}
 (x_1-x_2)\cdot(y_1-y_2)\ge-C_{J_0}q^2-C\kappa^{3/2}R^2 .
\end{equation}
For $x_1\in B_{2\ell}$ take a fully sampled active anchor of length $\le\ell$
in the ball for direction $y_1/|y_1|$, increasing $J_0$ if necessary.
The product is $\le C\ell^2-c'\ell|y_1|$, so both points lie in a fixed
enlargement. At distance $D'\ge\ell/8$ the omitted thickness
$O(\epsilon_\kappa\ell)$ leaves a ball of radius $c'\ell$ within $D'/8$ of
their midpoint. Energy supplies an active anchor of length $\le D'/8$
there, making the product $\le-c'(D')^2$, impossible. Transpose likewise.

\emph{Annular estimate.} Let $\chi=\eta^2$, $0\le\eta\le1$, one on $B_\ell$,
zero off $B_{2\ell}$, $|\nabla\eta|\le C/\ell$. The coupling
$\gamma=(T_X,T_Y)_\#\mu$ of the common law has cost $O(w_n^2)$ per pair,
since $2w_n\ll\kappa R$. Marginal cancellation gives
\[
 \tfrac12\int(\chi_x+\chi_y)|x-y|^2d\pi
 \le Cq^2\ell^d+O_D(n^{-J_0})-
 \int(\chi_x-\chi_y)(U(x)-V(y)-2c')\,d(\pi-\gamma).
\]
Indeed $(\chi_x+\chi_y)(U+V)=2\chi_x U+2\chi_y V-(\chi_x-\chi_y)(U-V)$.
Use both slack bounds, clipping $c'$ to the price range, bounded in an
anchored gauge by \eqref{eq:s6-A2}. Cutoff differences on active and
comparison pairs require both ends in $\mathcal A_\ell$. Young with
$|\chi_x-\chi_y|\le C|x-y|(\eta_x+\eta_y)/\ell$ gives \eqref{eq:s6-A16}.

For relative energy test with $z=\chi(p-c'/\tau)$, so on opposite tags
$2\Delta z=(\chi_i+\chi_j)u+(\chi_i-\chi_j)(p_i+p_j-2c'/\tau)$.
The first term controls $\mathfrak e(\ell)^2/h^2$. In the cross term use
Cauchy--Schwarz with $\Lambda(u)=(e^u-1)/u$, $\Lambda(0)=1$.
Rows of $W\Lambda(u)|X_i-Y_j|^2$ sum to $\le Ch^2a_i$, likewise columns.
For $u\ge|X_i-Y_j|^2/(2h^2)$ use $2h^2We^u$, otherwise $\Lambda\le e^{u_+}$
and Gaussian moments. Young absorbs a quarter and leaves $Ch^2/\ell^2$
times annular squared log norms. In the residual absorb $|u|\ge1$ by small
$c$ in the first term and use Young otherwise at cost $Cb_\ell^2\ell^d$.
For cutoff differences Cauchy--Schwarz with Gaussian moments gives the same costs.
Localization, polynomial bounds and Gaussian tails dispose of long edges.
Multiply by $h^2$. Thus $b_\ell=b_*+h/\ell$ adds only $O(h^4\ell^{d-2})$.

\textup{(b)} \emph{Rescaling.} For each fixed $T\ge1$ we have
\begin{equation}\label{eq:s6-A17}
 \mathfrak e(T\ell)\le C_T E_0,\qquad
 g_{T\ell}\ell^{d/2}=o(E_0),\qquad E_0=o(\ell^{1+d/2}),
 \qquad M_\ell=E_0\ell^{1-d/2}.
\end{equation}
In units $\ell,M_\ell$ the physical
interpolants converge subsequentially modulo means by \eqref{eq:s6-A11},
Poincar\'e and Rellich, strongly in local $L^2$ and weakly in gradients.
Wing Sobolev bounds control squares uniformly in collars. Transported prices
share these $L^2$ limits. Align means by $\widehat U+\widehat V\le Cq^2$ and
\[
 \int\chi_x(U+V)d\gamma
 =\int\chi_x(U+V)d\pi+
 \int(\chi_x-\chi_y)(V(y)-c')d(\gamma-\pi).
\]
The first term is $\ge-Cq^2\ell^d-O_D(n^{-J_0})$ by the slack bounds. For $c'$ the mean of
$\widetilde V$ on an enlarged ball, transport and \eqref{eq:s6-A11} give
$\|V-c'\|_{2,\beta|B_{C\ell}}\lesssim\ell E_0$. Localization and
Cauchy--Schwarz bound the remainder by $C(E_0+w_n\ell^{d/2})E_0$ plus negligible
tails. Divide by $M_\ell\ell^d$ for local $L^1$ vanishing of the normalized
sum. Thus $U_*=(\widetilde U-\widetilde V)/2$ has the common price limit $u$.

For relative prices the bounds in \textup{(b)} give the same compactness.
The normalized $L^1$ mismatch is $O_T(h/\ell+E_0/\ell^{1+d/2})$.
In both cases the smallness assumption gives
\begin{equation}\label{eq:s6-A18}
 E_0/(\epsilon_\kappa^2\ell^{1+d/2})\longrightarrow0 .
\end{equation}
Test on rescaled annuli outside $B_4$, or any punctured annulus if
$R/\ell\to0$. Continue smooth tests $H$ from each face, cutting off in
the gap with derivative bounds $C_H\epsilon_\kappa^{-j}$, $j=1,2$, initially
away from the limiting edge. For $H_\ell=H(\cdot/\ell)$, Taylor and
\eqref{eq:s6-A2} give $\int\nabla H_\ell\cdot\nabla U\,d\alpha
=(\alpha-\beta)H_\ell+O_H(E(T\ell)/(\epsilon_\kappa\ell)^2)$.
The penalty derivative vanishes on $\supp\nabla H_\ell$. Transport costs
$O_H(w_n\ell^{d-1}/\epsilon_\kappa)$ for the discrepancy,
$O_{D,H}(w_n\ell^{d-1})$ to shift the test gradient and insert
$\nabla\widetilde U$ by \eqref{eq:s6-A13}--\eqref{eq:s6-A14}.
For physical prices divide by $M_\ell\ell^{d-2}$ and pass weakly.
Cutting off bounded tests between transverse distances $\eta^2,\eta$ from
the slit edge logarithmically costs $O_T(1/|\log\eta|)$ in squared gradient.
Truncation then gives all Neumann tests. In the plane radial tests constant
on the inner disk are allowed too, excluding logarithmic flux.

For relative prices divide the mode test in \textup{(b)} by $E_0\ell^{-m_0}$.
This gives the same equation by strong convergence
of mode gradients and completeness along a diagonal (min--max with
multiplicities). Errors $O_D(g_\ell\ell^{1-a})$ and
$O(E_0^2/(\epsilon_\kappa^2\ell^{d+a}))$ vanish after division by
\eqref{eq:s6-A17} and \eqref{eq:s6-A18}.

Weak lower semicontinuity on $B_T$ and the interpolation bounds give
$\int_{B_T}|\nabla u|^2w\lesssim C_{C_0T}^2$ with the limiting weight.
Under the stated growth hypothesis this is $O(T^{d-2+2\lambda})$.
Lemma~\ref{lem:s6-ext-modes} now gives the constant, first growing mode
and decaying remainder on either exterior cone. When $R/\ell\to0$,
finite energy at zero excludes the remainder. If the growing coefficient
vanishes, in either case
\begin{equation}\label{eq:s6-A19}
 \mathfrak e(\ell)/E_0\longrightarrow0 .
\end{equation}
Indeed match the constant in \eqref{eq:s6-A16} at $T\ell$. Monotonicity,
strong convergence on enlarged annuli and \eqref{eq:s6-A17} give
\[
 \limsup\frac{\mathfrak e(\ell)^2}{E_0^2}
 \le C T^{-2}\int_{T/3<|x|<4T}|u_{\rm dec}|^2 w .
\]
Here transport shifts are $o(\ell)$ and $J_1'$ is chosen to make the tail
$o(E_0^2)$. Let $T\to\infty$ by Lemma~\ref{lem:s6-ext-modes}.
\end{proof}

On exterior annuli \eqref{eq:s6-A6} gives
$\mathcal P_{T\ell}(\mathcal U)/(E_0\ell^{-m_0})\to\mathcal P_T(u)$,
using the limiting angular data on the right.

\begin{lemma}\label{lem:s6-bootstrap}
Take $R\downarrow0$ at fixed prefix and aperture, also in $o_D(1)$,
before any aperture limit. Let $d_n\sim\delta_\kappa R^{2-a}$,
$|\mathcal F_n|\le C_*d_n$ and
$\mathfrak a_t=d_n(1+c_n t^\eta)$, $c_n\ge0$, $0<\eta\le1-a$,
$a+\eta<\lambda_2$. Take $R\ll u_n\ll1$, $c_n u_n^\eta\to0$.
Assume any violation $\mathfrak e(r)>K\mathfrak a_r r^{m_0}$ with
$R\ll r\ll1$ and $K\to\infty$ sufficiently slowly has a last violating
radius $\ell\to0$ on $r,2r,4r,\ldots$. On each rescaling used below assume
the localization, density and price hypotheses of
Lemma~\ref{lem:s6-toolkit}\textup{(b)} and $g_{T\ell}\ell^{d/2}=o(E_0)$
whenever $\mathfrak e(T\ell)\le C_T E_0$ and \eqref{eq:s6-A18} hold,
with $E_0$ at least inverse polynomial.

Use $f_t=\mathfrak a_t$ at $v=8\ell$ for last violations and intermediate
radii ($R\ll\ell\ll1$, $c_n\ell^\eta\to0$). For $8R\le v=O_D(R)$ replace
$f_t$ by $d_n$ below $u_n/(2C_0)$. Denote by $t_{\max}$ the outermost
shell scale tested in the projection estimate, allowing an empty range
if $v>t_{\max}$. In both cases require the following implication.
Suppose $\mathfrak e(C_0t)\le CK f_t t^{m_0}$ on the tested dyadic shells
$v\le t\le t_{\max}$, with
$K\ge1$ fixed or growing sufficiently slowly and $X_v=K f_v v^{a-2}$
below a fixed small localization threshold. Then
\begin{equation}\label{eq:s6-proj-bound}
 \frac{|\mathcal P_v(\mathcal U)-\mathcal F_n|}{K f_v}
 \le o_D(1)+C\left(X_v/\epsilon_\kappa^2+\1_{\{d=2\}} X_v^{1/3}\right).
\end{equation}
Allow $C_D$ above the split in the energy bound only. The displayed $C$ is
uniform. The smallness restriction on $X_v$ holds at the first two steps
below by taking $R/\ell\to0$, and at the corner since $K\delta_\kappa\to0$
along the aperture diagonal. Then $\mathfrak e(t)=O_D(\mathfrak a_t t^{m_0})$
for every sequence $t\to0$ with $R/t\to0$. Uniformly in small apertures and
prefixes, for fixed $T\ge8$,
\begin{equation}\label{eq:s6-corner}
 \limsup_{R\downarrow0}\sup_{2R\le t\le u_n}\frac{\mathfrak e(t)}{d_n t^{m_0}}
 \le C,\qquad
 \limsup_{R\downarrow0}\frac{|\mathcal P_{TR}(\mathcal U)-\mathcal F_n|}{d_n}
 \le C(A^{-2}+\1_{\{d=2\}}\kappa^{2/3}).
\end{equation}
\end{lemma}
\begin{proof}
If the $O_D(\mathfrak a_t t^{m_0})$ bound fails, choose $K\to\infty$ slowly, still
violated at $r$, with $K\mathfrak a_r r^{a-2}\to0$, possible since
$R/r\to0$ and $c_nR^\eta\to0$. At the last violating doubling put
$E_0=K\mathfrak a_\ell\ell^{m_0}$. Monotonicity and all larger doublings
give $\mathfrak e(T\ell)\le CT^{m_0+\eta}E_0$ for $T\ge1$.
Since $\mathfrak a_t t^{a-2}$ decreases, \eqref{eq:s6-A18} holds.
At $8\ell$ the normalized forcing is $O(1/K)$ and the error vanishes
by \eqref{eq:s6-proj-bound}. Equations \eqref{eq:s6-A8} and \eqref{eq:s6-A19}
contradict $\mathfrak e(\ell)>E_0$.

Next at intermediate scales use $E_0=d_n\ell^{m_0}$. The first bound gives
limiting energy growth $C_DT^{2m_0}$. Finite energy through zero leaves a
constant and the growing mode. By \eqref{eq:s6-proj-bound} at fixed $K=O_D(1)$
its coefficient is a subsequential limit of $\mathcal F_n/[(d-2+2a)I_\kappa d_n]$,
uniformly bounded. Match the constant in \eqref{eq:s6-A16} at $\ell$ to get
\begin{equation}\label{eq:s6-A20}
 \limsup\mathfrak e(\ell)/(d_n\ell^{m_0})\le C(a_0,C_*,d).
\end{equation}

Third, failure of the first bound in \eqref{eq:s6-corner} gives $\kappa_i\downarrow0$,
prefixes and $K_i\to\infty$ with $K_i/A_i^2\to0$ still violated for
arbitrarily small $R$ at each prefix. Take the last violating doubling
$\ell$ in $[2R,u_n]$ for $K_i d_n t^{m_0}$. At each large fixed $i$,
$\ell/R$ stays bounded by \eqref{eq:s6-A20}, else a subsequence is
intermediate. Thus all fixed enlargements eventually remain below $u_n$.
With $E_0=K_i d_n\ell^{m_0}$ we get $\mathfrak e(T\ell)\le CT^{m_0}E_0$ and
$E_0/(\epsilon_{\kappa_i}^2\ell^{1+d/2})\le CK_i/A_i^2\to0$.
Use the first bound above $u_n/(2C_0)$ and the doubling bounds below.
Choose $R$ successively small for increasing finite enlargements and vanishing
prefix errors. At $8\ell$ the normalized projection tends to zero since
$X_{8\ell}\lesssim K_i\delta_{\kappa_i}$. The exterior slit limit has growth
exponent $a_0<1$. Again \eqref{eq:s6-A19} contradicts the violation.

Finally the same split at $TR$ with uniform fixed $K$ gives
$X_{TR}\le C\delta_\kappa$, proving \eqref{eq:s6-corner}.
\end{proof}

\begin{proposition}[Inner limits]\label{prop:s6-inner-limit}
Assume the hypotheses of Lemma~\ref{lem:s6-bootstrap} and
$E(t)\lesssim\mathfrak e(t)^2+h^2t^d$ for $t\ge2R$. For fixed $T\ge2$,
\begin{equation}\label{eq:s6-inner-energy}
 \limsup_{R\downarrow0} E(TR)/(\delta_\kappa^2 R^{d+2})\le CT^{d-2+2a}.
\end{equation}
At fixed aperture scale positions by $R^{-1}$, potentials by $R^{-2}$ and
masses by the population normalizer times $R^{-d}$. Subsequentially the
potentials converge locally uniformly modulo gauge to $U_\kappa,V_\kappa$
and the plans locally weakly to $\gamma_\kappa$ with both marginals
$w_\kappa dx$ on $D_\kappa$. The limits satisfy $U_\kappa+V_\kappa\le c_\kappa$
with equality on the support and a contact at every point.

Suppose $(F_X,F_Y)$ agree with $(U,-V)$ up to gauge and $O_D(h^2L)$.
For relative prices assume the interpolant bounds of
Lemma~\ref{lem:s6-toolkit}\textup{(b)} also at $t=TR$ for fixed $T\ge2$.
For every fixed $T\ge8$ the projection of the divided average satisfies
\[
 \left|\frac{\mathcal P_T((U_\kappa-V_\kappa)/(2\delta_\kappa))}
 {(d-2+2a)I_\kappa}
 -\lim_{R\downarrow0}\frac{\mathcal F_n}{(d-2+2a)I_\kappa d_n}\right|
 \le C(A^{-2}+\1_{\{d=2\}}\kappa^{2/3})
\]
along subsequences on which the scalar limit exists.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:s6-inner-energy} follows from \eqref{eq:s6-corner},
$d_n\sim\delta_\kappa R^{2-a}$ and $h=o(R)$. Since $w_n=o(R)$,
the scaled marginals tend locally to $w_\kappa dx$ and atoms approximate the closure.
By \eqref{eq:s6-inner-energy} the energy divided by $(TR)^{d+2}$ decays
as $T^{2a-4}$. At a large multiple of $TR$,
Lemma~\ref{lem:s6-toolkit}\textup{(a)} with $J_0=120$ bounds partners
with $J\ge n^{-120}$ locally even at unsampled arguments, since only the
anchor in \eqref{eq:s6-A15} needs two sampled ends. Every point has
a sampled partner with $J\ge1$. Conditional tails $\le n^{-120}$ remain
negligible after scaling. Thus \eqref{eq:s6-A2} gives local wing Lipschitz
bounds. Fix one mean and use contacts to bound the other. Local uniform
limits are feasible by density and slack, with equality at all limiting
active pairs. Local weak plan limits have both marginals by localization,
are supported on contacts and inherit the energy by lower semicontinuity.
Every point has a contact.

In units $\delta_\kappa R^2$ on fixed scaled balls the interpolation errors
in local $L^2$ are $O_T(w_n/R)+o_D(1)$ by \eqref{eq:s6-A11}, or $O_T(h/R)$
for relative prices, with $L^1$ tag mismatch $O_T(h/R+\delta_\kappa)$ in
the latter case by the interpolant bounds of Lemma~\ref{lem:s6-toolkit}\textup{(b)}.
Since $h^2L=o_D(\delta_\kappa R^2)$, the scaled $\mathcal U$ converges
modulo constants to $(U_\kappa-V_\kappa)/(2\delta_\kappa)$ under the price
assumption. For fixed $T\ge8$, \eqref{eq:s6-A6} gives exactly
\[
 \mathcal P_T\!\left(\frac{\mathcal U(R\,\cdot)}{\delta_\kappa R^2}\right)
 =\frac{\mathcal P_{TR}(\mathcal U)}{\delta_\kappa R^{2-a}} .
\]
Pass to the limit using \eqref{eq:s6-corner} and $I_\kappa\asymp1$.
Once the divided limits are opposite and the source limit is exterior
Neumann harmonic, \eqref{eq:s6-A8} recovers its growing coefficient from
$\mathcal F_n/[(d-2+2a)I_\kappa d_n]$ up to
$C(A^{-2}+\1_{\{d=2\}}\kappa^{2/3})$, hence with exact identification
as $\kappa\downarrow0$.
\end{proof}

\section{Inner variational identification, boundary regularity, and pair-insertion stability}\label{sec:inner-pair}

\subsection{Inner identification and boundary translation regularity}

\begin{theorem}\label{thm:inner-id}
Let $\gamma_\kappa$ on $D_\kappa^2$ have both marginals $\mu_\kappa=w_\kappa dx$.
Assume $U_\kappa(x)+V_\kappa(y)\le c_\kappa(x,y)$ on the closures, with equality
on the support. Require an equality partner at every point and uniformly
bounded partners on bounded sets for all contacts considered, including
support pairs. Suppose for each fixed $T\ge2$
$\limsup_{\kappa\downarrow0}\delta_\kappa^{-2}
\int_{\min(|x|,|y|)<T}|x-y|^2d\gamma_\kappa\le CT^{d-2+2a_0}$.
For each limit $u$ of $U_\kappa/\delta_\kappa$ modulo constants, assume its
first growing exterior coefficient $z$ satisfies
\[
 z=\frac{\mathcal P_T(u)}{(d-2+2a_0)I_0}\quad(T\ge8),\qquad
 0<z<z_*(a_0,e):=(1-\xi_0 e/2)^2(1-e/2)^{-a_0}.
\]
Here \eqref{eq:s6-A6} and \eqref{eq:s6-A8} use the limiting slit data,
with $I_0=\int_{D_0\cap S^{d-1}}wH_1^2$.
Along subsequences with fixed limiting $z$, opposite gauge shifts give
convergence of the divided potentials to $H_z,-H_z$ locally in $L^2$ and
uniformly on smaller closed patches at $P,Q$, with \eqref{eq:s7-I8} and \eqref{eq:s7-I9}.
\end{theorem}
\begin{proof}
Contact and feasibility give locally Lipschitz potentials on each wing,
with gradients at differentiability points equal to cost derivatives at
every contact. Thus $\int_{B_T}(|\nabla U_\kappa|^2+|\nabla V_\kappa|^2)
\le C\delta_\kappa^2 T^{d-2+2a_0}$ for small $\kappa$ depending on $T$.
Use the wing charts of Section~\ref{sec:slit-toolkit}. In the plane one
can also rescale angles linearly on each circle. Width and slope bounds give
deleted half-angle and log-radius derivative $O(\epsilon_\kappa)$, hence
polar differential $I+O(\epsilon_\kappa)$ in orthonormal frames. Compare
means on overlapping sectors of angle $<\pi$.

Center $U_\kappa$ on an interior ball. For smooth compactly supported
$\chi\ge0$, one on $B_T$, balance gives
\begin{equation}\label{eq:s7-I1}
 \int\chi(x)c_\kappa\,d\gamma_\kappa
 =\int\chi(U_\kappa+V_\kappa)d\mu_\kappa+
 \int(\chi(x)-\chi(y))(V_\kappa(y)-c')d\gamma_\kappa .
\end{equation}
For $c'$ the mean on a ball containing all partners, Poincar\'e and
Cauchy--Schwarz bound the remainder by $C_\chi\delta_\kappa^2$. The nonpositive
diagonal sum thus has $L^1(B_T)$ norm $O_T(\delta_\kappa^2)$. Rellich gives
opposite limits $u,-u$ after division, strongly in local $L^2$, weakly in
local $H^1$ in wing charts. Zero extensions of functions and gradients have
the same respective limits by interior exhaustion, vanishing slab volume
and uniform $L^p$ function bounds for some $p>2$. By undivided Lipschitz
bounds a value $m$ persists at half size on volume $\gtrsim_T\min(|m|,1)^d$, so
\begin{equation}\label{eq:s7-I2}
 \sup_{B_T\cap\overline D_\kappa}(|U_\kappa|+|V_\kappa|)
 \le C_T\delta_\kappa^{2/(d+2)},\qquad |x-y|\le C_T\delta_\kappa^{1/(d+2)}
 \quad\text{on contacts}.
\end{equation}
At $x$ the first moment density of $(x-y)/\delta_\kappa$ converges weakly
in local $L^2$ to $w\nabla u$ since the divided penalty derivative costs
$O_T(\sqrt\kappa)$. Smooth testing and the second moment give the same limit
at $y$. For $0\le\chi\in C_c^\infty$,
\begin{equation}\label{eq:s7-I3}
 \limsup\delta_\kappa^{-2}\int\chi(U_\kappa+V_\kappa)d\mu_\kappa
 \le-\tfrac12\int_{D_0}\chi|\nabla u|^2w .
\end{equation}
Test at $x+\delta_\kappa b(x)$ for smooth $b$ supported compactly off slit,
edge and interfaces, retaining the diagonal elsewhere. The penalty vanishes
and the density eventually equals $w$ there. The diffeomorphism changes
test density to first order by $-\delta_\kappa w\divg(\chi b)$. Thus
$\delta_\kappa^{-2}\int\chi[V_\kappa(x)-V_\kappa(x+\delta_\kappa b)]d\mu_\kappa
\to\int\chi\nabla u\cdot b\,w$ by strong convergence. Minimize
$\int\chi(|b|^2/2+\nabla u\cdot b)w$ by density since excluded sets are null.

For $H=H_z$ with $0<z<z_*(a_0,e)$,
\begin{equation}\label{eq:s7-I4}
 z r^{a_0}<(1-\xi_0+\xi_0r)^2\qquad(0<r\le1-e/2).
\end{equation}
Indeed the log derivative of $r^{a_0}/(1-\xi_0+\xi_0r)^2$ times $r$
is $\ge a_0-2\xi_0>0$ up to one since $2\xi_0=a_0/4$.
Form $H_\eta$ by multiplying $H$ by a cutoff rising from zero to one
between transverse radii $\eta,2\eta$ in $(r,l)$ with derivative $O(1/\eta)$.
Call chords crossing the slit at depth $\ge\eta/2$ jumps.
On bounded sets \eqref{eq:s7-I2} forces common limiting positive depth and
opposite lateral signs. Length $\ge c_\eta\kappa$ gives mass
$O_\eta(\delta_\kappa)$, and uniformly on jumps
\begin{equation}\label{eq:s7-I5}
 c_\kappa(x,y)/\delta_\kappa\ge H_\eta(x)-H_\eta(y)-o(1).
\end{equation}
Indeed bounded left side forces limiting $v=0$ by \eqref{eq:s6-Dg1},
since width divided by $\kappa$ diverges otherwise, as also above depth
$1+e/2$. For $|r-1|\le e/2$ the penalty costs $\kappa^{-1/2}$ in these
units. Below, $t_\kappa\to0$ at fixed $\eta$ and
$|l_x-l_y|\ge\kappa(G_\kappa(r_x)+G_\kappa(r_y))$, giving cost in the limit
$\ge2(1-\xi_0+\xi_0r)^2>2zr^{a_0}$ in either order by \eqref{eq:s7-I4}.

Jumps cost $o(1)$ in the divided first moment on bounded tests by
Cauchy--Schwarz. Off jumps optimize the quadratic lower bound over continuous
fields with full first marginal in the square term. Add \eqref{eq:s7-I5} to get
\begin{equation}\label{eq:s7-I6}
 \liminf\delta_\kappa^{-2}\int\chi(x)c_\kappa\,d\gamma_\kappa
 \ge\tfrac12\int\chi|\nabla u|^2w-\int\nabla(\chi H_\eta)\cdot\nabla u\,w .
\end{equation}
On jumps replacing $\chi(x)(H_\eta(x)-H_\eta(y))$ by the difference of
$\chi H_\eta$ costs $o(\delta_\kappa)$ in integral. Balance gives the negative
of the integral off jumps. There expand on each smooth region, removing
an interface strip whose contribution is bounded by $C_\eta$ times the square
root of its mass by Cauchy--Schwarz, then shrink it. Crossings below $\eta/2$
eventually have both values zero. Now $H_\eta\to H$ locally in $H^1$ since
$a_0>0$. For $c'=0$ the divided remainder in \eqref{eq:s7-I1} tends to
$-\int u\nabla\chi\cdot\nabla u\,w$ by strong convergence and the moment at $y$.
The Taylor error vanishes by \eqref{eq:s7-I2} and Cauchy--Schwarz.
Thus \eqref{eq:s7-I1}, \eqref{eq:s7-I3}, \eqref{eq:s7-I6} give
\begin{equation}\label{eq:s7-I7}
 \int w\nabla[\chi(u-H)]\cdot\nabla u\le0 .
\end{equation}
This holds with $H+C$ since balance gives $\int w\nabla\chi\cdot\nabla u=0$.
Flux matching and zero normal derivative give the Neumann equation for $H$
on compactly supported $H^1$ tests by truncation. At the codimension-two
edge cut bounded tests off logarithmically between radii $\eta^2,\eta$
at squared gradient cost $O_T(1/|\log\eta|)$.

Outside $B_4$ tests up to either face away from the edge jump only on moves
of length $\gtrsim A\kappa$ on fixed annuli, of mass $O(\delta_\kappa/A^2)$.
Divide balance by $\delta_\kappa$, expand and use the same edge cutoffs.
Thus $u$ is exterior Neumann harmonic. In the plane, testing balance with
a radial cutoff equal to one on $B_4$ gives zero net flux across $\partial B_4$.
By growth and Lemma~\ref{lem:s6-ext-modes} only $H$, a constant $C$ and
decaying modes remain, since \eqref{eq:s6-A8} selects the coefficient $z$.
Subtract the equation for $H$ in \eqref{eq:s7-I7} with $H+C$. Use $\chi=\zeta^2$
cutting off from $T$ to $2T$, $|\nabla\zeta|\lesssim1/T$.
Cauchy--Schwarz and the annular decay give
$\int_{B_T}|\nabla(u-H)|^2w\lesssim T^{-2}\int_{B_{2T}\setminus B_T}|u-H-C|^2w
=O(T^{-2a_0})$ for $d=2$, $O(T^{2-d})$ otherwise.
Hence $u=H+C$ and we gauge away $C$.

\emph{Maximum estimate.} On both faces, for $r>0$ and fixed $v$,
\begin{equation}\label{eq:s7-I8}
 \limsup_{\kappa\downarrow0,\ x\to(r,0,v)}
 \delta_\kappa^{-1}\max(U_\kappa(x),V_\kappa(x))\le zr^{a_0}.
\end{equation}
At contact $F=-V_\kappa/\delta_\kappa$ satisfies
$F(x)\ge U_\kappa(x)/\delta_\kappa=F(y)+c_\kappa(x,y)/\delta_\kappa$,
$\delta_\kappa|\nabla F(y)|\le C|x-y|$ a.e. For $T=(F-k)_+$, $p\ge2$,
\[
 T(x)^{p-1}-T(y)^{p-1}\ge
 (p-1)T(y)^{p-2}\1_{\{F(y)>k\}}|x-y|^2/(2\delta_\kappa).
\]
Keep the indicator at $p=2$. Take $0\le\eta\le1$ supported in a fixed ball
$\mathcal B$ meeting both arms, one on $\mathcal B'\Subset\mathcal B$.
Put $L_\eta=\max(1,\Lip\eta)$, $D'=C\delta_\kappa^{1/(d+2)}$ bounding lengths,
$m=\lceil Kp\rceil$, $\chi=\eta^m$. Multiply by $\chi(x)^2$ and integrate.
Balance gives left side $\int(\chi(y)^2-\chi(x)^2)T(y)^{p-1}d\gamma_\kappa$.
On the positive part $y\in\mathcal B$. For $\eta(x)\ge4mL_\eta D'$,
$\chi(y)\le\exp(1)\chi(x)$ and $\chi(y)^2-\chi(x)^2$ is
$\le CmL_\eta|x-y|\chi(x)$. Young absorbs half the energy leaving
$Cm^2L_\eta^2\delta_\kappa\int_{\mathcal B}T^pd\mu_\kappa/(p-1)$.
Otherwise both cutoffs are $\le(5mL_\eta D')^m$ and
$T\le C_k\delta_\kappa^{-1}$ by \eqref{eq:s7-I2}. For $p,L_\eta$ at most
fixed powers of $\log(1/\delta_\kappa)$ and $K>d+3$,
$(5mL_\eta D')^{2m}\delta_\kappa^{-p}\le\delta_\kappa^p$.
Increase $K$ to bound the entire tail by $\delta_\kappa^{3p}$.
For $y\in\mathcal B'$, $\chi(x)\ge1/2$ since $mL_\eta D'=o(1)$.
Use the gradient bound and $p^2m^2/(p-1)^2\asymp p^2$ to get
\begin{equation}\label{eq:s7-I10}
 \int_{\mathcal B'}|\nabla T^{p/2}|^2\le Cp^2L_\eta^2\int_{\mathcal B}T^p+C\delta_\kappa^p .
\end{equation}
Use half the radius loss for another cutoff and reflect on each wing.
For $\gamma=d/(d-2)$ in $d>2$, $\gamma=2$ otherwise, Sobolev gives
$\|T\|_{\gamma p,t'}\le[Cp^2(1+(t-t')^{-2})]^{1/p}
(\|T\|_{p,t}^p+\delta_\kappa^p)^{1/p}$ on concentric balls $t'<t$.
Iterate with geometric losses and $p=2\gamma^j$ to the first
$p\ge\log(1/\delta_\kappa)$. Then $p,L_\eta$ remain polylogarithmic
and $\sum(j+1)\gamma^{-j}<\infty$ bounds the log product.
The last norm controls the interior supremum up to a fixed factor and
$O(\delta_\kappa)$ since $F$ oscillates by $O(\delta_\kappa)$ in same-wing
$\delta_\kappa^2$-balls of volume $\gtrsim\delta_\kappa^{2d}$.
Choose $k$ above both limiting patch maxima of $H$, so $\|T\|_2\to0$.
This bounds $U_\kappa/\delta_\kappa$. Reverse with $-U_\kappa/\delta_\kappa$
for $V_\kappa$ and shrink the balls.

\emph{Translation at the wall.} On smaller fixed rectangles at $P,Q$ we claim
\begin{equation}\label{eq:s7-I9}
 (x-y)/\delta_\kappa=\nabla H_z(x)+o(1)
\end{equation}
uniformly on contacts, continuing $H$ smoothly from its face.
By \eqref{eq:s7-I2} both cutoffs equal one and \eqref{eq:s7-I8} excludes
opposite wings since $\kappa^{3/2}/\delta_\kappa\to\infty$.
Cost is Euclidean, densities one, and wall slope
$\lambda=O_d(\epsilon_\kappa)$ in inward lateral coordinates.
First, on pairs starting or ending in a smaller patch,
\begin{equation}\label{eq:s7-I11}
 \int |(x-y)/\delta_\kappa-\nabla H(x)|^2\,d\gamma_\kappa\longrightarrow0 .
\end{equation}
Indeed take a cutoff in \eqref{eq:s7-I1} supported in the core on both
arms, one on the patch. By \eqref{eq:s7-I3} and
$\int w\nabla H\cdot\nabla(\chi H)=0$, the limsup of the divided cost is
$\le\frac12\int\chi|\nabla H|^2w$. Expand the square using the weak first
moment. Localization and continuity on each closed wing allow either endpoint.

Consider paired epigraph charts through $B_{10}$, possibly interior, with
zero in the closed source patch and heights differing by $\le\omega'$.
Assume Lebesgue marginals, Euclidean feasibility and contact equality
locally, all partners meeting $B_8$ staying in the charts. Put
$E=\int_{\min(|x|,|y|)<8}|x-y|^2d\gamma$. For fixed sufficiently small
$\theta\in(0,1/100)$, then small $E,\omega'$ and slopes, we claim some
$|b|\le C_1\sqrt E$ satisfies
\begin{equation}\label{eq:s7-I12}
 \theta^{-d}\int_{\{|x|<8\theta\}\cup\{|y-b|<8\theta\}}
 |x-y+b|^2d\gamma\le\theta E+C_2(\omega')^2 .
\end{equation}
Require $b$ horizontal if the source wall is within $16\theta$ of zero.
For interior balls omit the height term. Translating targets and recentering
preserves contact and feasibility after separate affine adjustments.

As the three parameters vanish, $\sup|x-y|\to0$ on contacts meeting $B_5$.
For length $\ge q'$, $0<q'\le1$ fixed, the point $q'/3$ toward the
partner has deficit $\le\omega'+2\lambda q'$ below the initial wall,
by interpolating the endpoint deficit $\le\omega'+\lambda|x-y|$ and
changing base. Shift inward slightly to fit a radius-$cq'$ ball.
Volume and $E\to0$ give a pair there of length $\le cq'$, contradicting
monotonicity by a negative crossed dot product. Either ordering works even
for distant partners by graph coverage, or the interior initial step.

If \eqref{eq:s7-I12} fails for large fixed $C_1$, take $e_*=\sqrt E\downarrow0$,
vanishing slopes and $\omega'=o(e_*)$ by sending $C_2\to\infty$ and trying
$b=0$. The common limit in $B_5$ is a ball possibly cut by a horizontal
plane through or below zero. Potential gradient norms are $\le e_*$ by
contact. The volume preserving shear $T(x',t)=(x',t+g_2(x')-g_1(x'))$
between graphs moves points by $\le\omega'$ (use $\Id$ inside).
Then $U(x)+V(Tx)\le(\omega')^2/2$ and the cutoff remainder in \eqref{eq:s7-I1}
becomes $\int(\chi(x)-\chi(T^{-1}y))(V(y)-c')d\gamma=O((e_*+\omega')e_*)$
by subtracting a mean and using Poincar\'e. Thus the sum has local $L^1$
norm $O(e_*^2+(\omega')^2)$. Opposite centering, division by $e_*$ and
reflection give strong local $L^2$ limits $u,-u$ up to the wall, unchanged
under $T$ by the $H^1$ bounds and vanishing shift.

At either end $(x-y)/e_*$ tends weakly to $\nabla u$. The shear gives
marginal mismatch $O(\omega')=o(e_*)$ on smooth tests through the boundary,
so Taylor gives the flat Neumann equation. Repeat \eqref{eq:s7-I3} with
$V\circ T$, testing at $T(x+e_*b'(x))$ for smooth interior fields $b'$.
The cost is $\le e_*^2|b'|^2/2+o(e_*^2)$. Change variables and optimize
by density. The cutoff remainder divided by $e_*^2$ has unchanged limit
since $\omega'=o(e_*)$. Expanding as in \eqref{eq:s7-I11} gives
strong convergence of displacements up to the wall on smaller balls.

Even reflection and interior estimates bound $|\nabla u(0)|$ and the local
Hessian by $C_d$. Take $b=-e_*\nabla u(0)$, dropping the normal component
within $16\theta$ since $\partial_{\rm nor}u(0)=O(\theta)$ there. Pass to
one side of the threshold even at limiting equality. Strong convergence
gives normalized error $\le C\theta^2E+o(E)$, impossible for small $\theta$
and large $C_1$.

For any source center $x_0$ in a smaller patch take $r_j=r_0\theta^j$,
$b_0=-\delta_\kappa\nabla H(x_0)$, dropping the normal component if the wall
is within $16r_0$. Translate $y$ to $y-b_j$ and set
\[
 e_j^2=r_j^{-d}\!\int_{\{|x-x_0|<8r_j\}\cup\{|y-b_j-x_0|<8r_j\}}
               |x-y+b_j|^2d\gamma_\kappa .
\]
Restrict to that wing even for overlapping balls. Localization gives
Lebesgue marginals on larger patches. By \eqref{eq:s7-I11}, smooth variation
and zero limiting normal derivative, $e_0\le Cr_0\delta_\kappa+o_{r_0}(\delta_\kappa)$
for fixed $r_0$. Horizontal shifts give height discrepancy $\le\lambda|b_j|$,
so \eqref{eq:s7-I12} gives $|b_{j+1}-b_j|\le Ce_j$,
$e_{j+1}\le\sqrt\theta\,e_j+C\lambda|b_j|$. At distance $>16\theta r_j$
allow unrestricted translation and thereafter omit the last term on interior
balls. Stop at $r_J\in[\delta_\kappa,\delta_\kappa/\theta)$.
Assuming $|b_j|\le C_0\delta_\kappa$, geometric summation through any step gives
\[
 \sum_{j=0}^J|b_{j+1}-b_j|\le Ce_0+CC_0\lambda\delta_\kappa
                              (1+\log(1/\delta_\kappa)).
\]
Since $\lambda\log(1/\delta_\kappa)=O(\kappa^{9/10}\log(1/\kappa))\to0$,
choose $C_0$ large, $r_0$ small relative to $\theta$, then $\kappa$ small.
This closes induction and keeps $e_j/r_j,\lambda|b_j|/r_j$ small since
$r_j\ge\delta_\kappa$. At the switch both height error and subsequent total
drift are $<\theta r_j$, leaving both next balls of radius $10\theta r_j$
interior and likewise thereafter. The recurrence gives $e_J=o(\delta_\kappa)$.
Anchoring at that scale gives $|x_0-y+b_J|=o(\delta_\kappa)$ for every
contact by the $o(\delta_\kappa)$ wall discrepancy or interior initial step.
Since $|b_J+\delta_\kappa\nabla H(x_0)|\le Cr_0\delta_\kappa+o_{r_0}(\delta_\kappa)$,
send $r_0\downarrow0$ for \eqref{eq:s7-I9} at moving centers in either order.
Bounded divided gradients on convex patches upgrade local $L^2$ convergence
to uniform convergence.
\end{proof}

\subsection{Two-sided pair-insertion stability}

Take $N,M\asymp n$, $s_n=n^{-1/d}$, $s_n\ll h\ll R$, $h^2\ll s_n R$ by
powers and $\tau=h^2/2$. Here $\mathsf P=M\Pi^*$ denotes the auxiliary plan in
raw units with row sums $p_i\in\{1,2\}$, $\sum p_i=M$, and unit columns. Set
\[
 \mathsf P_{ij}=e^{(U_i+V_j-c_R(X_i,Y_j))/\tau},\quad
 U(x)=-\tau\log\sum_j e^{(V_j-c_R(x,Y_j))/\tau},\quad
 V(y)=-\tau\log\sum_i e^{(U_i-c_R(X_i,y))/\tau}.
\]
Thus $U_i=U(X_i)+\tau\log p_i$, $V_j=V(Y_j)$ and the unit probabilities
$K_x(j)=e^{(U(x)+V_j-c_R(x,Y_j))/\tau}$,
$L_y(i)=e^{(U_i+V(y)-c_R(X_i,y))/\tau}$ satisfy
$p_iK_{X_i}(j)=L_{Y_j}(i)=\mathsf P_{ij}$. Primes append one source of mass
$p\in\{1,2\}$ and $p$ targets at unchanged cost and temperature.

\begin{proposition}\label{prop:pair-insertion}
At both sizes assume each uniform counting law $\nu'$ satisfies for convex
Borel $A'\subset\overline\Omega$
\begin{equation}\label{eq:s7-R1}
 c_0|A'|-C_0\log n/n\le\nu'(A')\le C_0|A'|+C_0\log n/n .
\end{equation}
Join $P_*,Q_*$ by $O_\kappa(1)$ segments of length $O_\kappa(R)$. At each
point $x$ require a closed convex patch $D'$ of diameter $\le C_0H$ containing
$B(z_0,c_0H)$, $H\asymp_\kappa R$, with
$\overline\Omega\cap B(x,c_0H)\subset D'\subset\overline\Omega$ and
$c_R=c$ on $(D')^2$. For each defining half-space $a\cdot z\le b_a$,
$|a|=1$, with $b_a-a\cdot x\le c_1H$, require $x-c_1Ha\in D'$.
At $z\in D'\cap B(x,c_0H/2)$ both conditional laws give each endpoint
beyond $\eta H$ probability $\le n^{-100}$, for $\eta$ small depending
on $d,c_0,C_0,c_1$. Include all terminal segments from $Q_*$ to domain points
within $\eta H$. Then for $r=nh^d/(\log n)^{d/2}$,
\begin{equation}\label{eq:s7-R2}
 |U'(P_*)+V'(Q_*)-U(P_*)-V(Q_*)|
 \le C_\kappa\tau\left(1+\frac{1+R/h}{r}\right)=o(s_nR).
\end{equation}
\end{proposition}
Intersect $\mathcal E_{\rm tr}$ of Lemma~\ref{lem:quant-sampling}\textup{(ii)}
with part \textup{(iii)} for unit weights under each proposal.
Then \eqref{eq:s2-R1-convex} gives \eqref{eq:s7-R1}. The union over both
lists and sizes in $[n,2n]$ (or a fixed enlargement covering both sizes)
has failure $O_D(n^{1-Q})$ for arbitrary $Q>1$, uniformly in $R$.
From $P$ to $(1,1,0)$ use \eqref{eq:s6-Dg1} on one wing at $H=\kappa R$
for $l\le e'$ in a fixed core, with contact lengths $O(\kappa^2R)\ll\eta H$
by \eqref{eq:s7-I9}. For $l\ge e'/2$ the wall distance $\gtrsim e'R$ allows
interior balls $H=c'e'R$ since \eqref{eq:s7-I2} gives
$O(\kappa^{2/(d+2)}R)\ll\eta H$ as $\kappa\downarrow0$.
The patches overlap on $[e'/2,e']$. Reflect for $Q$.

\begin{proof}
For either size and orientation we claim at each path point
\begin{equation}\label{eq:s7-R3}
 \#\{i:\|K_{X_i}-K_x\|_{\rm TV}<1/64\}\ge cr,\qquad \max_j K_x(j)\le C/r ,
\end{equation}
where total variation (TV) is half the $\ell^1$ distance. Put $B_{\rm log}=20\log n$,
$t=B_{\rm log}\tau$, $d_j(z)=-\log K_z(j)$. A minimizer $j_*$ at $x$ has
$d_{j_*}(x)\le\log M$ and $y_*=Y_{j_*}\in D'\cap B(x,\eta H)$.
For $Y_j\in D'\cap B(x,2\eta H)$ put $q_j=1+d_j(x)/B_{\rm log}$,
$y_j^*=y_*+(Y_j-y_*)/q_j$. Their hull has full dimension.
Contract the inscribed ball toward $x$ by a factor $c\eta$. Inside take
$d+1$ small balls forcing affine independence, occupied by \eqref{eq:s7-R1}
since $H^d\gg\log n/n$. Ray shortening preserves span about $y_*$,
itself in the hull.

Let $y_0+E$ be the John ellipsoid centered at $y_0$. With support function
$h_A(v)=\sup_{u\in A}v\cdot u$ and polar $A^\circ=\{h_A\le1\}$ put
$A=(D'-x)\cap tE^\circ$, $C'=\operatorname{conv}(A\cup(-A))$, $W=t(C')^\circ$.
Since $A\subset C'\subset A-A$, Rogers--Shephard and John give
$|A||W|\asymp_d t^d$. By symmetry $E\subset W$. Polar intersection gives
$W\subset E+t(D'-x)^\circ$ (the sum is closed), so $h_W\le h_E+t$ on $D'-x$.
Add bounds at $z_0-x\pm c_0Hu$ for unit $u$ using symmetry to get
$\operatorname{rad}W\le C(\operatorname{rad}E+t/H)$.
Also $A\subset\overline B_{C_0H}$ gives $B_{t/(C_0H)}\subset W$.
Thus $y_0+W/4\subset B(x,c_0H/4)$ since $t=o(H^2)$ and $\eta$ is small.
For near-active normals test at $-c_1Ha$, obtaining
$h_W(a)\le h_E(a)+t/(c_1H)\le b_a-a\cdot y_0+t/(c_1H)$.
Other normals have slack $\ge c_1H/2$ at $y_0$, so $y_0+\theta W$ violates
any bound by $\le\theta t/(c_1H)$ for small $\theta$. Interpolate toward
$z_0$ by $\lambda=2\theta t/(c_1c_0H^2)$. The image lies strictly in $D'$
and stays in $y_0+W/4$ by the inner ball of $W$ for small fixed $\theta$. Thus
\begin{equation}\label{eq:s7-R4}
 |D'\cap(y_0+W/4)|\ge c|W| .
\end{equation}

For $Y_j\in D'\cap(y_0+W/4)$, $d_j(X_i)\le B_{\rm log}$ gives
$L_{Y_j}(i)\ge n^{-20}$, hence $X_i\in D'$ by localization. Cancel the four
potentials for local $Y_k$ to obtain
\[
 (X_i-x)\cdot(Y_k-Y_j)/\tau
 =d_j(X_i)-d_k(X_i)+d_k(x)-d_j(x)\le d_j(X_i)+d_k(x).
\]
Taking the combination defining $y_k^*$ replaces $d_k(x)$ by at most
$B_{\rm log}+\log M\le2B_{\rm log}$. Maximizing on $y_0+E$ with $v=X_i-x$
gives $h_E(v)\le3t+h_W(v)/4\le3t+(h_E(v)+t)/4$, hence $h_E(v)\le13t/3<5t$.
Thus $X_i\in x+5A$ by convexity. Other rows cost $\le2Ne^{-B_{\rm log}}=o(1)$
per column. Sum columns using row masses $\le2$, \eqref{eq:s7-R4} and
\eqref{eq:s7-R1} on $D'\cap(x+5A)$ to get $c|W|\le C|A|+C\log n/n$.
The volume product and $\log n/n=o(t^{d/2})$ force $|A|\ge ct^{d/2}$.

For $z\in x+(\theta'/B_{\rm log})A$ with small fixed $\theta'$,
$|z-x|\le\eta H/2$ eventually. Restrict at both points to the local
targets, losing $O(n^{-99})$. Since the hull lies in $y_0+dE$ and
$Y_j=y_*+q_j(y_j^*-y_*)$, the tilt exponent $(z-x)\cdot(Y_j-y_0)/\tau$
has magnitude $\le C\theta' q_j$, hence $O(\theta')$ for $d_j(x)\le B_{\rm log}$.
Remaining tilted mass before normalization is $\le CM e^{-B_{\rm log}/2}$,
giving TV distance $<1/64$ and $K_z(j)\ge cK_x(j)$ on significant entries.
The contracted volume $\gtrsim h^d/(\log n)^{d/2}$ gives $\ge cr$ atoms
by \eqref{eq:s7-R1}. Summing the lower bound proves the cap by the column
equation. Transposing gives unit rows and column masses in $[1,2]$.
Significant reverse entries imply $K_{X_i}(j)\ge e^{-B_{\rm log}}/2$,
sufficient for localization. Both mass comparisons thus hold for $L$.

With reference $\mathsf P$ take $\Delta_X(i)=(U'_i-U_i)/\tau$,
$\Delta_Y(j)=-(V'_j-V_j)/\tau$ on old indices. For every strict superlevel indicator $z$,
\begin{equation}\label{eq:s7-R5}
 0\le\sum_{i\le N,j\le M}\mathsf P^{\rm ref}_{ij}
 (e^{\Delta_X(i)-\Delta_Y(j)}-1)(z_X(i)-z_Y(j))\le p\le2 .
\end{equation}
Terms are nonnegative. Preserved totals give incoming new row mass to
selected old columns minus outgoing selected old row mass to new columns.
Reverse with $-\Delta$ and $\mathsf P'$ on the old block, interchanging contributions.

Condition either reference on old indices. Path points lose $O(1/r)$
by \eqref{eq:s7-R3}. All but at most one of the $cr$ nearby rows are old.
They lose $\le1/64+O(1/r)$ by TV comparison, retain raw mass $\ge1/2$ and
after conditioning lie within TV $1/16$ of the conditioned path law.
Likewise for the terminal column. Let $M_x$ be a median of $\Delta_Y$
under the conditioned law at $x$. Cut halfway between quartiles. From either
side each nearby old row sends mass $\ge(1/2)(1/4-1/16)$ across at least
half their separation. Since $|e^u-1|\gtrsim\min(1,|u|)$, \eqref{eq:s7-R5}
bounds the width by $C/r$. Medians of laws within TV $1/8$ thus differ by $\le C/r$.

On each of $O_\kappa(1)$ straight pieces in a patch core restrict to old
targets in that patch and normalize, losing $O(n^{-99})$.
Along $z_0'+ue$, $|e|=1$, Euclidean tilting gives for probabilities $p_j$
and barycenter $m_D$
\[
 \sum_j|(\sqrt{p_j})'(u)|^2
 =\frac{\Var_{p(u)}(e\cdot Y)}{4\tau^2}
 =\frac1{4\tau}\frac{d}{du}(e\cdot m_D(u)).
\]
Cauchy--Schwarz and patch diameters bound Hellinger length by $C_\kappa R/h$.
TV is bounded by Euclidean distance of square roots. Subdivide at $1/32$
and restore tails for $\le C_\kappa(1+R/h)$ steps of TV below $1/8$.
Including final segments gives $M_{X_i}\ge M_{P_*}-C_\kappa(1+R/h)/r$
for old sources within $\eta H$ of $Q_*$. Let $a$ be a median of $\Delta_X$
under the conditioned column there. Localization and the cap for $L$ give
$\ge cr$ such sources with $\Delta_X(i)\le a$. Each retains raw mass
$\ge1/2$ at this path endpoint, at least half at or above $M_{X_i}$.
If the lower bound exceeds $a$, cut halfway between them in \eqref{eq:s7-R5}.
Hence $M_{P_*}-a\le C_\kappa(1+R/h)/r$.

Drop new terms in the compared extensions. Reference masses
$1-O(1/r)$ on old indices give at least $1/3$ on each median half, hence
\[
 U_{\rm target}(P_*)-U_{\rm ref}(P_*)\le\tau(M_{P_*}+\log3),\qquad
 V_{\rm target}(Q_*)-V_{\rm ref}(Q_*)\le\tau(-a+\log3).
\]
Sum and use both references for \eqref{eq:s7-R2}, since $\tau/(s_nR)\to0$
and $\tau R/(h r s_n R)=\tfrac12(s_n/h)^{d-1}(\log n)^{d/2}\to0$.
\end{proof}

\section{Fluctuation-driven outer amplitude in dimensions two and three}\label{sec:fluct-outer}

Fix a prefix $D$ and aperture $\kappa$ as in Section~\ref{sec:slit-toolkit},
with $\xi_0=a_0/8$, $\epsilon_\kappa=A\kappa=\kappa^{9/10}$ and $\delta_\kappa=\kappa^2$.
On $\Omega=\operatorname{int}D_R$ write $w$ for the prefix weight $w_D$ on $D$
extended by one on the addition. Use $Z_\Omega=\int_\Omega w$,
$\mu=w\,dx/Z_\Omega$ and cost $c_R$ (also allowing $P_0=0$).
Use \eqref{eq:s6-D1} and Lemma~\ref{lem:s6-singular-test}\textup{(i)} with $\mathsf A=wI$,
extending the centered $F_D=S+Z$ by zero off $D$. Write $\mathcal P_v$ as in \eqref{eq:s6-A6}.
For $\sigma_D=\|F_D\|_{L^2(\mu_D)}>0$ let $n$ be the nearest integer to
$(\sigma_D/(\delta_\kappa R^{2-a}))^2$. Put
\[
 \sigma_n=n^{-1/2},\quad d_n=\sigma_D\sigma_n\sim\delta_\kappa R^{2-a},\quad
 h=n^{-b_h},\quad \varepsilon=h^2,\quad \tau=\varepsilon/2=h^2/2,\quad q=h\sqrt L .
\]
With $0<a<1/2$ in the plane and $0<a<0.002$ in space, require
\begin{equation}\label{eq:s8-A1}
 d=2:\quad \frac14\left(1+\frac1{2-a}\right)<b_h<\frac12,\qquad
 d=3:\quad \frac16+\frac1{8-4a}<b_h<\frac7{24}+0.0003 .
\end{equation}
Strict inequalities at $a_0$ suffice for small $\kappa$. In particular
$s_n L^2\ll h\ll R$ and $h^2\ll s_n R$ by powers, where $s_n=n^{-1/d}$.
Write $a_X=\alpha-\mu$, $a_Y=\beta-\mu$.
For the potentials of \eqref{eq:s6-A2} use $E$ and $U_*=(\widetilde U-\widetilde V)/2$
of Lemma~\ref{lem:s6-toolkit}\textup{(b)}. Put $\gamma_2=0$, $\gamma_3=0.01$,
$m_0=d/2-1+a$, $\eta=1-\gamma_d-a$, $l_2=(d_n/q)^{1/\eta}/L$.

\begin{theorem}\label{thm:fluct-outer}
Let $d\in\{2,3\}$ and fix $B_0<\infty$, a prefix $D$ and a sufficiently
small aperture $\kappa$. Require $0<a<1/2$ in the plane. In $d=3$ take
$\lambda_2(\kappa)>0.99$ and $a<0.002$, possible since $a\to a_0<0.001$.
Take two independent i.i.d.\ lists from $\mu$ with ordinary masses, cost
$c_R$ (also allowing $P_0=0$), $n$ nearest to
$(\sigma_D/(\delta_\kappa R^{2-a}))^2$ and common $h=n^{-b_h}$
satisfying \eqref{eq:s8-A1}. There are events of probability $1-o_D(1)$
on which the following hold simultaneously for all equal sizes
$N=M=m\in[n,2n]$ satisfying $|(\alpha-\beta)F_D|\le B_0d_n$.
For $R\ll l\ll1$,
$E(l)^{1/2}=O_D(d_n l^{m_0}+q l^{d/2-\gamma_d})$.

For every fixed $T\ge8$ the following bounds hold uniformly over prefixes and small apertures,
\begin{align}
 \limsup_{R\downarrow0}\sup_{2R\le l\le l_2}
 \frac{E(l)^{1/2}}{d_n l^{m_0}}&\le C(a_0,B_0),\label{eq:s8-A4}\\
 \limsup_{R\downarrow0}\left|\frac{\mathcal P_{TR}(U_*)}{Z_\Omega d_n}
 -\frac{(\alpha-\beta)F_D}{d_n}\right|
 &\le C(a_0,B_0)(\kappa^{2/3}+A^{-2}).\label{eq:s8-A5}
\end{align}
The $\kappa^{2/3}$ term may be dropped for $d=3$. Both limsups are along
arbitrary admissible configurations in these events as $R\downarrow0$
at fixed prefix and aperture.
\end{theorem}

Use $\mathcal E_{\rm tr}$ of Lemma~\ref{lem:quant-sampling}\textup{(ii)}
with exponent $Q+1$. By \eqref{eq:s2-winf}, with failure $O_D(n^{-Q})$
for any prescribed $Q>0$, uniformly in $R$ and over the window,
$W_\infty(\alpha,\mu)+W_\infty(\beta,\mu)\le w_n=C_Ds_n L^2$.
Use the corresponding maps $T_X,T_Y$. With $v_n=L^{-1/4}$ and the tests
$F_v,F_v^{\rm fr}$ of Lemma~\ref{lem:s6-singular-test}\textup{(i),(ii)},
\begin{equation}\label{eq:s8-A10}
 \sup_{n\le m\le2n,\ 4R\le v\le v_n}
 \begin{cases}
 |(\alpha-\beta)(F_v^{\rm fr}-F_D)| & d=2,\\
 |(\alpha-\beta)(F_v-F_D)| & d=3
 \end{cases}
 =o_{\Prob}(\sigma_n).
\end{equation}
Indeed at $v_n$ the singular error in $L^2(\mu)$ is $O_D(v_n^{2-d/2-a})$,
and its $v$-derivative has norm $O_D(v^{1-d/2-a})$, integrable at zero.
The regular term in space costs less. The frozen planar part $\Psi_h=Z_n$
converges in $L^2$, including the constant extension on the addition.
Apply Doob's $L^2$ inequality to each centered sum through $2n$, divide by $n$
and integrate the derivative bound. We take deterministic vanishing tolerances
in all such estimates at a further probability cost $o_D(1)$.

For $d=2,3$ the unpenalized continuum scaling $\phi$ of
Section~\ref{sec:prelim} satisfies $c\le\phi\le C$ uniformly over $D_R$
by the argument of Proposition~\ref{prop:preliminaries}\textup{(iv)}. Indeed
\[
 G_{h/2}(z-y)G_{h/2}(z-y')\le
 2^{3d/2}G_{h/\sqrt2}(z-y)G_h(y-y').
\]
Integrate against $(\phi\mu)^{\otimes2}$ and use $\phi(G_h*(\phi\mu))=1$
to get $[G_{h/2}*(\phi\mu)]^2\le2^{3d/2}G_{h/\sqrt2}*\mu\le C$.
Convolution with $G_{\sqrt3 h/2}$ bounds $1/\phi$ above. The common ball
volume bound gives the reverse. On the $h$-collar the reciprocal equation
and \eqref{eq:G2} give the same bounds and order-$j$ derivative bounds
$C_jh^{-j}$ for $\phi,\log\phi$. For $\varrho=w\1_\Omega/Z_\Omega$ the
$L^2$ limit in part~\textup{(iv)} is uniform too. Indeed $\sqrt\varrho$ converges
in $L^2$ as $R\downarrow0$ since the additions lie in $B_{3R}$, so the
Gaussian approximation error below tends to zero in either dimension.

\subsection{Planar score estimate}

Let $d=2$ and use $k$ from Section~\ref{sec:prelim}.
The boundary graphs and material rays
admit $O_D(1/t)$ balls of radius $t$ covering them. Their strips have area
$O_D(t)$, so translation gives $\|\sqrt\varrho-G_h*\sqrt\varrho\|_2=O_D(\sqrt h)$.
With $e=\varrho\phi-\sqrt\varrho$ extended by zero,
\[
 G_h*e+\frac{\sqrt\varrho}{\varrho\phi}e=\sqrt\varrho-G_h*\sqrt\varrho
 \quad\text{on }\Omega,\qquad \int e(G_h*e)\ge0,\qquad \|e\|_2\le C_D\sqrt h .
\]
Indeed pair with $e$ and factor the Gaussian. Thus the first two moments
of $(Y-z)/h$ under $k(z,\cdot)\mu$ differ from $0,I/2$ by $O_D(\sqrt h)$
in $L^2(\mu)$. Use the same translation estimate for polynomial Gaussian
numerators and divide by $G_h*(\varrho\phi)\gtrsim1$. Transporting both
arguments changes the normalized moments by $O_D(w_n/h)$ uniformly,
by integrating the derivative bound $C_D h^{-1}G_{2h}$ along the displacements.

Set $R_h=k\,\alpha\otimes\beta$, $\pi_0=(T_X,T_Y)_\#(k\,\mu^{\otimes2})$.
With the mass correction in relative entropy,
\begin{equation}\label{eq:s8-P1}
 \KL(\pi\Vert R_h)\le C_D(w_n/h)^2,\qquad \int |x-y|^2d\pi\le C_D h^2 .
\end{equation}
Data processing against the product laws gives
\[
 \KL(\pi_0\Vert R_h)\le\iint k(x,y)\log\frac{k(x,y)}{k(T_Xx,T_Yy)}
 \,d\mu^2+R_h(1)-1 .
\]
Both first variations vanish since $\int\nabla_x k(x,y)d\mu(y)=0$ throughout
the collar and likewise for columns. The Hessians of $\log k,k$ along the shifts cost
$C_Dh^{-2},C_Dh^{-2}G_{2h}$ respectively. Separation $\gtrsim\kappa R$
gives $\tau^{-1}\pi_0(P_0)=O_D(n^{-Q})$ for every fixed $Q$.
The optimum minimizes $\KL(\cdot\Vert R_h)+\tau^{-1}\int P_0$ and $P_0\ge0$.
The normalized reference integrates $e^{|x-y|^2/(2h^2)}$ uniformly by transport.
Entropy duality gives the second bound and, restricting the exponent to the
separated tail, $\int_{|x-y|\ge c\kappa R}|x-y|^2d\pi\le C_D w_n^2$.

Row masses relative to $\alpha$ are $1+O_D(w_n/h)$. By the chain rule the
row entropies $D_x$ against the normalized reference satisfy $\alpha D_x\le C_D(w_n/h)^2$.
Centered components of $(Y-x)/h$ have log moment generating function $\le C_D t^2$,
as do centered products of two components for $|t|\le c_D$. Use the exponential
square moment in the Taylor remainder at zero and Young's inequality for large
linear tilts. Duality gives squared first-moment errors $\le C_D D_x$ and
absolute second-moment errors $\le C_D(\sqrt{D_x}+D_x)$. By \eqref{eq:s6-A2},
the penalty tail, transposition and $h^{3/2}=o(\sigma_n)$,
\begin{equation}\label{eq:s8-P2}
 \|\nabla U\|_\alpha+\|\nabla V\|_\beta\le C_Dw_n,\qquad
 \int|h^{-2}\Cov_{K_x}Y-I/2|\,d\alpha\le C_D(\sqrt h+w_n/h).
\end{equation}
Repeating the proof of~\eqref{eq:s6-A11} with
$\|\nabla U\|_\alpha\le C_Dw_n$ and its transpose from~\eqref{eq:s8-P2}
in place of the energy bound gives
$\|\nabla\widetilde U\|_2+\|\nabla\widetilde V\|_2\le C_Dw_n$. For each fixed $J_1$,
\begin{equation}\label{eq:s8-P3}
 \Lambda=\nabla U\circ T_X-\nabla\widetilde U,\qquad
 \|\Lambda\|_{L^1(\Omega)}=o_D(\sigma_n L^{-J_1}).
\end{equation}

Discard atoms in $B_{10R}$ or within $10h$ of the boundary, of mass
$O_D(R^2+h)$. At a remaining atom $x_0$ require $|\nabla U(x_0)|\le h$ and
$|h^{-2}\Cov_{K_{x_0}}Y-I/2|\le\epsilon_1=(\sqrt h+w_n/h)^{1/2}$,
losing mass $O_D((w_n/h)^2+\epsilon_1)$ by \eqref{eq:s8-P2}.
Require also an anchor $x'$ with $|\nabla U(x')|\le h$ in each
$B(x_0+he_j,h/10)$ for a fixed $1/10$-net of unit vectors $e_j$.
Each ball has mass $\ge c_D h^2$. Fubini and the upper count in $B(x',2h)$
bound the additional loss by $C_D(w_n/h)^2$.
On $B(x_0,4h)$ the penalty vanishes and $u_0(z)=|z|^2/2-U(z)$ is convex
with $\nabla u_0(z)=K_zY$. At every anchor, convexity and both score bounds give
\[
 \log K_{x_0}e^{(x'-x_0)\cdot(Y-\nabla u_0(x_0))/\tau}
 =\frac{u_0(x')-u_0(x_0)-\nabla u_0(x_0)\cdot(x'-x_0)}{\tau}\le C .
\]
The net yields a uniform exponential moment of $|Y-x_0|/h$. Tilting to
$B(x_0,5w_n)$ thus controls every fixed normalized moment, and differentiating
changes the normalized covariance by $O(w_n/h)$ over this ball. Hence
$\|D^2U\|\le C(\epsilon_1+w_n/h)$ there. The affine interpolation costs
$Cw_n(\epsilon_1+w_n/h)$ in gradient on good preimages. On the rest use
Cauchy--Schwarz and the global $L^2$ bounds. All losses in mass decay by
powers, proving \eqref{eq:s8-P3} on either side. On small shells with $l\ge4R$
and $E(C_0l)\le cl^4$, \eqref{eq:s6-A13}--\eqref{eq:s6-A14} give
\begin{equation}\label{eq:s8-P4}
 \|\Lambda\|_{L^1(B_l\cap\Omega)}\le C_\kappa w_n l^2
 \qquad(w_n\ll h\ll R).
\end{equation}

\emph{Transmission across the rays.} Sum dyadically from $4R\le v\le v_n$ to $l_{\rm out}=L^{-20}$, possibly
an empty range. Suppose $e_l=E(C_0l)^{1/2}\le c l^2$ on these shells,
with $C_0$ sufficiently large and $c$ small for all fixed enlargements.
We claim, with uniform $C$,
\begin{equation}\label{eq:s8-P5}
 \left|(\alpha-\beta)F_D-\frac{\mathcal P_v(U_*)}{Z_\Omega}\right|
 \le o_D(d_n)+C\sum_l l^{-a}e_l
 \left[\sqrt{w_n/l}+(e_l/l^2)^{1/3}+\frac{e_l}{\epsilon_\kappa^2 l^2}\right].
\end{equation}
Use \eqref{eq:s8-A10} for $F_v^{\rm fr}$. Split $\psi(|x|/v)S$ by a smooth radial partition
of bounded overlap. On $l/2\le |x|\le2l$ each piece $G$ is continuous,
with piecewise bounds $C l^{-a-j}$ through order two by the planar formula.
Since $\nabla G$ misses the penalty, expand
$(\alpha-\beta)G=\int\nabla G\cdot\nabla U\,d\alpha+\mathcal R_G$.
For moves of length $D'\ge c\epsilon_\kappa l$ meeting the support,
the value and gradient bounds give remainder $C l^{-a}(D'/(\epsilon_\kappa l))^2$.
Shorter moves cannot cross the gap or reach the support from the addition.
Continue across the same straight wall. The remainder is $C l^{-a-2}(D')^2$
unless a material ray is crossed, when it is $\le C l^{-a-1}D'$.
Set $\lambda=\max(w_n/l,(e_l/l^2)^{2/3})$. Crossings with $D'>\lambda l$
cost $C l^{-a-2}e_l^2/\lambda$. Otherwise the source strip has empirical
mass $O(\lambda l^2)$ by transport, giving $C l^{-a}e_l\sqrt\lambda$
by Cauchy--Schwarz. This includes points on rays with either gradient trace.

As $w_n\ll\epsilon_\kappa v$, shifting $\nabla G$ back by $T_X$ costs
$C l^{-a}e_l(w_n/l+\sqrt{w_n/l})$ by the derivative bound and the same
strip argument. Equation~\eqref{eq:s8-P4} costs $C_\kappa w_n l^{1-a}$,
summing to $O_D(w_n l_{\rm out}^{1-a})=o_D(d_n)$.
For the outer remainder and $\Psi_h$ separately, derivatives cost
$C_DL^{C_D}$ on each piece. Near kinks the regular test is constant,
and elsewhere the reflections and inversion of Lemma~\ref{lem:s6-singular-test}\textup{(ii)}
extend pieces a distance $\gtrsim_D L^{-C_D}$, with no new rays near zero.
Longer moves cost $O_D(L^{C_D}h^2)$ by \eqref{eq:s8-P1}. The same strip
estimates and \eqref{eq:s8-P3} give total error
$o_D(\sigma_n)+O_D(L^{C_D}(h^2+h^{4/3}+h\sqrt{w_n}))=o_D(\sigma_n)$
since $b_h>3/8$. Transpose and take half the difference.
For $F_v^{\rm fr}$ the remainder in Lemma~\ref{lem:s6-singular-test}\textup{(ii)}
costs $O_D(w_n)o_D(L^{-4})=o_D(\sigma_n)$, proving \eqref{eq:s8-P5}.

For $e_l\le CK(d_n l^a+q l)$ the sum is at most
\begin{equation}\label{eq:s8-P6}
 CK(d_n\sqrt{w_n/v}+q\sqrt{w_n})+CK^{4/3}(d_n^{4/3}v^{(a-2)/3}+q^{4/3})
 +CK^2\epsilon_\kappa^{-2}(d_n^2v^{a-2}+q^2v^{-a}).
\end{equation}
Sum geometrically using $1/2-a,2/3-a,a>0$, uniformly near $a_0$.
This holds for any tail from its own lower endpoint, omitting $q$ throughout
if absent in the hypothesis. Both $q^{4/3},q\sqrt{w_n}=o(\sigma_n)$.

\subsection{Three-dimensional reference correction, local maximum principle, and linearization}

Until the bootstrap let $d=3$, $\delta_n=\sqrt{\log n/(nh^d)}=n^{-d_\delta}\sqrt{\log n}$,
$d_\delta=(1-3b_h)/2\in(0.062,0.0625)$, $r_*=n^{-0.172}$, $r_c=n^{-0.142}$.
Then $R\ll r_*\ll r_c$. Use Section~\ref{sec:empirical-corr},
\eqref{eq:G2}, \eqref{eq:G3}--\eqref{eq:G6}, \eqref{eq:s2-G7}, \eqref{eq:G8}, \eqref{eq:s2-cut}
and \eqref{eq:W2}--\eqref{eq:W6}, with even discrepancy order $j_0>5$
and derivatives through $3j_0+10$. The common charts, the uniform scaling
bounds above and $nh^3\gg L^2$ give uniformity in $R$.
With base size $n$ and common bound $\delta_n$, summing
$O_D(n^{-Q-2})$ failure probabilities covers all $m\in[n,2n]$.
Freeze the largest dyadic
$T\le c_{\rm tr}\delta_n^{-4}$ throughout the window ($4d_\delta<2b_h$).
For $f,g$ of \eqref{eq:G5}, $F(x,y)=f(x)+g(y)$, use the reference density
$W=k e^{F-P_0/\tau}$, writing $\int W$ against $\alpha\otimes\beta$.
Thus the reference entries of Lemma~\ref{lem:s6-toolkit}\textup{(a)} are $a_i b_j W(X_i,Y_j)$. Set
\[
 U=\tau(\Lambda_h+\log\phi+f+p_X),\quad V=\tau(\Lambda_h+\log\phi+g-p_Y),
 \quad \Lambda_h=-\tfrac34\log(\pi h^2),\quad J=We^u,\quad u=\Delta p .
\]
Indeed $G_h=e^{2\Lambda_h-|\cdot|^2/h^2}$. The residual prices have a common gauge.

\emph{Window estimates.} For a fixed kernel of degree $k_0\le3$ in $a_X,a_Y$ center each argument
before identifying labels. On distinct labels the unnormalized sum is
a martingale in $m$. Different unordered label sets are orthogonal by
centering, so Doob bounds the maximal $L^2$ norm after normalization by
$C n^{-k_0/2}$ times the kernel $L^2$ norm. Count labels separately in the
independent clouds, revealing both observations at each index.
For $j$ distinct labels center or integrate each remaining argument.
With $i$ centered the factor is $C n^{j-k_0-i/2}$ since unused labels give
falling factorials. Scalar terms cancel by antisymmetry at equal sizes.
Integrating bounds for $v\partial_v$ against $dv/v$ costs $O(L)$ over polynomial ratios.
Shell summation and Markov's inequality cost two further logarithms.

\emph{Local entropy.} Write $\mathcal E_W(v)=\int W|\Delta v|^2$, $\mathcal R(z)=\alpha z_X-\beta z_Y-\int W\Delta z$.
Take $b_i^*=C_{D,c_{\rm tr}}(\delta_n^2+h)+C_D B_{c'}(i)^2$ for small fixed
Gaussian parameter $c'$. Lemma~\ref{lem:overlap-voronoi} compares broader
Gaussians with unchanged links within $6h$. On the penalty support half
the Gaussian absorbs every polynomial, including differentiated factors,
since $R/h$ grows by a power. Thus the residual changes by $O_D(n^{-Q})$
times local variation for arbitrary $Q>0$. By \eqref{eq:W5}--\eqref{eq:W6},
\begin{equation}\label{eq:s8-D3}
 \begin{aligned}
 |\mathcal R(z)|&=\left|\int W(e^u-1)\Delta z\right|
 \le\int W(b_i^*+b_j^*)|\Delta z|,\\
 \|b^*v\|_\nu&\le\eta_0\mathcal E_W(v)^{1/2}+C_{D,\eta_0}L\delta_n^2\|v\|_\nu .
 \end{aligned}
\end{equation}
Here $h\ll\delta_n^2$, and choosing $c_{\rm tr}$ small makes $\eta_0,\|b^*\|_\infty$
arbitrarily small. The same weights control relative degree errors.
After the penalty tail estimate, the arguments for \eqref{eq:W1} and
\eqref{eq:W5}--\eqref{eq:W7} use the new reference only through
$W\le C_D W^0$, $W\gtrsim_D h^{-3}$ within $6h$ (both in density units,
$W^0=k$) and \eqref{eq:s8-D3}.
Since $L\delta_n^2=o(1)$ the exponential test of \eqref{eq:W1}, \eqref{eq:W7}
gives in one gauge $\|p_X\|_\infty+\|p_Y\|_\infty\le C_DL^2\delta_n^2/h$.
This extends from atoms to the domain by reciprocity and two-sided degree
bounds from counts. Sampled and conditional kernels are $O_D(n^{-Q})$ beyond
$D_{\max}=C_DL^2\sqrt{h\delta_n^2}\ll r_*$ since $b_h/2+d_\delta>0.207$.

For $l\ge r_*$ a cutoff on $B_l$ supported in $B_{2l}$ of Lipschitz constant
$C/l$ has energy $\le C_D h^2l$ by Gaussian moments. Sum \eqref{eq:W5}
using $\sum_{1\le 2^i<T}m_{2^i}=O_D(1)$ to get
\begin{equation}\label{eq:s8-D4}
 \|B_{c'}\|_{2,B_l}\le C_Dl^{3/2}(\delta_n+h/l),\qquad
 \|B_{c'}^2\|_{2,B_l}+\|b^*\|_{2,B_l}\le C_Dl^{3/2}(L\delta_n^2+h/l).
\end{equation}
Use either tag, $\nu$, or Lebesgue measure by averaging over $h$-balls
in \eqref{eq:W4}. Choose the smallest Gaussian exponent first to allow
finitely many broadenings. For $c$ in the sampled range, the relative
estimate \eqref{eq:s6-A16} of Lemma~\ref{lem:s6-toolkit}\textup{(a)} gives
\begin{equation}\label{eq:s8-D5}
 \mathscr D(l):=\int_{\min(|x|,|y|)<l} W(e^u-1)u
 \le C_D l^3(L\delta_n^2+h/l)^2+
 \frac{C_Dh^2}{l^2}\int_{B_{3l}}|p-c|^2d\nu+O_D(n^{-Q}).
\end{equation}
Indeed the test $\chi^2(p-c)$ there uses \eqref{eq:s8-D3}--\eqref{eq:s8-D4}
and $D_{\max}\ll l$ for localization. The coefficient of the cutoff difference satisfies
\begin{equation}\label{eq:s8-D6}
 |x-y|^2W(e^u-1)/u\le C_Dh^2(\Gamma_{c_1}(x,y)+We^u)
\end{equation}
with continuous quotient and $c_1>0$. Use $We^u$
when $u\ge|x-y|^2/(2h^2)$, otherwise $(e^u-1)/u\le e^{u_+}$.
Both degrees are bounded. A constant cutoff gives $\mathscr D(\infty)\le C_DL^2\delta_n^4$.

\emph{Local maximum principle.} For $r_*\le l\le1$ let $\rho_l=hM_l/l$, $\eta'>0$, and suppose
\begin{equation}\label{eq:s8-D7}
 L\delta_n^2\le\rho_l,\quad L^2\rho_l\to0,\quad M_l/L^2\to\infty,\qquad
 \sup_{B_{sl}}|p-c|\le C M_l s^{1-\eta'}\quad(s\ge1).
\end{equation}
If $(p-c)/M_l\to0$ in $L^1(\nu/l^3)$ on every fixed $B_{sl}$, then
$\sup_{B_l}|p-c|=o(M_l)$. For either sign $\varsigma$ put
$Z'=\varsigma(p-c)-\theta$, $\theta=C_1M_l(|x|/l-1)_+$, so
$Z'\le-M_l|x|/l$ outside a fixed multiple for large $C_1$.
For $1\le p_0'\le C_2 L$ set $S'=M_l/p_0'$, $v=e^{Z'/(2S')}$ and
$t=\varsigma\Delta\theta$, so $\varsigma\Delta Z'=u-t$, $|t|\le C_1\rho_l|x-y|/h$.
We prove
\begin{equation}\label{eq:s8-D8}
 \int W|\Delta(v^2)|\le C_D(\rho_l/S')\|v\|_\nu^2 .
\end{equation}
Test \eqref{eq:s8-D3} by $\varsigma v^2$ and transfer $e^t-1$ to get
\[
 \mathcal I:=\int We^t|e^{u-t}-1||\Delta(v^2)|
 \le\int W(b_i^*+b_j^*+|e^t-1|)|\Delta(v^2)|.
\]
Beyond $hL$ the right side, variation and energy cost $O_D(n^{-Q})\|v\|_\nu^2$
by the reference Gaussian even with $e^{|t|}$. Else $t=o(1)$. On
$|u-t|\ge1$ absorb the right side into $\mathcal I/2$ and control variation
and energy by $C\mathcal I$ since $|\Delta v|^2\le|\Delta(v^2)|$.
On $|u-t|<1$ the ratio $v_i/v_j$ is bounded above and below and
$|u-t|=2S'|\log(v_i/v_j)|\ge4S'|\Delta v|/(v_i+v_j)$.
Thus the integrand controls $cS'W|\Delta v|^2$ there.
Use $\int Wt^2(v_i^2+v_j^2)\le C_D\rho_l^2\|v\|_\nu^2$ and Cauchy--Schwarz
only on small increments to obtain
\[
 \mathcal I\le C(\mathcal I/S')^{1/2}
 [\eta_0\mathcal I^{1/2}+C_D(\rho_l+L\delta_n^2)\|v\|_\nu]+O_D(n^{-Q})\|v\|_\nu^2 .
\]
Thus $\mathcal E_W(v)\le C\mathcal I$ up to tails suffices. The prefactor
gives $C\eta_0\mathcal I/\sqrt{S'}\le C\eta_0\mathcal I$, which we absorb.
Hence $\mathcal I\le C_D\rho_l^2\|v\|_\nu^2/S'$ by the polynomial scale bounds.
Variation costs $C\mathcal I+C_D(\mathcal I/S')^{1/2}\|v\|_\nu$ plus tails,
proving \eqref{eq:s8-D8}.

Test likewise with signed superlevels of $Z'$. Long edges are negligible
relative to \eqref{eq:s2-cut} since every atom weighs $\ge1/(4n)$.
At least half the crossing weight has $|u-t|<1$. If the maximum plateau
has mass $w'<h^3$, its flow is $\gtrsim_D w'$ and the weight to new
mass $w''$ is $\le C_D h^{-3}w'w''$. Lowering by two thus reaches
mass $\ge c_Dh^3$. Since $S'\ge1$, levels below $e^{-2}\max v^2$ have at
least this mass, hence crossing $\gtrsim_D h w'^{2/3}$ for level mass
$w'\le1/2$. Otherwise $(w')^{2/3}\le2w'$. Use Minkowski on indicator
layers of $\min(v^2,e^{-2}\max v^2)\ge e^{-2}v^2$ to get
\begin{align*}
 \|v^2\|_{3/2,\nu}&\le C_D(\|v^2\|_{1,\nu}+h^{-1}\int W|\Delta(v^2)|)
 \le C_D(p_0'/l)\|v^2\|_{1,\nu},\\
 \|e^{Z'/M_l}\|_{3p_0'/2,\nu/l^3}&\le(C_Dp_0')^{1/p_0'}\|e^{Z'/M_l}\|_{p_0',\nu/l^3}.
\end{align*}
Here $l^{-2}(p_0'/l)=p_0'l^{-3}$. Iterate from fixed $p_0\ge1$ to the first exponent $\ge C_2L/2$.
The product is $\le e^{C_D(1+\log p_0)/p_0}$. The last norm controls
the maximum within $(4nl^3)^{2/(C_2L)}$. The initial integral has limsup
bounded independently of fixed $p_0$ by local convergence and boundedness,
then linear decay against polynomial ball growth. Let $n\to\infty$, then
$C_2,p_0\to\infty$ for both signs.

\emph{Degree expansion.} On a fixed enlargement of $B_l$, $l\ge r_*$, assume
\begin{equation}\label{eq:s8-D9}
 \mathscr D(C_D l)\le C_D\sigma_l^2 l^3,\qquad L\delta_n^2+h/l\le C_D\sigma_l,\qquad \sigma_l=o(1).
\end{equation}
Allow successive fixed enlargements, using the whole domain at outer scale.
Write $[H]_j=\sum_{i=0}^j h^i|\nabla^iH|$,
$d_X=\int W\,d\beta$, $d_Y=\int W\,d\alpha$ and
\begin{equation}\label{eq:s8-D10}
 \bar p_X=\frac{1-d_X+\int Wp_Y\,d\beta}{d_X},\qquad
 \bar p_Y=\frac{d_Y-1+\int Wp_X\,d\alpha}{d_Y}.
\end{equation}
Degrees are $\asymp_D1$ with bounded scaled derivatives. At atoms
$d_X(\bar p_X-p_X)=\int W(e^u-1-u)d\beta$ and
$d_Y(p_Y-\bar p_Y)=\int W(e^u-1-u)d\alpha$.
Since $0\le e^u-1-u\le u(e^u-1)$ the empirical $L^1$ errors are $O_D(l^3\sigma_l^2)$.

Write $(A_2,A_1)$ for domination by two terms of $L^2,L^1$ norms
$\le A_2 l^{3/2},A_1 l^3$, respectively, for Lebesgue or empirical measures,
on pairs with any fixed Gaussian envelope. Polynomial distance factors
in $|x-y|/h$ merely broaden it. All sampled price differences, including
like tags, admit $C_D(\sigma_l,\sigma_l^2)$. Indeed the even convex function
$M_1(t)=t^2/(1+|t|)$ satisfies $M_1(u)\le C(e^u-1)u$ and
$M_1(ku)\le k^2M_1(u)$ for integers $k\ge1$.
Apply Lemma~\ref{lem:overlap-voronoi}\textup{(ii)} with $M_1$ and insert an
opposite tag for like tags. Links within $6h$ have $W\gtrsim_D h^{-3}$.
Chains through distance $hL=o(l)$ stay in the enlargement and longer
tails absorb all polynomial bounds. Split at absolute difference one.

Put $B_X^{(2)}=\int kF\,da_Y+\tfrac12\int kF^2d\mu$. We have, also by transposition for $Y$,
\begin{equation}\label{eq:s8-D11}
 \begin{aligned}
 \|[1-d_X]_j\|_2&\le C_Dl^{3/2}\sigma_l,\qquad
 \|[B_X^{(2)}]_j\|_2\le C_Dl^{3/2}(L\delta_n^2+h/l),\\
 \int_{B_l}[d_X-1-B_X^{(2)}]_j\,dx
 &\le C_D l^3 L^C(\delta_n^4+\delta_n\sigma_l+\sigma_l^2).
 \end{aligned}
\end{equation}
Expand $e^F$ through degree two. The linear term $P^{T+1}a_Y$ costs
$C_D\delta_n T^{-3/4}\lesssim_D\delta_n^4$ with derivatives by \eqref{eq:G4}--\eqref{eq:G6}.
By \eqref{eq:W3} and \eqref{eq:s2-G7}, $B_X^{(2)}$ costs
$C_D(B_{c'}^2+\delta_n B_{c'})$. The cubic remainder and quadratic
discrepancy cost $C_D(B_{c'}^3+\delta_n B_{c'}^2)$ up to negligible
penalty tails. Differentiation preserves at least three factors of $F$
or its derivatives in the cubic bound, with extra factors bounded.
Apply \eqref{eq:s8-D4} and Cauchy--Schwarz with $h/l\ll\delta_n$.
In particular \eqref{eq:s8-D9} absorbs $O_D(l^3 L\delta_n^3)$ into $C_Dl^3\delta_n\sigma_l$.

Differences of barred prices and their scaled derivatives obey the same
$C_D(\sigma_l,\sigma_l^2)$ bound for all pairs of measures, including
individual positive-order derivatives. When differentiating the normalized
average of $p_Y$, first subtract a source price, then average over source atoms
within $h$, and transpose for $p_X$. Scaled kernel derivatives cost $C_D\Gamma_c$,
and the defect costs $C_D[1-d_X]_j$. For differences insert independent
atoms from both averaging kernels, also at coincident centers. Jensen
and Fubini reduce both norms to sampled differences since integrating
two Gaussian envelopes leaves a broader one by completing squares and
upper counts, also for a normalized ball indicator in one factor.

\emph{Weak equation.} For smooth common tests $z$ with $|\nabla^jz|\le C_D Z_1 l^{1-j}$,
$j\ge1$, varying on a smooth shell of scale $l$ (constants inside allowed),
or on fixed outer patches, write $\bar p=(\bar p_X+\bar p_Y)/2$. Then
\begin{equation}\label{eq:s8-D12}
 \left|\mathcal R(z)-\tfrac{h^2}2\int\nabla\bar p\cdot\nabla z\,d\mu\right|
 \le C_D L^C h Z_1 l^3(\sigma_l^2+\delta_n\sigma_l+\sigma_l\sqrt{h/l}).
\end{equation}
Replace $e^u-1$ by $u$ in \eqref{eq:s8-D3}. Up to distance $hL$ this costs
$C_D hL Z_1\mathscr D(C_D l)$ by quasiconvexity. Beyond, for
$u\ge|x-y|^2/(2h^2)$ use $|x-y|(e^u-1-u)\le2h(e^u-1)u$ since $|x-y|/u\le2h$.
Otherwise $We^u,W,W|u|$ have negligible tails. Insert the bars by
\eqref{eq:s8-D10} and Gaussian integration. In units $h Z_1 l^3$,
removing $e^F$ and the penalty costs $C_D[(\delta_n+h/l)\sigma_l+\sigma_l^2]$
by \eqref{eq:s8-D4}, pairing the two terms with $L^2$ and sup bounds.
Replace each law successively by $\mu$ via \eqref{eq:s2-G7} at cost
$C_D\delta_n(\sigma_l+\sigma_l^2)$ in these units. Scaled derivatives
of test differences cost $C_DhZ_1(1+|x-y|/h)$ even for exterior chords,
using only endpoint derivatives and quasiconvexity. Symmetry leaves
$\iint k(\bar p(x)-\bar p(y))(z(x)-z(y))\,d\mu^2$.

Remove jumps beyond $hL$ and a boundary strip of width $C_DhL^2$.
Its relative volume $O_D(hL^2/l)$ costs $C_D(\sigma_l\sqrt{hL^2/l}+\sigma_l^2)$
in the same units for both pair and derivative integrals. Elsewhere
\begin{equation}\label{eq:s8-D13}
 k(x,y)d\mu(x)d\mu(y)=G_h(x-y)d\mu(x)dy\,[1+O_D(hL/l)]
 \qquad(|x-y|\le hL).
\end{equation}
Indeed the trial $-\tfrac12\log(w/Z_\Omega)$ in the log reciprocal equation
has residual $O_D(h/l)$ locally by $|\nabla^jw|\le C_{D,j}l^{-j}$, bounded globally.
Subtract and integrate along the segment of log factors. The difference solves
$(I+\bar P)v'=f'$ with this forcing and an average of normalized Gaussian
rows, bounded above by $C_D\Gamma_c$ and below by $c_Dh^{-3}$ within $2h$.
In the overlap inverse of Lemma~\ref{lem:overlap-voronoi}, truncate after
$C_D L$ steps for error $O_D(n^{-Q})$. Each jump may be restricted to
$hL$ at negligible cost since $|\bar P-\bar P^2|/2$ has mass $\le1$.
This proves locality on the stated strip scale. In $G_h*(\phi\mu)$
subtract the local constant before taking scaled positive derivatives.
The error integrates to $O_D(h/l)$ by Gaussian cancellation and the
interior estimate for $\phi$. Differentiate the reciprocal to obtain
$h|\nabla\log\phi|\le C_D h/l$ and the corresponding higher bounds.
Integrate the price difference along the interior segment and translate
to the gradient point. Freezing the density and test gradient there costs
$C_D L^C(h/l)(\sigma_l+\sigma_l^2)$ in the same units, moving the strip
by $O(hL)$ at its previous cost. Gaussian covariance $h^2I/2$ gives
\eqref{eq:s8-D12} without any sharp shell truncation.

\emph{Quadratic terms.} For small fixed $v_0$, uniformly over the window and $r_*\le v\le v_0$, with probability $1-o_D(1)$,
\begin{equation}\label{eq:s8-D14}
 |\mathcal R(F_v)|\le C_DL^C(h\delta_n^3+\sigma_n).
\end{equation}
Expand the product laws and $e^F$. On each dyadic shell $l\ge v$ use
$|\nabla F_v|\le C_D l^{-2-a}$. Degrees at least three cost at most
\[
 C_D h l^{1-a}\big[(\delta_n+h/l)(L\delta_n^2+h/l)
       +\delta_n(\delta_n+h/l)^2+\delta_n^2(\delta_n+h/l)\big].
\]
Indeed integrate the cubic remainder against the actual laws by \eqref{eq:W3},
\eqref{eq:s8-D4} and Cauchy--Schwarz. Apply \eqref{eq:s2-G7} per discrepancy
to lower Taylor terms as in \eqref{eq:s8-D12}, absorbing degree four and negligible penalty tails.
Sum using $h/l\ll\delta_n$, $hv^{-a}\ll\delta_n^2$
($b_h-0.172>d_\delta$, $b_h-0.172a>2d_\delta$).
By \eqref{eq:G13} the linear term $(a_X-a_Y)(P^{T+1}F_v)$ costs
$O_D(L^C\sigma_n)$ by contraction and the window estimate, also for $v\partial_v$.

Set $S_0=\sum_{j=1}^T(-P)^j$, $H_0=\sum_{j=1}^T P^j$,
$\mathsf S=I+S_0$, $\mathsf H=I+H_0$, with identities acting directly
on measures. Then $f+g=S_0(a_X+a_Y)$ and $f-g=H_0(a_X-a_Y)$.
On $L^2(\mu)$, $\|S_0\|+\|\mathsf S\|\le C$, $\|H_0\|\le T$. With $r$ the maximal row or column norm,
\begin{equation}\label{eq:s8-D15}
 \|S_0\|_\infty+\|H_0\|_\infty\le C_Dh^{-3},\qquad
 r(S_0)\le C_D h^{-3/2},\quad r(H_0)\le C_D h^{-3/2}\delta_n^{-1}.
\end{equation}
Sum \eqref{eq:G3} and the row squares as in \eqref{eq:G4}, using $T^{1/4}\asymp_D\delta_n^{-1}$
and $S_0=-P(I-P^T)(I+P)^{-1}$ for the sharper row bound.
Peel off the first $P$ and use \eqref{eq:G2} for the same differentiated row
bounds with factors $h^j$. Put $z=F_v$, $C_z(x,y)=k(x,y)(z(x)-z(y))$,
$d_z=(I-P)z$ and $V_v=C_Dv^{-1/2-a}$. Then
$\|(\int k(\cdot,y)|z(\cdot)-z(y)|^2d\mu(y))^{1/2}\|_2\le h V_v$
by summing $C_Dh^2 l^{-1-2a}$, with longer jumps beyond a small multiple
of $v$ negligible. This also holds for $v\partial_v F_v$.

The quadratic term pairs $-C_z$ with
\[
 (a_X+f\mu)\otimes(a_Y+g\mu)
 +(fa_X+\tfrac12 f^2\mu)\otimes\mu+\mu\otimes(ga_Y+\tfrac12 g^2\mu).
\]
By skew symmetry the first gives the kernel $\mathsf S C_z\mathsf H/2$
on $a_X+a_Y,a_X-a_Y$. The others pair $-d_z$ with $fa_X-ga_Y+(f^2-g^2)\mu/2$.
Since $2(fa_X-ga_Y)=(f+g)(a_X-a_Y)+(f-g)(a_X+a_Y)$, the remaining
kernels are $S_0M_{d_z},M_{d_z}H_0,S_0M_{d_z}H_0$ or transposes,
where $M_{d_z}$ multiplies by $d_z$. For each such kernel $\mathcal K_z$,
\begin{equation}\label{eq:s8-D16}
 \|\mathcal K_z\|_\HS\le C_D h^{-3/2}\delta_n^{-1}hV_v,\qquad
 \|\diag \mathcal K_z\|_2\le C_Dh^{-3}\delta_n^{-1}hV_v .
\end{equation}
Indeed $\|C_z\|_\HS\le C_Dh^{-3/2}hV_v$ and
$A_z=\int |C_z(\cdot,y)|d\mu(y)$ satisfies $\|d_z\|_2\le\|A_z\|_2\le hV_v$.
Rows of $C_zH_0$ cost $A_z r(H_0)$, its diagonal $C_D h^{-3}A_z$,
and $\diag C_z=0$. Left multiplication by $\mathsf S$ is bounded in
Hilbert--Schmidt norm, with extra diagonal cost at most $r(S_0)$ times
the preceding Hilbert--Schmidt bound. Use $|d_z|$ for $A_z$ in the
multiplication terms. Subtracting both marginal averages and restoring
the global average preserves the bounds. Cloud exchange negates the
quadratic expression, cancelling its diagonal mean for every $\mu$.
The window bound $C_D L^C(n^{-1}h^{-3/2}+n^{-3/2}h^{-3})\delta_n^{-1}h r_*^{-1/2-a}$
is $o_D(\sigma_n)$ since $\min(1-b_h/2,3/2-2b_h)-d_\delta-0.172(1/2+a)>1/2$,
proving \eqref{eq:s8-D14}.

\emph{Oscillation near zero.} For large fixed $K$ we claim on both tags
\begin{equation}\label{eq:s8-D17}
 \osc_{B_l}p\le M(l):=L^K(\delta_n^2 l^{0.99}+\delta_n^3)/h,\qquad r_*\le l\le1 .
\end{equation}
If this fails, take the last violating doubling $l$ up to one. The global bound forces
$l\to0$ for $K>3$. With $c$ the tagged average on $B_l$, the larger doublings
and the global bound give
$\sup_{B_{sl}}|p-c|\le C_D M(l)s^{0.99}$ for $s\ge1$.
Equation~\eqref{eq:s8-D5} gives \eqref{eq:s8-D9} at radii $t\ge l$ with
\begin{equation}\label{eq:s8-D18}
 \sigma_t=C_D L^K(\delta_n^2t^{-0.01}+\delta_n^3/t).
\end{equation}
These dominate $L\delta_n^2+h/t$ and decay polynomially since
$2d_\delta>0.00172$, $b_h>3d_\delta>0.186>0.172$.
For $M_l=M(l)$ and $\rho_l=hM_l/l$ this gives \eqref{eq:s8-D7} with
$\eta'=0.01$, including $M_l/L^2\to\infty$.

In coordinates $x/l$, $(\bar p_X-c)/M_l,(\bar p_Y-c)/M_l$ converge
subsequentially in local $L^1$ to a common $p_*$, with
$\int_{B_s}|\nabla p_*|^2\le C_Ds^{3-0.02}$ for fixed $s\ge1$.
Indeed \eqref{eq:s8-D10} and Gaussian tails give local sup bounds.
The scaled gradient $h\nabla\bar p_i/\rho_l$ has a locally bounded
$L^2$ part and a vanishing $L^1$ part since
$\sigma_{sl}/\rho_l\le C_Ds^{-0.01}$ and $\sigma_{sl}^2/\rho_l\to0$.
Use $W^{1,1}$ compactness on fixed conical annuli and distributional
gradient convergence. The sup bound controls omitted inner balls since
$R/l\to0$, and independent averages at the same center give equality
of limits by the difference estimate. Transported sampled prices have
the same normalized limit by \eqref{eq:s8-D10}. Indeed moving bar values
costs $C_D(w_n/h)(\sigma_l+\sigma_l^2)/M_l$ on average by taking derivative
suprema within $2w_n$ with broader Gaussian envelopes.
Thus $p_*$ has zero weighted mean on $B_1$.

On a fixed rescaled annulus \eqref{eq:s8-D3}--\eqref{eq:s8-D4} give
$|\mathcal R(z)|\le C_Dhl^2(L\delta_n^2+h/l)$ for smooth angular-radial tests.
Divide by $h^2M_l l=h\rho_l l^2$. This and the error in \eqref{eq:s8-D12}
vanish by $K>3$ and polynomial decay of $\sigma_l,\delta_n,\sqrt{h/l}$.
Thus $p_*$ is weighted Neumann harmonic on the punctured cone.
By Lemma~\ref{lem:s6-ext-modes} with $\lambda=0.99<\lambda_2(\kappa)$,
finite energy at zero leaves only the constant and first growing mode.
Apply \eqref{eq:s8-D14} to $F_{8l}$ and \eqref{eq:s8-D12} to its smooth
dyadic partition including the outer term. The errors sum to
\begin{equation}\label{eq:s8-D19}
 C_D L^C h\sum_{t\ge l} t^{1-a}(\sigma_t^2+\delta_n\sigma_t+\sigma_t\sqrt{h/t}).
\end{equation}
Divide by $h^2M_l l^{-a}=L^K h(\delta_n^2l^{0.99-a}+\delta_n^3l^{-a})$.
Equation~\eqref{eq:s8-D14} becomes negligible for $K>C+2$ since
$b_h+3d_\delta<1/2$. The square and root terms are bounded respectively by
$C_D L^{C+K}(\delta_n+\delta_n^3/l)$ and
$C_D L^C(\sqrt h/\delta_n+\sqrt{h/l})$, both $o(1)$ as $b_h/2>d_\delta$.
By global entropy, \eqref{eq:s8-D9} holds with $\sigma_t$ the minimum
of \eqref{eq:s8-D18} and $C_D L(\delta_n^2t^{-3/2}+h/t)$.
For the middle term use \eqref{eq:s8-D18} up to $L^{-H_1}$, giving
$C_DL^C(L^{-H_1(0.99-a)}+\delta_n)$ by geometric summation.
Beyond, the global bound gives $C_D L^{C+2+H_1(1/2+a)-K}$ plus
polynomially vanishing terms.
Choose $H_1$ large, then $K$ larger, since the earlier losses $L^C$
are independent of both. By \eqref{eq:s6-A7} the regular term before
multiplication by $h^2$ costs $O_D(M_l l^{1+a})=o_D(M_l l^{-a})$.
Passing to the limit in \eqref{eq:s6-A6} gives $\mathcal P_8(p_*)=0$.
By \eqref{eq:s6-A8} and centering, $p_*=0$. Now \eqref{eq:s8-D7}--\eqref{eq:s8-D8}
contradict the violation, proving \eqref{eq:s8-D17} and hence \eqref{eq:s8-D18} for $t\ge r_*$.

\emph{Gradient comparison up to $r_c$.} Use \eqref{eq:s6-A11}--\eqref{eq:s6-A14} for the physical potentials.
Within distance $H$ of $\overline\Omega$,
$|\nabla U|+|\nabla V|\le C_D(D_{\max}+H)$.
Indeed opposite atom potentials are $O_D(h^2(1+L^2\delta_n^2/h))$.
Compare the denominator with an atom within $H+2w_n$.
Separation excludes the penalty there for $H\ll\kappa R$, otherwise it
costs $O_D(H^2)$. Tails beyond $C_D(D_{\max}+H)$ are negligible and the
extended penalty gradient is $O_D(|x-y|)$.

Take a deterministic annular field $G$ at scale $l$, with
$|\nabla^jG|\le C_Dl^{-2-a-j}$ for $j=0,1$, as for pieces of $\nabla F_v$
and their $v\partial_v$ derivatives. For small $l\ge4R$ on unchanged
annuli with $E(C_0l)\le cl^5$,
\begin{equation}\label{eq:s8-D22}
 \left|\int G\cdot\nabla U\,d\alpha-\int G\cdot\nabla\widetilde U\,d\mu\right|
 \le C_D w_n l^{1-a}.
\end{equation}
Indeed the uniform anchor hypothesis in \eqref{eq:s6-A14} bounds
$\int_{B_{Cl}}\Delta f_*\le C_D l^3$, $f_*=C_\kappa|x|^2/2-U$, and
$|\nabla U|\le C_Dl$ for the test shift. Use \eqref{eq:s6-A13} and the
local continuation on unchanged annuli. Below $r_*$ this sums to
$o_D(\sigma_n)$ since $1/3+0.172(1-a)>1/2$.

For $l\ge r_*$ the notch is remote. A boundary layer of width $h\le H\ll l$
with cutoff derivative $O(1/H)$ contributes at most
\begin{equation}\label{eq:s8-D23}
 C_D w_n l^{-a}(D_{\max}+H).
\end{equation}
Indeed integrating against an enlarged cutoff after separating the quadratic
part gives $\int\Delta f_*\le C_Dl^2(H+D_{\max})$ on the strip.
The test shift costs $C_Dw_n l^{-2-a}(H^{-1}+l^{-1})(D_{\max}+H)l^2H$.
This is summably $o_D(\sigma_n)$ through $H_{\rm it}=C_D hL^2/\delta_n$
since $\min(b_h/2+d_\delta,b_h-d_\delta)>0.207>1/6+0.172a$
and $b_h-d_\delta>0.22$.

On enlarged annuli $r_*\le l\le r_c$, and for energy on full balls, we have
\begin{align}
 \int |\nabla U|^2d\alpha&\le C_D h^2 l^3\epsilon_l^2,\qquad
 \int |h^{-2}\Cov_{K_x}Y-I/2|d\alpha\le C_D l^3\epsilon_l,\quad
 \epsilon_l=C_D L^C(\delta_n+\sigma_l+\sqrt{h/l}),\label{eq:s8-D24}\\
 E(l)&\le C_D h^2 l^3\qquad(l\ge r_*).\label{eq:s8-D25}
\end{align}
Indeed integrated row entropy relative to normalized $k\,d\beta$ costs
$O_D(l^3(\sigma_l^2+\delta_n^2))$. Relative to $W\,d\beta$ it is bounded
before normalization by $\mathscr D(C_Dl)$. Changing reference costs another
such entropy and $C\int k F^2$ by boundedness of $F$ and the scalar inequality
$\int F(We^u-W)\le\KL(We^u\Vert W)+\int W(e^F-1-F)$ on the restricted rows.
Use \eqref{eq:s8-D4}. The penalty cross term is bounded above by
$\int WP_0/\tau=O_D(n^{-Q})$, and normalization removes row-mass entropy.
Exponential square moments give \eqref{eq:s8-D25} on both tags.
Use the moment argument of \eqref{eq:s8-P2}. Reference moments differ
from continuum ones by $O_D(\delta_n)$ by \eqref{eq:s2-G7}, and the latter
from Gaussian moments by $O_D(hL/l)$ by \eqref{eq:s8-D13} off a strip
of width $C_DhL^2$. Uniform bounds on the strip give \eqref{eq:s8-D24}.

Outside this strip require $|\nabla U|\le h$ at the atom $z$ and at an
anchor in each net ball as in \eqref{eq:s8-P3}. On $B(z,5w_n)$ the tilt
then gives $\|D^2U\|\le C_D(|h^{-2}\Cov_{K_z}Y-I/2|+w_n/h)$.
Interpolation costs $Cw_n$ times this bound. Every bad atom has within
$2h$ a ball of radius $ch$ with sampled mass $\ge ch^3$ where $|\nabla U|>ch$.
Use the failed anchor ball or, when the atom fails, monotonicity of
$\nabla(|x|^2/2-U)$ a small fraction of $h$ towards $-\nabla U$.
Maximal disjoint selection and \eqref{eq:s8-D24} bound the volume of the
entire $Ch$-neighborhood of bad preimages by $C_D l^3\epsilon_l^2$.
Cut off there with derivative $O(1/h)$, retaining the $Cw_n$ enlargement.
Then \eqref{eq:s6-A13} uses a Laplacian integral bounded by $C_D$ times
this volume plus $C h^{-1}\int|\nabla U|dx$ on the neighborhood.
The latter integral before division by $h$ is $\le C_Dl^3(h\epsilon_l+w_n)$.
Indeed monotonicity towards $-\nabla U$ at distance $Cw_n$ gives
$|\nabla U(x)|\le Cw_n+Cw_n^{-3}\int_{B(x,C'w_n)}|\nabla U|d\alpha$
using a directional ball of mass $\gtrsim w_n^3$ by transport.
Apply Fubini and \eqref{eq:s8-D24}. Including the test shift by the
same moment bound and restoring the strip by \eqref{eq:s8-D23} gives total error
\begin{equation}\label{eq:s8-D26}
 C_D w_n l^{1-a}(\epsilon_l+w_n/h)+C_Dw_n l^{-a}(D_{\max}+hL^2).
\end{equation}
With $\lambda_*=0.172$, $\lambda_c=0.142$ the first term decays up to logarithms with exponent at least
\[
 \tfrac13+\min\{\lambda_c(1-a)+d_\delta,\ \lambda_c(0.99-a)+2d_\delta,\
 3d_\delta-\lambda_*a,\ b_h/2+\lambda_c(1/2-a),\ 1/3-b_h+\lambda_c(1-a)\}>\tfrac12 .
\]

\emph{Interior linearization.} For $l\ge r_c$ put $H=H_{\rm it}$. Mollify a distance cutoff with derivative
$O(1/H)$ to retain $G_I=G$ beyond $20H$, zero within $10H$ of the boundary.
Apply \eqref{eq:s8-D23} to $G-G_I$. Define $\bar U,\bar V$ by replacing $p_X,p_Y$
by their bars. Against $G_I$, replacing sampled $\nabla U$ by $\nabla\bar U$ costs
\begin{equation}\label{eq:s8-D27}
 C_D L^C h l^{1-a}\sigma_l^2 .
\end{equation}
Indeed differentiation of the true row and \eqref{eq:s8-D10} gives
\[
 d_X\nabla\bar p_X-\nabla p_X
 =\int\nabla_x W(e^u-1-\bar p_X+p_Y)\,d\beta .
\]
Use $|h\nabla\log W|\le C_D(1+|x-y|/h)$, splitting $e^u-1-u$ at $hL$
as in \eqref{eq:s8-D12}, and \eqref{eq:s8-D10} on $p_X-\bar p_X$.
The product $(d_X-1)h\nabla\bar p_X$ costs $C_D l^3\sigma_l^2$ in $L^1$
by \eqref{eq:s8-D11} and the two derivative bounds. This also proves
the absolute estimate without $G_I$, dividing \eqref{eq:s8-D27} by $l^{-2-a}$.

For $\mu$ integrate by parts with no boundary term. Locally
$\|\widetilde U-\bar U\|_1\le C_DL^C l^3[h^2\sigma_l^2+w_n h(\delta_n+\sigma_l)]$.
Indeed insert $\bar U$ at each interpolation atom. Value and slope errors
use \eqref{eq:s8-D10}, \eqref{eq:s8-D27}. The supremum of $h^{-1}|\nabla\bar U|$
within $Cw_n$ admits $C_D(\delta_n+\sigma_l,\sigma_l^2)$ by
\eqref{eq:W3}--\eqref{eq:W5}, \eqref{eq:s8-D13} and broadened derivative bounds.
Thus on the transition strip replace the second bracket term by
$w_n h[(\delta_n+\sigma_l)\sqrt{H/l}+\sigma_l^2]$ by Cauchy--Schwarz on
volume $O_D(l^2H)$. Since the density derivative costs $C_D/l$, the error is
\begin{equation}\label{eq:s8-D28}
 C_D L^C l^{1-a}\left[\frac{h^2}H\sigma_l^2+\frac{w_n h}l(\delta_n+\sigma_l)
 +\frac{w_n h}H(\delta_n+\sigma_l)\sqrt{H/l}\right],
\end{equation}
absorbing $w_n h\sigma_l^2/H$ in the first term. Transpose for $V$.
Both errors sum to $o_D(\sigma_n)$. Indeed $b_h+4d_\delta>1/2$ and
$b_h+6d_\delta-\lambda_c(1+a)>1/2$ handle \eqref{eq:s8-D27} and the first term.
For the other two, \eqref{eq:s8-D18} gives respectively
\begin{align*}
 \tfrac13+b_h+\min\{d_\delta-\lambda_c a,2d_\delta-\lambda_c(0.01+a),3d_\delta-\lambda_c(1+a)\}&>\tfrac12,\\
 \tfrac13+(b_h-d_\delta)/2+\min\{2d_\delta,3d_\delta,4d_\delta-\lambda_c(1/2+a)\}&>\tfrac12.
\end{align*}

\subsection{Flat-Gaussian iteration and cubic cloud-exchange cancellation}

Only the discrepancies $a_X(G_I\cdot\nabla\bar U)-a_Y(G_I\cdot\nabla\bar V)$
remain for $l\ge r_c$. Let $P_f$ denote convolution on $\R^3$ by $G_h$,
using zero extensions. Put $N_{\rm it}=\lfloor\delta_n^{-2}\rfloor$ and
\begin{equation}\label{eq:s8-D29}
 H_X^{\rm it}=\sum_{j=0}^{N_{\rm it}-1} P_f^{2j}(-B_X^{(2)}+P_f B_Y^{(2)}),\qquad
 H_Y^{\rm it}=\sum_{j=0}^{N_{\rm it}-1} P_f^{2j}(B_Y^{(2)}-P_f B_X^{(2)}).
\end{equation}
For either tag we have the following discrepancy bound,
\begin{equation}\label{eq:s8-D30}
 |a_X(G_I\cdot\tau\nabla(\bar p_X-H_X^{\rm it}))|
 \le C_D L^C w_n l^{1-a}(\delta_n\sigma_l+\sigma_l^2+\delta_n^2\sqrt{H/l})+O_D(n^{-Q}).
\end{equation}
Indeed beyond distance $H=H_{\rm it}$ from the wall on the enlarged annulus,
\begin{equation}\label{eq:s8-D31}
 \begin{aligned}
 \bar p_X-P_f\bar p_Y&=-B_X^{(2)}+E_X,\qquad \bar p_Y-P_f\bar p_X=B_Y^{(2)}+E_Y,\\
 \int([E_X]_2+[E_Y]_2)&\le C_D L^C l^3(\delta_n\sigma_l+\sigma_l^2).
 \end{aligned}
\end{equation}
Before flattening, \eqref{eq:s8-D10} gives exactly
\[
 \bar p_X-P\bar p_Y=1-d_X+\int W(p_Y-\bar p_Y)d\beta+
 \int(\bar p_Y(y)-\bar p_X(x))[W(x,y)d\beta(y)-k(x,y)d\mu(y)] .
\]
Use \eqref{eq:s8-D11} and \eqref{eq:s8-D10} on the first two terms.
In units $l^3$, \eqref{eq:s2-G7} and the product rule cost
$C_D\delta_n(\sigma_l+\sigma_l^2)$ for the discrepancy, while $e^F-1$ costs
$C_D[(\delta_n+h/l)\sigma_l+\sigma_l^2]$ by \eqref{eq:W3}, \eqref{eq:s8-D4}.
Subtract $\bar p_X(x)$ inside both normalized averages up to negligible tails.
By \eqref{eq:s8-D13}, changing $P$ to $P_f$ costs $C_DL^C(h/l)(\sigma_l+\sigma_l^2)$.
These bounds include two scaled derivatives and suprema within $Cw_n$ on
smaller interiors. Broaden positive envelopes, taking suprema in the external
variable after applying \eqref{eq:s2-G7} to centered integrals.

Define the errors by the identities on all of $\R^3$. Iteration gives
\[
 \bar p_X-H_X^{\rm it}=P_f^{2N_{\rm it}}\bar p_X+
 \sum_{j=0}^{N_{\rm it}-1}P_f^{2j}(E_X+P_f E_Y).
\]
Here $h\sqrt{2N_{\rm it}}\asymp h/\delta_n\ll H_{\rm it}=C_DhL^2/\delta_n\ll l$.
Beyond $10H$ on the smaller annulus the uncontrolled region costs
$O_D(n^C e^{-cL^4})=O_D(n^{-Q})$, even after differentiation, by polynomial
value bounds. For the error sum $E'$,
\[
 \int\sup_{|z-x|\le2w_n}h^2|D^2E'(z)|\,dx
 \le C_DL^C l^3(\delta_n\sigma_l+\sigma_l^2).
\]
Indeed scaled second Gaussian derivatives cost $C j^{-1}G_{Ch\sqrt j}$
at positive time $j$, and zero time uses \eqref{eq:s8-D31}. For the terminal
term integrate by parts with an interior cutoff, leaving one differentiated
Gaussian on $h\nabla\bar p_X$ and negligible tails. This adds at most
$C_D l^3N_{\rm it}^{-1/2}(\sigma_l+\sigma_l^2)$.

For the test shift, $\|\sup_{B(\cdot,2w_n)}|h\nabla H_X^{\rm it}|\|_2\le C_DL^C l^{3/2}\delta_n$ locally.
Use \eqref{eq:s8-D11} at zero time and sum first derivative kernel masses
$O(\sqrt{N_{\rm it}})$ against $C_Dl^{3/2}(L\delta_n^2+h/l)$,
since $b_h-\lambda_c>2d_\delta$. In units $C_DL^Cw_n l^{1-a}$
the annular shift costs $(h/l)(\delta_n+\sigma_l)$ and the strip shift
$(h/H)[(\delta_n+\sigma_l)\sqrt{H/l}+\sigma_l^2]$.
Transport by $T_X$, extending the test by zero. Segments meeting its
support stay in the enlarged interior. Since $h/H\le\delta_n$,
$h/l\le\delta_n^2\le\sigma_l$, the Hessian and shift bounds give
\eqref{eq:s8-D30}. Summability to $o_D(\sigma_n)$ follows as in \eqref{eq:s8-D28} since
$1/3+\min(3d_\delta-\lambda_c a,6d_\delta-\lambda_c(1+a))>1/2$.

\emph{Fluctuations of the corrected score.} For the deterministic fields and their logarithmic cutoff derivatives,
$\|G_I\|_2\le V_0=C_Dr_c^{-1/2-a}$. Uniformly on the window we claim
\begin{equation}\label{eq:s8-D32}
 \begin{aligned}
 &\tau(a_X-a_Y)(G_I\cdot\nabla\log\phi)
 +\tau\{a_X(G_I\cdot\nabla f)-a_Y(G_I\cdot\nabla g)\}\\
 &\qquad{}+\tau\{a_X(G_I\cdot\nabla H_X^{\rm it})+a_Y(G_I\cdot\nabla H_Y^{\rm it})\}
 =o_{\Prob}(\sigma_n).
 \end{aligned}
\end{equation}
The first term costs $C_D\sigma_n h V_0$ in maximal $L^2$ by the reciprocal bounds. The second costs
$C_D h V_0(n^{-1}h^{-3/2}\delta_n^{-1}+n^{-3/2}h^{-3})$
by \eqref{eq:s8-D15} on $h\nabla f,h\nabla g$ and cancellation of the mean.
Both are $o_D(\sigma_n)$ by $b_h>\lambda_c(1/2+a)$ and the exponents after \eqref{eq:s8-D16}.

For any linear kernel $\mathcal L_1$ in $F$, or $k$, including first scaled derivatives,
\begin{equation}\label{eq:s8-D33}
 \|\mathcal L_1\|_\infty\le C_Dh^{-3},\quad
 \sup_x\|\mathcal L_1(x,\cdot)\|_2\le C_Dh^{-3/2}\delta_n^{-1},\quad
 \||\mathcal L_1|\|_{2\to2}\le C_D\delta_n^{-4}.
\end{equation}
Dominate the signed powers by their positive sum, with a broader first
Gaussian followed by at most $T$ Markov operators after differentiation.
For $k$ and its scaled derivatives both absolute Schur masses are bounded.
Factor $C_D\delta_n^{-1}$ out of the quadratic kernels of $h\nabla H_X^{\rm it},h\nabla H_Y^{\rm it}$,
using $1+\sum_{j=1}^{2N_{\rm it}}j^{-1/2}$. The remaining kernels
$K(x;u,v)$ are dominated by positive averages from $x$ to $z$ of finitely many types
\begin{equation}\label{eq:s8-D34}
 k_1(z,v)[\mathcal L_1(z,u)+\mathcal L_2(v,u)],\quad
 \int k_1(z,y)[\mathcal L_1(z,u)+\mathcal L_2(y,u)][\mathcal L_3(z,v)+\mathcal L_4(y,v)]d\mu(y),
\end{equation}
taking absolute values. Here $k_1$ denotes $k$ or a scaled derivative,
the $\mathcal L_i$ satisfy \eqref{eq:s8-D33}, and broader Gaussian averages have
bounded row and column masses and operator norm by density bounds.
Include identity at zero time, differentiating the product there.

Put $D_2=h^{-3}\delta_n^{-2}$, $D_1=h^{-9/2}\delta_n^{-1}$, $D_0=h^{-6}$.
Uniformly in $x$,
\begin{equation}\label{eq:s8-D35}
 \begin{aligned}
 \|K(x;\cdot,\cdot)\|_2+\int |K(x;u,u)|d\mu(u)&\le C_D D_2,\qquad \|K\|_\infty\le C_D D_0,\\
 \sup_u\|K(x;u,\cdot)\|_2+\sup_v\|K(x;\cdot,v)\|_2+\|K(x;u,u)\|_{L^2_u}&\le C_D D_1.
 \end{aligned}
\end{equation}
For the product use two row norms, with Cauchy--Schwarz on the diagonal,
or one sup and one row norm for a fixed or repeated input.
In the first type take the $u$ row first. For $k_1(z,u)\mathcal L_2(u,u)$ use
$\|\mathcal L_2\|_\infty$ and the $L^2,L^1$ row bounds of $k_1$. Average afterwards.
For each scalar component $G$ of $G_I$ we also need
\begin{equation}\label{eq:s8-D36}
 \left\|\int G(x)K(x;x,v)d\mu(x)\right\|_{L^2_v}
 +\left\|\int G(x)K(x;u,x)d\mu(x)\right\|_{L^2_u}
 \le C_D h^{-3}\delta_n^{-4}\|G\|_2 .
\end{equation}
For the product, bound the identified factor by $C_D h^{-3}$ and apply
the operator bounds to the positive averages and remaining factor in reverse.
In the first type with $u=x$ bound the bracket by $C_Dh^{-3}$ and use Schur
on $k_1$. With $v=x$ bound $k_1(z,x)$ by $C_Dh^{-3}$. Use the averaging
operator followed by $\mathcal L_1$ for the first summand, its row mass and $\mathcal L_2$
for the second.

Centering preserves these bounds. Integrating $x$ first gives pair norm
$\le C_DV_0 D_2$ by \eqref{eq:s8-D35}, decreasing under further integration.
Integrating an inner input first uses \eqref{eq:s8-D33}--\eqref{eq:s8-D35}.
Identifying the other with $x$ then gives at most $C_DV_0 D_1$ in $L^2$
and a scalar after contraction. Under $X\leftrightarrow Y$,
$B_X^{(2)}\leftrightarrow B_Y^{(2)}$ and $H_X^{\rm it}\leftrightarrow-H_Y^{\rm it}$ by
\eqref{eq:s8-D29}. Thus the last brace in \eqref{eq:s8-D32} changes sign.
At $N=M$ all deterministic scalar expectations cancel identically.

Three distinct labels cost $n^{-3/2}V_0D_2$, two centered labels
$n^{-2}V_0D_1$. Integrating the repeated label costs at most
$C_Dn^{-3/2}V_0 h^{-3}\delta_n^{-4}$ by \eqref{eq:s8-D35}--\eqref{eq:s8-D36}.
Integrating the singleton gives zero by original centering.
One triply repeated centered label costs $n^{-5/2}V_0D_0$.
Restoring the derivative and convolution factors gives
\begin{equation}\label{eq:s8-D37}
 C_D L^C h\delta_n^{-1}V_0
 [n^{-3/2}h^{-3}\delta_n^{-4}+n^{-2}h^{-9/2}\delta_n^{-1}+n^{-5/2}h^{-6}].
\end{equation}
Indeed $2b_h+5d_\delta+\lambda_c(1/2+a)<0.970<1$ and
$\min(2-7b_h/2-2d_\delta,5/2-5b_h-d_\delta)-\lambda_c(1/2+a)>1/2$.
This proves \eqref{eq:s8-D32} even after logarithmic losses, without conditioning.

\emph{Projection.} Combine \eqref{eq:s8-D22}--\eqref{eq:s8-D32} for $4R\le v\le v_n$,
assuming \eqref{eq:s8-D22} on tested shells below $r_*$ with fixed enlargements.
On events of probability tending to one,
\begin{equation}\label{eq:s8-D38}
 \tfrac12\int\nabla F_v\cdot(\nabla U\,d\alpha-\nabla V\,d\beta)
 =\int\nabla F_v\cdot\nabla U_*\,d\mu+o_D(\sigma_n).
\end{equation}
The large-shell tests are fixed for $v<r_c/4$ and controlled by $v\partial_v$ above.
Only their signed sum cancels the diagonal bias. Average the two endpoint
Taylor expansions of $F_v(x)-F_v(y)$. The penalty derivative vanishes on
the gradient support. By \eqref{eq:s6-A2},
\eqref{eq:s6-A7}, \eqref{eq:s8-A10} and \eqref{eq:s8-D38},
\begin{equation}\label{eq:s8-D41}
 \left|(\alpha-\beta)F_D-Z_\Omega^{-1}\mathcal P_v(U_*)\right|
 \le o_D(d_n)+\frac C{\epsilon_\kappa^2}\sum_{v\le t\le C r_*}t^{-3-a}E(Ct)
 +C_D v^{a-2}\int_{v<|x|<2v}|U_*-c'|\,dx .
\end{equation}
Indeed subtract the central constant and partition dyadically. By \eqref{eq:s6-D1}
second derivatives cost $C\epsilon_\kappa^{-2}t^{-3-a}$ on small shells,
including the regular part eventually at each prefix. For jumps below
$c\epsilon_\kappa t$ use local continuation, otherwise value and gradient
bounds give the same remainder times squared length regardless of the chord.
Above $r_*$ use \eqref{eq:s8-D25} at cost $O_D(h^2 r_*^{-a} L)=o_D(d_n)$
since $2b_h-\lambda_* a>1/2$. For $v\asymp l$ in \eqref{eq:s6-A17}, choose
$c'$ the enlarged ball mean. By \eqref{eq:s6-A11} and Poincar\'e the last term
is $O_D(v^{1+a}E_0l^{-1/2})=o_D(E_0 l^{-m_0})$.

\subsection{Bootstrap to the notched corner}

\begin{proof}[Proof of Theorem~\ref{thm:fluct-outer}]
On the intersection of our events use Lemma~\ref{lem:s6-bootstrap} with
$\mathfrak e=\sqrt E$, $g_l=q$, $\mathcal U=U_*$, $\mathcal F_n=Z_\Omega(\alpha-\beta)F_D$,
$c_n=q/d_n$, $u_n=l_2$, so $\mathfrak a_t=d_n+qt^\eta$ and $|\mathcal F_n|\le C B_0d_n$.
Here $0<\eta\le1-a$ and $a+\eta=1-\gamma_d<\lambda_2$.
By \eqref{eq:s8-A1} we have $q/R^{1+\gamma_d}\to0$,
$R\ll l_2\ll v_n$ and $c_n l_2^\eta=L^{-\eta}$.
In fact $l_2/R\asymp_D (R^{1+\gamma_d}/q)^{1/\eta}/L$.
By \eqref{eq:s8-P1} in the plane and \eqref{eq:s8-D25} in space,
a last violating doubling exists with
$l\le C_D h/(Kq)$ in the plane or $l<r_*$ in space, hence $8l\le v_n$.
For $E_0=K f_l l^{m_0}$ in the lemma, $ql^{d/2}/E_0=o(1)$ by $K\to\infty$
at violations or $c_n l^\eta\to0$ at intermediate and corner scales.
All scales are at least inverse polynomial. Under \eqref{eq:s6-A18} the decrease of
$\mathfrak a_t t^{a-2}$ gives localization and small normalized energy on all tested shells.
At the corner the ratio in \eqref{eq:s6-A18} is $\le CK/A^2$, vanishing on the lemma's
diagonal and small for fixed $K$ and small $\kappa$.
Thus Lemma~\ref{lem:s6-toolkit}\textup{(a),(b)} applies to the physical prices,
with growth exponent $a+\eta$ at violations for fixed aperture, $a$ at
intermediate radii and $a_0$ on the diagonal.

For \eqref{eq:s6-proj-bound} take $t_{\max}=l_{\rm out}$ in the plane
and $t_{\max}=C r_*$ in space. Put $X_v=K f_v v^{a-2}$. Dividing \eqref{eq:s8-P6}
by $K f_v$ leaves $o_D(1)+C(X_v^{1/3}+X_v/\epsilon_\kappa^2)$ since
$w_n/v\to0$ and $q\sqrt{w_n}+K^{1/3}q^{4/3}+Kq^2R^{-a}=o_D(d_n)$
for slowly growing $K$. Indeed $2b_h-a/(4-2a)>1/2$ in the plane.
In \eqref{eq:s8-D41} the sum costs $CK^2\epsilon_\kappa^{-2}(d_n^2v^{a-2}+q^2v^{-0.02-a})$,
with $K^2q^2R^{-0.02-a}=o_D(d_n)$ since $2b_h-(0.02+a)/(4-2a)>1/2$.
The regular term after division is $O_D(v^{1+2a})$ by
\eqref{eq:s6-A11} and Poincar\'e at scale $v$.
For $v=O_D(R)$ omit $q$ below $l_2/(2C_0)$. The tail above is $o_D(d_n)$
by the fixed-prefix bound since $d_n l_2^{a-2},q/l_2^{1+\gamma_d}\to0$.
Now \eqref{eq:s6-A20} holds at every fixed multiple of $l_2$.
At $v=TR$, $X_v\le CK\delta_\kappa$, so \eqref{eq:s6-corner} gives \eqref{eq:s8-A4}--\eqref{eq:s8-A5}
by $\delta_\kappa^{1/3}=\kappa^{2/3}$ and $\delta_\kappa/\epsilon_\kappa^2=A^{-2}$.
\end{proof}

For $N=M=m$ write $z_m^{\rm raw}=(\alpha-\beta)F_D$. Zero extension and $Z_\Omega\to Z_D$
give uniformly integrable squares and variance tending to $\sigma_D^2$ for $F_D$.
Thus $z_n^{\rm raw}/d_n\Rightarrow\mathcal N(0,2)$, so $|z_n^{\rm raw}|\asymp_D\sigma_n$
with positive limiting probability inside any positive cap. By truncation and Doob on the tails,
the paired sums through $\lfloor nt\rfloor$ in units $\sigma_D\sqrt n$ converge on $[0,2]$
after interpolation to Brownian motion of variance rate two. Section~\ref{sec:assembly}
uses this limit for the normalized coefficient $z_m=Z_D z_m^{\rm raw}/[(d-2+2a)I_\kappa d_n]$.

\section{Signed net current and periodic cell response}\label{sec:signed-current}
\subsection{Exact cubic and quartic Wick contractions}

For $N,M\asymp n$ with common lower size $n$, use the kernel and residual
estimates in the proof of Theorem~\ref{thm:prelim-positive}.
These precede the bandwidth condition for spectral convergence.
Set $\lambda_h=h/2$, $\kappa_h=h^{-d/2}$,
$\alpha_0=\kappa_h/\sqrt n$, $\delta_n=\sqrt{\log n/(nh^d)}$, $\ell=1+\1_{\{d\le4\}}\log(1/h)$.
Let deterministic $h,\alpha_0,h/\alpha_0^2$ decay as powers of $n$. Thus $nh^d\gg L^2$,
and the arbitrary polynomial tails in Section~\ref{sec:empirical-corr}
allow a union over polynomially many sizes. Assume uniform chart,
extension, Poincar\'e, density and weight bounds for triangular arrays.
Use $\mu=\mu_h$ for kernels and adjoints, $a_X=\alpha-\mu$, $a_Y=\beta-\mu$.
As in Lemma~\ref{lem:cut-osc}, $\mathcal R(Z)=(\alpha-\beta)(Z)-\sum W^{\rm ref}\Delta Z$.

\begin{theorem}\label{thm:signed-current}
For ordinary weights in $d\ge4$ use unnormalized $c$ in \eqref{eq:s9-B6} and
$\widetilde Z_h$ from \eqref{eq:s9-B9} with smooth collars. For the centered cubic
reference $W^{\rm ref}=W^0(1+f+f_2+f_3)(1+g+g_2+g_3)$ constructed
after \eqref{eq:C15} in the proof of \eqref{eq:s3-cubic-res},
\[
 \mathcal R(\widetilde Z_h) =-(N^{-2}-M^{-2})\lambda_h^{1-2d}
 \sum\nolimits_O\int_O\frac{Z_*}{c(x)}\,\Gamma_{a_x}\cdot\nabla Z\,dx+o_{\Prob}(h\alpha_0^4)
\]
uniformly over polynomially many sizes and deterministic smooth tests with common bounds.
\end{theorem}

The even and odd inverses $\An=(I-P^2)^\dagger=\Pi_0+R$, $\Bn=P\An$ vanish on constants.
Here $\Pi_0=I-\Pi$, $T=\An-\Bn=(I+P)^{-1}\Pi_0$ and $U=\An+\Bn=(I-P)^\dagger$.
In the notation of \eqref{eq:Q2}, the odd inverse is $\Bn=\Hm$.
In this section $R=P^2\An$ denotes just the even part of $PU=R+\Bn$. For multiplication $M_v$ and entrywise product $\circ$,
$H_0=M_{\diag R}+R\circ R$, $H'=\An\circ R=H_0-R$ since $I\circ R=M_{\diag R}$.
For skew $J$ write $J:C=\tr(J^\top C)$, using $\mu^2$ and ignoring diagonal mass.
Expand the endpoint measures formally as $\mu+\sum F_l,\mu+\sum G_l$.
Solve $F_l+\mu PG_l=A_l$, $G_l+\mu PF_l=B_l$ with equal masses,
$(A_1,B_1)=(a_X,a_Y)$, $A_l=-\sum_{i=1}^{l-1}F_i PG_{l-i}$ for $l\ge2$ and $B_l$ by exchange.
Set $C_l=\sum_{i=1}^{l-1}\int J\,dF_i\,dG_{l-i}$. For $J\1=0$ take actual expectations through degree three. At degree four
write $\E_{\rm pair}$ for the Wick pairings with covariances $\Pi_0/N,\Pi_0/M$.
Then
\begin{equation}\label{eq:s9-B1}
 \E C_2=0,\quad \E C_3=-2\mathcal J,\quad \E_{\rm pair} C_4=3\mathcal J,\qquad
 \mathcal J=(N^{-2}-M^{-2})\,J:(\An H_0\Bn).
\end{equation}
The exchange $(a_X,F_l)\leftrightarrow(a_Y,G_l)$ permutes the mixed Wick pairings with common factor $(NM)^{-1}$.
Skewness of $J$ reverses their signs, so their sum vanishes. Independence removes mixed cubics.
For a single centered source draw $\zeta=\delta_z-\mu$, $z\sim\mu$, of covariance $\Pi_0$ put $X=\An\zeta$, $Y=\Bn\zeta$, $X'=R\zeta$,
identifying densities with measures. Then $(F_1,G_1)=(X,-Y)$ gives $\E C_2=0$ by symmetry of $\An\Bn$.
For $H_1=XX'$, $H_2=Y^2$, $\gamma=\mu(Y^2)/2$, we have
$F_2=\An H_1-\Bn H_2+\gamma$, $G_2=\An H_2-\Bn H_1+\gamma$.
Only triple coincidences contribute, with factor $N^{-2}$.
For this draw $H_1,H_2$ are columns of $H',\Bn\circ\Bn$.
Averaging $F_1\otimes G_2+F_2\otimes G_1$ over $z$ gives, modulo constant endpoints,
$\An(\Bn\circ\Bn)\An+\Bn(\Bn\circ\Bn)\Bn-2\An H'\Bn$. The first two terms and $\An R\Bn$ are symmetric.

Average $k,J$ over refining product partitions for finite Wick contraction.
This preserves positivity, gap, skewness and centering. The averaged $k$ converges uniformly with vanishing mesh,
hence so do the inverse kernel parts by the factorizations following \eqref{eq:Q3}.
Evaluate identity kernels directly and pass by domination ($L^1$ approximation for bounded $J$).
Set $D_2=\Bn^2$, $E_2=\An\Bn$, $d_0=\diag D_2$, $r_0=\diag R$, $v_0=(I+P)^{-1}d_0$.
Then $\E(XX^\top,X'X^\top,X'X'^\top,YY^\top,XY^\top,X'Y^\top)=
(\An+D_2,D_2,D_2-R,D_2,E_2,E_2-\Bn)$. Hence $\E H_i=d_0$, $\E F_2=\E G_2=v_0$.
By the second-order equations $A_3=X'F_2-XPG_2=X(X')^2-(X+X')PG_2$ and $B_3=Y(PF_2-G_2)=Y(H_2-2G_2)$.
For the fourth-order pairings use Gaussian noise with the same covariance.
Wick pairing applies the linear factor's covariance to the expected derivatives
$L_1,L_2$ of $A_3,B_3$.
Between centered factors $\equiv$ discards symmetric operators commuting with $P$.
Put $J_0=M_{v_0}+2(\An\circ D_2)$, $N_0=2J_0-3M_{d_0}$, $K_0=2(\Bn\circ E_2)-\Bn\circ\Bn$. Then
\begin{equation}\label{eq:s9-B2}
 L_1\equiv J_0(2\An-I)-M_{d_0}(3\An-I)-H'-2K_0\Bn,\quad
 L_2\equiv-N_0\Bn+2K_0\An-2(\Bn\circ E_2).
\end{equation}
Indeed $X(X')^2$ gives $M_{d_0-r_0}\An+2M_{d_0}R$ and $\E PG_2=d_0-v_0$.
Differentiating $PG_2=\Bn H_2-RH_1+\gamma$ against $-(X+X')$ adds
$-2K_0\Bn+(R\circ(2D_2-R))\An+(R\circ(\An+2D_2))R$ since $\nabla\gamma=D_2\zeta$
gives commuting terms. Substitute $R\circ R=H'-M_{r_0}+R$,
$R\circ D_2=\An\circ D_2-M_{d_0}+D_2$, $R=\An-\Pi_0$.
Similarly $L_2\equiv(3M_{d_0}-2M_{v_0})\Bn-4(\An\circ D_2)\Bn+ 2(\Bn\circ(E_2-\Bn))\An+2(\Bn\circ E_2)R$.

For $C_{ij}=\E H_iH_j^\top$, $C_{12}=C_{21}=d_0d_0^\top+2E_2\circ(E_2-\Bn)$ and
$C_{22}-C_{11}=2D_2\circ D_2-(\An+D_2)\circ(D_2-R)-D_2\circ D_2=H'-M_{d_0}+D_2$.
Thus $F_1\otimes G_3+F_3\otimes G_1+F_2\otimes G_2$ projects as
$\An L_2^\top\An+\Bn L_2\Bn+\An(-L_1-L_1^\top+H'-M_{d_0})\Bn$.
By \eqref{eq:s9-B2} the last multiplier is equivalent to
$-N_0\An-\An N_0+N_0+3H'+2(K_0\Bn+\Bn K_0)$. The $N_0,K_0$ sums
\[
 -\An\Bn N_0\An-\Bn N_0\Bn^2-\An N_0\An\Bn-\An^2N_0\Bn+\An N_0\Bn,\quad
 2(\An^2K_0\An+\Bn K_0\An\Bn+\An K_0\Bn^2+\An\Bn K_0\Bn)
\]
are symmetric by $\An^2-\An=\Bn^2$, as are the $\Bn\circ E_2$ terms.
This leaves $3\An H'\Bn$. Cubic centering pairs with a zero-mean linear factor.

For skew $J$ the quadratic constant
$\gamma(z)=d_0(z)/2$ adds $\langle J\1,Ud_0/2\rangle_\mu$ at degree three before sample factors.
In $F_2\otimes G_2$, $U\E[(H_1-H_2)\gamma]=0$ since $\An D_2 R=\Bn D_2\Bn$.
Pairing $\gamma_3=A_3(1)/2$ with $F_1,-G_1$ gives
$\An L_1^\top\1/2,\Bn L_1^\top\1/2$, hence $UL_1^\top\1/2$ against $J\1$.
Use exact $L_1$. Transposed commuting terms and right projections give constants killed by $U$. For
$w_0=\diag(\An D_2)=\diag(\Bn E_2)$ the entrywise terms give
$2(2\An-I)w_0-2\Bn(2w_0-d_0)=(4T-2I)w_0+2\Bn d_0$.
Centered powers and \eqref{eq:G3} bound $U,\An,\Bn$ on $L^\infty$ by $Ch^{-2}$,
and Lemma~\ref{lem:overlap-voronoi} bounds $T$ by $C$.
By \eqref{eq:Q2} and Cauchy--Schwarz, $\|w_0\|_\infty\lesssim h^{-2}\kappa_h^2\ell$,
$\|d_0\|_\infty+\|H'\1\|_\infty\lesssim\kappa_h^2\ell$. Thus the omitted vectors $v$ are negligible if
\begin{equation}\label{eq:s9-B3}
 \|J\1\|_{L^1(\mu)}=o(h/\ell),\qquad\text{since}\quad\|v\|_\infty\lesssim h^{-4}\kappa_h^2\ell\le\kappa_h^4\ell.
\end{equation}

For $\delta_z-\mu$ use the coefficient formulas of \eqref{eq:Q4},
\eqref{eq:C7} and the third correction after \eqref{eq:C15} with the means set to zero.
Orders $1,2,3$ have respective atom bounds
$C(1,\kappa_h^2,\kappa_h^4\ell)$, density sup bounds $C(\kappa_h^2,\kappa_h^4\ell,\kappa_h^6\ell^5)$
and density $L^2(d\mu(z))$ bounds $C(\kappa_h\sqrt\ell,\kappa_h^3\ell,\kappa_h^5\ell^5)$.
For $F_3=f_2\zeta+\mu f_3$ and its counterpart use the triple diagonal bounds
in \eqref{eq:C12} for
the smoothed difference, $P(I+P)^{-1}$ with bounded mass on \eqref{eq:C7} for the sum.
Double atoms vanish. Evaluation or Cauchy--Schwarz in $z$ gives $O(\kappa_h^6\ell^6)$
off diagonal. Subtract three pairings controlled by \eqref{eq:s9-B1}, \eqref{eq:s9-B3}
and locality below. With factors $N^{-3},M^{-3}$ and absolute row mass
$O(h)$ the cumulant costs $O(hn^{-3}\kappa_h^6\ell^6)=o(h\alpha_0^4)$.

\subsection{Locality in dimension at least four}

Symmetry of $\An H_0\An$ isolates $T$. For $k_j$ the kernel of $P^j$,
\begin{align}
 J:(\An H_0\Bn)&=-J:(\An H_0T)=J:\mathscr K_h,\qquad
 \mathscr K_h=-(\An H_0T)_{\rm off},\label{eq:s9-B4}\\
 \sup_x\Big\|\sum_{j>j_0}|k_j(x,\cdot)-1|\Big\|_{L^3(\mu)}
 &\le Ch^{-2d/3}\sum_{j>j_0}j^{-d/3}.\label{eq:s9-B5}
\end{align}
Interpolate $\|k_j-1\|_\infty\lesssim h^{-d}j^{-d/2}$ from \eqref{eq:G3} and the gap
with row $L^1$ norm $\le2$. Summability requires precisely $d\ge4$.
Now $R=\sum_{j\ge1}(P^{2j}-\Pi)$ has sup $O(h^{-d})$ and
$\int|R(x,z)-1||R(z,y)|^2\,d\mu(z)\lesssim h^{-2d}$ by H\"older.
Thus $\|\mathscr K_h\|_\infty\lesssim h^{-2d}$ since $\An-I$ has kernel $R-1$ and
$T$ has bounded absolute masses and continuous part $O(h^{-d})$.
Omitting $-\Pi/2$ costs $O(h^{-2-d}\ell)=o(h^{-2d})$ by $\|\An\|_{\infty\to\infty}$
and the row mass of $H_0$. Truncate $R$ in scaled sup and row and column $L^3$ norms,
$(I+P)^{-1}$ in absolute mass and scaled continuous sup by the overlap series preceding \eqref{eq:C3}.
These bounds control errors uniformly. At fixed truncation constant kernels vanish in both
scaled norms and Gaussians localize the products.

Let $G(u)=(4\pi)^{-d/2}e^{-|u|^2/4}$, $G_h=\lambda_h^{-d}G(\cdot/\lambda_h)$.
Take a finite open partition modulo null sets with $t$-strip volume $O(t)$.
On each patch $O$, $c,a_x$ have uniform positive bounds and are Lipschitz,
$a_x$ in each smooth periodic norm on a fixed lattice. With $x$ frozen in convolution and
averaging, \eqref{eq:s9-B6} implies \eqref{eq:s9-B7}.
\begin{align}
 \rho_h(x)&=\frac{c(x)}{Z_{\mu_h}}w_x(x/\lambda_h),\quad
 D_a=G*a,\quad w_x=a_xD_{a_x},\quad
 Z_{\mu_h}\longrightarrow Z_*=\sum\nolimits_O\int_O c(x)\langle w_x\rangle\,dx,\label{eq:s9-B6}\\
 \phi_{\mu,h}(x)&=\phi_0(x)+O(h+e^{-c'\dist(x,O^c)/h}),\qquad
 \phi_0(x)=\sqrt{Z_{\mu_h}/c(x)}\,/D_{a_x}(x/\lambda_h).\label{eq:s9-B7}
\end{align}
Period averaging gives $Z_*$. Set $\phi_0=1$ on the null set $D\setminus\bigcup_O O$,
including the patch interfaces and $\partial\Omega$.
In $r=\log[\phi_0(G_h*(\phi_0\mu))]$, freezing
$\phi_0(y)\rho_h(y)=\sqrt{c(y)/Z_{\mu_h}}\,a_y(y/\lambda_h)$ costs $O(|y-x|)$
inside the patch. Gaussian tails and the cone bound give the stated error for $r$.
Logarithmic interpolation with $p=\log(\phi_{\mu,h}/\phi_0)$ gives $(I+\bar P)p=-r$,
where $\bar P$ averages rows proportional to $G_h\phi_0 e^{up}\,d\mu$, $0\le u\le1$.
These rows are comparable to $G_h\,d\mu$. Apply Lemma~\ref{lem:overlap-voronoi}
with weight $(h+e^{-c'\dist(x,O^c)/h})^{-1}$ for small $c'$ to obtain \eqref{eq:s9-B7}
even across jumps.

Freeze $a=a_x$, $w=aD_a$. On $\R^d$ use $P_\infty$ of kernel
$k_\infty(u,v)=G(u-v)/(D_a(u)D_a(v))$ against $w\,dv$.
Put $R_\infty=\sum_{j\ge1}P_\infty^{2j}$, $A_\infty=I+R_\infty$,
$T_\infty=(I+P_\infty)^{-1}$, $H_\infty=M_{\diag R_\infty}+R_\infty\circ R_\infty$,
$\mathscr K_\infty=-(A_\infty H_\infty T_\infty)_{\rm off}$.
Use kernel products. Rescaling \eqref{eq:G3} at each fixed power gives
$k_{\infty,j}\le Cj^{-d/2}$ and hence the preceding tail bounds.
For $x_h\to x$ inside $O$ with phase $x_h/\lambda_h\to u$ modulo periods,
\begin{equation}\label{eq:s9-B8}
 \lambda_h^{2d}\mathscr K_h(x_h,x_h+\lambda_h v)
 \longrightarrow (Z_*/c(x))^2\mathscr K_\infty(u,u+v).
\end{equation}
Each step supplies $Z_*/c(x)$, each integration $c(x)/Z_*$ by \eqref{eq:s9-B7}.
One factor remains per power, another from the diagonal or square. Truncation gives local
uniformity in $v$ for convergent data at distance $\gg h$ from boundaries.

With $\chi=\chi_a$ periodic of zero Lebesgue mean, $D_\chi(u,v)=u-v+\chi(u)-\chi(v)$, set
\begin{equation}\label{eq:s9-B9}
 \int k_\infty(u,v)D_\chi(u,v)w(v)\,dv=0,\qquad
 \widetilde Z_h(x)=Z(x)+\lambda_h\chi_{a_x}(x/\lambda_h)\cdot\nabla Z(x).
\end{equation}
Symmetry gives zero $w$-mean forcing. The folded kernel's positive minimum gives oscillation contraction.
The inverse identity and smooth rows give smooth dependence on profiles and fast variables.
Freezing $\chi$ costs $O(h|x-y|)$ in increments.
For $J_h=k\Delta\widetilde Z_h$, Taylor expansion, \eqref{eq:s9-B7} and \eqref{eq:s9-B9}
give absolute row mass $O(h)$ and $|J_h\1(x)|\lesssim h(h+e^{-c'\dist(x,O^c)/h})$.
Hence \eqref{eq:s9-B3} holds by strip integration. With $y=x+\lambda_h v$,
the densities, kernel and \eqref{eq:s9-B8} contribute
$(c/Z_*)^2(Z_*/c)(Z_*/c)^2=Z_*/c$. The majorant $C(1+|v|)e^{-c'|v|^2}$ allows us to remove tails and strips before period averaging, giving
\begin{equation}\label{eq:s9-B10}
\begin{aligned}
 \lambda_h^{2d-1}J_h:(\An H_0\Bn)&\longrightarrow
 \sum\nolimits_O\int_O (Z_*/c)\,\Gamma_{a_x}\cdot\nabla Z\,dx,\\
 \Gamma_a&=\Big\langle\int w(u)w(v)k_\infty(u,v)D_\chi(u,v)\mathscr K_\infty(u,v)\,dv\Big\rangle_u .
\end{aligned}
\end{equation}

\subsection{A periodic cell with nonzero response}

Take $a=1+\eta q$, $q(x)=\cos(K_\sharp x_1)+\sin(2K_\sharp x_1)$, $r=a/D_a$, $K_\sharp$ large then $|\eta|$ small.
Only the first component survives reflection. With $\chi$ its scalar corrector,
\begin{align}
 [\eta^3](\Gamma_a)_1&=\tfrac14(8\pi)^{-d}K_\sharp e^{-K_\sharp^2}+O_d(K_\sharp e^{-(1+c')K_\sharp^2}),\label{eq:s9-P1}\\
 D_a\chi-G*(a\chi)&=2\partial_1 D_a.\label{eq:s9-P2}
\end{align}
Equation~\eqref{eq:s9-B9} gives \eqref{eq:s9-P2}. Nonzero modes suffice as symmetry gives
$\langle a\partial_1D_a\rangle=0$ and zero $a$-mean residual.
Use $P=P_\infty$, $J=k_\infty(D_\chi)_1$, $1/2\le t<1$,
$A_t=(I-t^2P^2)^{-1}$, $R_t=A_t-I$, $\Bn_t=tPA_t$,
$H_t=M_{\diag R_t}+R_t\circ R_t$. Symmetrizing $\Bn_t(tJ)A_t$ gives $F_t=t^2A_t[P,J]A_t/2$.
Skewness and cyclicity per unit volume (absolute convergence and periodicity) give
$\Gamma_t=(tJ):(A_tH_t\Bn_t)=-\Tr_{\rm vol}(H_tF_t)$.
For real $\eta$, $\Gamma_t\to(\Gamma_a)_1$ by \eqref{eq:s9-B4}--\eqref{eq:s9-B5}
since $R_t\to R_\infty$ in sup and row and column $L^3$, and
$A_t-\Bn_t\to T_\infty$ in absolute mass and continuous sup by overlap for $(I+tP)^{-1}$.
Conjugation by $\sqrt w$ sends $(P,R_t,F_t)$ to $M_{\sqrt r}(G,\mathcal R_t,\mathcal F_t)M_{\sqrt r}$
on Lebesgue space, so the original kernels have denominator $D_a(x)D_a(y)$. Thus
\begin{equation}\label{eq:s9-P3}
 -\Gamma_t=\Big\langle\frac{a}{D_a^3}\mathcal R_t(x,x)\mathcal F_t(x,x)\Big\rangle+
 \Big\langle\int\frac{a(x)a(y)}{D_a(x)^2D_a(y)^2}
 \mathcal R_t(x,y)^2\mathcal F_t(y,x)\,dy\Big\rangle .
\end{equation}

On fibers $\xi_m=\xi+mK_\sharp e_1$, $\xi\in[-K_\sharp/2,K_\sharp/2)\times\R^{d-1}$, $m\in\mathbb Z$,
$p_m=e^{-|\xi_m|^2}$, multiplication convolves coefficients. Thus $P,J$ become
$\mathsf L=M_{\sqrt r}p M_{\sqrt r}$, $\mathsf N=M_{\sqrt r}(i\partial_{\xi_1}p+[M_\chi,p])M_{\sqrt r}$.
In the algebra $\sum_m e^{c_1|m|}|u_m|<\infty$, $r^{\pm1/2},\chi$ are analytic for small complex
$\eta$ by perturbing $I-G$ on nonzero modes in \eqref{eq:s9-P2}.
With $\dot D=G*q$, $\chi_j=[\eta^j]\chi$,
$(I-G)\chi_1=2\partial_1\dot D$ and $(I-G)\chi_j=G*(q\chi_{j-1})-\dot D\chi_{j-1}$
for $j>1$. Both terms gain $e^{-K_\sharp^2}$ on nonzero modes, so $\chi_j=O_j(K_\sharp e^{-jK_\sharp^2})$,
$j=1,2,3$, with finite Fourier support. Uniformly in $t$,
\begin{equation}\label{eq:s9-P4}
 \sum_{m,n}e^{c_1(|m|+|n|)}|V_{mn}(\xi)|\le C e^{-c'|\xi|^2}(1+|\xi|^{-2}),
 \qquad V=\mathcal R_t,\mathcal F_t.
\end{equation}
For $\mathsf L,\mathsf N$ the Gaussian gives this without the pole.
Off a small ball $\|\mathsf L\|<1-c'$. Inside, a fixed contour around $p_0$
isolates a simple eigenvalue $\lambda$ with projection $Q$. The resolvent series gives
a bounded complementary inverse and $O(|\eta|)$ changes in $\lambda,Q$ through two
$\xi$ derivatives. At zero $\sqrt w$ gives $\lambda(0)=1$. Conjugation for real $\eta$
then analyticity give $\lambda(-\xi)=\lambda(\xi)$, hence $\Re(1-\lambda^2)\gtrsim|\xi|^2$.
Only $Q$ gives a pole $O((1-t+|\xi|^2)^{-1})$ in the fiber $A_t=(I-t^2\mathsf L^2)^{-1}$. The double pole cancels by
$Q[\mathsf L,\mathsf N]Q=\lambda Q\mathsf NQ-\lambda Q\mathsf NQ=0$.
Use $Q=\lambda^{-2}\mathsf LQ\mathsf L$ and $A_t(I-Q)-I=-Q+t^2\mathsf L A_t(I-Q)\mathsf L$.
Sandwiching bounded operators between summable factors controls weighted sums
even after removing $\sqrt r$. Invert $\sum_{m,n}e^{i(\xi_m\cdot x-\xi_n\cdot y)}V_{mn}$
against $d\xi/(2\pi)^d$. In $d\ge4$ the $L^1\cap L^{3/2}$ majorant in \eqref{eq:s9-P4}
controls sup and row and column $L^3$ by Hausdorff--Young.
Convergence off zero, domination, H\"older in \eqref{eq:s9-P3} and Cauchy's formula
on smaller disks allow expansion before $t\uparrow1$.

In $\mathcal R_t$ sum paths of even length $l\ge2$ with links $tG$, internal weights $r$.
For $\mathcal F_t$, $(\Bn_t(tJ)A_t-A_t(tJ)\Bn_t)/2$ inserts
\begin{equation}\label{eq:s9-P5}
 \tfrac12\sum_{i=1}^l(-1)^i(z_{i-1,1}-z_{i,1}+\chi(z_{i-1})-\chi(z_i)).
\end{equation}
In \eqref{eq:s9-P3} two loops meet at $x$ or three paths join $x,y$.
At degree three translation retains only $\pm(1,1,-2)$. A vertex's charge is the sum of its harmonic indices.
Fourier inversion gives common momentum $p$ between
charges or endpoints, with signed incident sum equal to charge times $K_\sharp e_1$.
Two momenta are free, independent on loops, with the third a shifted sum for three paths.
Fix segment parities keeping paths even. Summing positive lengths gives
$t^j e^{-j|p|^2}/(1-t^2 e^{-2|p|^2})$, $j=1,2$ for odd and even lengths.
The alternating coordinate multiplier $-2ip_1$ cancels in even segments and occurs once up to sign in odd ones.
Corrector weights are $\pm1$ internally, $\pm1/2$ at endpoints. This gives finitely many terms.

Extract $e^{-19\inf E/20}$ for $E=\sum j|p|^2$. Each inverse denominator is
$\lesssim1+|p|^{-2}$. Distinct path momenta differ by at least $K_\sharp$.
Separating unit balls about poles gives $L^1,L^{3/2}$ bounds polynomial in $1+K_\sharp$
by the remaining Gaussians. Integrate loops separately or convolve two $L^{3/2}$
functions into $L^3$ and apply H\"older to the third. Repetition requires all three
harmonics inside one path since no proper subsum vanishes. On an $\mathcal R_t$ path
this leaves $\mathcal F_t^{[0]}=0$ by commutation, brackets denoting Taylor degree.
Otherwise on each fiber
\begin{equation}\label{eq:s9-P6}
 \tr(M_r\mathcal F_t)=\tfrac12t^2\tr(A_t[\mathsf L,\mathsf N]A_t)=0
\end{equation}
by trace class summability and $[A_t,\mathsf L]=0$.
For loops, constant $\mathcal R_t^{[0]}(x,x)$ lets us replace the mean diagonal of
$\mathcal F_t^{[3]}$ by that of $-[(r-1)\mathcal F_t]^{[3]}$.
For three paths the Fourier diagonal is weighted by the transform of
$(\mathcal R_t^{[0]})^2$, a convolution. At $m\ne0$ the repeated momentum has
norm $\ge K_\sharp/2$. At $m=0$ replace the entry pointwise by
$-\sum_{m\ne0}(\mathcal F_t^{[3]})_{mm}-\tr([(M_r-I)\mathcal F_t]^{[3]})$.
This leaves a high repeated momentum or a charged endpoint. Shifts and strip
restriction preserve the integral bounds. Half the remaining external Gaussian
sums $|m|>4$ since the momentum there has norm at least $(|m|-4)K_\sharp$.

Each $D_a-1$ or $\chi$ insertion costs at least $K_\sharp^2$ in the exponent.
A nonzero charge adds $\ge K_\sharp^2/4$ by Cauchy--Schwarz on at most four links.
Coincidence of all harmonics costs $\ge2K_\sharp^2$ by linearity of $a$, also with $r$
in \eqref{eq:s9-P6}. Without suppression three vertices are distinct.
A double charge costs $\ge2K_\sharp^2$ internally or on the identified path in
\eqref{eq:s9-P6}, and $\ge4K_\sharp^2/3$ at a three-path endpoint.
For a double charge at the loop junction, both unit charges on one loop cost $\ge2K_\sharp^2$.
With one per loop, $\min_p(i|p|^2+j|p+K_\sharp e_1|^2)=K_\sharp^2ij/(i+j)$ equals $K_\sharp^2/2$
for $i=j=1$ and is $\ge3K_\sharp^2/4$ otherwise since $i+j$ is even.
Restart odd sums at three after isolating length one. Outside two length-two loops the cost is $\ge5K_\sharp^2/4$.

Write $G^2=c_d N_1$ with $c_d=(8\pi)^{-d/2}$, $N_1$ standard normal, $T_0 f=N_1*f$.
The marked loop gives $y_1-x_1$ by \eqref{eq:s9-P5}. Integration by parts gives
$\int N_1(u)u_1q(x+u)\,du=\partial_1T_0q(x)$, so the contribution to $-\Gamma_t$ is
$t^4c_d^2\langle q(T_0q)\partial_1T_0q\rangle =t^4c_d^2(-K_\sharp e^{-K_\sharp^2}/4+O(K_\sharp e^{-5K_\sharp^2/2}))$
since $T_0q=e^{-K_\sharp^2/2}\cos(K_\sharp x_1)+e^{-2K_\sharp^2}\sin(2K_\sharp x_1)$.
Let $t\uparrow1$ and reverse sign for \eqref{eq:s9-P1}.
Degrees zero through two vanish by commutation, zero mean and reflection of conjugate pairs.
A nonnegative bump $q_0$ where $\partial_1Z$ has strict sign thus allows either sign at
amplitude $\eta q_0(x)$ with $O_{K_\sharp}(|\eta q_0|^4)$ error. Reflection annihilates constant profiles.

\subsection{Concentration of the fourth coefficient}

Fix $d\ge4$, $e=\alpha_0(\log n)^{C_0}$ with $C_0$ large, even $m>d+2$,
$\partial_{ij}^h=h^{i+j}\nabla_x^i\nabla_y^j$ ($i,j\le m$).
Use the first three log coefficients $u_j,v_j$ of $1+tf+t^2f_2+t^3f_3$ and its target
analogue, fixing $M_A,M_B$ in \eqref{eq:C15}. For deterministic smooth $J$ as in
\eqref{eq:s9-F1} and fixed $p\ge2$,
\begin{align}
 |\partial_{ij}^h J|&\le CWh\Gamma_c,\qquad
 q(t)=\exp\Big(\sum\nolimits_{j=1}^3 t^j(u_j(x)+v_j(y))\Big)=\sum\nolimits_j t^j q_j,\label{eq:s9-F1}\\
 \mathcal C&=[t^4]\iint Jq(t)\,d(\mu+t a_X)d(\mu+t a_Y),\label{eq:s9-F2}\\
 \|\mathcal C-\E\mathcal C\|_p&\le C_pW(e^3/\sqrt n+he^2\kappa_h^3/n^{3/2}),\label{eq:s9-F3}\\
 \|\mathcal C-\E\mathcal C\|_p/(h\alpha_0^4)&\le C_pW(\log n)^{3C_0}(h^{d/2-1}+\alpha_0).\label{eq:s9-F4}
\end{align}
Put $[z]=z_X(x)-z_Y(y)$, $E^2=\iint k[z]^2\,d\mu^2$, $E_m^2=E^2+\sum_{j=1}^m h^{2j}\|\nabla^j z\|_2^2$,
$\|v\|_{m,h}^2=\sum_{j=0}^m h^{2j}\|\nabla^j v\|_2^2$.
Write $[\zeta]_h$ for the dual norm to $\sum_{i=0}^m h^i\|\nabla^iv\|_1$.
Extension and rescaled $W^{m,1}$ embedding give $[\delta_x-\mu]_h\lesssim\kappa_h^2$. Also
\begin{align}
 \sup_x\Big(\int\Gamma_c[z]^2\,d\mu(y)\Big)^{1/2}&\le C\kappa_h E_m(z),\label{eq:s9-F5}\\
 \iint\Gamma_c[z]^2\,d\mu^2&\le C_c E(z)^2.\label{eq:s9-F6}
\end{align}
Alternating Voronoi chains in Lemma~\ref{lem:overlap-voronoi} give \eqref{eq:s9-F6}.
For \eqref{eq:s9-F5} apply the embedding in $x$ to the row integral.
Use wider Gaussians for scaled derivatives, Cauchy--Schwarz and \eqref{eq:s9-F6}.

Let $\omega_i^0=\mu$, $\omega_i^1=a_i$ ($i=X,Y$), $[a_X]_h+[a_Y]_h\lesssim e$.
Brackets integrate against $\omega_X^i\otimes\omega_Y^j$ (a measure subscript replaces that factor).
For $|\partial_{ab}^h V|\lesssim\Gamma_c$, $i,j\in\{0,1\}$,
\begin{align}
 |\langle V[z][w]\rangle_{ij}|&\lesssim e^{i+j}E_m(z)E_m(w),&
 |\langle V[w]\rangle_{\zeta j}|&\lesssim e^j D_\zeta E_m(w),\label{eq:s9-F7}\\
 \Big\|\int V[w]\,d\omega_Y^j\Big\|_{m,h}&\lesssim e^j E_m(w),&
 \Big\|\int V\,d\zeta(y)\Big\|_{m,h}&\lesssim D_\zeta ,\label{eq:s9-F8}
\end{align}
also with increments and their factors deleted or sides exchanged.
Take $D_\zeta=1$ for $\zeta=\Pi_0(v\,dx)$ or $h^{|\lambda|}\partial^\lambda v\,dx$,
$1\le|\lambda|\le m$, $v\in C_c^\infty(\Omega)$, $\|v\|_2\le1$,
and $D_\zeta=\kappa_h$ for $\delta_x-\mu$ or differences of atoms.
Apply discrepancy in each signed variable after integrating derivatives of $v$ by parts.
Use Cauchy--Schwarz with Gaussian weight and \eqref{eq:s9-F6}, at atoms \eqref{eq:s9-F5} for intact
differences and $\sup\Gamma_c=\kappa_h^2$ for derivatives. Differentiate rows before
squaring and integrating. Schur controls transferred derivatives in $L^2$ and columns
cost $C\kappa_h$ in $L^2$, $C\kappa_h^2$ in scaled sup.

For a one-sided variation $\partial$ along $\zeta$ set $z_l=(\partial u_{l+1},-\partial v_{l+1})$.
For $|\partial_{ij}^h q_r|\lesssim e^r$, $r=1,2$,
\begin{equation}\label{eq:s9-F9}
 E_m(z_l)\lesssim e^l L_0\quad(0\le l\le2),\qquad
 L_0=h^{-1}\ \text{for continuous variations},\quad L_0=\kappa_h\ \text{for atoms}.
\end{equation}
At order one, $z_{0X}-Pz_{0Y}=-P\zeta_Y$, $z_{0Y}-Pz_{0X}=P\zeta_X$.
Splitting into $I\pm P$ gives gap $ch^2$ modulo common constants, hence $E(z_0)\lesssim h^{-1}$
for bounded $L^2$ forcing. At atoms $\langle P\zeta,UP\zeta\rangle\lesssim\kappa_h^2$
by the bound on $P^2U$ after \eqref{eq:Q3}, and $(I+P)^{-1}$ contracts with
$\|P\zeta\|_2\lesssim\kappa_h$. For $i\ge1$ subtract $z_X(x)$ in the differentiated row to obtain
$h^i\|\nabla^iPz_Y\|_2\lesssim E(z)$ by \eqref{eq:G2}, \eqref{eq:s9-F6}.
Apply \eqref{eq:s9-F8} to the forcing.

By \eqref{eq:Q4}, \eqref{eq:C7} and the third correction after \eqref{eq:C15}, the pointwise row
$\int kq(t)\,d(\mu+t a_Y)$ has coefficients $(1,0,0,-m_A)$ through degree three,
the column $(1,0,0,-m_B)$. Multiplying by endpoint laws gives joint marginals
$\mu+t a_X-t^3 M_A,\mu+t a_Y-t^3 M_B$ modulo $t^4$.
Since $\partial q=q\sum_{l=0}^2 t^{l+1}[z_l]$ and the defects are fixed, degree $l+1$ for $l=1,2$ gives
\begin{align}
 \langle k[z_l][w]\rangle_{00}
 &=-\sum\nolimits_{a+r+i+j=l,\,a<l}\langle k q_r[z_a][w]\rangle_{ij}
 -\sum\nolimits_{r+j=l}\langle k q_r[w]\rangle_{\zeta_X j}
 -\sum\nolimits_{r+i=l}\langle k q_r[w]\rangle_{i\zeta_Y},\label{eq:s9-F10}\\
 z_{lX}-Pz_{lY}&=-\sum\nolimits_{a+r+j=l,\,a<l}\int kq_r[z_a]\,d\omega_Y^j
 -\int kq_l\,d\zeta_Y \qquad\text{pointwise}.\notag
\end{align}
By induction and \eqref{eq:s9-F7}, \eqref{eq:s9-F10} costs $O(e^lL_0 E_m(w))$.
For rows and columns \eqref{eq:s9-F8} bounds the forcing in $\|\cdot\|_{m,h}$ by $Ce^l L_0$.
Thus $E_m(z_l)\lesssim E(z_l)+e^lL_0$. Test by $z_l$ and absorb for \eqref{eq:s9-F9}. At atoms,
\begin{equation}\label{eq:s9-F11}
 \|\partial_{ij}^h[z_l]\|_\infty\le C\kappa_h^2e^l,\qquad 0\le i,j\le m.
\end{equation}
Indeed $E(z_l)$ bounds the mean difference. Modulo a common constant,
$\|z_l\|_{L^2(B_h)}\lesssim h\|z_l\|_{2d/(d-2)}\lesssim E_m(z_l)$
by H\"older and Sobolev--Poincar\'e. Extension and rescaled embedding give
$\|z_l\|_\infty\lesssim\kappa_h E_m(z_l)$. Differentiate rows by Gaussian integration
using lower orders of \eqref{eq:s9-F11} for discrepancy. Mixed derivatives vanish.

With failure $O(n^{-Q})$ for any fixed $Q$, \eqref{eq:s2-G7}, \eqref{eq:Q2}--\eqref{eq:Q9},
\eqref{eq:C9}--\eqref{eq:C15} give discrepancy and scaled sup bounds $Ce^r$ on factors and $q_r$, $r\le3$.
For source variations in \eqref{eq:s9-F2}, the log stops at three. With $G_X(x)=G_X[\delta_x-\mu]$,
\begin{align}
 G_X[\zeta]:=\partial\mathcal C&=\sum\nolimits_{a+r+i+j=3,\,a\le2}
 \langle Jq_r[z_a]\rangle_{ij}+\sum\nolimits_{r+j=3}\langle Jq_r\rangle_{\zeta j},\notag\\
 |G_X[\zeta]|&\le CWh e^3 L_0,\qquad \|G_X\|_{m,h}\le CWe^3,\label{eq:s9-F12}\\
 \int G_X^2\,d(\alpha+\mu)&\le C\|G_X\|_{m,h}^2\le CW^2e^6.\label{eq:s9-F13}
\end{align}
Use \eqref{eq:s9-F7}, \eqref{eq:s9-F9}, duality with continuous variations for the norm,
and discrepancy with Leibniz and Cauchy--Schwarz for the empirical square.

For $\zeta=\delta_x-\delta_{x'}$, adding $u\zeta$, $|u|\le e/\kappa_h^2$, preserves discrepancy.
Integrate $\partial q_l=\sum_{a+r=l-1}q_r[z_a]$ using \eqref{eq:s9-F11} at $a=0$ for $q_1$,
then \eqref{eq:s9-F9}--\eqref{eq:s9-F11} inductively for $q_2,q_3$.
Thus \eqref{eq:s9-F12} persists on the interval. Since $\deg\mathcal C\le4$,
Markov's polynomial inequality costs $C\kappa_h^2/e$ on its cubic derivative. As $1/N\le e/\kappa_h^2$,
\begin{equation}\label{eq:s9-F14}
 \mathcal C(a_X+\zeta/N,a_Y)-\mathcal C(a_X,a_Y)
 =\frac{G_X(x)-G_X(x')}{N}+O(Wh e^2\kappa_h^3/N^2).
\end{equation}
Transpose for targets. For independent replacements \eqref{eq:s9-F13}--\eqref{eq:s9-F14} give
$\mathcal{V}=\sum_i\E'|\mathcal C-\mathcal C^{(i)}|^2\lesssim W^2(e^6/n+h^2e^4\kappa_h^6/n^3)$
conditionally, also in any fixed $L^p$ by raising $Q$ since kernels grow polynomially
and discrepancies have total variation $\le2$.
Apply \cite[Theorem~2]{boucheron2005moment} to $\mathcal C$ at fixed
deterministic sample sizes. Since both positive and negative replacement
sums are bounded by $\mathcal V$, we obtain
$\|\mathcal C-\E\mathcal C\|_p\le C\sqrt p\,\|\mathcal V\|_{p/2}^{1/2}$
for every fixed $p\ge2$, giving \eqref{eq:s9-F3}--\eqref{eq:s9-F4}.
High moments allow polynomial unions and small power losses in $W$.

For \eqref{eq:s9-F1} mollify $\chi$ in $x$ at $h/2$, then cut off by convolving
the $3h$ inset indicator with an $h$-bump. Lipschitz dependence costs $O(h^2)$ in $\widetilde Z_h$
and $O_j(h^{1-j})$ in slow derivatives of $\chi$, $j\ge1$.
Bounded fast derivatives give $|\nabla^j\widetilde Z_h|\lesssim h^{1-j}$.
The $O(h)$ change on collars of volume $O(h)$ preserves \eqref{eq:s9-B10}
by the scaled kernel bound. Bernstein with sup $O(Wh)$ and $nh\gg\log n$
transfers the population row bound to \eqref{eq:s9-I3}.

The two references agree through degree three. At four both add $f_3a_X,g_3a_Y$
to the centered cross terms, and \eqref{eq:s9-F2} adds pure fourth exponential
coefficients against $\mu$. These endpoints cost
$Ce^4\|J_h\1\|_1+Ce^3\int|J_h\1|\,d(\mu+\alpha+\beta)=O(We^3h^2)=o(h\alpha_0^4)$,
also in expectation since $h/\alpha_0$ decays polynomially.
Higher products cost $O(Wh\alpha_0^5 L^C)$ by \eqref{eq:s2-G7} and the factor bounds.
Demand minus reference cancels through degree two, leaving
$(M_A-M_B)(\widetilde Z_h)=-\E C_3$ by \eqref{eq:C7}, then $-\E_{\rm pair}C_4$
up to the cumulant and \eqref{eq:s9-F4}. Thus \eqref{eq:s9-B1} gives
$-(-2+3)\mathcal J=-\mathcal J$ for $J=J_h$. Equation~\eqref{eq:s9-B10} proves
Theorem~\ref{thm:signed-current}, with prefactor $-\tfrac34 N^{-2}(2/h)^{2d-1}$ for $M=2N$.
Section~\ref{sec:current-outer} proves the localized residual bound for importance weights in $d=3$.

\subsection{Importance-weighted signed current}

Rescale raw weights so $d\mu_X=d\mu/w_X$ and similarly on $Y$.
Set $\bar a_X=N^{-1}\sum_iw_X(X_i)(\delta_{X_i}-\mu)$, $Z_X=N^{-1}\sum_iw_X(X_i)$.
Then $a_X=\bar a_X/Z_X$, $\Cov(\bar a_X)=N^{-1}\Pi_0 M_{w_X}\Pi_0$ by integration.
Bernstein gives $|Z_X-1|+|Z_Y-1|\lesssim\sqrt{(\log n)/n}$ with failure $O(n^{-Q})$
for any fixed $Q$. In \eqref{eq:G4}--\eqref{eq:G6}, \eqref{eq:G8} and \eqref{eq:G13}
take $T=l_*$ even with $l_*\asymp h^{-2}$, $l_*\le2h^{-2}$ for $d\ge4$.
In $d=3$ use \eqref{eq:W2}--\eqref{eq:W6} with the largest dyadic
$l_*\le\min(h^{-2},c_{\rm tr}\delta_n^{-4})$. Choose $c_{\rm tr}=c_{\rm tr}(D)$ small
for the fixed prefix $D$ after fixing the geometry, Gaussian rates and tail constants,
independently of the angular contrast $c_*$. Write $A_L,\Bn_L$ for sums of $P^j\Pi_0$
over even and odd $0\le j\le l_*$ respectively,
and set $T_L=A_L-\Bn_L$, $U_L=A_L+\Bn_L$.
By \eqref{eq:G5}, $F=a_X+\mu f=A_La_X-\Bn_La_Y$, $G'=a_Y+\mu g=A_La_Y-\Bn_La_X$.

\begin{proposition}\label{prop:importance-current}
For $d\ge3$ assume \eqref{eq:s9-B6}. Here and below $p_X$ denotes the raw source mark.
Take $p_X(x)=p_x(x/\lambda_h)\in\{1,2\}$, piecewise smooth in the two variables
and periodic in the fast variable, with null jump sets. Set $c_0=\mu(1/p_X)$,
$w_X=c_0p_X$, $w_Y=1$, so $d\mu_X=d\mu/(c_0p_X)$, $\mu_Y=\mu$. For $W^{\rm ref}=W^0 e^{f(x)+g(y)}$, simultaneously
as in Theorem~\ref{thm:signed-current},
\begin{equation}\label{eq:s9-I7}
 \mathcal R(\widetilde Z_h)=-\frac{c_{0,*}}N\lambda_h^{1-d}
 \sum\nolimits_O\int_O\Gamma^{(2)}_{a_x,p_x}\cdot\nabla Z\,dx+o_{\Prob}(h\alpha_0^2),
 \qquad c_{0,*}=\frac1{Z_*}\sum\nolimits_O\int_O c(x)\langle w_x/p_x\rangle\,dx .
\end{equation}
Only $c_{0,*}=\lim c_0$ involves $Z_*$. The response \eqref{eq:s9-I5} can be nonzero.
\end{proposition}

For general weights and deterministic skew $J$, \eqref{eq:s9-I1} implies \eqref{eq:s9-I2} with failure $O(n^{-Q})$.
\begin{align}
 |J(x,y)|&\le CWh\Gamma_c(x,y),\label{eq:s9-I1}\\
 \iint J\,dF\,dG'&=J:A_L M_{w_X/N-w_Y/M}T_L+O(Wh\alpha_0^2 L^C(h+n^{-1/2})).\label{eq:s9-I2}
\end{align}
Using $\bar a_X,\bar a_Y$ gives $-\langle\bar a_X+\bar a_Y,T_LJU_L(\bar a_X-\bar a_Y)\rangle/2$
of mean $-J:A_LM_{w_X/N-w_Y/M}\Bn_L$ by independence and covariance.
Symmetry of $A_LM_w A_L$ gives the plus sign.
Overlap bounds the absolute masses and operator norm of $T_L=(I+P^{l_*+1})T$.
By \eqref{eq:G3}--\eqref{eq:G4}, $U_L-I$ has sup $O(\kappa_h^2)$ and Hilbert--Schmidt
norm $O(H)$, $H=h^{-2}$ in $d=3$, $\kappa_h\sqrt\ell$ otherwise.
As $\|J\|_{\op}\lesssim Wh$, $\|J\|_{\HS}\lesssim Wh\kappa_h$,
$\|T_LJU_L\|_\infty\lesssim Wh\kappa_h^2$, $\|T_LJU_L\|_{\HS}\lesssim WhH$.
Centering and bounded weights preserve both bounds under the proposals.
Apply \eqref{eq:Q9} at even moment $\asymp\log n$ under the respective
proposal laws, splitting off-diagonal pairs within one cloud as in its proof.
Use sup bounds for rows and columns and Bernstein on centered diagonals. Relative to $Wh\alpha_0^2$ this costs
$O(L^C(H/\kappa_h^2+n^{-1/2}))$, with $H/\kappa_h^2\le h$ eventually.
Each mean costs $O(Wh\alpha_0^2)$ by the $O(\kappa_h^2)$ kernels of $A_L-I,T_L-I$,
bounded column mass of $T_L$ and $J(x,x)=0$.
Division by $Z_X^2,Z_Y^2,Z_X Z_Y$ preserves \eqref{eq:s9-I2}.

For corrected tests with $W$ at most a small power of $1/h$, \eqref{eq:s9-F1} and \eqref{eq:s9-I3} imply \eqref{eq:s9-I4}.
\begin{align}
 \|\widetilde Z_h\|_\infty&\lesssim W,\quad \int |J_h\1|\,d(\mu+\alpha+\beta)\lesssim Wh^2,\label{eq:s9-I3}\\
 \mathcal R(\widetilde Z_h)&=-J_h:A_LM_{w_X/N-w_Y/M}T_L+o_{\Prob}(h\alpha_0^2).\label{eq:s9-I4}
\end{align}
The linear term $\mu[\widetilde Z_h P^{l_*+1}(a_X-a_Y)]$ in \eqref{eq:G13} costs $O(W\sqrt{(\log n)/n})$
by Bernstein on the bounded propagated test, uniformly in truncation.
Relative to $h\alpha_0^2$ this is $O(W\sqrt n\,h^{d-1}\sqrt{\log n})=o(1)$ since
$\sqrt n\,h^{d-1}=h^{(d-3)/2}\sqrt{h/\alpha_0^2}$.
Beyond \eqref{eq:s9-I2}, the quadratic endpoints $fa_X+\mu f^2/2,ga_Y+\mu g^2/2$
cost $O(Wh^2)$ by boundedness and \eqref{eq:s9-I3}. In $d\ge4$ higher terms cost
$O(Wh\delta_n^3\ell^C)$ by \eqref{eq:G6}, \eqref{eq:s2-G7} as in \eqref{eq:G8}.
In $d=3$, summing \eqref{eq:W5} at $v=1$ gives $\|B_b\|_\nu\lesssim\delta_n$,
$\|B_b^2\|_\nu\lesssim\ell\delta_n^2$, also for $\mu$ by \eqref{eq:W4} and empirical
$h$-ball averaging. By \eqref{eq:W3} and counts the exponential remainder costs
$O(Wh\nu(B_b^3))=O(Wh\ell\delta_n^3)$.
For $(f+g)^2$ with discrepancies and $(f+g)$ with two, apply \eqref{eq:s2-G7}
per discrepancy, absorbing \eqref{eq:W3} in the Gaussian. This costs
$O(Wh[\delta_n\mu(B_b^2)+\delta_n^2\mu(B_b)])$, proving \eqref{eq:s9-I4}.

For the profiles $p=p_x(x/\lambda_h)$ of Proposition~\ref{prop:importance-current},
\begin{equation}\label{eq:s9-I5}
\begin{aligned}
 \lambda_h^{d-1}J_h:A_L M_p T_L&\longrightarrow\sum\nolimits_O\int_O
 \Gamma^{(2)}_{a_x,p_x}\cdot\nabla Z\,dx,\\
 \Gamma^{(2)}_{a,p}&=\Big\langle\int w(u)w(v) k_\infty(u,v)D_\chi(u,v)
 (A_\infty M_p T_\infty)_{\rm off}(u,v)\,dv\Big\rangle_u .
\end{aligned}
\end{equation}
Indeed $A_L M_p P^{l_*+1}T$ costs $O(\kappa_h^2 l_*^{1-d/2})$
in kernel sup by the $O(l_*)$ row mass of $A_L$ and \eqref{eq:G3}.
Projection onto constants costs $O(l_*)=o(h^{-d})$. The scaled sup tail of $A_L-I$
is $O(\sum_{j>j_0}j^{-d/2})$. Truncate as in \eqref{eq:s9-B8}.
One inverse density remains, so $(c/Z_*)^2(Z_*/c)(Z_*/c)=1$.
Smoothing jumps with bounded approximants costs $CW\|p-\tilde p\|_{L^1(\mu)}$
after scaling by the column mass of $T_L$ and sup of $A_L-I$, using the sup of $T_L-I$
for the identity in $A_L$. Symmetry cancels constant multipliers, including the target.
Period averaging gives $c_{0,*}$, proving \eqref{eq:s9-I7}.
For \eqref{eq:s9-B10}, \eqref{eq:s9-I5} conical cutoffs $v\ge h^\gamma$ cost fixed powers of
$1/v$, admissible for small $\gamma>0$. On shells $l\ge v$ the scaled kernels and Gaussian
moment against gradients $O(l^{1-d-a})$ cost $O(l^{1-a})$. Sum below a fixed radius
then send it to zero since the angular exponent $a<1$.

For $a=1+\eta\cos(K_\sharp u_1)$, $p=1+\1_{\{\sin(K_\sharp u_1)>0\}}$ we get
\begin{equation}\label{eq:s9-I6}
 [\eta](\Gamma^{(2)}_{a,p})_1=-\frac{K_\sharp}{\pi}(8\pi)^{-d/2}e^{-K_\sharp^2/2}
       +O_d(K_\sharp e^{-(1/2+c')K_\sharp^2}).
\end{equation}
By skewness $(tJ):A_tM_p(A_t-\Bn_t)=+\Tr_{\rm vol}(M_pF_t) =\langle pr\mathcal F_t(x,x)\rangle$.
Only $L^1$ of \eqref{eq:s9-P4} is needed, valid for $d\ge3$.
Since $\mathcal F_t^{[0]}=0$, a single cosine splits an even path into lengths
$i,j\ge1$ with momenta differing by $K_\sharp e_1$. In the geometric sums after \eqref{eq:s9-P5}
the minimum $K_\sharp^2ij/(i+j)$ is $\ge3K_\sharp^2/4$ except at $i=j=1$.
Corrector and $D_a-1$ terms gain $e^{-K_\sharp^2}$, with one integrable denominator
for an endpoint corrector. The length-two path gives $t^2c_d\partial_1T_0\cos(K_\sharp x_1)$.
Use $\langle p\sin(K_\sharp x_1)\rangle=1/\pi$ and let $t\uparrow1$. Transverse components vanish by reflection. Modulate $\eta$ where $\partial_1 Z$ has strict sign
and keep marks on a surrounding box, reflecting to reverse sign.
At $j'>j$ old marks $p_X(x)$ stay fixed, with $\Gamma^{(2)}_{1,p_X(x)}\equiv0$.
Their jumps preserve the effective density.

Simultaneity allows $M_N=\sum_{i\le N}p_X(X_i)\in[N,2N]$ without conditioning.
In units $1/M_N$ the masses are $p_X(X_i)$ and one. Advancing adds one source
and $p_X(X_{N+1})$ targets, preserving old masses. This is the mass convention
of Proposition~\ref{prop:pair-insertion}. Section~\ref{sec:assembly} verifies its
localization and counting hypotheses before applying it.

\section{Current-driven outer amplitude for unequal sizes and importance weights}\label{sec:current-outer}

We propagate the residual of Section~\ref{sec:signed-current} to the notch of
Section~\ref{sec:slit-toolkit}. For importance weights in $d=3$ we replace the global
hypothesis \eqref{eq:s10-H2} throughout by \eqref{eq:W6} and the localized estimate
\eqref{eq:s10-H20}. At a fixed smoothed prefix $D$ and aperture $\kappa$ use base size $n$,
$N=m\in[n,2n]$, $m\le M\le2m$, $s_n=n^{-1/d}$ and $L=1+\log n$. Take $\varepsilon=h^2$,
$\lambda_h=h/2$, $\tau=\varepsilon/2=h^2/2=2\lambda_h^2$ and $c_R(x,y)=|x-y|^2/2+P_0(x,y)$.

\begin{theorem}\label{thm:current-outer}
For ordinary weights with $M=2N$ in $d\ge4$ set $k=2$, $p_d=d/2+d/(4+4d)$. For importance
weights with $M=\sum_{i\le N}p_X(X_i)$ in $d\ge3$ set $k=1$, $p_d=d/2+d/[2(d+2)]$. Given
$p<p_d$, one can choose $a_0,\theta$ and then a small $\kappa$ so that $2p\theta<d$, $s_n\ll
h\ll R$, $h^2\ll s_nR$ by powers, with
\begin{equation}\label{eq:s10-H1}
 h=s_n^\theta,\quad b_{\rm cur}=(nh^d)^{-k}=h^{\beta_{\rm cur}},\quad
 0<\beta_{\rm cur}=kd(1/\theta-1)<1-a,\quad B_{\rm cur}=h b_{\rm cur},
 \quad d_n=\mathfrak s_D B_{\rm cur}=\delta_\kappa R^{2-a}.
\end{equation}
For each prefix one can choose $\mathfrak s_D>0$, profiles as in \eqref{eq:s9-B6} on an
arbitrarily small interior patch and a deterministic window $[n,m_1]\subset[n,2n]$. On events
of probability $1-o_D(1)$, \eqref{eq:s6-inner-energy} and \eqref{eq:s10-H19} hold
simultaneously throughout the window. In the successive sample and aperture limits the first
growing coefficient equals the subsequential limit of $z_m=(1+2\eta_z)(n/m)^k$, with
$z_{m_1}=1-2\eta_z+o(1)$. Choose $0<\eta_z<1/50$ small enough for \eqref{eq:s7-I4} up to
$1+3\eta_z$.
\end{theorem}

\subsection{Relative energy, localization and homogenization on outer annuli}

On $D_R$ take $\rho_h=c(x)w_x(x/\lambda_h)/Z_{\mu_h}$ as in \eqref{eq:s9-B6}, with $c(x)$
unnormalized, smooth off zero, equal to $w_\kappa$ in the cone and one on the addition. Let
$a_x(u)$ be smooth, periodic in $u$ and one off a compact subset of an interior ball away from
zero. Fix the cell frequency $K_\sharp$ once and for all before choosing the bootstrap
constant $K$ in \eqref{eq:s10-H11}. Take $K_\sharp$ sufficiently large for \eqref{eq:s9-P1}
if $k=2$ or \eqref{eq:s9-I6} if $k=1$, and keep it fixed as $K\to\infty$ with $K/A^2\to0$.
Period averaging gives $Z_{\mu_h}=Z_*+O_D(h+R^d)$, $Z_*=\int_D c(x)\langle
w_x\rangle\,dx\asymp1$. By Lemma~\ref{lem:quant-sampling}, \eqref{eq:s2-winf}, maps $T_X,T_Y$
from $\mu_h$ to $\alpha,\beta$ move points by at most $w_n=C_Ds_nL^2=O_D(h^{1+\omega})$,
$\omega>0$, with failure $O(n^{-Q})$ for arbitrary $Q$, uniformly in $R$ even with
self-normalized weights. Thus counts hold at fixed fractions of $h$. Ball volume bounds give
$k(x,y)\asymp G_h(x-y)$ and \eqref{eq:G2}.
Here $R$ again denotes the notch depth.
The slow factor $c$ need only be Lipschitz away from zero.
On each fixed outer region this gives \eqref{eq:s9-B7} locally, since the
overlap inverse suppresses contributions from outside an enlargement
exponentially in $1/h$. For \eqref{eq:s9-B10} and \eqref{eq:s9-I5} we first
keep the test constant near zero and then sum the inner shells below.
The concentration estimates use the uniform geometry and density bounds
and require no derivatives of $c$.

Set $W_{ij}=W^{\rm ref}_{ij}e^{-P_0(X_i,Y_j)/\tau}$, $W^{\rm ref}_{ij}=a_i b_j
k(X_i,Y_j)r_X(X_i)r_Y(Y_j)$ as in Theorem~\ref{thm:signed-current} or
Proposition~\ref{prop:importance-current}. Here $r_X,r_Y\asymp1$, even $1+O_D(h^{\omega'})$,
$\omega'>0$, outside the localized case. Write the auxiliary optimum as
$\pi_{ij}=W_{ij}e^{u_{ij}}$, $u_{ij}=p_i-q_j$ with $p,q$ now log prices.
Use $\mathcal R$ for the residual of $W$ and $\mathcal R^{\rm ref}$ for
that of $W^{\rm ref}$ in Section~\ref{sec:signed-current}. Thus
$\mathcal R(z)-\mathcal R^{\rm ref}(z)=\sum(W^{\rm ref}-W)\Delta z$.
For $b_*=C_D b_{\rm cur}L^J$ with fixed large $J$, first assume
\begin{equation}\label{eq:s10-H2}
 |\mathcal R(z)|=\left|\sum W_{ij}(e^{u_{ij}}-1)\Delta z\right|\le b_*\sum W_{ij}|\Delta z|.
\end{equation}
Indicators suffice by layer cake. Penalization changes either side by a superpolynomially
small multiple of the smaller cut mass since affected edges have length $\gtrsim\kappa R$.
Local links in \eqref{eq:s2-cut} absorb it, also for \eqref{eq:W6}.

For the corrected test below assume, as $v\to0$ with $v\ge h^{\gamma_0}$ for some small
$\gamma_0>0$,
\begin{align}
 \mathcal R(F_{v,h})&=\mathfrak b_m B_{\rm cur}+o_D(B_{\rm cur}),\label{eq:s10-H3}\\
 z_m&=\frac{Z_*\mathfrak b_m}{(d-2+2a)I_\kappa\mathfrak s_D}
 \in[1-3\eta_z,1+3\eta_z],\qquad I_\kappa=\int_{\ang}w_\kappa\Phi_\kappa^2 .\label{eq:s10-H4}
\end{align}
\paragraph{Relative prices.}
Set $\mathcal D(u)=u(e^u-1)$, $D_i=a_i^{-1}\sum_j W_{ij}\mathcal D(u_{ij})$ and define
$D'_j$ by columns. The relative energy $\mathfrak e(\ell)^2$ is $h^2$ times both vertex
integrals over $B_\ell$. Put $e_\ell=\mathfrak e(C_0\ell)$ for large fixed $C_0$. Then
\begin{equation}\label{eq:s10-H5}
 \mathfrak e(\infty)\le Ch b_*,\qquad \osc(p,q)\le C_D b_*/h,\qquad
 E(\ell)\le C(\mathfrak e(\ell)^2+h^2\ell^d)\quad(\ell\ge h).
\end{equation}
Test by the prices, absorb $|u|\ge1$ in \eqref{eq:s10-H2} and use Cauchy--Schwarz elsewhere.
Apply \eqref{eq:s2-osc} for the range. The normalized $W$-row has bounded exponential moment
of $|X_i-Y|^2/(2h^2)$. Relative to it the actual row has entropy $\le D_i+C$ by nonnegativity
of the reverse finite-measure entropy and bounded degrees. Thus $K_{X_i}|X_i-Y|^2\le
Ch^2(1+D_i)$ and likewise for columns. For either tag, uniformly in $\kappa$,
\begin{equation}\label{eq:s10-H6}
 |p_i-p_j|^2\le C(D_i+D_j)\qquad (|X_i-X_j|\le5h).
\end{equation}
For small $D_i+D_j$, both reference rows dominate $ch^{-d}\beta$ on $B(X_i,h)$ of target mass
$\gtrsim h^d$. Since $\mathcal D(u)\gtrsim\min(u^2,|u|)$, Markov gives a neighbor with both
increments $O(\sqrt{D_i+D_j})$. Otherwise apply Jensen to the reciprocal equations in each
actual row. The absolute log ratio of the reference rows per unit source mass is $\le
C(1+|X_i-y|/h)$ and likewise at $X_j$. Indeed $h\ll\kappa R$ keeps nearby sources on one
wing wherever the penalty acts. There $|\nabla_xP_0|\le C\kappa^{3/2}R$, so the extra log
ratio costs $C\kappa^{3/2}R h/\tau\le C\sqrt\kappa |X_i-y|/h$ by separation. The row moments
now give $|p_i-p_j|\le C(1+\sqrt{D_i+D_j})$.

Let $H_X,H_Y$ be normalized smooth sample bump averages of $\tau p,\tau q$ at radius $h$,
$H_*=(H_X+H_Y)/2$. On $B_\ell$, $\ell\gg h$,
\begin{equation}\label{eq:s10-H7}
 \|\nabla H_X\|_2+h^{-1}\|\tau p\circ T_X-H_X\|_2\le C e_\ell,\qquad
 \|H_X-H_Y\|_1\le C(h\ell^{d/2}e_\ell+e_\ell^2).
\end{equation}
For the first bound and its transpose subtract the transported price (the center atom's price
for empirical $L^2$). Insert an independent bump point and apply \eqref{eq:s10-H6}.
Integration over centers cancels $h^{-d}$ and differentiation costs $C/h$. For the second,
average opposite tags within $2h$ using the lower bound on $W$ and
$|u|\lesssim\sqrt{\mathcal D(u)}+\mathcal D(u)$.

For $\ell\ge2R$ with $e_\ell/\ell^{1+d/2}$ and $h\sqrt L/\ell$ small, \eqref{eq:s10-H5}
permits localization in Lemma~\ref{lem:s6-toolkit}\textup{(a)}. Pairs of density $J(x,y)\ge n^{-J_0}$ with
one sampled end have slack $O_{J_0}(h^2L)$. A fully sampled short anchor beyond $B_{2\ell}$ in
the partner direction first confines both ends to $B_{C\ell}$ by \eqref{eq:s6-A15}. At length
$\ge\ell/8$ a short midpoint anchor in the remaining material gives a product $\le-c\ell^2$,
dominating even $C\kappa^{3/2}R^2$. Both anchors exist by energy and the uniform volume
fractions. Thus \eqref{eq:s6-A16} gives, for $\mathcal A_\ell=B_{3\ell}\setminus
B_{\ell/2}$,
\begin{equation}\label{eq:s10-H8}
 \mathfrak e(\ell)^2\le Ch^2 b_*^2\ell^d+
 C\ell^{-2}\left(\int_{\mathcal A_\ell}|\tau p-c'|^2d\alpha+
 \int_{\mathcal A_\ell}|\tau q-c'|^2d\beta\right)+o_D(h^{20d}).
\end{equation}
Test by $\chi(p-c'/\tau),\chi(q-c'/\tau)$ with $\chi=\eta^2$ as there. The main term is
$\sum W(\chi_i+\chi_j)\mathcal D(u)/2$. For the cross term use $|\Delta\chi|\le
C|X_i-Y_j|(\eta_i+\eta_j)/\ell$ and $\Lambda(u)=(e^u-1)/u$ continued at zero. Rows of
$W\Lambda(u)|X_i-Y_j|^2$ sum to $\le Ch^2a_i$, likewise columns, by using $2h^2We^u$ for $u\ge
|X_i-Y_j|^2/(2h^2)$ and Gaussian moments otherwise. Young absorbs a quarter at cost
$Ch^2/\ell^2$ times annular squared log norms. Absorb large residual increments as above.
Small increments and cutoff differences cost $Cb_*^2\ell^d$ and the same annular term by
Cauchy--Schwarz. Clip $c'$ to the price range, discard Gaussian and inactive tails by
\eqref{eq:s10-H5} and large $J_0$, then multiply by $h^2$.

\paragraph{The singular test.}
With $\chi(x,u)=\chi_{a_x}(u)$ and $D_\chi$ of \eqref{eq:s9-B9}, freeze $x$ and put
\begin{equation}\label{eq:s10-H9}
 \mathsf A(x)=\frac{c(x)}2\left\langle\int k_\infty(u,v)w_x(u)w_x(v)
                  D_\chi(u,v)^{\otimes2}\,dv\right\rangle_u .
\end{equation}
The solution of \eqref{eq:s9-B9} minimizes the directional square over periodic corrections
and allows replacing one increment by $u-v$. The weight is comparable to $G(u-v)$, for which
translation kills the cross term and the minimum in direction $\xi$ is $2|\xi|^2$. Use the
zero trial for the upper bound. Thus $\mathsf A$ is uniformly elliptic, smooth off zero by
the cell inverse, and equals $c(x)I$ off the patch since $\chi=0$ there and
$\lambda_h^2/\tau=1/2$.

Apply Lemma~\ref{lem:s6-singular-test}\textup{(i)} to $\mathsf A$. For $F_D=S+Z$ and its cutoff $F_v$
write $F_{v,h}=F_v+\lambda_h\chi(x,x/\lambda_h)\cdot\nabla F_v$ for the corrected test
$\widetilde Z_h$ in \eqref{eq:s9-B9} with $Z=F_v$, constant on the addition
for $v\ge4R$. The corrector vanishes outside the interior patch, so no
collar adjustment is needed for \eqref{eq:s9-F1}. By
\eqref{eq:s6-A6}--\eqref{eq:s6-A8},
\begin{equation}\label{eq:s10-H10}
 \int\mathsf A\nabla F_v\cdot\nabla H=\mathcal P_v(H)+\mathcal Q_v(H),
 \qquad \mathcal P_v(z\varrho^a\Phi_\kappa)=+(d-2+2a)zI_\kappa .
\end{equation}
Indeed $-\int_1^2[t\psi''+(3-d-2a)\psi']\,dt=d-2+2a$. Partition $F_v-Z(0)$ smoothly over
dyadic shells from $v$ to the cone radius, counting the outer remainder as $\ell=1$. Denote
one piece and its correction by $F,F_h$. For $j\le2$, $|\nabla^j F|\le C_D\ell^{2-d-a-j}$,
with $C\epsilon_\kappa^{-j}$ replacing $C_D$ sufficiently near zero by \eqref{eq:s6-D1} and
the regular bound $C_D\ell^{a-j}$. Normal derivatives vanish on the walls. The bounds also
apply to fixed angular modes with radial cutoffs. For $L_F=\ell^{1-d-a}$, $|\Delta F_h|\le C_D
L_F|x-y|$ by local extension below distance $c_D\ell$ and by size otherwise. Thus
$\sum W|\Delta F_h|\le C_D h\ell^{1-a}$. Comparing smaller cutoffs with $h^{\gamma_0}$ costs
$O_D(h b_*h^{\gamma_0(1-a)})=o_D(B_{\rm cur})$ by \eqref{eq:s10-H2}, extending
\eqref{eq:s10-H3} to $4R$.

Choose $0<\eta<\min(1/5,(1-a-\beta_{\rm cur})/2)$, $J_1>J+2$,
$0<\iota<\min(\omega,\beta_{\rm cur})/4$. Assume on the shells tested
\begin{equation}\label{eq:s10-H11}
 e_\ell\le CK\mathfrak a_\ell\ell^{m_0},\quad
 \mathfrak a_\ell=d_n(1+L^{J_1}\ell^\eta),\quad m_0=d/2-1+a,\qquad
 \ell_c=h^{(\beta_{\rm cur}-\iota)/(1-a)} .
\end{equation}
Here $K\ge1$ may grow sufficiently slowly. Since $\beta_{\rm cur}<1-a$, $R\ll\ell_c$ and
$b_{\rm cur}\ell_c^{a-1}=h^\iota$. For $\ell\ge\ell_c$ we have $e_\ell/(h\ell^{d/2})\le C_D
K L^{J_1}h^\iota$ and claim for some $\sigma>0$
\begin{equation}\label{eq:s10-H12}
 \left|\mathcal R(F_h)-Z_*^{-1}\int\mathsf A\nabla F\cdot\nabla H_*\right|
 \le C_Dh^\sigma e_\ell\ell^{-m_0}+O_D(h^{20d}).
\end{equation}

\paragraph{Linearization and transport.}
In $\sum W(e^u-1)\Delta F_h$ replace $e^u-1$ by $u$. For lengths $r=|X_i-Y_j|\le2hL$, $0\le
e^u-1-u\le\mathcal D(u)$ costs $C_D hL L_F e_\ell^2/h^2$. Farther out, $u<r^2/(2h^2)$ leaves
a Gaussian tail times polynomial bounds. Otherwise $r/u\le Ch$ gives $r(e^u-1-u)\le
Ch\mathcal D(u)$. Thus the error apart from tails is $\le C_D L[e_\ell/(h\ell^{d/2})]
e_\ell\ell^{-m_0}$. Pull back by $T_X,T_Y$. Within $2hL$ the penalty vanishes. Dropping the
factors and moving the kernel costs relative $O_D(h^{\omega'}+Lw_n/h)$ by the reciprocal
equations and Gaussian differentiation. The test changes by $O_D(L_F w_n)$. Gaussian tails
persist under shifts. The local $W$-integral of $|u|$ is $\le
C(\ell^{d/2}e_\ell/h+e_\ell^2/h^2)$, so these errors fit \eqref{eq:s10-H12}. By symmetry of
$k$ the linear term becomes
\[
 \tau^{-1}\iint k(x,y)\Delta F_h\,\Delta J_*\,d\mu_h^2,\qquad
 J_*=\tfrac{\tau}{2}(p\circ T_X+q\circ T_Y).
\]
The sign is positive since $\mathcal R$ is demand minus reference flow, and $J_*$ averages
the prices corresponding to $+U,-V$.

For $P_h$ of kernel $k$ on $\mu_h$, on an enlarged shell with exponential tails beyond,
\begin{equation}\label{eq:s10-H13}
 |(I-P_h)F_h(x)|\le C_D h L_F(h/\ell+e^{-c_D\dist(x,\partial\Omega)/h}).
\end{equation}
Use $\phi_0=\sqrt{Z_{\mu_h}/c(x)}/D_{a_x}(x/\lambda_h)$ of \eqref{eq:s9-B7}. Freezing slow
factors of log Lipschitz constant $C_D/\ell$ bounds the log row error by $C_D$ times the
parenthesis. Log interpolation gives $(I+\bar P)\log(\phi/\phi_0)$ equal to minus this error
for averaged rows comparable to $G_h\,d\mu_h$. Lemma~\ref{lem:overlap-voronoi} with
exponential weight transfers the bound at a smaller rate, using only bounded error off the
enlargement. Expand $\Delta F_h$ keeping both fast phases. The frozen linear term integrates
to zero by \eqref{eq:s9-B9}. Slow errors, scaling errors and the missing exterior give
\eqref{eq:s10-H13}. Strip integration bounds the $L^2(\mu_h)$ norm by $C_D h
L_F\ell^{d/2}(h/\ell)^{1/2}$. Moving the kernel onto $F_h$, \eqref{eq:s10-H7} thus costs
$C_D(h/\ell)^{1/2}e_\ell\ell^{-m_0}$ to replace $J_*$ by $H_*$.

Set $t=\ell(h/\ell)^\zeta$, $t'=t(h/\ell)^\zeta$, $\zeta=1/(8(d+2))$. Subtract a local mean,
cut off and extend $H_*$ with gradient norm $O_D(e_\ell)$ by Poincar\'e and \eqref{eq:s10-H7}.
Integrate the segment inequality against the Gaussian to bound its nonlocal energy divided by
$\tau$ by $C_D e_\ell^2$. In a $Ct$ boundary collar the corresponding energy of $F_h$ is
$O_D(t\ell^{d-1}L_F^2)$. Thus both forms incur at most $C_D(t/\ell)^{1/2}e_\ell\ell^{-m_0}$ by
inserting in $x$ a smoothed distance cutoff $\vartheta$ rising from zero to one between
$t,3t$, $|\nabla\vartheta|\le C/t$. Mollify the extension at $t'$ to $H'$ at $L^2$ cost
$C_Dt'e_\ell$. Exchanging $x,y$ gives the adjoint test
\[
 2\vartheta(I-P_h)F_h+\int(\vartheta(y)-\vartheta(x))\Delta F_h\, k(x,y)d\mu_h(y)
\]
of norm $\le C_D h^2 L_F\ell^{d/2}/t$ by \eqref{eq:s10-H13} and Gaussian moments. Thus
smoothing costs $C_D(t'/t)e_\ell\ell^{-m_0}$, also in the local form by integration by parts
onto $\vartheta\mathsf A\nabla F$.

For $j=1,2$, $\|\nabla^jH'\|_\infty\le C_D(t')^{1-j-d/2}e_\ell$. Taylor expansion using the
scaling estimate gives the unaveraged matrix in \eqref{eq:s10-H9} with one increment $u-v$ and
divisor $Z_{\mu_h}$. Gaussian moments bound the error by
$C_D(h/t')(\ell/t')^{d/2}e_\ell\ell^{-m_0} =C_D(h/\ell)^{7/8}e_\ell\ell^{-m_0}$. Slow
oscillation of coefficients and test products on period cubes scaled by $\lambda_h$ gives the
same averaging error. Replacing $Z_{\mu_h}$ by $Z_*$ costs $C_D(h+R^d)e_\ell\ell^{-m_0}$.
Since $\ell_c/h$ grows by a power, this proves \eqref{eq:s10-H12}.

\subsection{Finer annuli, localized residual, bootstrap and window selection}

For $8R\le\ell<\ell_c$ under the localization hypotheses of \eqref{eq:s10-H8}, use
\eqref{eq:s6-A2}. In a compatible gauge $G_h=e^{2\Lambda_h-|\cdot|^2/h^2}$ gives on atoms
\[
 \Lambda_h=-\tfrac d4\log(\pi h^2),\qquad
 U=\tau(p+\Lambda_h+\log\phi+\log r_X),\quad
 V=\tau(-q+\Lambda_h+\log\phi+\log r_Y).
\]
Subtracting the common normalization term $\tau\Lambda_h$ from each physical
potential leaves errors $O_D(h^2)$ relative to $\tau p,-\tau q$.
This term cancels in $(U-V)/2$. The remaining gauge freedom shifts $U,V$
by opposite constants. We claim
\begin{equation}\label{eq:s10-H14}
 \left|Z_*^{-1}\int\mathsf A\nabla F\cdot\nabla H_*\right|
 \le C_D w_n\ell^{1-a}+
 \frac{Ce_\ell^2+C_Dh^2L\ell^d}{\epsilon_\kappa^2\ell^{d+a}}
 +C_D(h+R^d)e_\ell\ell^{-m_0}.
\end{equation}
Transport bounds $|(\alpha-\beta)F|\le C_Dw_n\ell^{1-a}$. Taylor compares this signed mismatch
with $\int\nabla F\cdot\nabla U\,d\alpha$ since $\nabla_xP_0=0$ on $\supp\nabla F$. Use
\eqref{eq:s6-D1} and chart extension for moves below $c\epsilon_\kappa\ell$, value and
gradient bounds for longer moves even across the gap. This costs
$C\epsilon_\kappa^{-2}\ell^{-d-a}E(C\ell)$ by counting pairs meeting the support.

For convex $f=C_\kappa|x|^2/2-U$, directional anchors and a cutoff give
$\sup|\nabla f|\lesssim_\kappa\ell$, $\int\Delta f\lesssim_\kappa\ell^d$ on enlarged balls
by \eqref{eq:s6-A14}. Integrating the gradient diameter bound \eqref{eq:s6-A12} at $w_n$ as in
\eqref{eq:s6-A13} costs $C_\kappa w_n\ell^d$ in $L^1$ to replace $\nabla U\circ T_X$ by
$\nabla U$. Moving $\nabla F$ costs $C_D w_n\ell^{1-a}$ by its second derivatives and the
gradient bound. This gives the form with $U$ and divisor $Z_{\mu_h}$. Here $\mathsf A=cI$,
$|\nabla c|\le C/(\epsilon_\kappa\ell)$, so $|\divg(c\nabla F)|\le
C\epsilon_\kappa^{-2}\ell^{-d-a}$. Integrate by parts using zero normal derivative. By
transport, the gauge formula and \eqref{eq:s10-H7}, the $L^1$ cost of replacing $U$ by $H_*$
is at most
\[
 C_\kappa w_n\ell^{d+1}+C_Dh^2L\ell^d+C(h\ell^{d/2}e_\ell+e_\ell^2).
\]
Use $2h\ell^{d/2}e_\ell\le h^2\ell^d+e_\ell^2$ and change the normalizer. Only the $e_\ell^2$
term in \eqref{eq:s10-H14} needs a uniform constant, supplied by
\eqref{eq:s10-H5}--\eqref{eq:s10-H7} and \eqref{eq:s6-D1}.

\paragraph{Localized residual for importance weights in dimension three.}
Here $b_{\rm cur}=\alpha_0^2=(nh^3)^{-1}$, $\delta_n=\sqrt{\log n/(nh^d)}$.
Use \eqref{eq:W2} with the same largest dyadic
$l_*\le\min(h^{-2},c_{\rm tr}\delta_n^{-4})$ as in Proposition~\ref{prop:importance-current},
and $r_X=e^f,r_Y=e^g$. In \eqref{eq:W6} use vertex weights $\le C(b_*+B_{b'}^2)$
with sufficiently small supremum by \eqref{eq:W3}. Local links are unchanged and remote
penalization errors are absorbed as in \eqref{eq:s10-H2}. For $\ell\ge h$
take a cutoff $v$ equal to one on $B_\ell$, supported in $B_{2\ell}$ with
slope $C/\ell$. Gaussian moments give $D_{W^{\rm ref}}(v)\le
C(h/\ell)^2\ell^d$, $\|v\|_\nu\le C\ell^{d/2}$. Sum \eqref{eq:W5} using $\sum_J m_J=M_*$ and
dyadic summability of $J^{-1/4}$. For either tag, also at smaller fixed Gaussian rates,
\begin{equation}\label{eq:s10-H20}
 \|B_{b'}\|_{2,\nu|B_\ell}\le C_D(\delta_n+h/\ell)\ell^{d/2},\qquad
 \|B_{b'}^2\|_{2,\nu|B_\ell}\le C(b_*+h/\ell)\ell^{d/2}.
\end{equation}
Indeed the two bounds before absorbing constants are
$C_D(\delta_n+M_*h/\ell)$ and $C_D(L\delta_n^2+M_*^2h/\ell)$ in units
$\ell^{d/2}$. Choose $c_{\rm tr}=c_{\rm tr}(D)$ small enough that $C_D M_*^2\le1$
and enlarge the fixed prefix constant in $b_*$ to cover $C_DL\delta_n^2$.
The constants $C$ in \eqref{eq:s10-H18}--\eqref{eq:s10-H19} are independent of $c_{\rm tr}$.
With $v\equiv1$ the energy term vanishes, giving global weight norm $O(b_*)$. Absorb $|u|\ge1$ by smallness and use Cauchy--Schwarz elsewhere
for \eqref{eq:s10-H5}, with the range from \eqref{eq:W1}--\eqref{eq:W7} since local energies
still control the Gaussian by Lemma~\ref{lem:overlap-voronoi}. Bounded factors preserve
\eqref{eq:s10-H6}--\eqref{eq:s10-H7}. In \eqref{eq:s10-H8} use \eqref{eq:s10-H20} on
$B_{3\ell}$ for small increments and cutoff differences, pairing annular prices with the
weight by Cauchy--Schwarz and Gaussian second moments in either orientation. The resulting
error $Ch^2(b_*^2+h^2/\ell^2)\ell^d$ adds $Ch^4\ell^{d-2}$. Its square root divided by
$d_n\ell^{m_0}$ is at most $C_D(h/b_{\rm cur})R^{-a}=O_D((h/R)^2)\to0$. For
\eqref{eq:s10-H12}, \eqref{eq:W3}--\eqref{eq:W5} and \eqref{eq:s10-H20} bound the local
$L^2(W^0)$ norm of $e^{f+g}-1$ by $C_D(\delta_n+h/\ell)\ell^{d/2}$ even with a factor
$|x-y|/h$. Use Cauchy--Schwarz on $|u|\le1$ for a power gain and $|u|\lesssim\mathcal D(u)$
elsewhere as in the linearization. Absolute shell residuals cost $C_D
h(b_*+h/\ell)\ell^{1-a}$, adding only $O_D(h^2R^{-a})=o_D(B_{\rm cur})$ in extending
\eqref{eq:s10-H3}.

\paragraph{Summation and bootstrap.}
For $8R\le v\to0$, \eqref{eq:s10-H3}, \eqref{eq:s10-H10} and \eqref{eq:s10-H11} give
\begin{equation}\label{eq:s10-H15}
 |Z_*^{-1}\mathcal P_v(H_*)-\mathfrak b_m B_{\rm cur}|
 \le o_D(B_{\rm cur})+C_D K\mathfrak a_v v^{d-2+2a}
 +C K^2\mathfrak a_v^2 v^{a-2}/\epsilon_\kappa^2 .
\end{equation}
Indeed \eqref{eq:s10-H12} sums to $O_D(K B_{\rm cur}h^\sigma L^{J_1+1})$. Fine residuals sum
to $O_D(h b_*\ell_c^{1-a}+h^2R^{-a})=o_D(B_{\rm cur})$. The displacement and thermal errors
in \eqref{eq:s10-H14} vanish since
\[
 w_n\ell_c^{1-a}/B_{\rm cur}=(w_n/h)h^{-\iota}\to0,\qquad
 h^2 L R^{-a}/(\epsilon_\kappa^2 B_{\rm cur})=O_D((h/R)^2 L)\to0 .
\]
Normalization costs $o_D(B_{\rm cur})$ even after logarithms. Sum squares using
$2m_0-d-a=a-2$ and $a-2+2\eta<0$. Subtract a mean in \eqref{eq:s6-A7} and apply Poincar\'e
with \eqref{eq:s10-H7} to bound $|\mathcal Q_v(H_*)|$ by $C_D v^{a-2}v^{d/2+1}e_v$.

Apply Lemma~\ref{lem:s6-bootstrap} with $\mathcal U=H_*$, $\mathcal F_n=Z_*\mathfrak b_m
B_{\rm cur}$, $c_n=L^{J_1}$, $u_n=L^{-2J_1/\eta}$, $t_{\max}=1$ and $g_\ell=Ch(b_*+h/\ell)$.
By \eqref{eq:s10-H4}, $|\mathcal F_n|\le Cd_n$ uniformly.
We have $R\ll u_n\ll1$, $c_nu_n^\eta=L^{-J_1}$ and $0<\eta<1-a$.
At a violation, \eqref{eq:s10-H5} implies $K\ell^{m_0+\eta}\lesssim_D L^{J-J_1}$,
so the last violating doubling exists and tends to zero. For
$E_0=K\mathfrak a_\ell\ell^{m_0}$, $g_{T\ell}\ell^{d/2}/E_0\to0$ by
$L^{J-J_1}\ell^{1-a-\eta}\to0$ and the localized estimate, also with $\mathfrak a_\ell=d_n$
below $u_n$ since $L^{J_1}u_n^\eta\to0$. Under \eqref{eq:s6-A17}--\eqref{eq:s6-A18},
\eqref{eq:s10-H7} gives normalized mismatch $O_T(h/\ell+E_0/\ell^{1+d/2})$. Test fixed angular
modes on exterior shells in units $\ell^{2-d-a}$ and divide by $E_0\ell^{-m_0}\gtrsim_D
B_{\rm cur}$. The residual vanishes by the $g_\ell$ bound, and
\eqref{eq:s10-H12}--\eqref{eq:s10-H14} leave $O_T(E_0/(\epsilon_\kappa^2\ell^{1+d/2}))$ plus
vanishing prefix errors. This verifies the relative test hypothesis of
Lemma~\ref{lem:s6-toolkit}\textup{(b)} on exterior annuli, and on every
punctured annulus if $R/\ell\to0$. Since $a+\eta<0.99$,
Lemma~\ref{lem:s6-ext-modes} applies at both fixed and limiting aperture,
giving \eqref{eq:s6-A19} by Lemma~\ref{lem:s6-toolkit}\textup{(b)}
when the growing coefficient vanishes.

Multiply \eqref{eq:s10-H15} by $Z_*\asymp1$ and divide by $K\mathfrak a_v$
for \eqref{eq:s6-proj-bound}. The first two
steps of Lemma~\ref{lem:s6-bootstrap} yield
\begin{align}
 \mathfrak e(\ell)&=O_D(\mathfrak a_\ell\ell^{m_0})\quad(R\ll\ell\ll1),\label{eq:s10-H16}\\
 \limsup\mathfrak e(\ell)/(d_n\ell^{m_0})&\le C\quad(R\ll\ell,\ L^{J_1}\ell^\eta\to0).\label{eq:s10-H17}
\end{align}
At intermediate radii only a constant and the growing mode with coefficient $\lim z_m$
survive. Since $u_n\gg\ell_c$, shells above $u_n/(2C_0)$ lie deep in the outer range and
\eqref{eq:s10-H16} costs only $o_D(B_{\rm cur})$ there. Below this split use
\eqref{eq:s10-H15} with $\mathfrak a_t=d_n$. By \eqref{eq:s10-H17} the last violation for
large $K$ has bounded $\ell/R$ at each fixed prefix. At $8\ell$ the normalized forcing is
$O(1/K)$ and the quadratic error $O(K/A^2)$ since $\delta_\kappa/\epsilon_\kappa^2=A^{-2}$.
Take $K\to\infty$ with $K/A^2\to0$ and prefix errors vanishing along the diagonal, then use
fixed $K$ at $TR$. Thus \eqref{eq:s6-corner} gives
\begin{align}
 \limsup_{R\downarrow0}\sup_{2R\le\ell\le u_n}
 \mathfrak e(\ell)/(d_n\ell^{m_0})&\le C,\label{eq:s10-H18}\\
 \left|\frac{\mathcal P_{TR}(H_*)}{Z_*d_n}-\frac{\mathfrak b_m}{\mathfrak s_D}\right|
 &\le CA^{-2}+o_D(1)\qquad(T\ge8\ \text{fixed}).\label{eq:s10-H19}
\end{align}
Thus \eqref{eq:s10-H5} and Proposition~\ref{prop:s6-inner-limit} give
\eqref{eq:s6-inner-energy} and identify the coefficient in \eqref{eq:s10-H4}
in the successive sample and aperture limits.

\paragraph{Choice of forcing.}
For $p<d/2+d/(4+2kd)$ choose $a_0$ small and $\theta$ just above $(kd+2-a_0)/(kd+3-2a_0)$. At
$a_0=0$ this fraction is $d/(2p_d)$ and $\beta_{\rm cur}=kd/(kd+2)<1$. Thus $2p\theta<d$,
$0<\theta<1$ and \eqref{eq:s10-H1} hold for small $\kappa$. Since $R\asymp_D
h^{(1+\beta_{\rm cur})/(2-a)}$, $h^2\ll s_nR$ is exactly
$2\theta>1+\theta(1+\beta_{\rm cur})/(2-a)$. Also $s_n\ll h\ll R$, $h/\alpha_0^2\to0$ by
powers, including $\sqrt n h^2\to0$ in $d=3$.

For $\mathsf A=cI$ the singular gradient of $F_D^0$ dominates the regular one in a small
sector. Choose an arbitrarily small closed ball inside the unchanged cone avoiding earlier
patches and an axis with $\partial_1 F_D^0$ of strict sign there. Shrink the cone neighborhood
accordingly. Take a nonzero nonnegative bump $q_0\in C_c^\infty$ in the ball. With $K_\sharp$ fixed as above
and small $\eta'\ne0$, set
\[
 a_x(u)=1+\eta' q_0(x)\big(\cos(K_\sharp u_1)+\1_{\{k=2\}}\sin(2K_\sharp u_1)\big).
\]
Use \eqref{eq:s9-B6} with multiplier in $[1/2,2]$. For $k=2$ both proposals equal $\mu_h$. For
$k=1$ set $p_x(u)=1+\1_{\{\sin(K_\sharp u_1)>0\}}$ on a box around $\supp q_0$ inside the ball. Keep
old marks elsewhere and one where unmarked. With $p_X(x)=p_x(x/\lambda_h)$, $c_0=\mu_h(1/p_X)$
the proposals $\mu_h/(c_0p_X),\mu_h$ and raw weights $p_X,1$ give effective law $\mu_h$. Old
profiles are fixed functions of position with zero fast response.

The singular parts cancel. Subtracting weak equations and testing by the difference gives
$\|\nabla(F_D-F_D^0)\|_2\le C\|\mathsf A-cI\|_\infty
\|\nabla F_D^0\|_{2,\supp q_0}=O_D(|\eta'|)$. By Theorem~\ref{thm:signed-current} and
Proposition~\ref{prop:importance-current} set
\[
 C_{\rm cur}=
 \begin{cases}
 -(1-2^{-2})2^{2d-1}\displaystyle\int_D (Z_*/c(x))\Gamma_{a_x}\cdot\nabla F_D\,dx,&k=2,\\
 -2^{d-1}c_{0,*}\displaystyle\int_D\Gamma^{(2)}_{a_x,p_x}\cdot\nabla F_D\,dx,&k=1 .
 \end{cases}
\]
By \eqref{eq:s9-P1} and \eqref{eq:s9-I6} the leading terms involve $(\eta'
q_0)^3\partial_1F_D^0$ and $\eta' q_0\partial_1F_D^0$, respectively, with nonzero coefficients
of fixed sign. Choose the sign for $C_{\rm cur}>0$. Only $c_{0,*}$ in the second line
involves $Z_*$. In either case
\begin{equation}\label{eq:s10-A1}
 \mathcal R(F_{v,h})=(n/m)^k C_{\rm cur} B_{\rm cur}+o_D(B_{\rm cur}).
\end{equation}
For fixed small $v$ the test uses $F_D$ on the ball. In the ordinary case orders one and two
cancel. Demand minus flow gives $-\E C_3-\E_{\rm pair}C_4$ with multiplier $-(-2+3)$ by
\eqref{eq:s9-B1}, $N^{-2}-M^{-2}=3/(4m^2)$ and $\lambda_h^{1-2d}=(2/h)^{2d-1}$. The subtracted
means pair with centered linear terms. The cumulant and \eqref{eq:s9-F4} gain powers. Pure
endpoint terms from the log expansion pair with rows of integrated absolute
defect $O_D(h^2)$ by
\eqref{eq:s10-H13}, as after \eqref{eq:s9-F14}. Higher products cost $O_D(h\alpha_0^5L^C)$ by
\eqref{eq:s2-G7}. For importance weights \eqref{eq:s9-I2}--\eqref{eq:s9-I7} give the negative
quadratic term with $c_{0,*}\lambda_h^{1-d}/m$ and negligible linear and higher errors.
In particular $m^{-k}\lambda_h^{1-kd}=2^{kd-1}(n/m)^k B_{\rm cur}$.
Penalization is negligible in both.

For $v\ge h^{\gamma_0}$ derivative losses are fixed powers of $1/v$, absorbed by choosing
$\gamma_0$ small. A polynomial mesh in $v$ suffices by polynomial derivative bounds, with high
moments covering all $m,M$ simultaneously. For the deterministic limits \eqref{eq:s9-B10},
\eqref{eq:s9-I5} first truncate at fixed $v_0$. Smaller shells cost $C_D\ell^{1-a}$ by scaled
kernel bounds and Gaussian differences. Sum and send $v_0\downarrow0$. This uses smoothness
only away from zero. Since $a_x=1$ off a compact subset of the ball, $\chi(x,u)=0$ there and
no patch-boundary jump occurs. For \eqref{eq:s10-H2} use \eqref{eq:s3-cubic-res} and
\eqref{eq:s2-cut} for ordinary weights, or \eqref{eq:G8} at even time $\asymp h^{-2}$ for
importance weights in $d\ge4$ since $\delta_n h^{(d-2)/2}\lesssim b_{\rm cur} L^J$.
Dimension three uses \eqref{eq:s10-H20}. All estimates apply to the random $M$ without
conditioning or replacing the sample normalization.

Finally choose $\mathfrak s_D=Z_*C_{\rm cur}/[(d-2+2a)I_\kappa(1+2\eta_z)]$ before
choosing $n$, then determine $R$ by \eqref{eq:s10-H1}. With
$m_1=\lfloor n((1+2\eta_z)/(1-2\eta_z))^{1/k}\rfloor<2n$, \eqref{eq:s10-A1} verifies
\eqref{eq:s10-H3}--\eqref{eq:s10-H4} with the asserted decreasing coefficient. This proves
Theorem~\ref{thm:current-outer}.

\section{Assembly, unpenalized cost restoration, and fixed-law quantifiers}\label{sec:assembly}

To prove Theorem~\ref{thm:main-lower}, fix a column, $d$ and $p<p_d$. Use base
size $n$, $s_n=n^{-1/d}$, $\delta_\kappa=\kappa^2$, $\xi_0=a_0/8$ and
$\epsilon_\kappa=\kappa^{9/10}$. Keep $c_R$ and $\tau=\varepsilon/2=h^2/2$ fixed
throughout each window.

\subsection{Empirical compactness, inner identification and positive corner surplus}

\paragraph{Windows.}
For ordinary samples in $d=2,3$ take $N=M=m\in[n,2n]$ as in
Section~\ref{sec:fluct-outer}. This also covers planar importance sampling.
Choose $a_0$ small ($a_0<0.001$ in $d=3$) and $b_h$ satisfying \eqref{eq:s8-A1}
and $2b_hp<1$. The lower endpoints tend to $3/8,7/24$ respectively, and strict
inequalities at $a_0$ persist for small $\kappa$. Take $h=n^{-b_h}$,
$d_n=\sigma_D\sigma_n$, $\sigma_n=n^{-1/2}$ and $n$ nearest to
$(\sigma_D/(\delta_\kappa R^{2-a}))^2$. Extend $F_D$ by zero on the addition.
Write $z_m^{\rm raw}=(\alpha-\beta)F_D$ as in Section~\ref{sec:fluct-outer}.
The normalized coefficient $z_m$ uses the same $d_n$ throughout the window.
By the partial-sum limit there, for $m=\lfloor nt\rfloor$ on $[1,2]$
and standard Brownian motion $W$,
\[
 z_m=\frac{Z_D}{(d-2+2a)I_\kappa}\frac{z_m^{\rm raw}}{d_n}
 \quad\Longrightarrow\quad
 \frac{Z_D}{(d-2+2a)I_\kappa}\frac{\sqrt2\,W(t)}{t}.
\]
Indeed $\mu|_D=(Z_D/Z_\Omega)\mu_D$ gives uniformly integrable squares and paired
variance tending to $2\sigma_D^2$ at fixed prefix. Choose $0<\eta_z<1/50$ so
\eqref{eq:s7-I4} holds up to $1+3\eta_z$. Require $|z_m-1|<3\eta_z$ throughout,
$z_n<1-\eta_z$ and $z_{2n}>1+\eta_z$. For each prefactor take an open tube about
a polygonal path from zero meeting these margins after scaling and division by
$t$. Independent increments and Brownian bridges give positive probability. Each
tube works for nearby prefactors, so a finite cover of their compact positive
range gives a common lower bound for sufficiently large $n$ at each prefix.
Since $Z_D,I_\kappa\asymp1$ and $a\to a_0>0$, a single $B_0$ gives
$|z_m^{\rm raw}|\le B_0d_n$ throughout these tubes. Intersect with the
events of Theorem~\ref{thm:fluct-outer} at cost $o_D(1)$.

For $N=m$ take $M=2m$ for ordinary weights in $d\ge4$ or $M=M_m=\sum_{i\le
m}p_X(X_i)$ for importance weights in $d\ge3$. Theorem~\ref{thm:current-outer}
uses $h=n^{-b_h}$, $b_h=\theta/d$, $2b_hp<1$ and \eqref{eq:s10-H1}. On $[n,m_1]$
the coefficient \eqref{eq:s10-H4} decreases from $1+2\eta_z$ to $1-2\eta_z+o(1)$,
with estimates of probability $1-o_D(1)$ without conditioning on $M_m$. Both
constructions give $s_n\ll h\ll R$, $h^2\ll s_nR$ by powers and
$d_n\sim\delta_\kappa R^{2-a}$.

\paragraph{Passage to contacts.}
Apply Proposition~\ref{prop:s6-inner-limit} at fixed aperture and prefix.
Scale positions by $R^{-1}$, marginals and plan by $Z_\Omega/R^d$ or
$Z_{\mu_h}/R^d$ respectively. Any new modulation stays a fixed
positive distance from zero. Thus \eqref{eq:s2-winf} and $w_n=o(R)$ give local
weak convergence of both marginals to $w_\kappa\,dx$ on $D_\kappa$. Atoms
approximate its closure locally. By \eqref{eq:s8-A4} or \eqref{eq:s10-H5} and
\eqref{eq:s10-H18},
\begin{equation}\label{eq:s11-energy}
 \limsup_{R\downarrow0}\frac{E(TR)}{\delta_\kappa^2R^{d+2}}
 \le CT^{d-2+2a}\qquad(T\ge2).
\end{equation}

Call a pair significant if at least one endpoint is sampled and $J(x,y)\ge
n^{-120}$ in \eqref{eq:s6-A2}. With one sampled endpoint $J\le Cn$ by
reciprocity, so $|c_R-U-V|\le C\tau\log n$ on significant pairs. Every argument
in the domain has a sampled partner with $J\ge1$. At a sufficiently large fixed multiple of
$TR$ the energy divided by the radius to power $d+2$ is small by the decay
$T^{2a-4}$. Lemma~\ref{lem:s6-toolkit}\textup{(a)} thus confines significant partners of
$B_{TR}$ to a fixed enlargement. Indeed a ball beyond $x$ towards a distant $y$,
shifted slightly off the thin slab, contains a fully sampled short significant
anchor $(x',y')$ by volume and energy. By \eqref{eq:s6-A15},
\[
 -C(\tau\log n+\kappa^{3/2}R^2)\le (x-x')\cdot(y-y')\le CT^2R^2-cTR|y|.
\]
Both crossed pairs have a sampled end even at an unsampled argument, in either
ordering.

The remaining conditional mass $\le n^{-120}$ contributes $O(n^{-120}/R)$ to
scaled derivatives. Thus \eqref{eq:s6-A2} and the penalty gradient bound give
local Lipschitz bounds for $U(R\,\cdot)/R^2,V(R\,\cdot)/R^2$ along wing charts.
Fix one mean and bound the other by contacts and paths behind the slit. Extract
locally uniform limits $U_\kappa,V_\kappa$ and a locally weak plan limit
$\gamma_\kappa$. Localization retains both marginals. Density and $J\le Cn$ give
feasibility on the closures. Every limit of significant pairs is an equality, so
the plan is supported on contacts and every point has one. For an arbitrary
equality pair, cross it with a short support pair in the same directional
anchor ball. Feasibility gives the preceding dot-product inequality with
$R=1$ and the thermal term zero in scaled coordinates. This bounds all
partners uniformly on bounded sets, including contacts outside the support.
Lower semicontinuity in \eqref{eq:s11-energy} and $a\to a_0$ give the energy hypothesis
of Theorem~\ref{thm:inner-id}.

For $\mathcal U=U_*$ or $H_*$ and fixed $T\ge8$, \eqref{eq:s6-A6} gives
\[
 \mathcal P_T\!\left(\frac{\mathcal U(R\,\cdot)}{\delta_\kappa R^2}\right)
 =\frac{\mathcal P_{TR}(\mathcal U)}{\delta_\kappa R^{2-a}} .
\]
In scaled $L^2$ the physical interpolation error vanishes by \eqref{eq:s6-A11}.
For currents \eqref{eq:s10-H7} gives separate errors $O_T(h/R)$ and $L^1$
mismatch $O_T(h/R+\delta_\kappa)$. The $O_D(h^2L)$ shifts preceding
\eqref{eq:s10-H14} vanish in these units at fixed aperture. By \eqref{eq:s7-I1}
the divided limits are opposite as $\kappa\downarrow0$, so both averages
represent $+U$ modulo constants. The bounded angular tests converge in $L^2$
with the prescribed sign. After division by $d_n$, the leading projection
in \eqref{eq:s8-A5} is $Z_\Omega z_m^{\rm raw}/d_n$, with $Z_\Omega/Z_D\to1$.
In \eqref{eq:s10-H19} it is $Z_*\mathfrak b_m/\mathfrak s_D$.
Thus in both cases the scaled projection tends to $\lim (d-2+2a)I_\kappa z_m$
along convergent subsequences. Testing balance off the core as in the proof of
Theorem~\ref{thm:inner-id} gives exterior harmonicity before identification.
By \eqref{eq:s6-A8} the growing mode contributes $+(d-2+2a)I_\kappa z$,
so its coefficient is $z=\lim z_m$.

\paragraph{Values and derivatives at the tips.}
In units $1/M$ the source masses $p_i$ are one, two or the raw marks in the
square, rectangular or weighted cases, with common value $p_*=1,2,1$ respectively
near the tips. Targets have unit mass and $\sum p_i=M$. For the old auxiliary
plan put
\[
 \widehat U_i=U(X_i)+\tau\log p_i,\qquad
 \widehat V_j=V(Y_j)-\tau\log M,\qquad
 P^{\rm old}_{ij}=M\pi_{ij}=e^{(\widehat U_i+\widehat V_j-c_R(X_i,Y_j))/\tau}.
\]
Use the same formulas near the tips with $p_i$ replaced by $p_*$.
The raw row and column extensions of Proposition~\ref{prop:pair-insertion}
are then $\widehat U-\tau\log p_*$ and $\widehat V$, respectively.
The shift $\tau\log p_*$ is fixed between successive sizes.
All changes to physical sums are $O(\tau\log n)=o(s_nR)$.
Subtract the unpenalized cost to define
\begin{equation}\label{eq:s11-T1}
 \mathcal A_m=\widehat U(RP)+\widehat V(RQ)-2\delta_\kappa R^2,\qquad
 \frac{\mathcal A_m}{\delta_\kappa R^2}=2z_m-2+o(1).
\end{equation}
Indeed Theorem~\ref{thm:inner-id} gives $H_z,-H_z$ after division, with
respective face values $z,z$. The error vanishes as $R\downarrow0$ at fixed
prefix then $\kappa\downarrow0$, uniformly in the controlled sizes and, in the
second limit, prefixes. Otherwise select apertures decreasing to zero and a
prefix at each with violations for arbitrarily small $R$. Extract at each prefix,
then along apertures using \eqref{eq:s8-A4}--\eqref{eq:s8-A5} or
\eqref{eq:s10-H18}--\eqref{eq:s10-H19}. The inner theorem contradicts the
violations, allowing prefix-dependent sample rates.

Write $U_0(x)=\widehat U(Rx)/R^2$, $V_0(y)=\widehat V(Ry)/R^2$. In smaller fixed
boxes about $P,Q$ respectively,
\begin{equation}\label{eq:s11-T2}
 \frac{a_0\delta_\kappa}2\le\partial_rU_0(x),\partial_rV_0(y)
 \le2a_0\delta_\kappa,\qquad
 |\nabla U_0(x)|+|\nabla V_0(y)|\le C\delta_\kappa .
\end{equation}
Indeed \eqref{eq:s7-I9} applies to every limiting significant pair. In
\eqref{eq:s6-A2} these give same-wing displacements with zero penalty derivative
and the remaining mass is negligible. The limiting divided depth derivatives at
the tips are both $za_0$. Shrink the boxes by one-sided continuity and use the
preceding two limits. The absolute gradient bound holds on each wing in both
orientations.

Let $g$ be the modified scaled half-width \eqref{eq:s6-Dg1} and write
$d_x=l_x-g(r_x,v_x)$, $d_y=-l_y-g(r_y,v_y)$ for the inward lateral distances. The
tangent inequality for the lateral cost gives
\[
 |x-y|^2/2\ge2\delta_\kappa+
 2\kappa\big(g(r_x,v_x)-\kappa+g(r_y,v_y)-\kappa+d_x+d_y\big).
\]
From each tip move along the wall in depth at $v=0$, then transversely on the
wall, then laterally inward. The correction to potential depth derivatives is
$O(\delta_\kappa\epsilon_\kappa)=o(\delta_\kappa)$. Below $r=1$ the cost slope is
$2\xi_0\delta_\kappa=a_0\delta_\kappa/4<a_0\delta_\kappa/2$, so decreasing depth
loses surplus. Above it the slope $2(2A-1)\delta_\kappa$ dominates
$2a_0\delta_\kappa$. The transverse slope per unit of $|v|_1$ is
$4A\delta_\kappa$ and the inward slope $2\kappa$, both dominating
$C\delta_\kappa$. Shrinking the boxes to keep these paths inside, we get for some
$c_1>0$
\begin{equation}\label{eq:s11-T3}
 \widehat U(Rx)+\widehat V(Ry)-R^2|x-y|^2/2
 \le\mathcal A_m-c_1\delta_\kappa R^2(|x-P|+|y-Q|).
\end{equation}
Reversing the wings gives an upper bound $-c_1\delta_\kappa R^2$ by uniform
convergence.

\subsection{Pair-insertion patches and restoration of the unpenalized cost}

For $|\mathcal A_m|/(\delta_\kappa R^2)$ sufficiently small, opposite pairs
in the penalty support outside the two products of small boxes satisfy
\begin{equation}\label{eq:s11-T4}
 \widehat U(Rx)+\widehat V(Ry)-R^2|x-y|^2/2\le-c_2\delta_\kappa R^2
\end{equation}
for some $c_2>0$. The support lies in the constant-mark region for small $R$. If
\eqref{eq:s11-T4} fails take violations in the successive limits with normalized
tip surplus tending to zero and normalized left side $\ge-o(1)$.
The support has depth $r\ge1-2e>0$ in scaled coordinates. Then $z_m\to1$
by \eqref{eq:s11-T1}. By \eqref{eq:s7-I2} the endpoints have common limiting
depth and transverse coordinate and both lateral coordinates vanish. By
\eqref{eq:s7-I8} the scaled cost divided by $\delta_\kappa$ stays bounded. Thus
\eqref{eq:s6-Dg1} forces the transverse coordinate to zero. The limiting depth is
separated from one by the boxes. Above one the normalized lateral cost diverges.
Below one the limiting upper bound $2r^{a_0}$ for the potential sum is strictly
below the cost lower bound $2(1-\xi_0+\xi_0r)^2$ by the monotonicity in
\eqref{eq:s7-I4} at $z=1$ for all $0<r<1$. This excludes both
orderings.

\paragraph{The insertion path.}
At $v=0$ follow $P,(1,1),(-1,1),(-1,-1),(1,-1),Q$ in scaled coordinates. In the
core $g$ is a maximum over two affine branches and all transverse signs. Each
wing is convex with outward unit normals satisfying $a_{\alpha,\sigma}\cdot
a_{\alpha',\sigma'}\ge1-O_d(\epsilon_\kappa^2)>0$. Thus stepping opposite a
near-active normal respects all wall inequalities. Intersect with a closed ball
of radius $c\kappa R$ about the path point. Along the lateral segments the
same-depth gap to the opposite arm is $\ge2\kappa R$, giving Euclidean
clearance $\ge2\kappa R/\sqrt{1+C_d\epsilon_\kappa^2}$ by the slope bound. Thus
small $c$ excludes that arm. At any point of a terminal segment from $RQ$
of length $\le\eta\kappa R$, the triangle inequality reduces this lower
bound by at most $\eta\kappa R$. The endpoint lies on the same wing, whose
convexity keeps the entire segment there. Artificial faces have fixed relative
slack and moving laterally inward fits a comparable ball. This gives uniform patch constants and $c_R=c$ on each patch
square.

On the segment from $P=(1,\kappa,0)$ to $(1,1,0)$, inside a smaller core of fixed
size $e'>0$ independent of $\kappa$, \eqref{eq:s7-I9} bounds contact lengths by
$C\kappa^2R\ll\eta\kappa R$ on these single-wing convex patches of scale
$H=\kappa R$. For $l\ge e'/2$ the distance to $\partial\Omega$ is $\ge ce'R$
independently of $\kappa$, so interior balls of scale $H=c'e'R$ apply with
lengths $C\kappa^{2/(d+2)}R\ll\eta H$ by \eqref{eq:s7-I2}, overlapping the first
regime on $l\in[e'/2,e']$. Reflect at $Q$ and use interior balls on the remaining
segments, away from the penalty. A finite subdivision suffices at fixed aperture.
Taking $\kappa$ small first gives the required ratios also in neighborhoods of
the path. Every significant pair obeys them for sufficiently small $R$ by
compactness, at both sizes and for all points in the required patch cores.
Indeed each conditional entry is at most $CJ/n$, hence less than $Cn^{-121}$ beyond
$\eta H$. In either orientation, summing over at most $4n+2$ entries gives total conditional
mass $\le Cn^{-120}\le n^{-100}$.

Lemma~\ref{lem:quant-sampling}, \eqref{eq:s2-R1-convex}, applied with unit
weights to each proposal gives \eqref{eq:s7-R1} simultaneously by a polynomial
union bound. Advancing $m$ adds a source of mass $p_{m+1}\in\{1,2\}$ and that
many targets. Old raw masses stay fixed, so
Proposition~\ref{prop:pair-insertion}, \eqref{eq:s7-R2}, gives
\begin{equation}\label{eq:s11-T5}
 |\mathcal A_{m+1}-\mathcal A_m|
 \le C_\kappa\tau\left(1+\frac{1+R/h}{nh^d/(\log n)^{d/2}}\right)
 =o(s_nR)
\end{equation}
since $h^2\ll s_nR$ and $(s_n/h)^{d-1}(\log n)^{d/2}\to0$.

\paragraph{Selecting the surplus.}
Fix $\kappa$ small enough for these comparisons and error below $\eta_z$ in
\eqref{eq:s11-T1}. Exclude hits by either old list through lengths $2n,4n$ on the
balls of radius $d_0s_n$ about both tips. The union bound costs $\le Cd_0^d$,
leaving uniformly positive probability for small fixed $d_0$. Set
$D_*=c_1\kappa^2d_0$. Take the first $m$ with $\mathcal A_m\ge D_*s_nR/4$ in
the fluctuation window or $\mathcal A_m\le D_*s_nR/2$ in the current window.
The margins in \eqref{eq:s11-T1}, $s_n\ll R$ and \eqref{eq:s11-T5} give
$D_*s_nR/4\le\mathcal A_m\le D_*s_nR/2$ without assuming monotonicity.
Continuity of finite scaling for each mark pattern gives measurability.

Insert one source $x$ within $d_1s_n$ of $RP$ and $p_*$ targets $y_j$ within
$d_1s_n$ of $RQ$. For fixed $\kappa$ choose $0<d_1<d_0/3$ so that
$4\kappa d_1\le c_1\kappa^2d_0/32$, decreasing it further if necessary. The
cost changes by at most $4\kappa d_1s_nR+2d_1^2s_n^2$ and the sum by
$C\delta_\kappa d_1s_nR$ by \eqref{eq:s11-T2}. Thus
\[
 D_j=\widehat U(x)+\widehat V(y_j)-|x-y_j|^2/2\ge D_*s_nR/8 .
\]
For every pair in the penalty support with an old endpoint the unpenalized
numerator is $\le-c_\kappa s_nR$ by \eqref{eq:s11-T3}--\eqref{eq:s11-T4} and
the exclusion radius $d_0s_n$.

\paragraph{Restoring the cost.}
Form $A'$ by exponentiating the sum of raw potentials minus the original half
squared distance, divided by $\tau$. Keep old potentials and assign the new ones
$\widehat U(x)-D_{\min}/2$ and $\widehat V(y_j)-D_j+D_{\min}/2$, $D_{\min}=\min_j
D_j$. The new $1$-by-$p_*$ block consists of ones. Each of the two strips between
old and new indices has total $\le Cn e^{-c_\kappa s_nR/\tau}$. Indeed on the
penalty support use the individual bounds above. Elsewhere the old extended row
and column equations bound the sums by $p_*$ and one before the decreases of at
least $D_{\min}/2$. On the old block
\[
 P^{\rm old}_{ij}\le A'_{ij}=P^{\rm old}_{ij}e^{P_0(X_i,Y_j)/\tau}
 \le P^{\rm old}_{ij}+e^{-c_\kappa s_nR/\tau}.
\]
Here the penalty is nonnegative and the upper bound uses the negative numerator
wherever it acts.

Set $P^{\rm blk}=\diag(P^{\rm old},\1_{1\times p_*})$ and let $P^+$ be the
enlarged unpenalized optimum in raw units. These arrays have the same
marginals. Since $\log(P^+/A')$ is additive in the two indices, its pairing
with $P^{\rm blk}-P^+$ vanishes. Thus generalized KL satisfies
\begin{equation}\label{eq:s11-T6}
 \KL(P^{\rm blk}\Vert P^+)=\KL(P^{\rm blk}\Vert A')-\KL(P^+\Vert A')
 \le Cn^2 e^{-c_\kappa s_nR/\tau}.
\end{equation}
Indeed $P^{\rm old}_{ij}\log(P^{\rm old}_{ij}/A'_{ij})\le0$ and the mass
excess is bounded by the four block estimates. Pinsker on each unit column and
Cauchy--Schwarz bound the raw leakage by $\sqrt{2(M+p_*)\KL(P^{\rm blk}\Vert P^+)}$,
smaller than every inverse power since $s_nR/\tau$ grows polynomially. Center the
new-target indicator by $\lambda=p_* /(M+p_*)$ and predict it by the new-source
indicator minus $\lambda$. Its mean squared prediction error is the leakage
divided by $M+p_*$ and its target variance is $\lambda(1-\lambda)$. Conditional
expectation minimizes this error. The Schur quotient therefore gives $g_S/h^2\le
n^{-1}$ for the enlarged problem.

\subsection{Reverse-index counting, one fixed law and a deterministic schedule}

From independent lists of lengths $2n+1,4n+p_*$ delete one of the first $n$
source labels and an unordered set of $p_*$ of the first $n$ target labels.
The old events and the stopping index $m$ depend only on the retained lists in their original
order. In addition to these events, require the deleted observations to lie in the respective
smaller balls. Independence and the volume bounds on each wing
$\gtrsim_\kappa s_n^d$ give probability $\ge c_\kappa n^{-1-p_*}$ per choice.
These events are disjoint. A label deleted in just one choice would have
to lie in a smaller ball and also obey the exclusion for the other choice.
There are $n\binom n{p_*}$ choices. Since $m,M\ge n$, reinsertion gives exactly the prefix
$(m+1,M+p_*)$ of the original lists, up to permutations within each list.
It is square for $p_*=1$ with $M=m$ and double for $p_*=2$ with $M=2m$.
For importance weights $M_{m+1}=M_{\rm old}+1$ since the inserted mark is one.
Permuting within prefixes preserves the gap. Hence with probability $\ge
c'_\kappa>0$ some pair in the following deterministic set has $g_S/h^2\le
n^{-1}$. Take $n+1\le N\le2n+1$ with the prescribed ordinary ratio or all integer
$N\le M\le2N$ for importance weights.

\paragraph{One domain and one law.}
Keep this aperture. Choose each new patch and mark box, if needed, inside an
unchanged conical neighborhood disjoint from earlier patches. After choosing
their volumes take $R_j$ small or $n_j$ large as above, with $n_j>5n_{j-1}$,
$h_j<h_{j-1}/2$ and disjoint supports in graph coordinates. Keep planar kinks. In
higher dimensions smooth each kink after its window as in
Section~\ref{sec:slit-toolkit}, at volume cost $\le2^{-j}/n_j$ including density
changes. At each later step $i$ make the patch, box, domain changes and
subsequent smoothing together cost $\le2^{-i}/n_{i-1}$. After smoothing at step
$j$ the remaining cost is therefore $\sum_{i>j}2^{-i}/n_{i-1}\le2^{-j}/n_j$.

The inverse walls give one Lipschitz graph at zero. The back region joins both
wings at every scale, giving a bounded connected nonconvex Lipschitz domain
$\Omega$. The planar angular weight takes the two values
$c_*=\tan^2(\pi a_0/2)$ and $1$. In higher dimensions the spherical
interpolation stays in $[c_*,1]$. Together with disjoint multipliers in
$[1/2,2]$ these bounds give, after normalization, a single measurable
density bounded above and away from zero. For importance sampling in $d\ge3$ keep the fixed marks
$p_X\in\{1,2\}$, proposals $\mu/(\mu(1/p_X)p_X),\mu$ and weights $p_X,1$.
For the bounded importance weights in Theorem~\ref{thm:main-lower}, the ordinary construction
with $N_m=M_m$ in Section~\ref{sec:fluct-outer} witnesses $p_2=4/3$ in $d=2$ because
$w_X\equiv w_Y\equiv1$ is admissible.

For each observation the total variation distance to its final marked law is at
most a constant times the changed volume, including all normalizers. Couple
positions and marks for at most $6n_j+3$ draws. The union bound gives error
$O(2^{-j})\to0$. Under the final law let $E_j$ denote the event that some
candidate unpenalized gap in window $j$ satisfies $g_S/h_j^2\le n_j^{-1}$. Thus
$\Prob(\limsup_j E_j)\ge\limsup_j\Prob(E_j)\ge c'_\kappa>0$.

Every inspected prefix eventually contains any given finite initial block. Hence
$\limsup_j E_j$ is invariant under finite permutations of the i.i.d.\ pairs
$(X_i,Y_i)$. By the Hewitt--Savage zero--one law
\cite[Theorem~2.5.4]{durrett2019probability}, this exchangeable event has probability one.

\paragraph{Deterministic bandwidths.}
Enumerate candidate pairs by window, then by $N$ and $M$, including all $N\le
M\le2N$ in the weighted case. For each of the finitely many sizes and mark patterns in window $j$,
positive matrix scaling and singular values are continuous even at coincidences.
On configurations in a common closed box times $[h_j^2/2,2h_j^2]$, uniform continuity gives
a common $\delta_j>0$ such that $|\varepsilon-h_j^2|<\delta_j$ changes every $g_S/\varepsilon$
by at most $n_j^{-1}$. Choose strictly decreasing values of $\varepsilon$ within the window
with $|\varepsilon/h_j^2-1|<\min(1/4,1/j,\delta_j/h_j^2)$.

For ordinary weights one may use every integer $N$ at the prescribed ratio. Since
$h_j=n_j^{-b_h}$ and $N\asymp n_j$, $\log h_N+b_h\log N$ stays bounded.
Interpolate $\log h_N$ affinely in $\log N$ between windows, preserving the
bound, and extend strictly decreasingly over the finite initial segment. In all
cases $\varepsilon_m\asymp n_m^{-2b_h}$ decreases strictly to zero. Thus
$2b_hp<1$ gives $n_m\varepsilon_m^p/(\log n_m)^q\to\infty$ for every fixed
$q\in\R$. Almost surely infinitely many windows give $g_S/\varepsilon_m\le2/n_j$,
hence limit inferior zero.

For ordinary uniform masses the exact $2\times2$ identity in Proposition~\ref{prop:preliminaries}\textup{(i)} gives
\[
 \frac{N_m+M_m}{2\varepsilon_m}\lambda_2(H)
 =\frac{g_S/\varepsilon_m}{1+\sqrt{1-\zeta_{N_m,M_m}g_S}}
 \le\frac{g_S}{\varepsilon_m}.
\]
For bounded importance weights apply the obstruction transfer in
Proposition~\ref{prop:ordinary-hessian} on the same small-gap subsequence. In
both cases nonnegativity gives $\liminf_m
(N_m+M_m)\lambda_2(H)/(2\varepsilon_m)=0$ almost surely. This proves
Theorem~\ref{thm:main-lower}.

\paragraph{Provenance statement.}
The author developed this work with extensive assistance from large language
models, in particular GPT-6.3 Astra in persistent multi-agent mode. The models
helped explore proof strategies, derive intermediate estimates, construct the
nonconvex corner obstructions and prepare this paper. The author used
cross-checks of the arguments and numerical verification of selected
identities and finite-sample calculations.

\end{document}